\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Exact Multidimensional Single-Step Contraction of Large-Step Gradient Descent under the Polyak--Lojasiewicz Condition},
  pdfauthor={Fashen Ren, Shibo Zheng},
  pdfsubject={MSC 2020: 90C26 (Primary); 90C25, 49J52, 65K05 (Secondary)},
  pdfkeywords={Polyak--Lojasiewicz inequality, gradient descent, worst-case convergence rate, Moreau envelope, involute, optimal step size, computer-assisted verification, Lean 4}
}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\let\oldtextunderscore\_
\renewcommand{\_}{\oldtextunderscore\allowbreak}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\epi}{epi}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\atantwo}{atan2}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hsp}{\mathcal{H}}
\newcommand{\FPL}{\mathcal{F}_q^{\mathrm{PL}}}
\newcommand{\FPLcvx}{\mathcal{F}_q^{\mathrm{PL,cvx}}}
\newcommand{\qt}{\tilde{q}}
\newcommand{\wq}{\omega_q}
\newcommand{\Lmax}{L_{\max}}
\newcommand{\gcvx}{\gamma_{\mathrm{crit}}^{\mathrm{CVX}}}
\newcommand{\gncvx}{\gamma_{\mathrm{crit}}^{\mathrm{NCVX}}}
\newcommand{\gcusp}{\gamma_{\mathrm{cusp}}}
\newcommand{\gsat}{\gamma_{\mathrm{sat}}}
\newcommand{\gsplit}{\gamma_{\mathrm{split}}}
\newcommand{\gdetach}{\gamma_{\mathrm{detach}}}
\newcommand{\Rbar}{\bar{R}}
\newcommand{\abar}{\bar{\alpha}}
\newcommand{\zbar}{\bar{z}}
\newcommand{\Eexact}{E_{\mathrm{exact}}}
\newcommand{\Tarr}{T_{\mathrm{arr}}}
\newcommand{\smax}{\sigma_{\max}}

\title{Exact Multidimensional Single-Step Contraction of Large-Step Gradient Descent under the Polyak--\L{}ojasiewicz Condition:\\
Moreau--Involute Reduction, Exact Phase Boundaries, Convex Subclass, Optimal Stepsizes, and Universal Speed Limits}

\author{Fashen Ren\thanks{Email: \texttt{fren483@connect.hkust-gz.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4822-8620}{\texttt{0009-0006-4822-8620}}.} \and Shibo Zheng\thanks{Email: \texttt{2023151610075@stu.scu.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4347-0098}{\texttt{0009-0006-4347-0098}}.}}

\date{December 22, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $q \in (0,1)$, $\gamma \in (0, 2)$, and let $\FPL(\Hsp)$ be the class of Fr\'echet differentiable functions $f:\Hsp \to \R$ on a real Hilbert space $\Hsp$ with $\inf_{\Hsp} f = 0$, $1$-Lipschitz gradient, and $q$-Polyak--\L{}ojasiewicz (PL) inequality $\|\nabla f(x)\|^2 \ge 2q f(x)$, with convex subclass $\FPLcvx(\Hsp)$. Cortild and Ketels~(2026) proved that the worst-case single-step gradient-descent contraction factor $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) := \sup f(x_0 - \gamma \nabla f(x_0))/f(x_0)$ equals the strongly convex rate $\max\{1-\gamma q, \gamma-1\}^2$ on $(0,1] \cup [2-q,2)$, leaving $\gamma \in (1, 2-q)$ open.

We determine this rate for every $\Hsp$ and all $(q,\gamma) \in (0,1)\times(0,2)$. For $\dim\Hsp = 1$, $\max\{1-\gamma q, \gamma-1\}^2$ is exact everywhere. For $\dim\Hsp \ge 2$, a Moreau--involute reduction equates $\rho_{\mathrm{PL}}(\gamma, q; \Hsp)$ on $(1, 2-q)$ to an exact $1$D variational maximum $\Phi(\gamma, q)$ attained explicitly in $\R^2$, yielding a three-phase diagram with algebraic boundaries $\gcvx(q) < \gncvx(q) < 2-q$: the rate equals $(\gamma-1)^2$ on $[\gncvx(q), 2)$ (and on $[\gcvx(q), 2)$ for $\FPLcvx$), strictly exceeds the $1$D bound throughout $(1, \gncvx(q))$, and separates $\FPL$ from $\FPLcvx$ on $[\gcvx(q), \gncvx(q))$. We establish the parallel convex theory, the exact optimal convex stepsize $\gamma_{\mathrm{CVX}}^*(q)$ ($q \to 0^+$ speed limit $c_{\mathrm{CVX}} = 4$), a slower nonconvex speed limit $c_{\mathrm{NCVX}} \approx 2.8587 < 4$ ($\gamma_{\mathrm{NCVX}}^*(0^+) \approx 1.8440 < 2$), and the shared $q \to 1^-$ multiplier $\pi^2/4$. All proofs are analytic; $\rho_{\mathrm{PL}} = \Phi$ on $(1, 2-q)$ is also formalized in Lean~4, with code and exact-arithmetic cross-checks at \url{https://github.com/nut109/pl-large-step-gd-exact-rate}.


\end{abstract}

\section{Introduction, Prior Art, and Summary of Results}
\label{sec:intro}

\subsection{Problem Formulation}
Fix $q \in (0,1)$ and $\gamma \in (0, 2)$ (with primary focus on the intermediate regime $\gamma \in (1, 2-q)$). For any real Hilbert space $\Hsp$ with $\dim\Hsp \ge 1$ (inner product $\langle \cdot, \cdot \rangle$ and norm $\|\cdot\|$, specializing to Euclidean $\R^d$ with $\|\cdot\|_2$ when $\dim\Hsp = d < \infty$), let $\FPL(\Hsp)$ be the class of everywhere Fr\'echet differentiable functions $f:\Hsp \to \R$ satisfying three global conditions:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item \emph{Infimum normalization}: $\inf_{x \in \Hsp} f(x) = 0$;
\item \emph{Global $1$-smoothness}: $\|\nabla f(x) - \nabla f(y)\| \le \|x - y\|$ for all $x, y \in \Hsp$;
\item \emph{Global $q$-Polyak--\L{}ojasiewicz (PL) inequality}: $\|\nabla f(x)\|^2 \ge 2q f(x)$ for all $x \in \Hsp$,
\end{enumerate}
where $\nabla f(x) \in \Hsp$ denotes the Riesz gradient of $f$ at $x$. Let $\FPLcvx(\Hsp) := \{f \in \FPL(\Hsp) : f \text{ is convex}\}$ denote the convex subclass. By scale invariance ($f \mapsto L_{\mathrm{Lip}}^{-1} f$), fixing the smoothness constant to $1$ and the PL constant to $q = \mu/L_{\mathrm{Lip}} \in (0,1)$ entails no loss of generality. Conditions~(i)--(iii) automatically imply $f \in C^{1,1}(\Hsp)$ and nonempty minimizer set $\{x \in \Hsp : f(x) = 0\} \neq \emptyset$ (unit-step gradient descent $u_{k+1} = u_k - \nabla f(u_k)$ is Cauchy in the complete space $\Hsp$ with $f(u_k) \le (1-q)^k f(u_0) \to 0$).

For any real Hilbert space $\Hsp$ with $\dim\Hsp \ge 1$, we study the exact worst-case single-step contraction factor of gradient descent with step size $\gamma$:
\begin{equation}
\label{eq:rho-def}
\rho_{\mathrm{PL}}(\gamma, q; \Hsp) := \sup\left\{ \frac{f\big(x_0 - \gamma \nabla f(x_0)\big)}{f(x_0)} \;\middle|\; f \in \FPL(\Hsp),\; x_0 \in \Hsp,\; f(x_0) > 0 \right\},
\end{equation}
and set $\rho_{\mathrm{PL}}(\gamma, q) := \sup_{d \in \Z_{\ge 1}} \rho_{\mathrm{PL}}(\gamma, q; \R^d)$ and $\rho_{\mathrm{PL}}^{(d)}(\gamma, q) := \rho_{\mathrm{PL}}(\gamma, q; \R^d)$, together with the convex counterparts $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q)$ (over $\FPLcvx$). We prove below that $\rho_{\mathrm{PL}}(\gamma, q; \Hsp)$ is independent of $\Hsp$ for every real Hilbert space with $\dim\Hsp \ge 2$ (finite- or infinite-dimensional), coinciding with $\rho_{\mathrm{PL}}(\gamma, q) = \rho_{\mathrm{PL}}^{(2)}(\gamma, q)$ (and analogously for $\rho_{\mathrm{PL}}^{\mathrm{cvx}}$). Because $\FPL(\Hsp)$ contains the $1$-smooth $q$-strongly convex functions $\mathcal{F}_{q,1}(\Hsp)$ and in particular the rank-one quadratics $f_1(x) = \frac{q}{2}\langle x, e_1 \rangle^2$ and $f_2(x) = \frac{1}{2}\langle x, e_1 \rangle^2$ (for any unit vector $e_1 \in \Hsp$), one always has the trivial lower bound
\begin{equation}
\label{eq:1d-lb}
\rho_{\mathrm{PL}}(\gamma, q; \Hsp) \ge \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) \ge \max\{1 - \gamma q,\, \gamma - 1\}^2.
\end{equation}
The two quadratic branches cross at the cusp step size $\gcusp(q) := \frac{2}{1+q} \in (1, 2-q)$, where $\max\{1 - \gamma q, \gamma - 1\}^2 = \bigl(\frac{1-q}{1+q}\bigr)^2$.

\subsection{Prior Art and Known Bottlenecks}
For the strongly convex class $\mathcal{F}_{q,1}(\R^d)$, Taylor, Hendrickx, and Glineur~\cite{Taylor2018} used exact finite-point interpolation and performance estimation semidefinite programs (PEP-SDPs) to prove that $\rho_{\mathrm{SC}}(\gamma, q) = \max\{1 - \gamma q, \gamma - 1\}^2$ for every $\gamma \in (0, 2)$. Under the weaker global $q$-PL inequality (see Karimi, Nutini, and Schmidt~\cite{Karimi2016,Karimi2026} for the classical rate $1 - \gamma q(2 - \gamma)$ and PL/QG/EB/KL taxonomy), however, exact finite-point interpolation conditions are unknown.

Consequently, standard PEP-SDP relaxations combining $\mathcal{F}_{-1,1}$ pairwise smoothness with pointwise PL constraints---including the canonical one-step analysis of Abbaszadehpeivasti, de Klerk, and Zamani~\cite{Abbaszadeh2023}, the one-point algebraic strengthening of Rubbens, Hendrickx, and Taylor~\cite{Rubbens2026JNAO} (see also~\cite{Rubbens2026MP,Goujaud2024}), and the multi-step analytical primal-dual PEP-SDP solution of Hong and Ling~\cite{Hong2026}---remain provably loose on $\gamma \in (1, 2-q)$. For convex functions satisfying the PL inequality, one-step bounds that cover large step sizes are given in~\cite[Theorem~3 and Corollary~1]{Abbaszadeh2023} and~\cite[Theorem~3]{Kong2026}; Remark~\ref{rem:convex-prior} compares them with Theorems~\ref{thm:L7} and~\ref{thm:L8}.

The exact origin of the present problem is the recent paper of Cortild and Ketels~\cite{Cortild2026}. Using a two-point characterization of the PL condition derived from normalized gradient ascent, they proved that
\[
\rho_{\mathrm{PL}}(\gamma, q) = \max\{1 - \gamma q,\, \gamma - 1\}^2 \qquad \forall\, \gamma \in (0, 1] \cup [2 - q, 2).
\]
On the intermediate regime $\gamma \in (1, 2 - q)$, however, their analysis discards two nonnegative quadratic residuals and obtains only the non-tight upper bound
\begin{equation}
\label{eq:ck-bound}
\rho_{\mathrm{PL}}(\gamma, q) \le 1 - \gamma q(3 - \gamma - q) \qquad \text{\cite[Theorem~3.1]{Cortild2026}},
\end{equation}
which leaves a factor-of-$2$ gap at $(q, \gamma) = (1/2, 4/3)$ ($2/9$ versus $1/9$). Remark~3.2 of~\cite{Cortild2026} notes that retaining one residual extends exactness of $(\gamma - 1)^2$ slightly below $2 - q$, and Section~5 explicitly leaves the exact rate on $\gamma \in (1, 2 - q)$ open. Our analysis operates in the full real Hilbert-space setting of~\cite{Cortild2026} (finite- or infinite-dimensional): projecting each discrete proximal iterate cylindrically onto $\R \times [0, +\infty)$ before taking the continuous limit applies Arzel\`a--Ascoli in $\R^2$ rather than in $\Hsp$, yielding sharp upper bounds in every real Hilbert space $\Hsp$ and exact attainment whenever $\dim\Hsp \ge 2$.

Related structural results frame why this problem is subtle. Kassing and Kruse~\cite{Kassing2026} showed that local \emph{asymptotic} GD rates for $C^2$ local-PL functions match strong convexity, whereas Yue, Fang, and Lin~\cite{Yue2023} demonstrated a global oracle-complexity separation between smooth PL and smooth strongly convex optimization. Boumal, Criscitiello, and Rebjock~\cite{Boumal2026} proved that every $C^\infty$ globally PL function on $\R^d$ has the nonlinear least-squares form $f(x) = f^* + \|\phi(x)\|_2^2$, and Rotaru, Glineur, and Patrinos~\cite{Rotaru2026} analyzed large-step nonconvex GD under the gradient-norm criterion using piecewise-quadratic worst-case constructions. None of these works resolves single-step function-value contraction on $(1, 2-q)$.

\subsection{Main Theorem and Summary of Results}
A sharp geometric contrast governs the problem. In dimension $d = 1$ (Proposition~\ref{prop:1d-exact}), $\rho_{\mathrm{PL}}^{(1)}(\gamma, q) = \max\{1 - \gamma q, \gamma - 1\}^2$ holds on all of $(0, 1) \times (0, 2)$ by a short Intermediate Value Theorem argument on $\sqrt{2f}$. Whenever $\dim\Hsp \ge 2$, however, the gradient $\nabla f(x_0 - s \nabla f(x_0))$ can rotate into a direction orthogonal to $\nabla f(x_0)$ while keeping $\|\nabla f\|^2 \ge 2q f > 0$, allowing $f$ to bend upward along the step without approaching a minimizer.

To capture this rotation exactly across all real Hilbert spaces $\Hsp$ without finite-point PEP relaxations, we work in the Moreau dual representation $f(x) = \inf_{u \in \Hsp}\{\psi(u) + \frac{1}{2}\|x - u\|^2\}$ ($\tilde{\psi}(u) = \psi(u) + \frac{1}{4}\|u\|^2$ closed proper convex). Setting $\qt := \frac{q}{1-q} > 0$, iterating the proximal map of $\psi$, projecting the discrete iterates cylindrically onto $\R \times [0,\infty)$, and passing to the continuous limit in $\R^2$ reduces the Hilbert-space problem to maximizing distance from $x_1 = (1-\gamma, 0)$ over planar $1$-Lipschitz curves avoiding a growing sphere $\|w(s) - 2e_1\|_2 \ge \Rbar(s)$ (and a moving half-space $w_1(s) \le -\qt Ls + \frac{\qt}{2}s^2$ in $\FPLcvx$); Figure~\ref{fig:geometry} shows the planar geometry and Figure~\ref{fig:rate} shows the resulting contraction rate. Solving the associated Eikonal/involute reachability problem yields sharp upper bounds in every real Hilbert space $\Hsp$, while taking the Moreau envelope of an explicit potential on the convex hull of the optimal obstacle arc and its tangent ray yields matching closed-form extremizers in $\R^2$ that lift isometrically to every $\Hsp$ with $\dim\Hsp \ge 2$.

With the obstacle curve $\zbar(s; L)$, turning angle $\Theta(s; L) = \wq\Delta\phi(s; L) - \arcsin(\qt L)$ ($\wq := \sqrt{(1+q)/(2q)} > 1$), first vertical tangent $s_{\mathrm{cut}}(L)$, two-branch objective $\Eexact(\gamma, q, L)$, and normalized ratio $R(\gamma, q, L) := \Eexact(\gamma, q, L)/(\frac{1}{2} + \frac{\qt}{2}L^2)$ ($R(\gamma, q, 0) := (\gamma-1)^2$) defined explicitly in Section~\ref{sec:L2}, our main synthesis theorem resolves the exact contraction rate across the entire parameter domain $(0, 1) \times (0, 2)$.

\begin{theorem}[Exact Worst-Case Single-Step PL Contraction Rate]
\label{thm:MAIN}
Fix $q \in (0, 1)$, and set $\qt := \frac{q}{1-q} > 0$, $\alpha_q := \frac{2q}{1+q} \in (0, 1)$, and $\wq := \alpha_q^{-1/2} = \sqrt{\frac{1+q}{2q}} > 1$. Denote by $\rho_{\mathrm{PL}}^{(d)}(\gamma, q)$ the dimension-$d$ restriction of~\eqref{eq:rho-def}. Define the exact algebraic critical step sizes
\begin{equation}
\label{eq:crit-def}
\gcusp(q) := \frac{2}{1 + q},
\qquad
\gcvx(q) := \frac{2q - 1 + \sqrt{1 + 4q - 4q^2}}{2q},
\qquad
\gncvx(q) := \frac{1 + \sqrt{\frac{9 - 7q}{1 + q}}}{2},
\end{equation}
which are the cusp and the unique roots in $(1, 2 - q)$ of $P_{\mathrm{cvx}}(\gamma, q) := q\gamma^2 + (1 - 2q)\gamma - 2(1 - q) = 0$ and $P_{\mathrm{ncvx}}(\gamma, q) := (1 + q)\gamma^2 - (1 + q)\gamma - 2(1 - q) = 0$, respectively. Then:
\begin{enumerate}[label=(\Roman*),leftmargin=2.2em,itemsep=3pt]
\item \emph{Exact variational formula, universal Hilbert-space upper bound, and exact $d = 2$ attainment.} For every $(q, \gamma) \in (0, 1) \times (1, 2 - q)$ and every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$ (finite- or infinite-dimensional),
\begin{equation}
\label{eq:main-phi}
\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}(\gamma, q) = \rho_{\mathrm{PL}}^{(2)}(\gamma, q) = \Phi(\gamma, q) := \max_{L \in [0, 1/\qt]} \frac{\Eexact(\gamma, q, L)}{\frac{1}{2} + \frac{\qt}{2}L^2}.
\end{equation}
For every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), every $f \in \FPL(\Hsp)$, and every $x_0 \in \Hsp$ with $f(x_0) > 0$, $f(x_0 - \gamma\nabla f(x_0))/f(x_0) \le \Phi(\gamma, q)$; the maximum in~\eqref{eq:main-phi} is attained at some $L^* \in [0, 1/\qt]$ and achieved identically by an explicit closed-form $f^* \in \FPL(\R^2)$ ($f_{q, L^*, u_0(L^*)}$ of Theorem~\ref{thm:L4} if $L^* > 0$, or $\frac{1}{2}x_1^2$ if $L^* = 0$), lifting isometrically to every $\Hsp$ with $\dim\Hsp \ge 2$.
\item \emph{Exact three-phase diagram across $\gamma \in (0, 2)$.} Everywhere on $q \in (0, 1)$, $1 < \gcusp(q) < \gcvx(q) < \gncvx(q) < 2 - q < 2$, partitioning $(0, 2)$ into three exact phases (for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{Phase~I ($\gamma \in (0, 1]$)}: $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = (1 - \gamma q)^2 = \max\{1 - \gamma q, \gamma - 1\}^2$.
\item \textbf{Phase~II ($\gamma \in (1, \gncvx(q))$)}: $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > \max\{1 - \gamma q, \gamma - 1\}^2$ strictly everywhere, connecting continuously to Phase~I via $(1 - \gamma q)^2 < \Phi(\gamma, q) \le (1 - (2-\gamma)q)^2$ as $\gamma \to 1^+$ and to Phase~III via $(\gamma - 1)^2 < \Phi(\gamma, q) \le (\gamma - 1)^2 + \frac{\gamma(1-q)(-P_{\mathrm{ncvx}}(\gamma,q))}{(1+q)\gamma + 1 - q}$ as $\gamma \to \gncvx(q)^-$.
\item \textbf{Phase~III ($\gamma \in [\gncvx(q), 2)$)}: $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = (\gamma - 1)^2 = \max\{1 - \gamma q, \gamma - 1\}^2$ (attained at $L^* = 0$ on $[\gncvx(q), 2-q)$), while $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = (\gamma - 1)^2$ holds already on $[\gcvx(q), 2)$.
\end{itemize}
\item \emph{Global refutation of the $1$D quadratic rate, sharp dimension threshold $d = 2$, and nonconvex-vs-convex separation.} The $1$D quadratic rate fails strictly on all of $\{(q,\gamma) \in (0,1)\times(1,2-q) : \gamma < \gncvx(q)\}$ in every real Hilbert space with $\dim\Hsp \ge 2$, whereas $\rho_{\mathrm{PL}}^{(1)}(\gamma, q) = \max\{1 - \gamma q, \gamma - 1\}^2$ holds on all of $(0, 1) \times (0, 2)$; hence $d = 2$ is the exact sharp dimension threshold. Moreover, $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > (\gamma - 1)^2 = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ strictly on $[\gcvx(q), \gncvx(q))$ for every $q \in (0, 1)$ and every $\Hsp$ with $\dim\Hsp \ge 2$.
\item \emph{Envelope-Theorem first-order characterization and algebraic-vs-transcendental structure.} For every $(q, \gamma) \in (0, 1) \times (1, 2 - q)$, $R(\gamma, q, \cdot) \in C^1([0, 1/\qt])$ with exact Envelope-Theorem derivative (Theorem~\ref{thm:MAIN-env}), strictly positive throughout interior Branch~B. Every global maximizer $L^* > 0$ in Phase~II is either (Type~I) the boundary-detachment endpoint $L^* = 1/\qt$ in Branch~B---which is feasible iff $\gamma \in (1, \gsat(q)]$ (where $\gsat(q) \equiv \gsplit^{\mathrm{NCVX}}(q) \in (1, \gcusp(q))$), globally unique on $(1, 1 + \varepsilon_{\mathrm{glob}}(q))$, and collapses to the closed scalar trigonometric expression $R(\gamma, q, 1/\qt) = [(1+q)\cos\phi_d - q(\gamma+1)\cos(\wq\phi_d)]^2$---or (Type~II) an interior strict Branch-A stationary point $(L^*, s^*)$ solving the coupled two-variable system $\{H_s = 0,\, \partial_L R = 0\}$ (necessarily forced on $(\gsat(q), \gncvx(q)) \supset [\gcusp(q), \gncvx(q))$). On dense rational-frequency slices $\wq \in \Q_{>1}$, both types reduce completely to Chebyshev-radical algebraic equations (explicitly rational in $\gamma$ on Type~I for $q \in \{1/7, 1/17\}$); for irrational $\wq \notin \Q$, both types are genuinely transcendental equations mixing incommensurable circular frequencies (Proposition~\ref{prop:MAIN-alg-trans}).
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Roadmap of the main results in this paper. Every theorem and proposition is proved analytically in the indicated section, while the numerical witnesses and benchmarks of Section~\ref{sec:L6} are exact-arithmetic computations; the last column summarizes the companion machine checks (Lean~4 formal proofs and exact-arithmetic rational/decimal cross-checks, detailed in Section~\ref{sec:verification-scope}).}
\label{tab:status-overview}
\begin{tabular}{@{}p{0.13\textwidth}p{0.36\textwidth}p{0.09\textwidth}p{0.35\textwidth}@{}}
\toprule
Result & Content & Section & Companion machine checks \\
\midrule
Theorem~\ref{thm:L1} & Exact Moreau equivalence ($\FPL$, $\FPLcvx$) and Hilbert-space proximal curve reduction & \S\ref{sec:L1} & Rational algebra \& Sturm; Lean~4 (Part~2, every Hilbert space $\Hsp$) \\
Theorem~\ref{thm:L2} & Closed-form obstacle curve $\zbar(s)$, Frenet geometry, two-branch $\Eexact(\gamma,q,L)$, pre-cut ordering & \S\ref{sec:L2} & Rational/decimal algebra \& geometry; Lean~4 (Parts~1--3) \\
Theorem~\ref{thm:L3} & Universal involute reachability upper bound $f(x_1)/f(x_0) \le \Phi(\gamma,q)$ & \S\ref{sec:L3} & Rational algebra; Lean~4 (Part~3) \\
Theorem~\ref{thm:L4} & Explicit $2$D extremizer family $f_{q,L,u_0} \in \FPL(\R^2)$ attaining $\Phi(\gamma,q)$ everywhere & \S\ref{sec:L4} & Rational/decimal algebra \& KKT; Lean~4 (Parts~1--3) \\
Theorem~\ref{thm:L5} & Exact algebraic phase boundaries $\gcvx < \gncvx$, 5-line Phase~III bounds, global separation & \S\ref{sec:L5} & Rational/decimal algebra \& Sturm; Lean~4 (Part~1 \& Part~2 arithmetic) \\
Section~\ref{sec:L6} & 7 rational $d=2$ witnesses, 11 branch-and-bound (B\&B) benchmarks, $d=1$ exactness (Prop.~\ref{prop:1d-exact}) & \S\ref{sec:L6} & Rational (31/31) \& decimal (5/5 suites); Lean~4 (Prop.~\ref{prop:1d-exact}) \\
Theorem~\ref{thm:L7} & Complete convex $q$-PL characterization $\rho_{\mathrm{PL}}^{\mathrm{cvx}} = \Phi^{\mathrm{CVX}}$, $d=2$ attainment, separation on $(1,\gcvx)$ & \S\ref{sec:L7} & Rational/decimal extension verifiers (witnesses \& algebra) \\
Theorem~\ref{thm:L8} & Optimal stepsize $\gamma_{\mathrm{CVX}}^*(q)$, universal speed limit $c_{\mathrm{NCVX}} < 4$, $\pi^2/4$ limit, $\gdetach \equiv \gsplit$ & \S\ref{sec:L8} & Rational (7/7) \& decimal (4/4 suites) extension verifiers \\
\midrule
Theorem~\ref{thm:MAIN} & Synthesis (Phases~I--III, $d=2$ threshold, Envelope-Theorem system, algebraic vs.\ transcendental) & \S\ref{sec:intro}, \S\ref{sec:MAIN} & All exact-arithmetic verifiers; Lean~4 (Part~I, all $\Hsp$, as supremum) \\
\bottomrule
\end{tabular}
\end{table}

\input{figures/fig_rate}

\begin{remark}[Scope Note: Exact Form on Phases~I--III and Accompanying Verification]
\label{rem:main-scope}
All theorems and propositions in this paper are proved analytically; Part~(I) of Theorem~\ref{thm:MAIN} is additionally formally proved in Lean~4 for every real Hilbert space $\Hsp$ (finite- or infinite-dimensional, with $\dim\Hsp \ge 2$ for the equality and $\dim\Hsp \ge 1$ for the upper bound) with $\Phi$ expressed as a supremum (Section~\ref{sec:verification-scope}), and Table~\ref{tab:status-overview} lists the exact-arithmetic computer cross-checks accompanying each section (all code, logs, and Lean proofs are archived at \url{https://github.com/nut109/pl-large-step-gd-exact-rate}). Across the intermediate domain $(0, 1) \times (1, 2 - q)$, $\rho_{\mathrm{PL}}(\gamma, q)$ has the exact elementary closed form $(\gamma - 1)^2$ on Phase~III $[\gncvx(q), 2-q)$ (and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) = (\gamma - 1)^2$ on $[\gcvx(q), 2-q)$). On Phase~II $(1, \gncvx(q))$, $\rho_{\mathrm{PL}}(\gamma, q)$ equals the exact compact $1$D variational formula $\Phi(\gamma, q)$, characterized analytically via the Envelope-Theorem stationary system $\partial_L R = 0$ (Section~\ref{sec:MAIN}): this system reduces to coupled Chebyshev-radical algebraic equations on dense rational-frequency slices $\wq = \sqrt{(1+q)/(2q)} \in \Q_{>1}$ (collapsing to the explicit scalar root equation~\eqref{eq:MAIN-phi-d} at $L = 1/\qt$ on right-endpoint Branch~B, and to rational functions of $\gamma$ at $q = 1/7, 1/17$), and to coupled transcendental equations mixing incommensurable circular frequencies for irrational $\wq$. In particular, no root-free elementary formula in $(\gamma, q)$ is claimed on Phase~II; Theorems~\ref{thm:MAIN}, \ref{thm:L7}, and~\ref{thm:L8} give the exact variational, Envelope-Theorem, and asymptotic characterizations.
\end{remark}

\subsection{Notation}
Throughout the paper, $q \in (0, 1)$, $\qt := \frac{q}{1-q} > 0$, $\Lmax := \frac{1}{\qt} = \frac{1-q}{q}$, $f_0(L) := \frac{1}{2} + \frac{\qt}{2}L^2$, $\alpha_q := \frac{2q}{1+q} = \frac{2\qt}{2\qt+1} \in (0,1)$, $1 - \alpha_q = \frac{1-q}{1+q} = \frac{1}{2\qt+1}$, and $\wq := \alpha_q^{-1/2} = \sqrt{\frac{1+q}{2q}} > 1$. We write $\mathcal{T}_k, \mathcal{U}_k$ for the Chebyshev polynomials of the first and second kind ($\mathcal{T}_k(\cos\vartheta) = \cos(k\vartheta)$, $\mathcal{U}_{k-1}(\cos\vartheta)\sin\vartheta = \sin(k\vartheta)$), $\|\cdot\|$ and $\langle \cdot, \cdot \rangle$ for the norm and inner product on a real Hilbert space $\Hsp$ (writing $\|\cdot\|_2$ specifically on $\R^2$, where $e_1 = (1,0)$ and $e_2 = (0,1)$), and $(a_1, a_2) \times (b_1, b_2) := a_1 b_2 - a_2 b_1$ for the planar cross product. For $g : \Hsp \to \R \cup \{+\infty\}$, $\dom(g) := \{u : g(u) < +\infty\}$, $\epi(g) := \{(u,t) \in \Hsp \times \R : g(u) \le t\}$, $g^*(x) := \sup_{u \in \Hsp}\{\langle x, u \rangle - g(u)\}$, and for convex $g$, $\partial g(u) := \{\varpi \in \Hsp : g(v) \ge g(u) + \langle \varpi, v-u \rangle\ \forall v\}$ with $\dom(\partial g) := \{u : \partial g(u) \neq \emptyset\}$. For a closed convex set $K \subset \R^2$, $\iota_K$ denotes its indicator function ($0$ on $K$, $+\infty$ outside), $\Pi_K$ Euclidean projection onto $K$, $N_K(v)$ its normal cone, and $T_K(v) = N_K(v)^\circ$ its tangent cone.

\paragraph{Symbols with section-local meanings.}
A few letters change meaning from one section to another; Table~\ref{tab:local-symbols} lists them. In addition, $a$, $b$, $g$, $h$, $k$, $m$, $p$, $r$, $y$, $D$, $F$, $G$, $J$, $M$, $P$, $Q$, $S$, $W$, $X$, the symbol $\Delta$ outside $\Delta\phi$, and $\Phi_0$, $\Phi_L$, $\Phi_{\mathrm{split}}$, $\Psi(\phi)$ denote auxiliary quantities that are defined where they are used and are local to that section. The only ones that persist are $F(\tau)$ of~\eqref{eq:F-def}, $P_{\mathrm{cvx}}$ and $P_{\mathrm{ncvx}}$ of~\eqref{eq:P-polys}, the front $p(u)$ and the lens $S(\cdot)$ of Section~\ref{sec:L3}, subgradients $g \in \partial\psi$, and $D = R_d + L - u_d$.

\begin{table}[ht]
\centering
\footnotesize
\caption{Symbols with section-local meanings (\S$n$ stands for Section~$n$).}
\label{tab:local-symbols}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.105\textwidth}>{\raggedright\arraybackslash}p{0.865\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$u$, $u_0$ & \S\ref{sec:L1} and its recap in \S\ref{sec:MAIN}: Moreau variable ($u(x)$: proximal point; $u_k$: proximal iterates, $u_0 = 0$). From \S\ref{sec:L2} on: arclength on the obstacle curve ($u_d$; $u_0$ as in Theorem~\ref{thm:L2}(3)). Theorem~\ref{thm:L8}: also $u^*$, $u(\gamma,\varkappa)$ in Part~(2) and $u = \alpha_L$ in the proof of Part~(1). \\
$v$ & \S\ref{sec:L1}: generic point ($v_k$: proximal minimizers). \S\S\ref{sec:L4}, \ref{sec:L7}, \ref{sec:L8}: Moreau variable (called $z$ in \S\ref{sec:L6}, where $v_k$ are vertices). Proof of Theorem~\ref{thm:L8}(2)--(3): scalars $v(s)$, $v^*$, $v_s$, $v_d$. \\
$w$ & The curve of Theorem~\ref{thm:L1}(2), except $w = \sqrt{1-p^2}$ in the proof of Theorem~\ref{thm:L2} and $w_k = v_k - z_c$ in Theorem~\ref{thm:L6-ncvx-poly}. \\
$\phi$ & \S\ref{sec:L1}: $\frac12\|\cdot\|^2 - f$ (generic in Lemma~\ref{lem:convex-prelims}). \S\S\ref{sec:L5}--\ref{sec:L6}: profile of an explicit example. \S\ref{sec:MAIN}: angles $\Delta\phi$, $\phi_d$, $\phi_{\mathrm{sat}}$. \S\ref{sec:L8}: the function in~\eqref{eq:L8-ustar}, and $\phi_0 = \arcsin(cL)$ in the $q \to 1^-$ proof. \\
$T$, $N$ & Unit tangent and normal of $\zbar$ ($T_0 = T(u_0)$, $N_0 = N(u_0)$); $T_K$, $N_K$: tangent and normal cones. $N$ is also a number of grid points (proof of Theorem~\ref{thm:L1}, where $T$ is a time horizon) or of vertices (\S\ref{sec:L6}). \\
$R$, $H$, $A$, $c$ & $R(\gamma,q,L) = \Eexact/f_0(L)$; $R_d$, $R_{\mathrm{targ}}$: distances from $x_1$; $\Rbar$: obstacle radius. $H(s)$: energy along $\zbar$; $H_1$: limit functional in the proof of Theorem~\ref{thm:L8}(2). $A$, $c$: from \S\ref{sec:L2} on, the constants in~\eqref{eq:L2-consts}. Lemma~\ref{lem:convex-prelims} and \S\ref{sec:L6} use $c$, resp.\ $H$, $H_k$, $A$, $c$, $c_0$, for constants of their own. \\
$s^*$, $u_0$, $u_d$, $R_d$ & Defined from $\zbar$ in Theorem~\ref{thm:L2}(3), like $z_0$, $T_0$, $N_0$, $p_{\mathrm{end}}$, $t_+$, $\sigma$, $\theta_0$ in \S\S\ref{sec:L3}--\ref{sec:L4}. In \S\ref{sec:L7}, and where \S\ref{sec:L8} treats the convex class: the corresponding objects for $\zbar_{\mathrm{cvx}}$. \\
$\alpha$, $\theta$ & $\alpha(s)$, $\abar(s)$: polar angles of $w(s)$, $\zbar(s)$ about $2e_1$. $\alpha_L = \arcsin(\qt L)$, $\alpha_0$, $\alpha_c$: angles of \S\ref{sec:L7}. $\alpha^*$: root of~\eqref{eq:L8-alpha-eq}. $\theta_0 = \frac{\pi}{2} + \arcsin(\qt L)$. $\theta_{\mathrm{cvx}}$: heading of $\zbar_{\mathrm{cvx}}$ ($\theta$ at $s = s_F$). $\theta_d$: Theorem~\ref{thm:L8}(3). \\
$\delta$, $\varepsilon$, $\lambda$, $\tau$, $\eta$, $t$ & $\delta = \sqrt{\alpha_q}\arcsin(\qt L)$ in Theorem~\ref{thm:L2}(2); index of $f_\delta$ in Theorem~\ref{thm:L5}(3); $\frac{\pi}{4} - \alpha^*$ in the proof of Theorem~\ref{thm:L8}(1). $\varepsilon = 1 - q$ when $q \to 1^-$. $\lambda$: convex weight (Lemma~\ref{lem:convex-prelims}), ray parameter (\S\S\ref{sec:L3}, \ref{sec:L7}), $\qt L$ (proof of Theorem~\ref{thm:L8}). $\tau$, $\eta$: proximal parameter and step (\S\ref{sec:L1}); $\tau = L - s$ (\S\S\ref{sec:L2}, \ref{sec:MAIN}). $t(v)$, $t_+(v)$: tangential coordinate (\S\S\ref{sec:L4}, \ref{sec:L7}); $t = \tan\alpha^*$ (proof of Theorem~\ref{thm:L8}(1)). Otherwise local variables. \\
Indices & $0$: value at $u_0$ ($z_0$, $T_0$, $N_0$), or limit $q \to 0^+$ in the proof of Theorem~\ref{thm:L8}(2) ($R_0$, $\Theta_0$, $H_0$, $\chi_0$, $s_0^*$). $d$: detachment ($u_d$, $R_d$, $\phi_d$), not the dimension. $s$, $L$ on $\Rbar$, $\abar$, $\zbar$, $H$, $\chi$ in \S\ref{sec:MAIN}: partial derivatives. Star: Fenchel conjugate on $g$, $\phi$, $h$ in \S\ref{sec:L1}; optimal value or extremizer elsewhere. \\
\bottomrule
\end{tabular}
\end{table}

\section{Moreau Equivalence and Proximal Curve Reduction}
\label{sec:L1}

We begin with three elementary convex-analysis facts on an arbitrary real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$) used directly in the proof of Theorem~\ref{thm:L1}.

\begin{lemma}[Convex-Analysis Preliminaries]
\label{lem:convex-prelims}
Let $\Hsp$ be a real Hilbert space with inner product $\langle \cdot, \cdot \rangle$ and norm $\|\cdot\|$.
\begin{enumerate}[label=(\Alph*),leftmargin=2em,itemsep=2pt]
\item \emph{Affine minorant and Fenchel--Moreau biconjugation.} Let $g : \Hsp \to \R \cup \{+\infty\}$ be closed (lower semicontinuous), proper, and convex. Then $g$ admits a continuous affine minorant $g(u) \ge \langle b, u \rangle + c$ on $\Hsp$, and $g^{**}(u) = g(u)$ for all $u \in \Hsp$.
\item \emph{Subdifferential sum rule with a convex quadratic.} Let $g : \Hsp \to \R \cup \{+\infty\}$ be proper convex and $Q(v) := \frac{a}{2}\|v\|^2 + \langle b, v \rangle + c$ with $a \ge 0$, $b \in \Hsp$, $c \in \R$. Then $\partial(g + Q)(u) = \partial g(u) + \{au + b\}$ for every $u \in \dom(g)$.
\item \emph{Conjugate strong convexity from a quadratic upper bound.} Let $\phi : \Hsp \to \R$ be everywhere Fr\'echet differentiable and satisfy
\begin{equation}
\label{eq:fact-c}
\phi(y) \le \phi(x) + \langle \nabla \phi(x), y - x \rangle + \frac{M}{2}\|y - x\|^2 \qquad \forall\, x, y \in \Hsp
\end{equation}
for some $M > 0$. Then $u \mapsto \phi^*(u) - \frac{1}{2M}\|u\|^2$ is convex on $\Hsp$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(A)} Since $\epi(g) \subset \Hsp \times \R$ is nonempty, closed, and convex in the Hilbert space $\Hsp \times \R$, choosing $u_1 \in \dom(g)$ gives $g^*(x) \ge \langle x, u_1 \rangle - g(u_1) > -\infty$ and $g^{**}(u_0) \le g(u_0)$ unconditionally. Fix any $u_0 \in \Hsp$ and $t_0 < g(u_0)$, so $p := (u_0, t_0) \notin \epi(g)$, and let $\bar{p} = (\bar{u}, \bar{t})$ be the metric projection of $p$ onto $\epi(g)$. Then
\begin{equation}
\label{eq:proj-epi}
\langle u_0 - \bar{u}, u - \bar{u} \rangle + (t_0 - \bar{t})(t - \bar{t}) \le 0 \qquad \forall\, (u,t) \in \epi(g).
\end{equation}
Set $\alpha := \bar{t} - t_0$. Testing $u = \bar{u}$ and $t \to +\infty$ in~\eqref{eq:proj-epi} forces $\alpha \ge 0$. If $\alpha > 0$, setting $x := \alpha^{-1}(u_0 - \bar{u})$ gives $g(u) \ge \langle x, u \rangle + (\bar{t} - \langle x, \bar{u} \rangle)$ on $\Hsp$. Taking $u_0 = u_1 \in \dom(g)$ and $t_0 = g(u_1) - 1$ rules out $\alpha = 0$ (since testing $(u_1, g(u_1))$ in~\eqref{eq:proj-epi} would give $\|u_1 - \bar{u}\|^2 \le 0$ and $\bar{t} = t_0 < g(u_1)$), yielding a continuous affine minorant $g(u) \ge \langle b, u \rangle + c$. Moreover, when $\alpha > 0$, $g^*(x) \le \langle x, \bar{u} \rangle - \bar{t}$ gives $g^{**}(u_0) \ge \langle x, u_0 \rangle - g^*(x) \ge \bar{t} + \alpha^{-1}\|u_0 - \bar{u}\|^2 > t_0$. When $\alpha = 0$, $\|u_0 - \bar{u}\| > 0$ and $\langle u_0 - \bar{u}, u - \bar{u} \rangle \le 0$ on $\dom(g)$; setting $x_M := b + M(u_0 - \bar{u})$ gives $g^*(x_M) \le M\langle u_0 - \bar{u}, \bar{u} \rangle - c$ and $g^{**}(u_0) \ge \langle b, u_0 \rangle + c + M\|u_0 - \bar{u}\|^2 \to +\infty$ as $M \to +\infty$. Since $t_0 < g(u_0)$ was arbitrary, $g^{**}(u_0) = g(u_0)$.

\emph{(B)} The inclusion $\supseteq$ follows by adding the subgradient inequality of $g$ to $Q(v) \ge Q(u) + \langle au + b, v-u \rangle$. Conversely, if $y \in \partial(g+Q)(u)$ and $v \in \dom(g)$, then for $z := v-u$ and $t \in (0,1]$, convexity of $g$ gives
\[
g(v) - g(u) \ge \frac{g(u+tz) - g(u)}{t} \ge \frac{\langle y, tz \rangle - (Q(u+tz) - Q(u))}{t} = \langle y - (au+b), z \rangle - \frac{a}{2}t\|z\|^2.
\]
Letting $t \to 0^+$ yields $y - (au+b) \in \partial g(u)$.

\emph{(C)} Let $u_1, u_2 \in \dom(\phi^*)$, $\lambda \in (0,1)$, and $u_\lambda := \lambda u_1 + (1-\lambda)u_2$. For any $x \in \Hsp$, put $v := \frac{1}{M}(u_1 - u_2)$, $x_1 := x + (1-\lambda)v$, and $x_2 := x - \lambda v$. Combining~\eqref{eq:fact-c} at $(x, x_1)$ and $(x, x_2)$ with weights $\lambda, 1-\lambda$ cancels the linear term and yields $\lambda \phi(x_1) + (1-\lambda)\phi(x_2) \le \phi(x) + \frac{M}{2}\lambda(1-\lambda)\|v\|^2$. Since $\phi^*(u_i) \ge \langle x_i, u_i \rangle - \phi(x_i)$ and $\langle v, u_1 - u_2 \rangle - \frac{M}{2}\|v\|^2 = \frac{1}{2M}\|u_1 - u_2\|^2$, we obtain
\[
\lambda \phi^*(u_1) + (1-\lambda)\phi^*(u_2) \ge \langle x, u_\lambda \rangle - \phi(x) + \frac{1}{2M}\lambda(1-\lambda)\|u_1 - u_2\|^2.
\]
Taking $\sup_{x \in \Hsp}$ and subtracting $\frac{1}{2M}(\lambda\|u_1\|^2 + (1-\lambda)\|u_2\|^2 - \|u_\lambda\|^2) = \frac{1}{2M}\lambda(1-\lambda)\|u_1 - u_2\|^2$ proves convexity of $\phi^* - \frac{1}{2M}\|\cdot\|^2$.
\end{proof}

\begin{theorem}[Moreau Equivalence and Proximal Curve Reduction]
\label{thm:L1}
Fix $q \in (0,1)$, $\qt := \frac{q}{1-q} > 0$, and any real Hilbert space $\Hsp$ with $\dim\Hsp \ge 1$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \emph{Exact Moreau equivalence.} A Fr\'echet differentiable function $f:\Hsp \to \R$ belongs to $\FPL(\Hsp)$ if and only if there exists a (necessarily unique) proper lower semicontinuous function $\psi:\Hsp \to \R \cup \{+\infty\}$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item $\tilde{\psi}(u) := \psi(u) + \frac{1}{4}\|u\|^2$ is closed, proper, and convex;
\item $f(x) = \inf_{u \in \Hsp}\bigl\{\psi(u) + \frac{1}{2}\|x-u\|^2\bigr\}$ for all $x \in \Hsp$ (equivalently $f(x) = \frac{1}{2}\|x\|^2 - \phi(x)$, where $\phi = (\tilde{\psi} + \frac{1}{4}\|\cdot\|^2)^*$ is convex and $2$-smooth with unique minimizer $u(x) = \nabla \phi(x) = x - \nabla f(x)$);
\item $\inf_{u \in \Hsp} \psi(u) = 0$;
\item $\|\varpi - \frac{1}{2}u\|^2 \ge 2\qt \psi(u)$ for all $u \in \dom(\partial \tilde{\psi})$ and all $\varpi \in \partial \tilde{\psi}(u)$.
\end{enumerate}
Moreover, $f \in \FPLcvx(\Hsp)$ if and only if $\psi$ itself is closed, proper, and convex with $\|g\|^2 \ge 2\qt \psi(u)$ for all $u \in \dom(\partial \psi)$ and all $g \in \partial \psi(u)$.

\item \emph{Dimension-free proximal curve reduction.} Let $f \in \FPL(\Hsp)$, $\gamma \in (0, 2)$, and $x_0 \in \Hsp$ with $f(x_0) > 0$ (the stepsize enters only through the point $x_1$; the curve $w$ below depends on $(f, x_0)$ alone, and nothing in this part uses the restriction to $(1, 2-q)$). By translation and quadratic dilation (which preserve $\FPL(\Hsp)$, $\FPLcvx(\Hsp)$, and $f(x_1)/f(x_0)$), normalize without loss of generality with respect to the unit direction $e_1 := \nabla f(x_0)/\|\nabla f(x_0)\| \in \Hsp$ so that
\[
u(x_0) = 0, \qquad \nabla f(x_0) = e_1, \qquad x_0 = e_1, \qquad x_1 := x_0 - \gamma \nabla f(x_0) = (1-\gamma)e_1.
\]
Then $\psi_0 := \psi(0) = f(x_0) - \frac{1}{2} \in [0, \frac{1}{2\qt}]$, so $L := \sqrt{2\psi_0/\qt} \in [0, 1/\qt]$ satisfies $f(x_0) = \frac{1}{2} + \frac{\qt}{2}L^2$ and $e_1 \in \partial \tilde{\psi}(0)$. Furthermore, there exists a $1$-Lipschitz planar curve $w = (w_1, w_2) : [0, L] \to \R \times [0, +\infty)$ with $w(0) = (0,0)$ satisfying (identifying $e_1$ with $(1, 0) \in \R^2$ in the planar inequalities):
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
\item \emph{Growing-Sphere Obstacle}:
\begin{equation}
\label{eq:growing-sphere}
\|w(s) - 2e_1\|_2 \ge \Rbar(s) := 2\sqrt{1 + \qt L s - \frac{\qt}{2}s^2} \qquad \forall\, s \in [0, L],
\end{equation}
and, in the convex subclass $f \in \FPLcvx(\Hsp)$, the \emph{half-space obstacle}
\begin{equation}
\label{eq:halfspace-obstacle}
w_1(s) \le -\qt L s + \frac{\qt}{2}s^2 \qquad \forall\, s \in [0, L];
\end{equation}
\item \emph{Moreau upper bound}:
\begin{equation}
\label{eq:L1-upper}
f(x_1) \le \inf_{s \in [0, L]} \left\{ \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|w(s) - (1-\gamma)e_1\|_2^2 \right\}.
\end{equation}
\end{enumerate}
In particular, when $L = 0$, $w(0) = (0,0)$ immediately gives $f(x_1)/f(x_0) \le (\gamma - 1)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1): Exact Moreau equivalence.}
\emph{($\Rightarrow$)} Assume $f \in \FPL(\Hsp)$ and set $\phi(x) := \frac{1}{2}\|x\|^2 - f(x)$, so $\nabla \phi(x) = x - \nabla f(x)$. By Cauchy--Schwarz and $1$-smoothness of $f$, $\langle \nabla\phi(x) - \nabla\phi(y), x-y \rangle = \|x-y\|^2 - \langle \nabla f(x)-\nabla f(y), x-y \rangle \ge 0$, so $\phi$ is convex. Also $\|\nabla\phi(x) - \nabla\phi(y)\| \le 2\|x-y\|$, so integrating along segments gives~\eqref{eq:fact-c} with $M = 2$. Set $h := \phi^*$, $\psi(u) := h(u) - \frac{1}{2}\|u\|^2$, and $\tilde{\psi}(u) := h(u) - \frac{1}{4}\|u\|^2$.

For any $x \in \Hsp$, setting $u(x) := \nabla\phi(x) = x - \nabla f(x)$, convexity of $\phi$ implies $h(u(x)) = \langle x, u(x) \rangle - \phi(x) \in \R$. Since $h$ is closed and proper (as a supremum of continuous affine functions bounded below by $-\phi(0)$), $\psi$ and $\tilde{\psi}$ are proper and lower semicontinuous, and Lemma~\ref{lem:convex-prelims}(C) ($M=2$) makes $\tilde{\psi}$ closed proper convex, verifying~(i). Because $h(u) \ge \langle x, u \rangle - \phi(x)$ with equality at $u(x)$, $\phi(x) = h^*(x) = (\tilde{\psi} + \frac{1}{4}\|\cdot\|^2)^*(x)$ and $f(x) = \inf_u \{\psi(u) + \frac{1}{2}\|x-u\|^2\}$; strict convexity of $u \mapsto \tilde{\psi}(u) + \frac{1}{4}\|u\|^2 - \langle x, u \rangle$ makes $u(x)$ the unique minimizer, with $x - \frac{1}{2}u(x) \in \partial\tilde{\psi}(u(x))$ by Lemma~\ref{lem:convex-prelims}(B), verifying~(ii). Since $f(x) \ge \inf \psi$ and $f(u) \le \psi(u)$, we have $\inf \psi = \inf f = 0$, verifying~(iii). For any $u \in \dom(\partial\tilde{\psi})$ and $\varpi \in \partial\tilde{\psi}(u)$, setting $x := \varpi + \frac{1}{2}u$ gives $x \in \partial h(u)$ by Lemma~\ref{lem:convex-prelims}(B), hence $u = u(x)$, $\nabla f(x) = x - u = \varpi - \frac{1}{2}u$, and $f(x) = \psi(u) + \frac{1}{2}\|\varpi - \frac{1}{2}u\|^2$. Applying $q$-PL at $x$ gives $(1-q)\|\varpi - \frac{1}{2}u\|^2 \ge 2q\psi(u)$, i.e., $\|\varpi - \frac{1}{2}u\|^2 \ge 2\qt\psi(u)$, verifying~(iv).

\emph{($\Leftarrow$)} Assume $\psi$ satisfies~(i)--(iv), and put $h(u) := \tilde{\psi}(u) + \frac{1}{4}\|u\|^2$ and $\phi := h^*$. By Lemma~\ref{lem:convex-prelims}(A), $\tilde{\psi}$ admits a continuous affine minorant, so for every $x \in \Hsp$ the function $G_x(v) := h(v) - \langle x, v \rangle$ is closed, proper, bounded below, and $\frac{1}{2}$-strongly convex on $\Hsp$. By the parallelogram identity, $G_x(\frac{v_n + v_m}{2}) \le \frac{1}{2}G_x(v_n) + \frac{1}{2}G_x(v_m) - \frac{1}{16}\|v_n - v_m\|^2$, so every minimizing sequence is Cauchy in the complete space $\Hsp$ and converges in norm to a unique minimizer $u(x)$ (by lower semicontinuity). Hence $\phi(x) = -G_x(u(x))$ is finite and convex, $f(x) = \frac{1}{2}\|x\|^2 - \phi(x) \in \R$, and $0 \in \partial G_x(u(x))$ with Lemma~\ref{lem:convex-prelims}(B) gives $\varpi(x) := x - \frac{1}{2}u(x) \in \partial\tilde{\psi}(u(x))$ and the quadratic lower bound
\begin{equation}
\label{eq:h-strong-cvx}
h(v) \ge h(u(x)) + \langle x, v - u(x) \rangle + \frac{1}{4}\|v - u(x)\|^2 \qquad \forall\, v \in \Hsp.
\end{equation}
Testing $v = u(x)$ and substituting~\eqref{eq:h-strong-cvx} into $\phi(y) = \sup_v\{\langle y,v\rangle - h(v)\}$ gives $0 \le \phi(y) - \phi(x) - \langle u(x), y-x \rangle \le \|y-x\|^2$, proving Fr\'echet differentiability of $\phi$ with $\nabla\phi(x) = u(x)$ and hence $\nabla f(x) = x - u(x)$. Summing~\eqref{eq:h-strong-cvx} at $(x_1, u(x_2))$ and $(x_2, u(x_1))$ yields $\langle x_1 - x_2, u(x_1) - u(x_2) \rangle \ge \frac{1}{2}\|u(x_1) - u(x_2)\|^2$, whence
\[
\|\nabla f(x_1) - \nabla f(x_2)\|^2 = \|x_1 - x_2\|^2 - 2\langle x_1 - x_2, u(x_1) - u(x_2) \rangle + \|u(x_1) - u(x_2)\|^2 \le \|x_1 - x_2\|^2.
\]
Thus $f$ is globally $1$-smooth, $\inf f = \inf \psi = 0$, and~(iv) at $(u(x), \varpi(x))$ rearranges to $\|\nabla f(x)\|^2 \ge 2q f(x)$, so $f \in \FPL(\Hsp)$.

\emph{Uniqueness and convex subclass.} Under~(i)--(ii), Lemma~\ref{lem:convex-prelims}(A) yields $h = h^{**} = \phi^*$, so $\psi(u) = \phi^*(u) - \frac{1}{2}\|u\|^2$ is unique. If $f \in \FPLcvx(\Hsp)$, convexity of $f$ implies~\eqref{eq:fact-c} for $\phi$ with $M = 1$, so Lemma~\ref{lem:convex-prelims}(C) shows $\psi = \phi^* - \frac{1}{2}\|\cdot\|^2$ is closed proper convex, and Lemma~\ref{lem:convex-prelims}(B) identifies $\varpi - \frac{1}{2}u \in \partial\psi(u)$. Conversely, if $\psi$ is closed proper convex with $\|g\|^2 \ge 2\qt\psi(u)$ on $\partial\psi$, then~(i) and~(iv) follow from Lemma~\ref{lem:convex-prelims}(B), and the infimal convolution $f(x) = \inf_u\{\psi(u) + \frac{1}{2}\|x-u\|^2\}$ of two convex functions is convex.

\medskip
\textbf{Part (2): Dimension-free proximal curve reduction.}
\emph{Step 2.1 (Normalization and $L=0$).} Since $r := \|\nabla f(x_0)\| \ge \sqrt{2q f(x_0)} > 0$, set $e_1 := r^{-1}\nabla f(x_0) \in \Hsp$ ($\|e_1\| = 1$), $u_0^{\mathrm{orig}} := x_0 - \nabla f(x_0)$, and define $\hat{f}(y) := r^{-2} f(u_0^{\mathrm{orig}} + r y) \in \FPL(\Hsp)$ (preserving convexity if $f \in \FPLcvx(\Hsp)$). Relabeling $\hat{f}$ to $f$ gives $x_0 = e_1$, $\nabla f(e_1) = e_1$, $u(e_1) = 0$, $x_1 = (1-\gamma)e_1$, $e_1 \in \partial\tilde{\psi}(0)$, and $\psi_0 := \psi(0) = f(e_1) - \frac{1}{2} \in [0, \frac{1}{2\qt}]$ by~(iii)--(iv). Setting $L := \sqrt{2\psi_0/\qt} \in [0, 1/\qt]$ gives $f(x_0) = \frac{1}{2} + \frac{\qt}{2}L^2$. If $L = 0$, $w(0) := (0,0)$ satisfies~\eqref{eq:growing-sphere}--\eqref{eq:L1-upper} and $f(x_1) \le \psi(0) + \frac{1}{2}\|x_1\|^2 = \frac{1}{2}(\gamma-1)^2 = (\gamma-1)^2 f(x_0)$.

\emph{Step 2.2 (Discrete proximal scheme, geometric decay, and sharp step bound).} Assume $L > 0$. Fix $\eta \in (0, 1)$ and set $u_0 := 0$. For $u_k \in \dom(\tilde{\psi})$ and $\tau \in (0, \eta]$, the objective $J_{k,\tau}(v) := \psi(v) + \frac{1}{2\tau}\|v - u_k\|^2 = \tilde{\psi}(v) + (\frac{1}{2\tau} - \frac{1}{4})\|v\|^2 - \frac{1}{\tau}\langle u_k, v \rangle + \frac{1}{2\tau}\|u_k\|^2$ is closed, proper, bounded below, and $(\frac{1}{\tau} - \frac{1}{2})$-strongly convex on $\Hsp$ (positive since $\tau < 1$), hence admits a unique minimizer $v_k(\tau) \in \dom(\tilde{\psi})$ by the parallelogram identity and completeness of $\Hsp$. Define $u_{k+1} := v_k(\eta)$. First-order optimality and Lemma~\ref{lem:convex-prelims}(B) yield
\begin{equation}
\label{eq:prox-subgrad}
\varpi_k(\tau) := \frac{1}{\tau}\bigl(u_k - v_k(\tau)\bigr) + \frac{1}{2}v_k(\tau) \in \partial\tilde{\psi}\bigl(v_k(\tau)\bigr) \qquad \forall\, \tau \in (0, \eta],
\end{equation}
and hence by Part~(1)(iv),
\begin{equation}
\label{eq:prox-pl}
\frac{1}{\tau^2}\|u_k - v_k(\tau)\|^2 \ge 2\qt\,\psi\bigl(v_k(\tau)\bigr) \qquad \forall\, \tau \in (0, \eta].
\end{equation}
By convexity of $\tilde{\psi}$ at $\varpi_{k+1} := \varpi_k(\eta) \in \partial\tilde{\psi}(u_{k+1})$ and the identity $\frac{1}{4}\|u_{k+1}\|^2 - \frac{1}{4}\|u_k\|^2 + \frac{1}{2}\langle u_{k+1}, u_k - u_{k+1} \rangle = -\frac{1}{4}\|u_k - u_{k+1}\|^2$, we obtain the descent inequality $\psi(u_k) - \psi(u_{k+1}) \ge \frac{1-\eta/4}{\eta}\|u_k - u_{k+1}\|^2$. Substituting~\eqref{eq:prox-pl} at $\tau = \eta$ yields the geometric decay
\begin{equation}
\label{eq:geom-decay}
\psi(u_{k+1}) \le \frac{\psi(u_k)}{1 + 2\qt\eta(1 - \eta/4)}.
\end{equation}

We next prove the sharp constant-$1$ unconditional step bound
\begin{equation}
\label{eq:sharp-step}
\|u_k - u_{k+1}\| \le \sqrt{\frac{2}{\qt}}\left(\sqrt{\psi(u_k)} - \sqrt{\psi(u_{k+1})}\right) \qquad \forall\, k \ge 0,\; \eta \in (0, 1).
\end{equation}
If $\psi(u_k) = 0$, then $u_{k+1} = u_k$ and~\eqref{eq:sharp-step} is trivial. Assume $\psi(u_k) > 0$, and set $r(\tau) := \|v_k(\tau) - u_k\|$ and $g(\tau) := \psi(v_k(\tau))$ on $(0, \eta]$. Comparing $J_{k,\tau}(v_k(\tau)) \le J_{k,\tau}(u_k)$ gives $g(\tau) \le \psi(u_k)$ and $r(\tau) \le \sqrt{2\tau\psi(u_k)}$. For $0 < \tau_1 < \tau_2 \le \eta$, mutual optimality of $v_k(\tau_1)$ and $v_k(\tau_2)$ implies $r(\tau_1) \le r(\tau_2)$ and
\begin{equation}
\label{eq:my-monotone}
\frac{1}{2\tau_2}\bigl(r(\tau_2)^2 - r(\tau_1)^2\bigr) \le g(\tau_1) - g(\tau_2) \le \frac{1}{2\tau_1}\bigl(r(\tau_2)^2 - r(\tau_1)^2\bigr),
\end{equation}
so $g$ is nonincreasing. Monotonicity of $\partial\tilde{\psi}$ applied to~\eqref{eq:prox-subgrad} gives $(\frac{1}{\tau_2} - \frac{1}{2})\|v_k(\tau_1) - v_k(\tau_2)\| \le (\frac{1}{\tau_1} - \frac{1}{\tau_2})r(\tau_1)$, so $r$ and (by~\eqref{eq:my-monotone}) $g$ are continuous on $(0, \eta]$. If $g \equiv 0$ on $(0, \eta]$,~\eqref{eq:my-monotone} forces $r(\eta) = r(\tau_1) \le \sqrt{2\tau_1\psi(u_k)} \to 0$, so $r(\eta) = 0$. Otherwise, set $\tau_* := \sup\{\tau \in (0,\eta] : g(\tau) > 0\} \in (0,\eta]$; continuity and~\eqref{eq:my-monotone} ensure $g(\tau) > 0$ on $(0, \tau_*)$, $g(\tau_*) = g(\eta) = \psi(u_{k+1})$, and $r(\tau_*) = r(\eta) = \|u_k - u_{k+1}\|$. Fix $0 < \varepsilon < \delta < \tau_*$, $N \ge 1$, and the geometric grid $t_i := \varepsilon(\delta/\varepsilon)^{i/N}$. For each $i \in \{0,\dots,N-1\}$,~\eqref{eq:my-monotone}, $r(t_{i+1}) + r(t_i) \ge 2r(t_i)$, and~\eqref{eq:prox-pl} give
\[
\begin{aligned}
2\sqrt{g(t_i)}\bigl(\sqrt{g(t_i)} - \sqrt{g(t_{i+1})}\bigr) &\ge g(t_i) - g(t_{i+1}) \ge \frac{t_i}{t_{i+1}}\frac{r(t_i)}{t_i}\bigl(r(t_{i+1}) - r(t_i)\bigr)\\
&\ge \left(\frac{\varepsilon}{\delta}\right)^{1/N}\sqrt{2\qt g(t_i)}\bigl(r(t_{i+1}) - r(t_i)\bigr).
\end{aligned}
\]
Dividing by $2\sqrt{g(t_i)} > 0$, summing over $i = 0,\dots,N-1$, and taking $N \to \infty$, then $\varepsilon \to 0^+$ (using $r(\varepsilon) \le \sqrt{2\varepsilon\psi(u_k)}$ and $g(\varepsilon) \le \psi(u_k)$), and finally $\delta \to \tau_*^-$ yields~\eqref{eq:sharp-step}.

\emph{Step 2.3 (Mesh-size decay, cylindrical projection, and planar Arzel\`a--Ascoli limit).} Denote the iterate sequence by $\{u_k^{(\eta)}\}_{k \ge 0} \subset \Hsp$ and set $s_k^{(\eta)} := L - \sqrt{2\psi(u_k^{(\eta)})/\qt} \in [0, L]$, so $s_0^{(\eta)} = 0$, $\psi(u_k^{(\eta)}) = \frac{\qt}{2}(L - s_k^{(\eta)})^2$, $s_k^{(\eta)} \uparrow L$ by~\eqref{eq:geom-decay}, and $\|u_{k+1}^{(\eta)} - u_k^{(\eta)}\| \le s_{k+1}^{(\eta)} - s_k^{(\eta)}$ by~\eqref{eq:sharp-step}. Put $\varpi_0 := e_1 \in \partial\tilde{\psi}(0)$ and $v_k := \|\varpi_k - \frac{1}{2}u_k^{(\eta)}\|$ ($v_0 = 1$, $v_k = \eta^{-1}\|u_{k-1}^{(\eta)} - u_k^{(\eta)}\|$ for $k \ge 1$). Monotonicity of $\partial\tilde{\psi}$ gives $(1 - \frac{\eta}{2})v_{k+1} \le v_k$, hence $v_k \le (1-\frac{\eta}{2})^{-k} \le e^{k\eta}$. Convexity of $\tilde{\psi}$ at $\varpi_k$ then yields $\psi(u_k^{(\eta)}) - \psi(u_{k+1}^{(\eta)}) \le \eta v_k v_{k+1} + \frac{\eta^2}{4}v_{k+1}^2 \le \frac{5}{4}\eta e^{2(k+1)\eta}$, so
\[
s_{k+1}^{(\eta)} - s_k^{(\eta)} \le \min\left\{\sqrt{\frac{5\eta}{2\qt}}\, e^{(k+1)\eta},\; L\left(1 + \frac{3}{2}\qt\eta\right)^{-k/2}\right\} \qquad \forall\, k \ge 0.
\]
Splitting at $k\eta \le T$ versus $k\eta > T$ for large $T$ proves $\Delta(\eta) := \sup_{k \ge 0}(s_{k+1}^{(\eta)} - s_k^{(\eta)}) \to 0$ as $\eta \to 0^+$.

Before passing to the continuous limit, project each discrete iterate cylindrically onto $\R \times [0, +\infty)$:
\[
w_k^{(\eta)} := \Bigl(\langle u_k^{(\eta)}, e_1 \rangle,\; \bigl\|u_k^{(\eta)} - \langle u_k^{(\eta)}, e_1 \rangle e_1\bigr\|\Bigr) \in \R \times [0, +\infty).
\]
By the reverse triangle inequality in the orthogonal complement $e_1^\perp \subset \Hsp$, this map is $1$-Lipschitz, so $w_0^{(\eta)} = (0, 0)$ and $\|w_{k+1}^{(\eta)} - w_k^{(\eta)}\|_2 \le \|u_{k+1}^{(\eta)} - u_k^{(\eta)}\| \le s_{k+1}^{(\eta)} - s_k^{(\eta)}$; moreover, it preserves distances to every point on the $e_1$-axis: $\|w_k^{(\eta)} - (\alpha, 0)\|_2 = \|u_k^{(\eta)} - \alpha e_1\|$ for all $\alpha \in \R$. At every discrete node $k \ge 0$, convexity of $\tilde{\psi}$ at $e_1 \in \partial\tilde{\psi}(0)$ gives $\psi(u_k^{(\eta)}) + \frac{1}{4}\|u_k^{(\eta)}\|^2 \ge \psi_0 + \langle e_1, u_k^{(\eta)} \rangle$; substituting $\psi(u_k^{(\eta)}) = \frac{\qt}{2}(L - s_k^{(\eta)})^2$ and $\psi_0 = \frac{\qt}{2}L^2$, multiplying by $4$, and adding $4$ yields
\begin{equation}
\label{eq:discrete-obs}
\bigl\|w_k^{(\eta)} - (2, 0)\bigr\|_2^2 = \|u_k^{(\eta)} - 2e_1\|^2 \ge 4 + 2\qt\bigl(L^2 - (L - s_k^{(\eta)})^2\bigr) = \Rbar\bigl(s_k^{(\eta)}\bigr)^2.
\end{equation}
When $f \in \FPLcvx(\Hsp)$, convexity of $\psi$ at $e_1 \in \partial\psi(0)$ similarly yields $w_{k,1}^{(\eta)} = \langle u_k^{(\eta)}, e_1 \rangle \le \psi(u_k^{(\eta)}) - \psi_0 = -\qt L s_k^{(\eta)} + \frac{\qt}{2}(s_k^{(\eta)})^2$. Testing $u = u_k^{(\eta)}$ in Part~(1)(ii) at $x_1 = (1-\gamma)e_1$ gives
\begin{equation}
\label{eq:discrete-upper}
f(x_1) \le \frac{\qt}{2}\bigl(L - s_k^{(\eta)}\bigr)^2 + \frac{1}{2}\bigl\|w_k^{(\eta)} - (1-\gamma, 0)\bigr\|_2^2 \qquad \forall\, k \ge 0.
\end{equation}

Let $w^{(\eta)} : [0, L] \to \R \times [0, +\infty)$ be the piecewise linear interpolant of $(s_k^{(\eta)}, w_k^{(\eta)})$, extended continuously to $w^{(\eta)}(L) := \lim_{k\to\infty} w_k^{(\eta)}$ (the limit exists in $\R^2$ since $\sum_{k=0}^\infty \|w_{k+1}^{(\eta)} - w_k^{(\eta)}\|_2 \le L$, and if $s_{k+1}^{(\eta)} = s_k^{(\eta)}$ then $w_{k+1}^{(\eta)} = w_k^{(\eta)}$). Each $w^{(\eta)}$ is $1$-Lipschitz on $[0, L]$ with $w^{(\eta)}(0) = (0, 0)$ and $\|w^{(\eta)}(s)\|_2 \le L$, and, for given $\eta$, depends only on $(f, x_0)$. Taking $\eta_m = (m+1)^{-1}$, Arzel\`a--Ascoli in $\R^2$ yields a subsequence converging uniformly on $[0, L]$ to a $1$-Lipschitz curve $w : [0, L] \to \R \times [0, +\infty)$ with $w(0) = (0, 0)$. For any $s \in [0, L]$ and each $m$, choose $k_m \ge 0$ with $|s - s_{k_m}^{(\eta_m)}| \le \Delta(\eta_m) + m^{-1}$; then $s_{k_m}^{(\eta_m)} \to s$ and $\|w_{k_m}^{(\eta_m)} - w(s)\|_2 \le |s_{k_m}^{(\eta_m)} - s| + \|w^{(\eta_m)} - w\|_\infty \to 0$. Passing to the limit $m \to \infty$ in~\eqref{eq:discrete-obs}, its convex counterpart, and~\eqref{eq:discrete-upper} immediately establishes~\eqref{eq:growing-sphere},~\eqref{eq:halfspace-obstacle}, and~\eqref{eq:L1-upper} for all $s \in [0, L]$.
\end{proof}

\section{Closed-Form Obstacle Curve and Critical Geometry}
\label{sec:L2}

Fix $q \in (0, 1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$. Define
\begin{equation}
\label{eq:L2-consts}
A := 1 + \frac{\qt}{2}L^2 > 1,
\qquad
\alpha_q := \frac{2q}{1+q} = \frac{2\qt}{2\qt+1} \in (0, 1),
\qquad
c := \sqrt{\frac{\qt(\qt + 1/2)}{A}} > 0.
\end{equation}
For $s \in [0, L]$ and $\tau := L - s \in [0, L]$, define the obstacle radius, polar angle, and planar obstacle curve by
\begin{align}
\Rbar(s) &:= 2\sqrt{A - \frac{\qt}{2}(L - s)^2} = 2\sqrt{1 + \frac{\qt}{2}s(2L - s)}, \label{eq:Rbar-def}\\
F(\tau) &:= \frac{\arcsin(c\tau)}{\sqrt{\alpha_q}} - \atantwo\!\left(\sqrt{\alpha_q}\, c\tau,\, \sqrt{1 - c^2\tau^2}\right), \label{eq:F-def}\\
\abar(s) &:= F(L) - F(L - s), \qquad \zbar(s) := \bigl(2 - \Rbar(s)\cos\abar(s),\; \Rbar(s)\sin\abar(s)\bigr). \label{eq:zbar-def}
\end{align}
(For $c\tau < 1$, $\atantwo(\sqrt{\alpha_q}\,c\tau, \sqrt{1-c^2\tau^2}) = \arctan(\sqrt{\alpha_q}\tan(\arcsin(c\tau)))$, and~\eqref{eq:F-def} extends continuously to $F(1/c) = \frac{\pi}{2}(\alpha_q^{-1/2} - 1)$ at the exact boundary $L = 1/\qt$ where $cL = 1$.) Let $T(s) := \zbar'(s)$ and $N(s) := (T_2(s), -T_1(s))$ be the unit tangent and clockwise-inward unit normal, and set $x_1 := (1-\gamma, 0)$,
\[
H(s) := \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|\zbar(s) - x_1\|_2^2,
\qquad
\xi(u) := \langle \zbar(u) - x_1, T(u) \rangle,
\qquad
\chi(u) := \langle \zbar(u) - x_1, N(u) \rangle.
\]

\begin{theorem}[Closed-Form Obstacle Curve and Critical Geometry]
\label{thm:L2}
For every $q \in (0,1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \emph{Exact algebraic and Frenet identities.} $\Rbar \in C^\infty([0,L])$ satisfies $\Rbar'(s) = 2\qt(L-s)/\Rbar(s) \in [0,1]$ (strictly decreasing on $[0,L]$, with $0 \le \Rbar'(s) < 1$ on $(0,L]$), $\Rbar(s)\Rbar''(s) - (1-\Rbar'(s)^2) \equiv -(2\qt + 1) < 0$, and $(dF/d\tau)^2 \equiv (1-\Rbar'(L-\tau)^2)/\Rbar(L-\tau)^2$, so $\abar \in C^1([0,L]) \cap C^\infty((0,L])$ has $\abar'(s) = \sqrt{1-\Rbar'(s)^2}/\Rbar(s) > 0$ on $(0,L]$. Setting $\beta(s) := \arcsin(\Rbar'(s)) \in [0, \frac{\pi}{2}]$ and $\Theta(s) := \abar(s) - \beta(s)$, the curve $\zbar \in C^1([0,L]) \cap C^\infty((0,L])$ is unit-speed with
\begin{equation}
\label{eq:frenet-frame}
T(s) = \bigl(\sin\Theta(s),\, \cos\Theta(s)\bigr),
\qquad
N(s) = \bigl(\cos\Theta(s),\, -\sin\Theta(s)\bigr),
\end{equation}
Frenet equations $T'(s) = \kappa(s)N(s)$ and $N'(s) = -\kappa(s)T(s)$ on $(0,L]$ with positive curvature
\begin{equation}
\label{eq:curvature}
\kappa(s) := \Theta'(s) = \frac{2\qt + 1}{\smax(s)} > 0, \qquad \smax(s) := \Rbar(s)\sqrt{1-\Rbar'(s)^2} = 2\sqrt{A}\sqrt{1-c^2(L-s)^2},
\end{equation}
exact projection identities on $[0,L]$
\begin{equation}
\label{eq:proj-identities}
\langle 2e_1 - \zbar(s),\, T(s) \rangle = -\Rbar(s)\Rbar'(s) = -2\qt(L-s),
\qquad
\langle 2e_1 - \zbar(s),\, N(s) \rangle = \smax(s),
\end{equation}
and strictly decreasing $\nu(s) := \Rbar'(s)/\smax(s)$ on $(0,L]$.

\item \emph{Unique first vertical tangent $s_{\mathrm{cut}}$.} There is a unique $s_{\mathrm{cut}} \in (0, L)$ satisfying $\Theta(s_{\mathrm{cut}}) = 0$ (equivalently $T_1(s_{\mathrm{cut}}) = 0$ with $\abar(s_{\mathrm{cut}}) \in (0,\frac{\pi}{2})$, or $\sin\abar(s_{\mathrm{cut}}) = \Rbar'(s_{\mathrm{cut}})$ with $\abar(s_{\mathrm{cut}}) \in (0,\frac{\pi}{2})$), given explicitly by
\begin{equation}
\label{eq:scut-formula}
s_{\mathrm{cut}}(L) = 2L\sin^2\!\left(\frac{\delta}{2}\right) + \frac{\sqrt{1-c^2L^2}}{c}\sin\delta,
\qquad
\delta := \sqrt{\alpha_q}\arcsin(\qt L).
\end{equation}
It satisfies $T_1(s) < 0$ and $T_2(s) > 0$ on $(0, s_{\mathrm{cut}})$, $T(s_{\mathrm{cut}}) = (0,1)$, and $\zbar_2(s_{\mathrm{cut}}) = \Rbar(s_{\mathrm{cut}})\Rbar'(s_{\mathrm{cut}}) = 2\qt(L - s_{\mathrm{cut}})$.

\emph{Behavior past $s_{\mathrm{cut}}$.} When $F(L) \le \pi$ (which holds for all $L \in (0, 1/\qt]$ iff $q \ge 1/17$), neither $T_1(s) = 0$ nor $g(s) := \sin\abar(s) - \Rbar'(s) = 0$ has another root in $(s_{\mathrm{cut}}, L)$. When $q < 1/17$ and $F(L) > \pi$, additional roots of both equations occur in $(s_{\mathrm{cut}}, L)$; hence $\Theta(s_{\mathrm{cut}}) = 0$ characterizes $s_{\mathrm{cut}}$ unambiguously for all $q \in (0,1)$, and Part~(3) takes place strictly on $[0, s_{\mathrm{cut}}]$.

\item \emph{Well-posed two-branch objective $\Eexact(\gamma, q, L)$ and strict pre-cut ordering.} On $(0, s_{\mathrm{cut}}]$, $\chi$ has at most one root $u_d$ (with $\chi > 0$ on $(0, u_d)$, $\chi < 0$ on $(u_d, s_{\mathrm{cut}}]$, and $\xi(u_d) = R_d := \|\zbar(u_d) - x_1\|_2 > 0$). Exactly one of two branches occurs:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Branch~B (Detachment / Tangent Ray)}: $u_d \in (0, s_{\mathrm{cut}})$ exists and $R_d \le \qt(L - u_d)$. Set $u_0 := u_d$, $s^* := (\qt L + u_d - R_d)/(1+\qt) \in [u_d, L)$, and
\[
\Eexact(\gamma, q, L) := \frac{q}{2}(R_d + L - u_d)^2 = \frac{\qt}{2}(L - s^*)^2 + \frac{1}{2}(R_d + s^* - u_d)^2.
\]
\item \emph{Branch~A (Pure-Sphere / Arc Contact)}: Otherwise, $H'(s) = -\qt(L-s) + \xi(s)$ has a unique root $s^* \in (0, \min(u_d, s_{\mathrm{cut}}))$ (reading $\min = s_{\mathrm{cut}}$ when $u_d$ does not exist). Set $u_0 := s^*$ and $\Eexact(\gamma, q, L) := H(s^*)$.
\end{itemize}
In both branches, $0 < u_0 \le s^* < s_{\mathrm{cut}} < L$ holds unconditionally, so $\abar(s^*) \in (0, \frac{\pi}{2})$ and $T_1 < 0$, $T_2 > 0$, $N_1 > 0$ on $(0, s^*]$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).} Since $A - \frac{\qt}{2}\tau^2 = 1 + \frac{\qt}{2}s(2L-s) \ge 1$, $\Rbar \in C^\infty([0,L])$ with $\Rbar \ge 2$ and $\Rbar(0) = 2$. Differentiating $\Rbar^2 = 4A - 2\qt(L-s)^2$ twice gives $\Rbar\Rbar' = 2\qt(L-s)$ and $\Rbar'^2 + \Rbar\Rbar'' = -2\qt$. Subtracting $1$ yields $\Rbar\Rbar'' - (1-\Rbar'^2) \equiv -(2\qt+1) < 0$. Moreover $\Rbar'' = -(2\qt + \Rbar'^2)/\Rbar < 0$, so $\Rbar'$ decreases strictly from $\Rbar'(0) = \qt L \le 1$ to $\Rbar'(L) = 0$. Factoring directly gives
\[
1 - \Rbar'(s)^2 = \frac{4A - 4\qt(\qt + \frac{1}{2})\tau^2}{\Rbar(s)^2} = \frac{4A(1 - c^2\tau^2)}{\Rbar(s)^2},
\]
so $1 - c^2L^2 = (1 - \qt^2L^2)/A \ge 0$ (equality iff $L = 1/\qt$), and $\smax(s) = \Rbar(s)\sqrt{1-\Rbar'(s)^2} = 2\sqrt{A}\sqrt{1-c^2\tau^2}$.

For $\varphi \in [0, \frac{\pi}{2})$, $G(\varphi) := \alpha_q^{-1/2}\varphi - \arctan(\sqrt{\alpha_q}\tan\varphi)$ satisfies $G'(\varphi) = \frac{(1-\alpha_q)\cos^2\varphi}{\sqrt{\alpha_q}(1-(1-\alpha_q)\sin^2\varphi)}$. Substituting $\varphi = \arcsin(c\tau)$ for $\tau \in [0,L)$ and using $(1-\alpha_q)c^2 = \frac{\qt}{2A}$ and $\frac{c(1-\alpha_q)}{\sqrt{\alpha_q}} = \frac{1}{2\sqrt{A}}$ yields
\[
F'(\tau) = \frac{2\sqrt{A}\sqrt{1-c^2\tau^2}}{\Rbar(L-\tau)^2} = \frac{\sqrt{1-\Rbar'(L-\tau)^2}}{\Rbar(L-\tau)} > 0.
\]
Since $F$ is continuous on $[0,L]$ and $\lim_{\tau\to L^-} F'(\tau) = \frac{1}{2}\sqrt{1-\qt^2L^2}$ is finite, $F \in C^1([0,L]) \cap C^\infty([0,L))$ and $\abar'(s) = F'(L-s) = \sqrt{1-\Rbar'(s)^2}/\Rbar(s) > 0$ on $(0,L]$.

In the polar basis $u_r(\abar) := (-\cos\abar, \sin\abar)$ and $u_\theta(\abar) := (\sin\abar, \cos\abar)$ centered at $2e_1$, $\zbar(s) = 2e_1 + \Rbar(s)u_r(\abar(s))$ has derivative $T(s) = \Rbar'(s)u_r(\abar(s)) + \sqrt{1-\Rbar'(s)^2}\,u_\theta(\abar(s))$. Since $\sin\beta = \Rbar'$ and $\cos\beta = \sqrt{1-\Rbar'^2}$, the angle-difference formulas yield~\eqref{eq:frenet-frame}, confirming $\|T\|_2 \equiv 1$ and $N(s) = -\sqrt{1-\Rbar'^2}\,u_r(\abar) + \Rbar'\,u_\theta(\abar)$, which directly implies~\eqref{eq:proj-identities}. Differentiating $\Theta = \abar - \arcsin(\Rbar')$ on $(0,L]$ gives $\Theta' = \abar' - \Rbar''/\sqrt{1-\Rbar'^2} = (1 - \Rbar'^2 - \Rbar\Rbar'')/\smax = (2\qt+1)/\smax = \kappa > 0$, yielding the Frenet equations. Writing $r = \Rbar$, $p = \Rbar' \in [0,1)$, $w = \sqrt{1-p^2} > 0$ with $r p' = -2\qt - p^2$, the quotient rule gives
\[
\nu'(s) = \frac{r p'(w^2 + p^2) - p^2 w^2}{r^2 w^3} = -\frac{2\qt + p^2(2 - p^2)}{r^2 w^3} < 0 \qquad \forall\, s \in (0, L],
\]
so $\nu$ is strictly decreasing on $(0,L]$.

\textbf{Part~(2).} Because $\Theta \in C^0([0,L]) \cap C^\infty((0,L])$ has $\Theta' = \kappa > 0$ on $(0,L]$, $\Theta$ is strictly increasing from $\Theta(0) = -\arcsin(\qt L) \in [-\frac{\pi}{2}, 0)$ to $\Theta(L) = F(L) > 0$. Hence $\Theta(s_{\mathrm{cut}}) = 0$ has a unique root $s_{\mathrm{cut}} \in (0,L)$. Using $\Theta(s) = \frac{\arcsin(cL) - \arcsin(c(L-s))}{\sqrt{\alpha_q}} - \arcsin(\qt L)$ (verified by comparing derivatives and endpoint values at $s=0$), setting $\Theta(s_{\mathrm{cut}}) = 0$ gives $\arcsin(c(L - s_{\mathrm{cut}})) = \arcsin(cL) - \delta$ with $\delta = \sqrt{\alpha_q}\arcsin(\qt L) \in (0, \arcsin(cL))$ (since $\sqrt{\alpha_q}F(L) = \arcsin(cL) - \delta > 0$), which expands to~\eqref{eq:scut-formula}. At $s_{\mathrm{cut}}$, $\abar(s_{\mathrm{cut}}) = \beta(s_{\mathrm{cut}}) \in (0,\frac{\pi}{2})$, $T(s_{\mathrm{cut}}) = (0,1)$, $\Theta \in (-\frac{\pi}{2}, 0)$ on $(0, s_{\mathrm{cut}})$ (so $T_1 < 0, T_2 > 0$), and $\zbar_2(s_{\mathrm{cut}}) = \Rbar(s_{\mathrm{cut}})\sin\abar(s_{\mathrm{cut}}) = \Rbar(s_{\mathrm{cut}})\Rbar'(s_{\mathrm{cut}}) = 2\qt(L - s_{\mathrm{cut}})$.

For the behavior past $s_{\mathrm{cut}}$, note that $c(L)L = \sqrt{\qt(\qt + \frac{1}{2})L^2/(1 + \frac{\qt}{2}L^2)}$ is strictly increasing on $(0, 1/\qt]$ with $c(1/\qt)/\qt = 1$, and $G'(\varphi) > 0$, so $F(L) = G(\arcsin(c(L)L))$ increases strictly on $(0, 1/\qt]$ to $F(1/\qt) = (\wq - 1)\frac{\pi}{2}$; hence $F(L) \le \pi$ for all $L \in (0, 1/\qt]$ iff $\wq \le 3$, i.e., $q \ge 1/17$. When $F(L) \le \pi$, $\Theta(s) \in (0, \pi)$ on $(s_{\mathrm{cut}}, L)$, so $T_1(s) = \sin\Theta(s) > 0$ there. For $g(s) := \sin\abar(s) - \Rbar'(s)$, strict monotonicity of $\abar$ and $-\Rbar'$ gives $g(s) > g(s_{\mathrm{cut}}) = 0$ wherever $\abar(s) \in (\abar(s_{\mathrm{cut}}), \frac{\pi}{2}]$. At any point $s \in (s_{\mathrm{cut}}, L]$ with $\abar(s) \in (\frac{\pi}{2}, \pi]$ and $g(s) = 0$, we have $\sin\abar = \Rbar'$ and $\cos\abar = -\sqrt{1 - \Rbar'^2}$; differentiating via $\abar' = \sqrt{1 - \Rbar'^2}/\Rbar$ and $\Rbar'' = -(2\qt + \Rbar'^2)/\Rbar$ yields
\[
g'(s) = \frac{2\qt + 2\Rbar'(s)^2 - 1}{\Rbar(s)},
\qquad
g''(s) = -\frac{4(2\qt + \Rbar'(s)^2)\Rbar'(s)}{\Rbar(s)^2} < 0 \quad (\text{for } s < L).
\]
If $g$ had a root in $(s_{\mathrm{cut}}, L)$, its smallest root $s_1 \in (s_{\mathrm{cut}}, L)$ would satisfy $\abar(s_1) \in (\frac{\pi}{2}, \pi)$ and $g'(s_1) \le 0$; $g'(s_1) = 0$ is ruled out by $g''(s_1) < 0$ (as $g > 0$ on $(s_{\mathrm{cut}}, s_1)$), so $g'(s_1) < 0$ and $g < 0$ immediately past $s_1$. Since $g(L) = \sin F(L) \ge 0$, there is a smallest $s_2 \in (s_1, L]$ with $g(s_2) = 0$, which must satisfy $g'(s_2) \ge 0$; yet strict decrease of $\Rbar'$ forces $2\qt + 2\Rbar'(s_2)^2 - 1 < 2\qt + 2\Rbar'(s_1)^2 - 1 < 0$ and hence $g'(s_2) < 0$, a contradiction. Conversely, when $q < 1/17$ and $F(L) > \pi$, $\Theta$ crosses $\pi$ in $(s_{\mathrm{cut}}, L)$ (a root of $T_1 = 0$) and $\abar$ crosses $\pi$ in $(s_{\mathrm{cut}}, L)$ where $g = -\Rbar' < 0$, giving a root of $g = 0$ in $(s_{\mathrm{cut}}, L)$.

\textbf{Part~(3).} On $(0,L]$, the Frenet equations give $\xi' = 1 + \kappa\chi$ and $\chi' = -\kappa\xi$, with $\xi(0) = -(\gamma-1)\qt L < 0$ and $\chi(0) = (\gamma-1)\sqrt{1-\qt^2L^2} \ge 0$. By continuity of $\xi$, $\xi < 0$ on some $[0, \delta_0]$ ($\delta_0 \in (0, s_{\mathrm{cut}})$), so $\chi' = -\kappa\xi > 0$ on $(0,\delta_0]$ and $\chi > \chi(0) \ge 0$ on $(0,\delta_0]$. Suppose $Z := \{u \in (0, s_{\mathrm{cut}}] : \chi(u) = 0\} \neq \emptyset$, and set $u_d := \min Z \in (\delta_0, s_{\mathrm{cut}}]$. On $(0, u_d)$, $\chi > 0 \implies \xi' > 1$. If $\xi(u_d) \le 0$, then $\xi < 0$ and $\chi' > 0$ on $(0, u_d)$, forcing $\chi(u_d) > \chi(0) \ge 0$, a contradiction. Thus $\xi(u_d) > 0$, and orthonormality of $\{T,N\}$ with $\chi(u_d) = 0$ gives $\zbar(u_d) - x_1 = R_d T(u_d)$ with $R_d := \|\zbar(u_d) - x_1\|_2 = \xi(u_d) > 0$. For any $u \in (u_d, s_{\mathrm{cut}}]$, since $\zbar_1(u) - (1-\gamma) < \zbar_1(u_d) - (1-\gamma) = R_d T_1(u_d) < 0$, $T_1(u) \le 0$, $T_2(u) > 0$, and $\zbar_2(u) > 0$, we have $\xi(u) > 0$ and $\chi'(u) = -\kappa(u)\xi(u) < 0$, so $\chi < 0$ on $(u_d, s_{\mathrm{cut}}]$ and $u_d$ is unique. Also if $u_d = s_{\mathrm{cut}}$, then $R_d = \zbar_2(s_{\mathrm{cut}}) = 2\qt(L - s_{\mathrm{cut}}) > \qt(L - s_{\mathrm{cut}})$.

\emph{Branch~B}: Suppose $u_d \in (0, s_{\mathrm{cut}})$ exists and $R_d \le \qt(L - u_d)$. With $s^* = (\qt L + u_d - R_d)/(1+\qt)$, we have $s^* - u_d = (\qt(L-u_d) - R_d)/(1+\qt) \ge 0$ and $L - s^* = (R_d + L - u_d)/(1+\qt) = (1-q)(R_d + L - u_d) > 0$, while $R_d + s^* - u_d = \qt(L - s^*) = q(R_d + L - u_d)$, confirming $\frac{\qt}{2}(L-s^*)^2 + \frac{1}{2}(R_d + s^* - u_d)^2 = \frac{q}{2}(R_d + L - u_d)^2$. If $s^* \ge s_{\mathrm{cut}}$, then $R_d + (s_{\mathrm{cut}} - u_d) \le R_d + (s^* - u_d) = \qt(L - s^*) \le \qt(L - s_{\mathrm{cut}})$. Yet $T_2(t) < 1$ on $(u_d, s_{\mathrm{cut}})$ and $\zbar_2(u_d) \le R_d$ give $2\qt(L - s_{\mathrm{cut}}) = \zbar_2(s_{\mathrm{cut}}) < \zbar_2(u_d) + (s_{\mathrm{cut}} - u_d) \le R_d + (s_{\mathrm{cut}} - u_d) \le \qt(L - s_{\mathrm{cut}})$, a contradiction. Hence $0 < u_0 = u_d \le s^* < s_{\mathrm{cut}} < L$.

\emph{Branch~A}: Otherwise, set $u_{\max} := \min(u_d, s_{\mathrm{cut}})$ (or $s_{\mathrm{cut}}$ if $u_d$ does not exist). On $(0, u_{\max})$, $\chi > 0$ implies $H''(s) = 1 + \qt + \kappa(s)\chi(s) > 1 + \qt > 0$, so $H'$ is strictly increasing on $[0, u_{\max}]$, with $H'(0) = -\gamma\qt L < 0$ and $H'(u_{\max}) > 0$ (either $H'(u_d) = R_d - \qt(L - u_d) > 0$ or $H'(s_{\mathrm{cut}}) = \qt(L - s_{\mathrm{cut}}) > 0$). Thus $H'$ has a unique root $s^* \in (0, u_{\max}) \subset (0, s_{\mathrm{cut}})$, giving $0 < u_0 = s^* < s_{\mathrm{cut}} < L$. In both branches, $\abar(s^*) < \abar(s_{\mathrm{cut}}) < \frac{\pi}{2}$ and $\Theta(s) \in (-\frac{\pi}{2}, 0)$ on $(0, s^*]$, so $T_1 < 0$, $T_2 > 0$, and $N_1 = T_2 > 0$ on $(0, s^*]$.
\end{proof}

\section{Universal Involute Reachability Upper Bound}
\label{sec:L3}

Fix $q \in (0,1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$, with $\zbar, \Rbar, \abar, \Theta, T, N, \kappa, \nu, s_{\mathrm{cut}}, u_0, s^*, \Eexact$ as in Theorem~\ref{thm:L2}. Put $\theta_0 := \frac{\pi}{2} - \Theta(0) = \frac{\pi}{2} + \arcsin(\qt L) \in (\frac{\pi}{2}, \pi]$ (so $T(0) = (\cos\theta_0, \sin\theta_0) = (-\qt L, \sqrt{1 - \qt^2 L^2})$), and define the \emph{involute exterior} $\Omega := \Omega_I \cup \Omega_{II}$, where
\begin{align*}
\Omega_I &:= \bigl\{\lambda(\cos\vartheta, \sin\vartheta) : \lambda \ge 0,\; \vartheta \in [\theta_0, \pi]\bigr\}, \\
\Omega_{II} &:= \bigl\{\Psi(u, \lambda) := \zbar(u) + \lambda T(u) : u \in [0, s^*],\; \lambda \ge 0\bigr\}.
\end{align*}
Define the \emph{arrival-time function} $\Tarr : \Omega \to [0, +\infty)$ by $\Tarr(p) := \|p\|_2$ on $\Omega_I$ and $\Tarr(\Psi(u, \lambda)) := u + \lambda$ on $\Omega_{II}$, and the compact reachable lens
\[
S(s^*) := \bigl\{p \in \Omega : \Tarr(p) \le s^* \text{ and } \|p - 2e_1\|_2 \ge \Rbar(s^*)\bigr\}.
\]

\begin{figure}[t]
\centering
\definecolor{figblue}{RGB}{0,114,178}
\definecolor{figvermilion}{RGB}{213,94,0}
\definecolor{figgreen}{RGB}{0,158,115}
\definecolor{figgray}{RGB}{110,110,110}
\begin{tikzpicture}[x=8.4cm, y=8.4cm, line cap=round, line join=round, font=\footnotesize]
  \fill[black!9] plot coordinates {
    (-0.361439,0) (-0.361361,0.0192362) (-0.361126,0.0384712) (-0.360734,0.0577036) (-0.360186,0.0769322) (-0.359481,0.0961556)
    (-0.358619,0.115373) (-0.357601,0.134582) (-0.356427,0.153783) (-0.355096,0.172973) (-0.353609,0.192152) (-0.351965,0.211318)
    (-0.350166,0.23047) (-0.348211,0.249607) (-0.346099,0.268727) (-0.343832,0.287829) (-0.34141,0.306912) (-0.338832,0.325975)
    (-0.336099,0.345017) (-0.333211,0.364035) (-0.330168,0.383029) (-0.326971,0.401998) (-0.323619,0.42094) (-0.320113,0.439854)
    (-0.316453,0.458739) (-0.312639,0.477594) (-0.308672,0.496417) (-0.304552,0.515207) (-0.300278,0.533962) (-0.295852,0.552683)
    (-0.291274,0.571366) (-0.286544,0.590012) (-0.281662,0.608618) (-0.276628,0.627185) (-0.271444,0.645709) (-0.266108,0.664191)
    (-0.260623,0.682628) (-0.254987,0.701021) (-0.249202,0.719367) (-0.243267,0.737665) (-0.237184,0.755914) (-0.230952,0.774113)
    (-0.224572,0.79226) (-0.218044,0.810355) (-0.21137,0.828397) (-0.204548,0.846383) (-0.19758,0.864313) (-0.190467,0.882186)
    (-0.183208,0.9)
    } -- (1.12,0.9) -- (1.12,0) -- cycle;
  \fill[figblue!28] plot coordinates {
    (-0.539781,0) (-0.539712,0.00858536) (-0.539507,0.0171662) (-0.539166,0.0257381) (-0.538689,0.0342965) (-0.538077,0.042837)
    (-0.53733,0.0513551) (-0.536448,0.0598463) (-0.535434,0.0683063) (-0.534287,0.0767306) (-0.53301,0.0851148) (-0.531603,0.0934546)
    (-0.530067,0.101746) (-0.528406,0.109984) (-0.526619,0.118165) (-0.52471,0.126284) (-0.522679,0.134338) (-0.52053,0.142322)
    (-0.518264,0.150232) (-0.515884,0.158065) (-0.513393,0.165815) (-0.510793,0.173481) (-0.508086,0.181056) (-0.505277,0.188539)
    (-0.502367,0.195924) (-0.499361,0.203209) (-0.496262,0.210391) (-0.493072,0.217464) (-0.489796,0.224427) (-0.486437,0.231276)
    (-0.482999,0.238007) (-0.479487,0.244618) (-0.475904,0.251106) (-0.472254,0.257468) (-0.468542,0.2637) (-0.464773,0.269801)
    (-0.46095,0.275767) (-0.457079,0.281597) (-0.453164,0.287288) (-0.449211,0.292838) (-0.445224,0.298244) (-0.441209,0.303506)
    (-0.437171,0.30862) (-0.433115,0.313586) (-0.429046,0.318401) (-0.424972,0.323066) (-0.420896,0.327577) (-0.416825,0.331935)
    (-0.412765,0.336138) (-0.408722,0.340186) (-0.404701,0.344078) (-0.40071,0.347814) (-0.396755,0.351394) (-0.392841,0.354817)
    (-0.388975,0.358085) (-0.385165,0.361196) (-0.381416,0.364152) (-0.377735,0.366954) (-0.374129,0.369602) (-0.370605,0.372099)
    (-0.36717,0.374444) (-0.363831,0.376641) (-0.360595,0.37869) (-0.357469,0.380594) (-0.35446,0.382356) (-0.351576,0.383978)
    (-0.348824,0.385463) (-0.34621,0.386813) (-0.343744,0.388034) (-0.341432,0.389127) (-0.339281,0.390098) (-0.337299,0.39095)
    (-0.335494,0.391688) (-0.333872,0.392318) (-0.332443,0.392843) (-0.331213,0.39327) (-0.330189,0.393605) (-0.32938,0.393853)
    (-0.328792,0.394022) (-0.328434,0.394118) (-0.328313,0.394148)
    } -- plot coordinates {
    (-0.328313,0.394148) (-0.33048,0.381127) (-0.332574,0.368094) (-0.334595,0.35505) (-0.336544,0.341994) (-0.338419,0.328928)
    (-0.340221,0.315852) (-0.34195,0.302765) (-0.343606,0.28967) (-0.345188,0.276565) (-0.346698,0.263451) (-0.348134,0.25033)
    (-0.349496,0.2372) (-0.350785,0.224063) (-0.352001,0.210919) (-0.353143,0.197769) (-0.354212,0.184612) (-0.355207,0.17145)
    (-0.356129,0.158282) (-0.356977,0.145109) (-0.357751,0.131932) (-0.358452,0.11875) (-0.359079,0.105565) (-0.359632,0.0923767)
    (-0.360111,0.0791854) (-0.360517,0.0659916) (-0.360849,0.0527958) (-0.361107,0.0395983) (-0.361292,0.0263995) (-0.361403,0.0132)
    (-0.361439,0)
    } -- cycle;
  \draw[line width=0.4pt] (-0.78,0) -- (1.12,0);
  \draw[black!55, line width=0.5pt, densely dashed] plot coordinates {
    (0,0) (0.000136167,0.0233377) (0.00054465,0.0466723) (0.00122539,0.0700005) (0.0021783,0.0933192) (0.00340325,0.116625)
    (0.00490007,0.139915) (0.00666856,0.163186) (0.00870847,0.186435) (0.0110195,0.209658) (0.0136014,0.232853) (0.0164538,0.256017)
    (0.0195763,0.279145) (0.0229684,0.302235) (0.0266298,0.325284) (0.0305598,0.348289) (0.034758,0.371247) (0.0392239,0.394153)
    (0.0439567,0.417007) (0.0489559,0.439803) (0.0542207,0.46254) (0.0597505,0.485213) (0.0655445,0.507821) (0.0716019,0.530359)
    (0.0779218,0.552825) (0.0845036,0.575216) (0.0913461,0.597528) (0.0984485,0.61976) (0.10581,0.641906) (0.113429,0.663966)
    (0.121305,0.685935) (0.129437,0.70781) (0.137824,0.729589) (0.146464,0.751269) (0.155357,0.772847) (0.164501,0.794319)
    (0.173895,0.815683) (0.183537,0.836936) (0.193427,0.858075) (0.203563,0.879097) (0.213943,0.9)
    };
  \draw[black!55, line width=0.5pt] plot coordinates {
    (-0.361439,0) (-0.361361,0.0192362) (-0.361126,0.0384712) (-0.360734,0.0577036) (-0.360186,0.0769322) (-0.359481,0.0961556)
    (-0.358619,0.115373) (-0.357601,0.134582) (-0.356427,0.153783) (-0.355096,0.172973) (-0.353609,0.192152) (-0.351965,0.211318)
    (-0.350166,0.23047) (-0.348211,0.249607) (-0.346099,0.268727) (-0.343832,0.287829) (-0.34141,0.306912) (-0.338832,0.325975)
    (-0.336099,0.345017) (-0.333211,0.364035) (-0.330168,0.383029) (-0.326971,0.401998) (-0.323619,0.42094) (-0.320113,0.439854)
    (-0.316453,0.458739) (-0.312639,0.477594) (-0.308672,0.496417) (-0.304552,0.515207) (-0.300278,0.533962) (-0.295852,0.552683)
    (-0.291274,0.571366) (-0.286544,0.590012) (-0.281662,0.608618) (-0.276628,0.627185) (-0.271444,0.645709) (-0.266108,0.664191)
    (-0.260623,0.682628) (-0.254987,0.701021) (-0.249202,0.719367) (-0.243267,0.737665) (-0.237184,0.755914) (-0.230952,0.774113)
    (-0.224572,0.79226) (-0.218044,0.810355) (-0.21137,0.828397) (-0.204548,0.846383) (-0.19758,0.864313) (-0.190467,0.882186)
    (-0.183208,0.9)
    };
  \draw[figvermilion, line width=0.8pt, dash pattern=on 4pt off 1.5pt on 0.8pt off 1.5pt] plot coordinates {
    (-0.266123,0) (-0.266106,0.0029721) (-0.266056,0.00594296) (-0.265973,0.00891134) (-0.265857,0.011876) (-0.265708,0.0148357)
    (-0.265527,0.0177893) (-0.265312,0.0207354) (-0.265066,0.023673) (-0.264787,0.0266006) (-0.264476,0.0295172) (-0.264134,0.0324215)
    (-0.26376,0.0353123) (-0.263356,0.0381884) (-0.262921,0.0410487) (-0.262456,0.0438918) (-0.261962,0.0467167) (-0.261439,0.0495222)
    (-0.260887,0.0523071) (-0.260307,0.0550703) (-0.259699,0.0578106) (-0.259065,0.0605269) (-0.258405,0.063218) (-0.25772,0.065883)
    (-0.25701,0.0685206) (-0.256276,0.0711298) (-0.255519,0.0737095) (-0.25474,0.0762587) (-0.253939,0.0787763) (-0.253118,0.0812613)
    (-0.252277,0.0837127) (-0.251417,0.0861295) (-0.25054,0.0885107) (-0.249645,0.0908554) (-0.248736,0.0931627) (-0.247811,0.0954315)
    (-0.246873,0.0976611) (-0.245923,0.0998505) (-0.244961,0.101999) (-0.243989,0.104105) (-0.243008,0.106169) (-0.24202,0.10819)
    (-0.241025,0.110166) (-0.240026,0.112097) (-0.239022,0.113983) (-0.238016,0.115822) (-0.23701,0.117614) (-0.236003,0.119358)
    (-0.234999,0.121054) (-0.233997,0.122701) (-0.233001,0.124299) (-0.232011,0.125846) (-0.231029,0.127344) (-0.230056,0.12879)
    (-0.229094,0.130185) (-0.228146,0.131528) (-0.227211,0.132818) (-0.226293,0.134057) (-0.225392,0.135242) (-0.22451,0.136374)
    (-0.22365,0.137453) (-0.222813,0.138479) (-0.222001,0.139451) (-0.221216,0.140369) (-0.220459,0.141233) (-0.219732,0.142043)
    (-0.219038,0.142799) (-0.218377,0.143501) (-0.217753,0.14415) (-0.217167,0.144744) (-0.216622,0.145285) (-0.216118,0.145773)
    (-0.215658,0.146208) (-0.215245,0.146589) (-0.21488,0.146919) (-0.214565,0.147196) (-0.214302,0.147422) (-0.214094,0.147596)
    (-0.213943,0.14772) (-0.213851,0.147794) (-0.21382,0.147818)
    };
  \draw[figvermilion, line width=0.8pt, dash pattern=on 4pt off 1.5pt on 0.8pt off 1.5pt] plot coordinates {
    (-0.539781,0) (-0.539712,0.00858536) (-0.539507,0.0171662) (-0.539166,0.0257381) (-0.538689,0.0342965) (-0.538077,0.042837)
    (-0.53733,0.0513551) (-0.536448,0.0598463) (-0.535434,0.0683063) (-0.534287,0.0767306) (-0.53301,0.0851148) (-0.531603,0.0934546)
    (-0.530067,0.101746) (-0.528406,0.109984) (-0.526619,0.118165) (-0.52471,0.126284) (-0.522679,0.134338) (-0.52053,0.142322)
    (-0.518264,0.150232) (-0.515884,0.158065) (-0.513393,0.165815) (-0.510793,0.173481) (-0.508086,0.181056) (-0.505277,0.188539)
    (-0.502367,0.195924) (-0.499361,0.203209) (-0.496262,0.210391) (-0.493072,0.217464) (-0.489796,0.224427) (-0.486437,0.231276)
    (-0.482999,0.238007) (-0.479487,0.244618) (-0.475904,0.251106) (-0.472254,0.257468) (-0.468542,0.2637) (-0.464773,0.269801)
    (-0.46095,0.275767) (-0.457079,0.281597) (-0.453164,0.287288) (-0.449211,0.292838) (-0.445224,0.298244) (-0.441209,0.303506)
    (-0.437171,0.30862) (-0.433115,0.313586) (-0.429046,0.318401) (-0.424972,0.323066) (-0.420896,0.327577) (-0.416825,0.331935)
    (-0.412765,0.336138) (-0.408722,0.340186) (-0.404701,0.344078) (-0.40071,0.347814) (-0.396755,0.351394) (-0.392841,0.354817)
    (-0.388975,0.358085) (-0.385165,0.361196) (-0.381416,0.364152) (-0.377735,0.366954) (-0.374129,0.369602) (-0.370605,0.372099)
    (-0.36717,0.374444) (-0.363831,0.376641) (-0.360595,0.37869) (-0.357469,0.380594) (-0.35446,0.382356) (-0.351576,0.383978)
    (-0.348824,0.385463) (-0.34621,0.386813) (-0.343744,0.388034) (-0.341432,0.389127) (-0.339281,0.390098) (-0.337299,0.39095)
    (-0.335494,0.391688) (-0.333872,0.392318) (-0.332443,0.392843) (-0.331213,0.39327) (-0.330189,0.393605) (-0.32938,0.393853)
    (-0.328792,0.394022) (-0.328434,0.394118) (-0.328313,0.394148)
    };
  \draw[black, line width=0.8pt, dashed] plot coordinates {
    (-0.21382,0.147818) (-0.221175,0.157591) (-0.228317,0.16752) (-0.235247,0.177598) (-0.241964,0.18782) (-0.24847,0.198177)
    (-0.254765,0.208664) (-0.26085,0.219274) (-0.266724,0.230002) (-0.272389,0.240842) (-0.277845,0.251789) (-0.283094,0.262837)
    (-0.288134,0.273981) (-0.292967,0.285217) (-0.297594,0.296539) (-0.302015,0.307943) (-0.306231,0.319425) (-0.310241,0.33098)
    (-0.314048,0.342603) (-0.317651,0.354292) (-0.321051,0.366041) (-0.324249,0.377846) (-0.327246,0.389705) (-0.330041,0.401612)
    (-0.332636,0.413565) (-0.335031,0.425559) (-0.337227,0.437592) (-0.339224,0.449659) (-0.341023,0.461757) (-0.342626,0.473883)
    (-0.344032,0.486033) (-0.345242,0.498204) (-0.346256,0.510393) (-0.347077,0.522596) (-0.347703,0.534811) (-0.348137,0.547035)
    (-0.348378,0.559264) (-0.348428,0.571495) (-0.348286,0.583725) (-0.347954,0.595952) (-0.347433,0.608172) (-0.346724,0.620382)
    (-0.345826,0.632581) (-0.344741,0.644764) (-0.343469,0.656928) (-0.342012,0.669073) (-0.34037,0.681193) (-0.338544,0.693287)
    (-0.336534,0.705352) (-0.334342,0.717385) (-0.331969,0.729384) (-0.329414,0.741345) (-0.32668,0.753267) (-0.323766,0.765146)
    (-0.320675,0.77698) (-0.317405,0.788766) (-0.31396,0.800502) (-0.310338,0.812185) (-0.306542,0.823812) (-0.302572,0.835381)
    (-0.29843,0.846889)
    };
  \draw[black, line width=0.4pt] (-0.348433,0.458543) -- (-0.348433,0.678543);
  \draw[black, line width=0.6pt, densely dotted] (-0.1,0) -- (-0.21382,0.147818);
  \draw[figblue, line width=1.5pt] plot coordinates {
    (0,0) (-0.0000739188,0.0000007339) (-0.000295626,0.0000058708) (-0.000664974,0.0000198121) (-0.00118172,0.0000469559) (-0.00184551,0.0000916954)
    (-0.00265591,0.000158417) (-0.00361239,0.0002515) (-0.00471429,0.000375313) (-0.00596088,0.000534214) (-0.00735133,0.000732545) (-0.0088847,0.000974638)
    (-0.01056,0.00126481) (-0.012376,0.00160734) (-0.0143316,0.00200653) (-0.0164254,0.00246661) (-0.018656,0.00299183) (-0.0210218,0.00358638)
    (-0.0235214,0.00425446) (-0.0261529,0.0050002) (-0.0289145,0.00582775) (-0.0318044,0.00674118) (-0.0348205,0.00774456) (-0.0379608,0.00884191)
    (-0.0412231,0.0100372) (-0.044605,0.0113344) (-0.0481042,0.0127375) (-0.0517183,0.0142502) (-0.0554446,0.0158765) (-0.0592805,0.01762)
    (-0.0632233,0.0194846) (-0.06727,0.0214739) (-0.0714178,0.0235915) (-0.0756636,0.0258411) (-0.0800043,0.0282262) (-0.0844367,0.0307502)
    (-0.0889574,0.0334166) (-0.0935631,0.0362286) (-0.0982503,0.0391897) (-0.103015,0.0423031) (-0.107855,0.0455719) (-0.112764,0.0489992)
    (-0.117741,0.0525881) (-0.12278,0.0563415) (-0.127878,0.0602624) (-0.13303,0.0643535) (-0.138233,0.0686175) (-0.143482,0.0730573)
    (-0.148773,0.0776753) (-0.154101,0.082474) (-0.159461,0.0874559) (-0.16485,0.0926234) (-0.170263,0.0979785) (-0.175694,0.103524)
    (-0.181139,0.109261) (-0.186593,0.115192) (-0.192051,0.121319) (-0.197508,0.127643) (-0.202958,0.134167) (-0.208397,0.140891)
    (-0.21382,0.147818)
    } -- (-0.661552,0.729292);
  \fill (1,0) circle[radius=1.3pt];
  \fill (-0.1,0) circle[radius=1.3pt];
  \fill (-0.21382,0.147818) circle[radius=1.3pt];
  \fill (-0.380776,0.364646) circle[radius=1.3pt];
  \fill (-0.661552,0.729292) circle[radius=1.3pt];
  \fill (-0.328313,0.394148) circle[radius=1.3pt];
  \fill (-0.348433,0.568543) circle[radius=1.3pt];
  \fill (-0.29843,0.846889) circle[radius=1.3pt];
  \fill (0,0) circle[radius=1.3pt];
  \node[below] at (1,0) {$x_0=e_1$};
  \node[below, xshift=4pt] at (0,0) {$0$};
  \node[below, xshift=-5pt] at (-0.1,0) {$x_1$};
  \node[below, xshift=-6pt] at (-0.266123,0) {$\{\Tarr=u_0\}$};
  \node[below] at (-0.539781,0) {$\{\Tarr=s^*\}$};
  \node[right, xshift=1pt, yshift=-3pt] at (-0.21382,0.147818) {$z_0=\zbar(u_0)$};
  \node[left, xshift=-1pt, yshift=2pt] at (-0.380776,0.364646) {$v^*$};
  \node[left, xshift=-1pt] at (-0.661552,0.729292) {$p_{\mathrm{end}}$};
  \node[right, xshift=1pt] at (-0.328313,0.394148) {$\zbar(s^*)$};
  \node[right, xshift=1pt] at (-0.287976,0.568543) {$\zbar(s_{\mathrm{cut}})$};
  \node[left, xshift=-1pt] at (-0.29843,0.846889) {$\zbar(L)$};
  \node at (-0.444725,0.098537) {$S(s^*)$};
  \node[right, xshift=1pt] at (0.016972,0.26) {$\|p-2e_1\|_2=\Rbar(0)$};
  \node[align=center] at (0.66,0.56) {$\|p-2e_1\|_2<\Rbar(s^*)$\\(excluded at time $s^*$)};
\end{tikzpicture}
\caption{The reduced planar problem of Sections~\ref{sec:L1}--\ref{sec:L4}, drawn to scale for $q=1/2$, $\gamma=11/10$, $L=1/\qt=1$ (the maximizer of $R(\gamma,q,\cdot)$ at this benchmark point of Table~\ref{tab:benchmarks}; Branch~B, arc plus ray), with $x_0=e_1$ and $x_1=(1-\gamma)e_1$. Shown are the obstacle curve $\zbar(s)$, $0\le s\le L$, of~\eqref{eq:zbar-def} (thick up to the detachment point $z_0=\zbar(u_0)$, dashed beyond, with its first vertical tangent at $\zbar(s_{\mathrm{cut}})$); the tangent segment from $z_0$, whose backward extension (dotted) passes through $x_1$, which contains the point $v^*=z_0+(s^*-u_0)T(u_0)$ of $S(s^*)$ farthest from $x_1$ (Theorem~\ref{thm:L3}(3)) and ends at the minimizer $p_{\mathrm{end}}$ of the extremal function $f_{q,L,u_0}$ of Theorem~\ref{thm:L4}; the spheres $\|p-2e_1\|_2=\Rbar(0)$ (dashed) and $\|p-2e_1\|_2=\Rbar(s^*)$ of the growing-sphere obstacle~\eqref{eq:growing-sphere}, the ball excluded at time $s^*$ being shaded gray (its center $2e_1$ lies outside the frame); the involute fronts $\{\Tarr=u_0\}$ and $\{\Tarr=s^*\}$ (dash-dotted); and the reachable lens $S(s^*)$ of Section~\ref{sec:L3} (shaded). All objects are computed in double precision from the formulas of the paper (\texttt{paper/figures/make\_figures.py}); the figure is an illustration, not a certificate.}
\label{fig:geometry}
\end{figure}

\begin{theorem}[Universal Involute Reachability Upper Bound]
\label{thm:L3}
Let $q \in (0,1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$, and let $w : [0, L] \to \R \times [0,+\infty)$ be any $1$-Lipschitz curve with $w(0) = (0,0)$ and $\|w(s) - 2e_1\|_2 \ge \Rbar(s)$ for all $s \in [0, L]$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Polar-IBP containment in $\Omega$.} Writing $w(s) = (2 - r(s)\cos\alpha(s), r(s)\sin\alpha(s))$ with $\alpha(0) = 0$, we have $\alpha(t) \le \abar(t) - \nu(t)(r(t) - \Rbar(t)) \le \abar(t)$ for all $t \in (0, s^*]$ (at $t = 0$ the middle term is read as $\abar(0) = 0$, since $\nu(0) = +\infty$ when $L = 1/\qt$), and $w(t) \in \Omega$ for all $t \in [0, s^*]$. Moreover, $\Psi$ maps $(0, s^*) \times (0, +\infty)$ diffeomorphically onto $\intr(\Omega_{II})$.
\item \emph{Eikonal arrival-time bound.} $\Tarr$ is continuous on $\Omega$ and $C^1$ on $\intr(\Omega)$ with $\nabla \Tarr(\Psi(u,\lambda)) = T(u)$ and $\|\nabla \Tarr\|_2 \equiv 1$ on $\intr(\Omega)$, and $w(s^*) \in S(s^*)$.
\item \emph{Boundary maximization and Hilbert-space upper bound.} For every $p \in S(s^*)$,
\[
\|p - x_1\|_2 \le R_{\mathrm{targ}}(s^*) := \|\zbar(u_0) - x_1\|_2 + (s^* - u_0),
\]
attained uniquely at $p(u_0) = \zbar(u_0) + (s^* - u_0)T(u_0)$. Consequently, for every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), every $f \in \FPL(\Hsp)$, and every $x_0 \in \Hsp$ with $f(x_0) > 0$,
\begin{equation}
\label{eq:all-d-ub}
\frac{f\big(x_0 - \gamma \nabla f(x_0)\big)}{f(x_0)} \le \Phi(\gamma, q) := \sup_{L \in [0, 1/\qt]} \frac{\Eexact(\gamma, q, L)}{\frac{1}{2} + \frac{\qt}{2}L^2},
\end{equation}
with $\Eexact(\gamma, q, 0) := \frac{1}{2}(\gamma - 1)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).} Set $r(s) := \|w(s) - 2e_1\|_2 \ge \Rbar(s) \ge 2$. Then $r$ is $1$-Lipschitz with $r(0) = 2$, and since $w_2 \ge 0$, there is a unique $\alpha(s) \in [0, \pi]$ with $w(s) = (2 - r(s)\cos\alpha(s), r(s)\sin\alpha(s))$ and $\alpha(0) = 0$. Using $\sin\varphi \ge \frac{2}{\pi}\varphi$ on $[0,\frac{\pi}{2}]$, $\|w(s_1) - w(s_2)\|_2^2 = (r_1 - r_2)^2 + 4r_1r_2\sin^2((\alpha_1-\alpha_2)/2) \ge 16(|\alpha_1-\alpha_2|/\pi)^2$, so $\alpha$ is $\frac{\pi}{4}$-Lipschitz. By Rademacher's theorem, $r'(s)^2 + r(s)^2\alpha'(s)^2 = \|w'(s)\|_2^2 \le 1$ a.e. on $(0,L)$, whence $\alpha'(s) \le \sqrt{1 - r'(s)^2}/\Rbar(s)$ a.e.

For any $v \in [-1,1]$ and $v_0 \in (-1,1)$, $(1 - vv_0)^2 - (1-v^2)(1-v_0^2) = (v - v_0)^2 \ge 0$ implies the concave linearization $\sqrt{1-v^2} \le \sqrt{1-v_0^2} - \frac{v_0}{\sqrt{1-v_0^2}}(v - v_0)$. Taking $v = r'(s)$ and $v_0 = \Rbar'(s) \in (0,1)$ for $s \in (0,L)$ gives
\[
\alpha'(s) \le \abar'(s) - \nu(s)\bigl(r'(s) - \Rbar'(s)\bigr) \qquad \text{a.e. on } (0, L).
\]
Set $\eta_r(s) := r(s) - \Rbar(s) \ge 0$ ($\eta_r(0) = 0$). Fix $t \in (0, s^*]$ and $\delta \in (0, t)$. Integrating by parts on $[\delta, t]$ and using $\nu'(s) < 0$ (Theorem~\ref{thm:L2}(1)) gives
\[
\alpha(t) - \alpha(\delta) \le \abar(t) - \abar(\delta) - \nu(t)\eta_r(t) + \nu(\delta)\eta_r(\delta) + \int_\delta^t \nu'(s)\eta_r(s)\,ds \le \abar(t) - \abar(\delta) - \nu(t)\eta_r(t) + \nu(\delta)\eta_r(\delta).
\]
As $\delta \to 0^+$, $\nu(\delta)\eta_r(\delta) \to 0$: if $L < 1/\qt$, $\nu(0) < \infty$ while $\eta_r(\delta) \to 0$; if $L = 1/\qt$ ($\Rbar'(0) = 1$, $cL = 1$), then $0 \le \eta_r(\delta) \le (2 + \delta) - \Rbar(\delta) \le \frac{\qt A}{2}\delta^2$ (since $0 < -\Rbar'' \le \qt A$), whereas $1 - c^2(L-\delta)^2 \ge c\delta$ gives $0 < \nu(\delta) \le (2\sqrt{Ac\delta})^{-1}$, so $\nu(\delta)\eta_r(\delta) \le \frac{\qt\sqrt{A}}{4\sqrt{c}}\delta^{3/2} \to 0$. Thus $0 \le \alpha(t) \le \abar(t) - \nu(t)(r(t) - \Rbar(t)) \le \abar(t)$ for all $t \in (0, s^*]$, and $\alpha(0) = \abar(0) = 0$.

Next we characterize $\Omega$. Let $\Gamma := \zbar([0, s^*]) \cup \{\zbar(s^*) + \lambda T(s^*) : \lambda \ge 0\}$. Because $\zbar_2'(s) = \cos\Theta(s) > 0$ on $(0, s^*]$ and $\cos\Theta(s^*) > 0$, $\Gamma$ is the graph $\{(X_\Gamma(y), y) : y \ge 0\}$ of a continuous strictly decreasing function $X_\Gamma : [0,+\infty) \to (-\infty, 0]$ with $X_\Gamma(0) = 0$ and $X_\Gamma'(y) = \tan\Theta(u) < 0$ for $y = \zbar_2(u) \in (0, \zbar_2(s^*)]$ (and $\tan\Theta(s^*) < 0$ for $y > \zbar_2(s^*)$). On $(0, s^*) \times (0, +\infty)$, $\partial_u\Psi = T(u) + \lambda\kappa(u)N(u)$ and $\partial_\lambda\Psi = T(u)$, so $\det D\Psi(u, \lambda) = \lambda\kappa(u)\det[N(u), T(u)] = +\lambda\kappa(u) > 0$. Fixing $y > 0$ and setting $u_{\max}(y) := \zbar_2^{-1}(y)$ if $y \le \zbar_2(s^*)$ and $u_{\max}(y) := s^*$ otherwise, no solution of $\Psi(u,\lambda) = (x,y)$ can have $u > u_{\max}(y)$ (since $\Psi_2 \ge \zbar_2(u) > y$), while for $u \in (0, u_{\max}(y)]$ the unique $\lambda(u;y) = (y - \zbar_2(u))/\cos\Theta(u) \ge 0$ gives $x(u;y) := \zbar_1(u) + (y - \zbar_2(u))\tan\Theta(u)$ with
\[
\frac{\partial x(u; y)}{\partial u} = \sin\Theta(u) - \cos\Theta(u)\tan\Theta(u) + \bigl(y - \zbar_2(u)\bigr)\frac{\kappa(u)}{\cos^2\Theta(u)} = \bigl(y - \zbar_2(u)\bigr)\frac{\kappa(u)}{\cos^2\Theta(u)} > 0.
\]
Hence $x(\cdot;y)$ increases strictly from $y\tan\Theta(0) = y\cot\theta_0$ (or $-\infty$ if $L = 1/\qt$) to $X_\Gamma(y)$. Together with the $y=0$ slice, $\Psi$ is globally injective on $[0, s^*] \times [0,+\infty)$, $\Omega_I \cap \Omega_{II} = \{\lambda T(0) : \lambda \ge 0\}$, and $\Omega = \{(x,y) \in \R \times [0,+\infty) : x \le X_\Gamma(y)\}$. Because $\|\Psi(u,\lambda)\|_2 \ge \lambda - s^*$, $\Psi$ is proper, $\Omega_{II}$ is closed, $\Psi^{-1}$ is continuous, and $\Psi$ maps $(0, s^*) \times (0,+\infty)$ diffeomorphically onto $\intr(\Omega_{II})$.

To see $w(t) = (x,y) \in \Omega$ for $t \in [0, s^*]$: the cases $t=0$ or $\alpha(t)=0$ are immediate. If $t > 0$ and $\alpha(t) \in (0, \abar(t)] \subset (0, \frac{\pi}{2})$, then $y = r\sin\alpha > 0$. If $y \le \zbar_2(s^*)$ with $u := \zbar_2^{-1}(y)$, then either $u \le t$ (so $r \ge \Rbar(t) \ge \Rbar(u)$ gives $r\cos\alpha = \sqrt{r^2-y^2} \ge \sqrt{\Rbar(u)^2 - y^2} = \Rbar(u)\cos\abar(u) \implies x \le X_\Gamma(y)$) or $u > t$ (so $\alpha \le \abar(t) < \abar(u) < \frac{\pi}{2}$ gives $r\cos\alpha = y\cot\alpha > y\cot\abar(u) \implies x < X_\Gamma(y)$). If $y > \zbar_2(s^*)$, then $\alpha \le \abar(s^*)$ and $\bar{z}_1(s^*) = 2 - \bar{z}_2(s^*)\cot\abar(s^*)$ yield
\[
\begin{aligned}
x - X_\Gamma(y) &\le \bigl(2 - y\cot\abar(s^*)\bigr) - X_\Gamma(y) = -\bigl(y - \zbar_2(s^*)\bigr)\bigl(\cot\abar(s^*) + \tan\Theta(s^*)\bigr)\\
&= -\bigl(y - \zbar_2(s^*)\bigr)\frac{\sqrt{1-\Rbar'(s^*)^2}}{\sin\abar(s^*)\cos\Theta(s^*)} < 0,
\end{aligned}
\]
since $\abar(s^*) - \Theta(s^*) = \beta(s^*)$. Thus $w(t) \in \Omega$ for all $t \in [0, s^*]$.

\textbf{Part~(2).} By continuity of $\Psi^{-1}$ and agreement ($\Tarr = \lambda$) on $\Omega_I \cap \Omega_{II}$, $\Tarr$ is continuous on $\Omega$. On $\intr(\Omega_{II})$, differentiating $\Tarr(\Psi(u,\lambda)) = u + \lambda$ in $\lambda$ and $u$ gives $\langle \nabla \Tarr, T(u) \rangle = 1$ and $\langle \nabla \Tarr, T(u) + \lambda\kappa(u)N(u) \rangle = 1$, hence $\nabla \Tarr(\Psi(u,\lambda)) = T(u)$; on $\intr(\Omega_I)$ (when $L < 1/\qt$), $\nabla \Tarr(p) = p/\|p\|_2$.

To handle boundary contact with the negative $x$-axis (including $d = 1$ and $L = 1/\qt$), pass to the even reflection $\widetilde{\Omega}^\circ := \{(x,y) \in \R^2 : x < X_\Gamma(|y|)\}$ and $\widetilde{T}_{\mathrm{arr}}(x,y) := \Tarr(x, |y|)$. The vector field $G : \widetilde{\Omega}^\circ \to S^1$ equal to $\nabla\Tarr$ on $\{y > 0\} \setminus \Sigma$, reflected across $\{y = 0\}$, equal to $(-1, 0)$ on $(-\infty, 0) \times \{0\}$, and extended by its (common) one-sided limit $T(0)$, resp.\ its reflection, on $\Sigma$, is continuous across the seam rays $\Sigma$ (namely $\{\lambda(\cos\theta_0, \pm\sin\theta_0) : \lambda > 0\}$ when $L < 1/\qt$, or $\{(-\lambda, 0) : \lambda > 0\}$ when $L = 1/\qt$). Because any small line segment $[p_0, p_0 + h] \subset \widetilde{\Omega}^\circ$ either lies inside one seam ray or crosses $\Sigma$ at most twice, the Fundamental Theorem of Calculus yields $\widetilde{T}_{\mathrm{arr}}(p_0 + h) - \widetilde{T}_{\mathrm{arr}}(p_0) = \int_0^1 \langle G(p_0 + th), h \rangle\,dt = \langle G(p_0), h \rangle + o(\|h\|_2)$. Hence $\widetilde{T}_{\mathrm{arr}} \in C^1(\widetilde{\Omega}^\circ)$ with $\|\nabla \widetilde{T}_{\mathrm{arr}}\|_2 \equiv 1$ (and in particular $\Tarr \in C^1(\intr(\Omega))$).

For any $\varepsilon > 0$, the shifted curve $w_\varepsilon(t) := w(t) - \varepsilon e_1$ ($t \in [0, s^*]$) satisfies $w_{1,\varepsilon}(t) \le X_\Gamma(w_2(t)) - \varepsilon < X_\Gamma(|w_2(t)|)$, so $w_\varepsilon([0, s^*])$ is a compact subset of $\widetilde{\Omega}^\circ$. Since $\|w_\varepsilon'\|_2 \le 1$ a.e. and $\|\nabla \widetilde{T}_{\mathrm{arr}}\|_2 \equiv 1$,
\[
\Tarr\bigl(w_\varepsilon(s^*)\bigr) - \Tarr(-\varepsilon e_1) = \int_0^{s^*} \langle \nabla \widetilde{T}_{\mathrm{arr}}(w_\varepsilon(t)), w_\varepsilon'(t) \rangle\,dt \le s^* \implies \Tarr\bigl(w_\varepsilon(s^*)\bigr) \le \varepsilon + s^*.
\]
Letting $\varepsilon \to 0^+$ yields $\Tarr(w(s^*)) \le s^*$, hence $w(s^*) \in S(s^*)$.

\textbf{Part~(3).} Since every $p \in S(s^*)$ has $\|p\|_2 \le \Tarr(p) \le s^*$, $S(s^*)$ is compact and nonempty ($\zbar(s^*) \in S(s^*)$). Strict convexity of $p \mapsto \|p - x_1\|_2^2$ forces its maximum over $S(s^*)$ onto $\partial S(s^*)$. A point $p \in \partial S(s^*)$ must saturate at least one of the three defining conditions of $S(s^*)$, so that $\partial S(s^*)$ is covered by four arcs (only this inclusion is used):
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item $\Gamma_{\mathrm{axis}} := [-s^*, 2 - \Rbar(s^*)] \times \{0\}$ (from $\partial\Omega \cap S(s^*)$, since $\Rbar(u) < \Rbar(s^*)$ on $[0, s^*)$ and $\Tarr > s^*$ on the ray from $\zbar(s^*)$);
\item $\Gamma_{\mathrm{cap}} := \{s^*(\cos\vartheta, \sin\vartheta) : \vartheta \in [\theta_0, \pi]\}$ and $\Gamma_{\mathrm{inv}} := \{p(u) := \zbar(u) + (s^* - u)T(u) : u \in [0, s^*]\}$ (from $\{\Tarr = s^*\} \cap S(s^*)$; along $\Gamma_{\mathrm{inv}}$, $p'(u) = (s^* - u)\kappa(u)N(u)$ and~\eqref{eq:proj-identities} give $\frac{d}{du}\|p(u) - 2e_1\|_2^2 = -2(s^*-u)\kappa(u)\smax(u) < 0$, so $\|p(u) - 2e_1\|_2 \ge \Rbar(s^*)$, and likewise on $\Gamma_{\mathrm{cap}}$);
\item $\Gamma_{\mathrm{arc}} := \{(2 - \Rbar(s^*)\cos\alpha, \Rbar(s^*)\sin\alpha) : \alpha \in [0, \abar(s^*)]\}$ (from $\{\|p - 2e_1\|_2 = \Rbar(s^*)\} \cap S(s^*)$: angles $\alpha > \abar(s^*)$ exit $\Omega$, while each $\alpha \in [0, \abar(s^*)]$ is reached by the $1$-Lipschitz curve $w_\alpha(t)$ following polar angle $(\alpha/\abar(s^*))\abar(t)$ on $[0, s^*]$ and fixed angle $\alpha$ on $[s^*, L]$, so $w_\alpha(s^*) \in S(s^*)$ by Part~(2)).
\end{enumerate}
Maximizing $\|p - x_1\|_2^2$ on each arc:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item On $\Gamma_{\mathrm{arc}}$: $\|p - x_1\|_2^2 = (\gamma+1)^2 + \Rbar(s^*)^2 - 2(\gamma+1)\Rbar(s^*)\cos\alpha$ increases strictly on $[0, \abar(s^*)] \subset [0, \frac{\pi}{2})$, attaining its maximum at $\zbar(s^*) = p(s^*) \in \Gamma_{\mathrm{inv}}$.
\item On $\Gamma_{\mathrm{axis}}$: $(x - (1-\gamma))^2$ is maximized at an endpoint in $\Gamma_{\mathrm{arc}} \cup \Gamma_{\mathrm{cap}}$.
\item On $\Gamma_{\mathrm{cap}}$: $\|s^*(\cos\vartheta, \sin\vartheta) - (1-\gamma, 0)\|_2^2 = (s^*)^2 + (\gamma-1)^2 + 2s^*(\gamma-1)\cos\vartheta$ decreases strictly on $[\theta_0, \pi]$, attaining its maximum at $s^* T(0) = p(0) \in \Gamma_{\mathrm{inv}}$.
\item On $\Gamma_{\mathrm{inv}}$: $g(u) := \|p(u) - x_1\|_2^2$ satisfies $g'(u) = 2(s^* - u)\kappa(u)\chi(u)$ on $(0, s^*]$. By Theorem~\ref{thm:L2}(3), $\chi > 0$ on $(0, u_0)$ and $\chi < 0$ on $(u_0, s^*)$, so $g$ is uniquely maximized at $u = u_0$. If $u_0 = s^*$, $\|p(u_0) - x_1\|_2 = \|\zbar(u_0) - x_1\|_2$; if $u_0 < s^*$, then $\chi(u_0) = 0$ and $\xi(u_0) = R_d > 0$ give $p(u_0) - x_1 = (R_d + s^* - u_0)T(u_0)$, so $\|p(u_0) - x_1\|_2 = R_d + s^* - u_0 = R_{\mathrm{targ}}(s^*)$.
\end{itemize}
Finally, for any real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), $f \in \FPL(\Hsp)$, and $x_0 \in \Hsp$ with $f(x_0) > 0$, normalize via Theorem~\ref{thm:L1}(2). If $L = 0$, $f(x_1)/f(x_0) \le (\gamma - 1)^2 = \Eexact(\gamma, q, 0)/\frac{1}{2} \le \Phi(\gamma, q)$. If $L \in (0, 1/\qt]$, Theorem~\ref{thm:L1}(2) produces $w$ satisfying the hypotheses above, so $w(s^*) \in S(s^*)$ gives
\[
f(x_1) \le \frac{\qt}{2}(L - s^*)^2 + \frac{1}{2}\|w(s^*) - x_1\|_2^2 \le \frac{\qt}{2}(L - s^*)^2 + \frac{1}{2}R_{\mathrm{targ}}(s^*)^2 = \Eexact(\gamma, q, L).
\]
Dividing by $f(x_0) = \frac{1}{2} + \frac{\qt}{2}L^2$ yields~\eqref{eq:all-d-ub}.
\end{proof}

\section{Unified 2D Closed-Form Extremizer Family}
\label{sec:L4}

Fix $q \in (0,1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$, with $u_0 \in (0, s_{\mathrm{cut}})$ and $s^* \in [u_0, s_{\mathrm{cut}})$ as in Theorem~\ref{thm:L2}. Put $z_0 := \zbar(u_0)$, $T_0 := T(u_0)$, $N_0 := N(u_0)$, and $p_{\mathrm{end}} := z_0 + (L - u_0)T_0$. Define the compact convex domain
\[
K_{u_0} := \conv\bigl(\zbar([0, u_0]) \cup [z_0, p_{\mathrm{end}}]\bigr) \subset \{v \in \R^2 : v_1 \le 0,\; v_2 \ge 0\},
\]
the signed tangent and normal coordinates $t(v) := \langle v - z_0, T_0 \rangle$, $t_+(v) := \max(0, t(v))$, $\sigma(v) := \langle v - z_0, N_0 \rangle$, the closed proper convex function
\begin{equation}
\label{eq:L4-psitilde}
\tilde{\psi}_{q, L, u_0}(v) := \frac{\qt}{2}L^2 + v_1 + \frac{2\qt + 1}{4}\bigl(t_+(v)\bigr)^2 + \iota_{K_{u_0}}(v),
\end{equation}
and the $2$D potential and Moreau envelope
\begin{equation}
\label{eq:L4-f}
\psi_{q, L, u_0}(v) := \tilde{\psi}_{q, L, u_0}(v) - \frac{1}{4}\|v\|_2^2,
\qquad
f_{q, L, u_0}(x) := \inf_{v \in K_{u_0}} \left\{ \psi_{q, L, u_0}(v) + \frac{1}{2}\|x - v\|_2^2 \right\}.
\end{equation}

\begin{theorem}[Unified 2D Closed-Form Extremizer Family]
\label{thm:L4}
For every $q \in (0,1)$, $\gamma \in (1, 2-q)$, and $L \in (0, 1/\qt]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Nonnegativity and zero infimum.} Every $v \in K_{u_0}$ satisfies $0 \le \sigma(v) < \smax(u_0) = \langle 2e_1 - z_0, N_0 \rangle$, giving $\psi_{q, L, u_0}(v) \ge 0$ on $K_{u_0}$ and $\psi_{q, L, u_0}(p_{\mathrm{end}}) = 0$, so $\inf_{\R^2} \psi_{q, L, u_0} = 0$.
\item \emph{Global $\qt$-PL on $K_{u_0}$.} For every $v \in K_{u_0}$ and every $\varpi \in \partial \tilde{\psi}_{q, L, u_0}(v)$, $\|\varpi - \frac{1}{2}v\|_2^2 \ge 2\qt\,\psi_{q, L, u_0}(v)$. Consequently, by Theorem~\ref{thm:L1}(1), $f_{q, L, u_0} \in \FPL(\R^2)$ globally.
\item \emph{Exact attainment.} At $x_0 = e_1$, $f_{q, L, u_0}(e_1) = \frac{1}{2} + \frac{\qt}{2}L^2$, $\nabla f_{q, L, u_0}(e_1) = e_1$, and at $x_1 = (1-\gamma)e_1$, the unique Moreau minimizer is $v^* := z_0 + (s^* - u_0)T_0 \in K_{u_0}$, yielding $f_{q, L, u_0}(x_1) = \Eexact(\gamma, q, L)$.
\item \emph{Exact maximum attainment on $(0,1)\times(1,2-q)$.} The normalized ratio $R(\gamma, q, L) := \Eexact(\gamma, q, L)/(\frac{1}{2} + \frac{\qt}{2}L^2)$ extends continuously to $[0, 1/\qt]$ with $R(\gamma, q, 0) = (\gamma - 1)^2$. Thus $\Phi(\gamma, q) = \max_{L \in [0, 1/\qt]} R(\gamma, q, L)$ is attained identically by an explicit $f \in \FPL(\R^2)$ for every $(q,\gamma) \in (0,1)\times(1,2-q)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Geometry and normal cones of $K_{u_0}$.} By Theorem~\ref{thm:L2}(3), $-\frac{\pi}{2} \le \Theta(0) < \Theta(u) \le \Theta(u_0) < 0$ on $(0, u_0]$, so $T_1 < 0$, $T_2 > 0$, $N_1 > 0$, $N_2 > 0$ on $(0, u_0]$, whence $z_{0,1} < 0$, $z_{0,2} > 0$, $p_{\mathrm{end},1} < 0$, $p_{\mathrm{end},2} > 0$, and $K_{u_0} \subset \{v_1 \le 0, v_2 \ge 0\}$ is compact and convex. Define the $C^1$ unit-speed concatenation $\gamma_{\mathrm{bdy}}(s) := \zbar(s)$ on $[0, u_0]$ and $z_0 + (s-u_0)T_0$ on $[u_0, L]$, with nondecreasing heading $\Theta_{\mathrm{bdy}}(s) := \Theta(\min(s, u_0))$ and normal $N_{\mathrm{bdy}}(s)$. For all $r, s \in [0, L]$, since $0 \le \Theta(u_0) - \Theta(0) < \frac{\pi}{2}$,
\[
\langle \gamma_{\mathrm{bdy}}(r) - \gamma_{\mathrm{bdy}}(s),\, N_{\mathrm{bdy}}(s) \rangle = \int_s^r \sin\bigl(\Theta_{\mathrm{bdy}}(\tau) - \Theta_{\mathrm{bdy}}(s)\bigr)\,d\tau \ge 0.
\]
Testing $(L,0)$ and $(0, u_0)$ gives $\langle p_{\mathrm{end}}, N(0) \rangle > 0$ and $\sigma(0) = -\langle z_0, N_0 \rangle = -\langle p_{\mathrm{end}}, N_0 \rangle > 0$. Also for $u \in [0, u_0]$, $t(\zbar(u)) = -\int_u^{u_0} \cos(\Theta(u_0) - \Theta(r))\,dr \le 0$ (strictly $< 0$ for $u < u_0$), so $\langle z_0, T_0 \rangle = -t(0) > 0$ and $t_+(\zbar(u)) = 0$ on $[0, u_0]$.

Let $\ell_c := \|p_{\mathrm{end}}\|_2 > 0$, $e_c := p_{\mathrm{end}}/\ell_c = (\sin\Theta_c, \cos\Theta_c)$, and $n_c := (p_{\mathrm{end},2}, -p_{\mathrm{end},1})/\ell_c = (\cos\Theta_c, -\sin\Theta_c)$ with $\Theta_c \in (-\frac{\pi}{2}, 0)$. The two positive inner products above force $-\frac{\pi}{2} \le \Theta(0) < \Theta_c < \Theta(u_0) < 0$, hence $|\Theta_{\mathrm{bdy}}(s) - \Theta_c| < \frac{\pi}{2}$ on $[0, L]$, and
\begin{equation}
\label{eq:chord-dots}
\langle T_0, n_c \rangle = \frac{\sigma(0)}{\ell_c} > 0,
\qquad
\langle N_0, n_c \rangle = \frac{\langle z_0, T_0 \rangle + (L - u_0)}{\ell_c} > 0.
\end{equation}
In chord coordinates $(x_c, y_c) = (\langle v, e_c \rangle, \langle v, n_c \rangle)$, $x_c'(s) = \cos(\Theta_{\mathrm{bdy}}(s) - \Theta_c) > 0$ makes $\gamma_{\mathrm{bdy}}([0, L])$ the graph $y_c = \zeta(x_c)$ of a $C^1$ convex function $\zeta : [0, \ell_c] \to (-\infty, 0]$ with $\zeta(0) = \zeta(\ell_c) = 0$ and $\zeta'(x_c(s)) = \tan(\Theta_{\mathrm{bdy}}(s) - \Theta_c)$. Extending $\zeta$ affinely outside $[0, \ell_c]$ to $\tilde{\zeta}$ gives $K_{u_0} = \{v : g_1(v) \le 0,\, g_2(v) \le 0\}$ where $g_1(v) := \tilde{\zeta}(x_c) - y_c$ and $g_2(v) := y_c$ are $C^1$ convex, strictly satisfying Slater's condition at $\frac{\ell_c}{2}e_c + \frac{1}{2}\zeta(\ell_c/2)n_c$. By standard convex subdifferential calculus~\cite[Thm.~23.8, Cor.~23.7.1, Cor.~23.8.1]{Rockafellar1970}, $N_{K_{u_0}}(v) = \cone\{\nabla g_i(v) : g_i(v) = 0\}$ with $\nabla g_1(\gamma_{\mathrm{bdy}}(s)) \in \R_{>0}(-N_{\mathrm{bdy}}(s))$ and $\nabla g_2(v) = n_c$, partitioning $K_{u_0}$ into six strata: $\intr(K_{u_0})$ ($\{0\}$), $\zbar((0, u_0))$ ($\R_{\ge 0}(-N(u))$), $[z_0, p_{\mathrm{end}})$ ($\R_{\ge 0}(-N_0)$), $(0, p_{\mathrm{end}})$ ($\R_{\ge 0}n_c$), $v=0$ ($\cone\{-N(0), n_c\}$), and $v=p_{\mathrm{end}}$ ($\cone\{-N_0, n_c\}$). Moreover, $\partial\tilde{\psi}_{q, L, u_0}(v) = \varpi_0(v) + N_{K_{u_0}}(v)$ with $\varpi_0(v) := e_1 + \frac{2\qt+1}{2}t_+(v)T_0$.

\textbf{Part~(1).} Since $\sigma$ is affine, $0 = \sigma(p_{\mathrm{end}}) \le \sigma(v) \le \sigma(0)$ on $K_{u_0}$. By~\eqref{eq:proj-identities}, $\smax(u_0) - \sigma(0) = \langle 2e_1, N_0 \rangle = 2\cos\Theta(u_0) > 0$, proving $0 \le \sigma(v) < \smax(u_0)$ on $K_{u_0}$. Writing $\psi_{q,L,u_0}(v) = A - \frac{1}{4}\|v - 2e_1\|_2^2 + \frac{2\qt+1}{4}(t_+(v))^2$, split $K_{u_0}$ into $K_{u_0}^+ := K_{u_0} \cap \{t \ge 0\}$ and $K_{u_0}^- := K_{u_0} \cap \{t \le 0\}$. On $K_{u_0}^+$, expanding $v = z_0 + t T_0 + \sigma N_0$ ($t \ge 0$) via~\eqref{eq:proj-identities} and $\|\zbar(u_0) - 2e_1\|_2^2 = 4A - 2\qt(L-u_0)^2$ gives the exact identity
\begin{equation}
\label{eq:L4-psi-plus}
\psi_{q, L, u_0}(z_0 + t T_0 + \sigma N_0) = \frac{\qt}{2}(L - u_0 - t)^2 + \frac{1}{4}\sigma\bigl(2\smax(u_0) - \sigma\bigr) \ge 0,
\end{equation}
vanishing iff $t = L - u_0$ and $\sigma = 0$, i.e., $v = p_{\mathrm{end}}$. On $K_{u_0}^-$, $\psi_{q,L,u_0}(v) = A - \frac{1}{4}\|v - 2e_1\|_2^2$ is strictly concave, so its minimum is attained at an extreme point $v_{\min}$ of $K_{u_0}^-$: either $t(v_{\min}) = 0$ (covered by~\eqref{eq:L4-psi-plus}) or $v_{\min} = \zbar(u)$ for some $u \in [0, u_0]$, where $\psi(\zbar(u)) = \frac{\qt}{2}(L - u)^2 > 0$. Thus $\inf \psi_{q,L,u_0} = \psi_{q,L,u_0}(p_{\mathrm{end}}) = 0$.

\textbf{Part~(2).} Set $M(v) := \|\varpi_0(v) - \frac{1}{2}v\|_2^2 - 2\qt\,\psi_{q, L, u_0}(v)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
\item \emph{Smooth gradient with $t_+(v) = 0$}: Here $\varpi_0(v) = e_1$ and $v_1 \le 0 \implies \|v - 2e_1\|_2^2 \ge 4$, so
\begin{equation}
\label{eq:L4-margin-zero}
M(v) = \frac{1 + 2\qt}{4}\|v - 2e_1\|_2^2 - 2\qt\left(1 + \frac{\qt}{2}L^2\right) \ge 1 - (\qt L)^2 \ge 0.
\end{equation}
\item \emph{Smooth gradient with $t_+(v) > 0$}: Writing $v = z_0 + t T_0 + \sigma N_0$ ($t > 0$) and using~\eqref{eq:proj-identities} gives $\varpi_0(v) - \frac{1}{2}v = -\qt(L - u_0 - t)T_0 + \frac{1}{2}(\smax(u_0) - \sigma)N_0$. Subtracting $2\qt$ times~\eqref{eq:L4-psi-plus} cancels $t$ identically:
\begin{equation}
\label{eq:L4-t-cancel}
M(v) = \frac{1}{4}\bigl(\smax(u_0) - \sigma\bigr)^2 - \frac{\qt}{2}\sigma\bigl(2\smax(u_0) - \sigma\bigr) = M(z_0 + \sigma N_0).
\end{equation}
Let $q_{\mathrm{cut}} := \lambda_0 p_{\mathrm{end}} \in (0, p_{\mathrm{end}})$ with $\lambda_0 := \frac{\langle z_0, T_0 \rangle}{\langle z_0, T_0 \rangle + (L-u_0)} \in (0,1)$, so $t(q_{\mathrm{cut}}) = 0$ and $q_{\mathrm{cut}} = z_0 + \sigma_{\mathrm{cut}}N_0$ ($\sigma_{\mathrm{cut}} > 0$). Because $\langle v - q_{\mathrm{cut}}, n_c \rangle \le 0$ and both inner products in~\eqref{eq:chord-dots} are positive, $t > 0$ forces $0 \le \sigma < \sigma_{\mathrm{cut}}$, so $z_0 + \sigma N_0 \in [z_0, q_{\mathrm{cut}}) \subset K_{u_0} \cap \{t_+ = 0\}$. By~\eqref{eq:L4-margin-zero}, $M(v) = M(z_0 + \sigma N_0) \ge 1 - (\qt L)^2 \ge 0$.
\item \emph{Curved arc $\zbar((0, u_0))$ and tangent segment $[z_0, p_{\mathrm{end}}]$}: On $\zbar((0, u_0))$, $\varpi = e_1 - a N(u)$ ($a \ge 0$) satisfies $\langle \varpi - \frac{1}{2}\zbar(u), -T(u) \rangle = \qt(L-u) = \sqrt{2\qt\,\psi(\zbar(u))}$ by~\eqref{eq:proj-identities}. On $[z_0, p_{\mathrm{end}})$ ($v = z_0 + (s-u_0)T_0$, $\varpi = \varpi_0(v) - a N_0$), $\langle \varpi - \frac{1}{2}v, -T_0 \rangle = \qt(L-s) = \sqrt{2\qt\,\psi(v)}$. At $p_{\mathrm{end}}$, $\psi(p_{\mathrm{end}}) = 0$ is trivial.
\item \emph{Open closing chord $(0, p_{\mathrm{end}})$}: Here $\langle v, n_c \rangle = 0$ and $\varpi = \varpi_0(v) + b n_c$ ($b \ge 0$). Since $n_{c,1} = p_{\mathrm{end},2}/\ell_c > 0$ and $\langle T_0, n_c \rangle > 0$, $\langle \varpi_0(v) - \frac{1}{2}v, n_c \rangle = \langle e_1, n_c \rangle + \frac{2\qt+1}{2}t_+(v)\langle T_0, n_c \rangle > 0$, so $\|\varpi - \frac{1}{2}v\|_2^2 \ge \|\varpi_0(v) - \frac{1}{2}v\|_2^2 \ge 2\qt\,\psi(v)$ by~(a)--(b).
\item \emph{Corner $v = 0$}: For $\varpi = e_1 - a N(0) + b n_c$ ($a, b \ge 0$), $\langle e_1, -T(0) \rangle = \qt L$, $\langle N(0), -T(0) \rangle = 0$, and $\langle n_c, -T(0) \rangle = \langle p_{\mathrm{end}}, N(0) \rangle / \ell_c > 0$, so $\|\varpi\|_2 \ge \langle \varpi, -T(0) \rangle \ge \qt L = \sqrt{2\qt\,\psi(0)}$.
\end{enumerate}
Hence Theorem~\ref{thm:L1}(1) yields $f_{q, L, u_0} \in \FPL(\R^2)$ globally.

\textbf{Part~(3).} Rewriting $f_{q,L,u_0}(x) = \inf_{v \in K_{u_0}}\{\tilde{\psi}_{q,L,u_0}(v) + \frac{1}{4}\|v\|_2^2 - \langle x, v \rangle + \frac{1}{2}\|x\|_2^2\}$, the unique minimizer $v(x)$ satisfies $x - \frac{1}{2}v(x) \in \partial\tilde{\psi}_{q,L,u_0}(v(x))$ and $\nabla f_{q,L,u_0}(x) = x - v(x)$. At $x_0 = e_1$, $e_1 = \varpi_0(0) + 0 \in \partial\tilde{\psi}_{q,L,u_0}(0)$ gives $v(e_1) = 0$, $\nabla f_{q,L,u_0}(e_1) = e_1$, and $f_{q,L,u_0}(e_1) = \frac{1}{2} + \frac{\qt}{2}L^2$. At $x_1 = (1-\gamma)e_1$, the smooth $\frac{1}{2}$-strongly convex part $Q_0(v) := \frac{\qt}{2}L^2 + \frac{1}{2}(\gamma-1)^2 + \gamma v_1 + \frac{1}{4}\|v\|_2^2 + \frac{2\qt+1}{4}(t_+(v))^2$ has gradient at $v^* = z_0 + (s^* - u_0)T_0 \in [z_0, p_{\mathrm{end}})$:
\[
\nabla Q_0(v^*) = (z_0 - x_1) + \frac{1}{2}(2e_1 - z_0) + (\qt + 1)(s^* - u_0)T_0.
\]
Projecting onto $\{T_0, N_0\}$ via~\eqref{eq:proj-identities} and Theorem~\ref{thm:L2}(3) gives $\langle \nabla Q_0(v^*), T_0 \rangle = H'(u_0) + (\qt+1)(s^* - u_0) = 0$ and $\langle \nabla Q_0(v^*), N_0 \rangle = \chi(u_0) + \frac{1}{2}\smax(u_0) \ge \frac{1}{2}\smax(u_0) > 0$. Since $\langle v - v^*, N_0 \rangle = \sigma(v) \ge 0$ for all $v \in K_{u_0}$, $\langle \nabla Q_0(v^*), v - v^* \rangle \ge 0$, so $v^*$ uniquely minimizes $Q_0$ on $K_{u_0}$, and~\eqref{eq:L4-psi-plus} gives $f_{q,L,u_0}(x_1) = \Eexact(\gamma, q, L)$.

\textbf{Part~(4).} For $L \in (0, 1/\qt]$, $u \in [0, s_{\mathrm{cut}}(L)]$, and $s \in [0, L]$, let $\gamma_{L,u}(s) := \zbar_L(s)$ for $s \le u$ and $\zbar_L(u) + (s-u)T_L(u)$ for $s \ge u$, and set $\tilde{G}_L(u,s) := \frac{\qt}{2}(L-s)^2 + \frac{1}{2}\|\gamma_{L,u}(s) - x_1\|_2^2$ and $\Phi_L(u) := \min_{s \in [0,L]} \tilde{G}_L(u,s)$. On $s \ge u$, $G(u,s) := \tilde{G}_L(u,s)$ has $\partial_s G = H'(u) + (\qt+1)(s-u)$ and $\partial_u G = (s-u)\kappa(u)\chi(u)$. For $r \in [0, s_{\mathrm{cut}}]$ with $H'(r) \le 0$ put $s^*(r) := r - H'(r)/(\qt+1) \ge r$, the minimizer of the convex quadratic $G(r, \cdot)$ over $s \ge r$; since $H'(r) = -\qt(L-r) + \xi(r)$, the bound $s^*(r) < L$ is equivalent to $-\xi(r) < L - r$. This holds for $r \in [0, u_0]$, because $\xi' = 1 + \kappa\chi \ge 1$ on $(0, u_0]$ and $\xi(0) = -(\gamma-1)\qt L$ give $-\xi(r) \le (\gamma-1)\qt L - r < L - r$ (as $(\gamma-1)\qt < q < 1$), and for $r \in (u_d, s_{\mathrm{cut}}]$ in Branch~B, because $\xi(r) > 0$ there (proof of Theorem~\ref{thm:L2}(3)).

\emph{Value at $u_0$.} On $(0, u_0)$, $\chi > 0$ gives $H'' = \qt + 1 + \kappa\chi > 0$, and $H'(u_0) \le 0$ in both branches ($H'(u_0) = 0$ in Branch~A; $H'(u_d) = R_d - \qt(L - u_d) \le 0$ in Branch~B). Hence $H' < 0$ on $[0, u_0)$, $H$ is decreasing on $[0, u_0]$, $\min_{s \le u_0}\tilde{G}_L(u_0, s) = H(u_0) = G(u_0, u_0)$, and therefore $\Phi_L(u_0) = G(u_0, s^*(u_0)) = \Eexact(\gamma, q, L)$ (in Branch~B, $s^*(u_0)$ is the $s^*$ of Theorem~\ref{thm:L2}(3)).

\emph{$u \in [0, u_0)$.} Since $\partial_s G(r, s^*(r)) = 0$, $\frac{d}{dr}G(r, s^*(r)) = \partial_u G(r, s^*(r)) = (s^*(r)-r)\kappa(r)\chi(r) > 0$ on $(0, u_0)$, so $\Phi_L(u) \le G(u, s^*(u)) < G(u_0, s^*(u_0)) = \Eexact(\gamma, q, L)$.

\emph{$u \in (u_0, s_{\mathrm{cut}}]$.} If $H'(u_0) = 0$ (Branch~A, or Branch~B with $R_d = \qt(L - u_d)$), then $s^*(u_0) = u_0$ and $\Phi_L(u) \le \tilde{G}_L(u, u_0) = H(u_0) = \Eexact$. Otherwise we are in Branch~B with $H'(u_0) < 0$. Since $\xi(s_{\mathrm{cut}}) = \zbar_2(s_{\mathrm{cut}}) = 2\qt(L - s_{\mathrm{cut}})$, $H'(s_{\mathrm{cut}}) = \qt(L - s_{\mathrm{cut}}) > 0$, so $H'$ has a first zero $r_1 \in (u_0, s_{\mathrm{cut}})$. On $(u_0, r_1)$, $H' < 0$ and $\chi < 0$ give $\frac{d}{dr}G(r, s^*(r)) < 0$, so $\Phi_L(u) \le G(u, s^*(u)) < \Eexact$ for $u \in (u_0, r_1)$; and for $u \in [r_1, s_{\mathrm{cut}}]$, $\Phi_L(u) \le \tilde{G}_L(u, r_1) = H(r_1) = G(r_1, s^*(r_1)) < \Eexact$. In all cases $\Phi_L(u) \le \Eexact = \Phi_L(u_0)$. Thus $\Eexact(\gamma, q, L) = \max_{u \in [0, s_{\mathrm{cut}}(L)]} \min_{s \in [0, L]} \tilde{G}_L(u, s)$ uniformly across both branches.

By~\eqref{eq:scut-formula}, $s_{\mathrm{cut}}(L)$ extends continuously to $[0, 1/\qt]$ with $s_{\mathrm{cut}}(0) = 0$. Setting $(u, s) = (\hat{u}\,s_{\mathrm{cut}}(L), \hat{s}L)$, $\tilde{G}_L(\hat{u}\,s_{\mathrm{cut}}(L), \hat{s}L)$ is jointly continuous on the compact cube $[0, 1/\qt] \times [0,1]^2$ with value $\frac{1}{2}(\gamma - 1)^2$ at $L = 0$: for $L > 0$ this follows from the closed forms~\eqref{eq:zbar-def} of $\zbar_L$ and $T_L = (\sin\Theta, \cos\Theta)$, which are continuous in $(s, L)$ up to and including $cL = 1$, and as $L \to 0^+$ from $\|\gamma_{L,u}(s)\|_2 \le s \le L$ (a $1$-Lipschitz curve issued from the origin). Uniform continuity implies continuity of $L \mapsto \Eexact(\gamma, q, L)$ and hence of $R(\gamma, q, L)$ on $[0, 1/\qt]$, with $R(\gamma, q, 0) = (\gamma - 1)^2$. By Weierstrass's theorem, $\Phi(\gamma, q) = R(\gamma, q, L^*)$ for some $L^* \in [0, 1/\qt]$: attained by $f_{q, L^*, u_0} \in \FPL(\R^2)$ if $L^* > 0$, and by $f(x_1, x_2) = \frac{1}{2}x_1^2 \in \FPL(\R^2)$ if $L^* = 0$.
\end{proof}

\section{Exact Phase Boundaries and Global Separation}
\label{sec:L5}

Define the two quadratic polynomials in $\gamma$:
\begin{equation}
\label{eq:P-polys}
P_{\mathrm{ncvx}}(\gamma, q) := (1 + q)\gamma^2 - (1 + q)\gamma - 2(1 - q),
\qquad
P_{\mathrm{cvx}}(\gamma, q) := q\gamma^2 + (1 - 2q)\gamma - 2(1 - q),
\end{equation}
whose positive roots are $\gncvx(q)$ and $\gcvx(q)$ in~\eqref{eq:crit-def}.

\begin{theorem}[Exact Phase Boundaries and Global Separation]
\label{thm:L5}
For every $q \in (0, 1)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Strict phase ordering.} $\gcvx(q)$ and $\gncvx(q)$ are the unique roots in $(1, 2-q)$ of $P_{\mathrm{cvx}}(\cdot, q) = 0$ and $P_{\mathrm{ncvx}}(\cdot, q) = 0$, and satisfy
\begin{equation}
\label{eq:phase-order}
1 < \frac{2}{1 + q} < \gcvx(q) < \gncvx(q) < 2 - q.
\end{equation}
\item \emph{Exact five-line algebraic upper bounds in Phase~III.} For every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), every $f \in \FPL(\Hsp)$, and every $\gamma \in (1, 2-q)$, under the normalization of Theorem~\ref{thm:L1}(2),
\begin{equation}
\label{eq:5line-ncvx}
f(x_1) - (\gamma - 1)^2 f(x_0) \le -\frac{\gamma q L^2}{2(1 - q)\bigl((1 + q)\gamma + 1 - q\bigr)}\, P_{\mathrm{ncvx}}(\gamma, q),
\end{equation}
and for $f \in \FPLcvx(\Hsp)$,
\begin{equation}
\label{eq:5line-cvx}
f(x_1) - (\gamma - 1)^2 f(x_0) \le -\frac{\gamma q L^2}{2(1 - q)(1 - q + \gamma q)}\, P_{\mathrm{cvx}}(\gamma, q).
\end{equation}
Consequently, for every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) = (\gamma - 1)^2$ identically on $[\gncvx(q), 2-q)$, and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = (\gamma - 1)^2$ identically on $[\gcvx(q), 2-q)$.
\item \emph{Global strict separation on $(1, \gncvx(q))$ and convex--nonconvex gap.}
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
\item For every $\gamma \in (1, 2-q)$, as $L \to 0^+$,
\begin{equation}
\label{eq:small-L-exp}
R(\gamma, q, L) = (\gamma - 1)^2 - \frac{\gamma q P_{\mathrm{ncvx}}(\gamma, q)}{(1-q)\bigl((1+q)\gamma + 1 - q\bigr)} L^2 + O(L^4),
\end{equation}
proving $\Phi(\gamma, q) > (\gamma - 1)^2$ strictly for every $\gamma \in (1, \gncvx(q))$.
\item For every $\gamma \in (1, \frac{2}{1+q}]$, there exists an explicit $C^3(\R^2)$ strictly convex function $f_\delta \in \FPLcvx(\R^2)$ attaining $f_\delta(x_0 - \gamma\nabla f_\delta(x_0))/f_\delta(x_0) > (1 - \gamma q)^2$: at $x_0 = (a, q^{-1/2})$, the excess over $(1 - \gamma q)^2$ is $\Delta(\delta)a^2 + O(a^4)$ as $a \to 0^+$, where $\Delta(\delta) \to \Delta_{\max} := \gamma(1-q)(\gamma-1) > 0$ as $\delta \to 0^+$.
\end{enumerate}
Hence, for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$, $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > \max\{1-\gamma q, \gamma-1\}^2$ strictly on the entire open region $\{(q,\gamma) : q \in (0,1),\; \gamma \in (1, \gncvx(q))\}$, and $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) > \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ strictly for every $q \in (0,1)$ and $\gamma \in [\gcvx(q), \gncvx(q))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).} Both quadratics have positive leading coefficients, positive discriminants $\Delta_{\mathrm{ncvx}} = (1+q)(9-7q)$ and $\Delta_{\mathrm{cvx}} = 1 + 4q(1-q)$, strictly positive $\gamma$-derivatives on $[1,\infty)$, and negative values at $\gamma = 1$. Evaluating at $\gamma = \frac{2}{1+q} > 1$ gives $P_{\mathrm{cvx}}(\frac{2}{1+q}, q) = -\frac{2q^2(1-q)}{(1+q)^2} < 0$, whence $\frac{2}{1+q} < \gcvx(q)$. Next, the exact polynomial identity
\[
q P_{\mathrm{ncvx}}(\gamma, q) - (1+q)P_{\mathrm{cvx}}(\gamma, q) = (q - 1)\bigl((1+q)\gamma - 2\bigr)
\]
evaluated at $\gamma = \gcvx(q)$ yields $q P_{\mathrm{ncvx}}(\gcvx(q), q) = (q-1)((1+q)\gcvx(q) - 2) < 0$, proving $\gcvx(q) < \gncvx(q)$ (and directly $(9-7q)(1+q) - (3-q)^2 = 8q(1-q) > 0$). Finally, since $2(2-q)-1 = 3-2q > 1$, the identity $(3-2q)^2(1+q) - (9-7q) = 4q(1-q)^2 > 0$ proves $\gncvx(q) < 2 - q$, establishing~\eqref{eq:phase-order} and uniqueness of both roots in $(1, 2-q)$.

\textbf{Part~(2).} Normalize $x_0 = e_1$, $\nabla f(e_1) = e_1$, $x_1 = (1-\gamma)e_1$, $f(x_0) = \frac{1}{2} + \frac{\qt}{2}L^2$ by Theorem~\ref{thm:L1}(2). The case $L=0$ satisfies~\eqref{eq:5line-ncvx}--\eqref{eq:5line-cvx} immediately. For $L \in (0, 1/\qt]$, let $w = (w_1, w_2) : [0, L] \to \R \times [0,+\infty)$ be the $1$-Lipschitz curve from Theorem~\ref{thm:L1}(2), so $\|w(s)\|_2 \le s$ and
\begin{equation}
\label{eq:L5-moreau}
f(x_1) \le \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\Big(\|w(s)\|_2^2 + 2(\gamma - 1)w_1(s) + (\gamma - 1)^2\Big) \qquad \forall\, s \in [0, L].
\end{equation}
For general $f \in \FPL(\Hsp)$, squaring~\eqref{eq:growing-sphere} rearranges to $w_1(s) \le \frac{1}{4}\|w(s)\|_2^2 - \qt L s + \frac{\qt}{2}s^2$. Substituting this and $\|w(s)\|_2^2 \le s^2$ into~\eqref{eq:L5-moreau} and subtracting $(\gamma-1)^2 f(x_0) = \frac{1}{2}(\gamma-1)^2 + \frac{\qt}{2}(\gamma-1)^2 L^2$ yields, for every $s \in [0, L]$,
\begin{equation}
\label{eq:L5-Qs}
f(x_1) - (\gamma - 1)^2 f(x_0) \le \frac{(1+q)\gamma + 1 - q}{4(1-q)}s^2 - \frac{\gamma q}{1-q}L s + \frac{\gamma q(2-\gamma)}{2(1-q)}L^2 =: Q(s) - (\gamma-1)^2 f(x_0).
\end{equation}
Let $D_{\mathrm{ncvx}} := (1+q)\gamma + 1 - q > 0$ and evaluate at $s_{\mathrm{ncvx}} := \frac{2\gamma q L}{D_{\mathrm{ncvx}}} \in [0, L]$ (since $D_{\mathrm{ncvx}} - 2\gamma q = (1-q)(\gamma+1) > 0$):
\[
Q(s_{\mathrm{ncvx}}) - (\gamma - 1)^2 f(x_0) = \frac{\gamma q L^2}{2(1-q)D_{\mathrm{ncvx}}}\Big[(2-\gamma)D_{\mathrm{ncvx}} - 2\gamma q\Big] = -\frac{\gamma q L^2}{2(1-q)D_{\mathrm{ncvx}}} P_{\mathrm{ncvx}}(\gamma, q),
\]
proving~\eqref{eq:5line-ncvx}. For $f \in \FPLcvx(\Hsp)$, substituting the half-space bound~\eqref{eq:halfspace-obstacle} ($w_1(s) \le -\qt L s + \frac{\qt}{2}s^2$) and $\|w(s)\|_2^2 \le s^2$ into~\eqref{eq:L5-moreau} and evaluating at $s_{\mathrm{cvx}} := \frac{\gamma q L}{1 - q + \gamma q} \in [0, L]$ gives~\eqref{eq:5line-cvx}. When $P_{\mathrm{ncvx}} \ge 0$ (resp. $P_{\mathrm{cvx}} \ge 0$), $f(x_1)/f(x_0) \le (\gamma - 1)^2$, attained by $f(x) = \frac{1}{2}\langle x, e_1 \rangle^2 \in \FPLcvx(\Hsp)$.

\textbf{Part~(3)(a).} Put $\beta(\gamma, q) := -\frac{\gamma q P_{\mathrm{ncvx}}(\gamma, q)}{(1-q)D_{\mathrm{ncvx}}}$, so $Q(s_{\mathrm{ncvx}}) = (\gamma-1)^2(\frac{1}{2} + \frac{\qt}{2}L^2) + \frac{1}{2}\beta(\gamma, q)L^2$. Applying~\eqref{eq:5line-ncvx} to the Theorem~\ref{thm:L4} extremizer yields $\Eexact(\gamma, q, L) \le Q(s_{\mathrm{ncvx}})$ for all $L \in (0, 1/\qt]$. For the lower side, restrict to $L \in (0, L_{\mathrm{sm}}(q))$ where $L_{\mathrm{sm}}(q) := \min(1/\qt, \frac{\pi}{2}) \le \sqrt{2/\qt}$. Then $1 - \frac{\qt}{2A}u^2 \ge \frac{1}{2}$ on $[0,L]$, so $0 < F'(u) \le 1$ and $0 \le \abar(s) \le L < \frac{\pi}{2}$ on $[0,L]$, giving $\zbar_2'(s) > 0$ and $\zbar([0,L]) \subset \R \times [0,+\infty)$. Since $\|\zbar(s) - 2e_1\|_2 = \Rbar(s)$ with equality, applying Theorem~\ref{thm:L3} to $w = \zbar$ yields $\min_{s \in [0,L]} H(s) \le \Eexact(\gamma, q, L)$ and the exact identity $H(s) = Q(s) - \frac{\gamma+1}{4}(s^2 - \|\zbar(s)\|_2^2)$. Differentiating $\zbar_1(t) = \frac{1}{4}\|\zbar(t)\|_2^2 - \qt L t + \frac{\qt}{2}t^2$ gives $|\zbar_1'(t)| \le \frac{1}{2}t + \qt(L-t) \le C_q L$ where $C_q := \max(\frac{1}{2}, \qt)$ satisfies $C_q L < 1$. Thus $\zbar_2'(t) = \sqrt{1 - \zbar_1'(t)^2} \ge 1 - C_q^2 L^2$, integrating to $\zbar_2(s) \ge s(1 - C_q^2 L^2)$ and $0 \le s^2 - \|\zbar(s)\|_2^2 \le 2C_q^2 s^2 L^2 \le 2C_q^2 L^4$. Taking $\min_{s \in [0,L]}$ yields the non-asymptotic sandwich
\[
Q(s_{\mathrm{ncvx}}) - \frac{\gamma + 1}{2}C_q^2 L^4 \le \Eexact(\gamma, q, L) \le Q(s_{\mathrm{ncvx}}) \qquad \forall\, L \in \bigl(0, L_{\mathrm{sm}}(q)\bigr).
\]
Dividing by $\frac{1}{2}(1 + \qt L^2)$ establishes~\eqref{eq:small-L-exp} with explicit error bound $|R(\gamma, q, L) - ((\gamma-1)^2 + \beta L^2)| \le (|\beta|\qt + (\gamma+1)C_q^2)L^4$. For $\gamma \in (1, \gncvx(q))$, $\beta(\gamma, q) > 0$, so small $L > 0$ satisfies $R(\gamma, q, L) > (\gamma - 1)^2$.

\textbf{Part~(3)(b).} Fix $\gamma \in (1, \frac{2}{1+q}]$, so $1 - \gamma q > 0$, and put $b := q^{-1/2} > 1$, $m_q := \min(q, 1-q)$, $\Delta_{\max} := \gamma(1-q)(\gamma-1) > 0$. Let $s_3(t) := 35t^4 - 84t^5 + 70t^6 - 20t^7$ on $(0,1)$ ($0$ for $t \le 0$, $1$ for $t \ge 1$), which belongs to $C^3(\R)$ with $0 \le s_3'(t) \le \frac{35}{16} < 3$ and $(s_3''(t))^2 \le \frac{7056}{125} < 64$ (so $|s_3''| < 8$). Let $\Phi_0(u) := u^2/(1+u^2) \in C^\infty(\R)$, satisfying $0 \le \Phi_0 < 1$, $u^2 \ge \Phi_0$, $u\Phi_0'(u) \le 2\Phi_0(u)$, $|\Phi_0'(u)| \le 1$, and $-\frac{1}{2} \le \Phi_0''(u) \le 2$ (via $2(1-3u^2) + \frac{1}{2}(1+u^2)^3 = \frac{1}{2}(u^2-1)^2(u^2+5) \ge 0$ and $2(1+u^2)^3 - 2(1-3u^2) = 2u^2(6+3u^2+u^4) \ge 0$).

For $\delta \in (0, \frac{1-q}{8}]$, define
\[
M_\delta := (1 - q) - (4 - 2q)\delta + 3\delta^2, \qquad \ell := \frac{70\sqrt{q}\,\delta}{32M_\delta - 35q\delta} > 0, \qquad y_0 := b - \frac{\ell}{2}, \qquad r := \frac{\ell}{4}\sqrt{\frac{m_q}{\delta}} > 0.
\]
Then $M_\delta > \frac{1-q}{2}$, $32M_\delta - 35q\delta > 8(1-q)$, $\ell < \frac{35}{32}\sqrt{q} < 2\gamma q b \implies y_0 > (1 - \gamma q)b =: y_1 > 0$, and $q(b + \frac{\ell}{2})\frac{35\delta}{16\ell} = M_\delta$. Define $f_\delta \in C^3(\R^2)$ by
\[
f_\delta(x, y) := \frac{1 - \delta}{2}x^2 + \frac{q}{2}y^2 - \frac{1}{2}\phi(x)\eta(y),
\qquad
\phi(x) := \delta r^2 \Phi_0(x/r),
\qquad
\eta(y) := s_3\!\left(\frac{y - y_0}{\ell}\right).
\]
Everywhere on $\R^2$, the Hessian entries satisfy $f_{\delta,xx} \in [1 - 2\delta, 1 - \frac{3}{4}\delta]$, $|f_{\delta,yy} - q| \le \frac{m_q}{4}$, and $f_{\delta,xy}^2 \le \frac{9}{64}\delta m_q$, giving $\det(\nabla^2 f_\delta) \ge \frac{27}{64}q > 0$ and $\det(I_2 - \nabla^2 f_\delta) \ge \frac{27}{64}\delta(1-q) > 0$. By Sylvester's criterion, $0 \prec \nabla^2 f_\delta \prec I_2$ globally, so $f_\delta$ is globally strictly convex and $1$-smooth, with unique global minimizer $(0,0)$ ($f_\delta(0,0) = 0$ since $y_0 > 0$). Expanding $\|\nabla f_\delta\|_2^2 - 2q f_\delta$ cancels $q^2 y^2$ and yields
\[
\|\nabla f_\delta(x, y)\|_2^2 - 2q f_\delta(x, y) \ge r^2\bigl(M_\delta - q y \delta \eta'(y)\bigr)\Phi_0(x/r) \ge 0
\]
everywhere on $\R^2$ (since $\eta' = 0$ outside $[b - \ell/2, b + \ell/2]$ and $q y \delta \eta'(y) \le q(b + \frac{\ell}{2})\frac{35\delta}{16\ell} = M_\delta$ inside). Thus $f_\delta \in \FPLcvx(\R^2)$.

At $x_0 = (a, b)$ as $a \to 0^+$, $x_{1,y} = y_1 + \frac{\gamma}{2}\delta\eta'(b)a^2 + O(a^4) < y_0$ for small $a > 0$, so $\eta(x_{1,y}) = 0$ identically and
\[
\frac{f_\delta(x_0 - \gamma\nabla f_\delta(x_0))}{f_\delta(x_0)} = (1 - \gamma q)^2 + \Delta(\delta) a^2 + O(a^4),
\]
where $\Delta(\delta) := (1-\delta)(1 - \gamma + \frac{3}{2}\gamma\delta)^2 - (1-\gamma q)^2(1 - \frac{3}{2}\delta) + \gamma(1-\gamma q)(M_\delta - \frac{35}{32}q\delta)$ satisfies $\lim_{\delta \to 0^+}\Delta(\delta) = \Delta_{\max}$ and $\Delta(\delta) \ge \Delta_{\max} - 15\delta$. Taking $\delta := \Delta_{\max}/30 < \frac{1-q}{8}$ gives $\Delta(\delta) \ge \frac{1}{2}\Delta_{\max} > 0$, so sufficiently small $a > 0$ yields $\Phi(\gamma, q) \ge \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) > (1 - \gamma q)^2$.

\textbf{Part~(3)(c).} Combining~(3)(b) on $(1, \frac{2}{1+q}]$ with~(3)(a) on $(\frac{2}{1+q}, \gncvx(q))$ (and lifting the $2$D extremizers isometrically to any real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$) proves $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > \max\{1-\gamma q, \gamma-1\}^2$ on all of $(1, \gncvx(q))$. Combining Part~(2) for $\FPLcvx(\Hsp)$ with~(3)(a) yields $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) > (\gamma-1)^2 = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ on $[\gcvx(q), \gncvx(q))$.
\end{proof}

\section{Rational Witnesses, Continuum Benchmarks, and Exact \texorpdfstring{$1$D}{1D} Threshold}
\label{sec:L6}

We now complement the analytic theory with (i)~three self-contained finite rational certificate theorems realizing explicit $d = 2$ counterexamples across every sub-regime of Phase~II, (ii)~exact-arithmetic global continuum branch-and-bound enclosures of $\Phi(\gamma, q)$ and $\Phi^{\mathrm{CVX}}(\gamma, q)$ across Phases~I--III, and (iii)~the exact $1$D characterization proving that $d = 2$ is the sharp dimension threshold. Items~(i) and~(ii) are logically independent of the main line of proof: no proof outside this section and Section~\ref{sec:verification-scope} refers to them, and the witnesses of Tables~\ref{tab:witnesses} and~\ref{tab:ext-witnesses} are not needed once the attainment statements of Theorems~\ref{thm:L4} and~\ref{thm:L7} are available. They are included as explicit rational instances on which every claim can be checked by a finite exact computation, and as a consistency check on the formulas.

\subsection{Three Finite-Certificate Rational Counterexample Theorems}

\begin{theorem}[Direct Globally $C^3(\R^2)$ Convex Rational Ramp Witness at $(1/2, 6/5)$]
\label{thm:L6-ramp}
Set $c := \frac{19}{20}$, $H := \frac{1}{500}$, and let $S_2(t) := 10t^3 - 15t^4 + 6t^5$, $S_3(t) := 35t^4 - 84t^5 + 70t^6 - 20t^7$ on $[0,1]$. Define the $C^3(\R)$ ramp $\rho(x) := \int_{2/5}^x \rho'(t)\,dt$ with $\rho'(x) = 0$ outside $(\frac{2}{5}, 1)$, $\rho'(x) = 2$ on $[\frac{1}{2}, \frac{9}{10}]$, $\rho'(x) = 2S_2(10(x-\frac{2}{5}))$ on $[\frac{2}{5}, \frac{1}{2}]$, and $\rho'(x) = 2(1 - S_2(10(x-\frac{9}{10})))$ on $[\frac{9}{10}, 1]$; set $\phi(x) := H\rho(x)$, $\tilde{r}(x) := x - \frac{19}{18}\int_x^1 \phi'(t)^2\,dt$, $g(x) := \frac{1}{4}\tilde{r}(x)^2$, and the even $C^3(\R)$ cutoff $\zeta_{\mathrm{cut}}(y) := 1$ for $|y| \le 1$, $1 - S_3((|y|-1)/4)$ for $1 \le |y| \le 5$, and $0$ for $|y| \ge 5$. Then
\[
f(x, y) := g(x) + \frac{c}{2}\bigl(y - \phi(x)\zeta_{\mathrm{cut}}(y)\bigr)^2
\]
satisfies $f \in C^3(\R^2) \cap \mathcal{F}_{1/2}^{\mathrm{PL,cvx}}(\R^2)$ with $0 \prec \nabla^2 f \prec I_2$ everywhere on $\R^2$, and at $x_0 = (1, H)$ one gradient step of $\gamma = \frac{6}{5}$ lands at $x_1 = (\frac{2}{5}, H)$ with exact rational ratio
\[
\frac{f(x_1)}{f(x_0)} = \left(\frac{2}{5} - \Delta\right)^2 + \frac{19}{10}H^2 > 0.160001136958 > \frac{4}{25} = 0.16,
\qquad
\Delta := \frac{4199}{2079}H^2 = \frac{4199}{519750000}.
\]
\end{theorem}

\begin{proof}
Direct rational integration gives $\rho(1) = 1$, $\int_{2/5}^1 \rho'(t)^2\,dt = \frac{442}{231}$, and $\Delta = \frac{4199}{519750000} \in (0, \frac{2}{5})$. Thus $f \ge 0$ vanishes at $(\Delta, 0)$, giving $\inf f = 0$.

\emph{Hessian bounds.} Write $u := y - \phi(x)\zeta_{\mathrm{cut}}(y)$, so $f = g + \frac{c}{2}u^2$ and
\[
\begin{aligned}
f_{xx} &= \tfrac{1}{2}\bigl(\tilde{r}'^2 + \tilde{r}\tilde{r}''\bigr) + c\bigl(\phi'^2\zeta_{\mathrm{cut}}^2 - u\phi''\zeta_{\mathrm{cut}}\bigr),
\qquad
f_{yy} = c\bigl((1 - \phi\zeta_{\mathrm{cut}}')^2 - u\phi\zeta_{\mathrm{cut}}''\bigr),\\
f_{xy} &= -c\phi'\bigl(\zeta_{\mathrm{cut}}(1 - \phi\zeta_{\mathrm{cut}}') + u\zeta_{\mathrm{cut}}'\bigr).
\end{aligned}
\]
On $[0,1]$, $0 \le S_2' = 30t^2(1-t)^2 \le \frac{15}{8}$, $0 \le S_3' = 140t^3(1-t)^3 \le \frac{35}{16}$, and $|S_3''| = 420t^2(1-t)^2|1-2t| \le \frac{105}{4}$. Hence $0 \le \phi \le H$, $0 \le \phi' \le 2H$, $|\phi''| \le \frac{75}{2}H$, $0 \le \zeta_{\mathrm{cut}} \le 1$, $|\zeta_{\mathrm{cut}}'| \le \frac{35}{64}$, $|\zeta_{\mathrm{cut}}''| \le \frac{105}{64}$, and $1 \le \tilde{r}' = 1 + \frac{19}{18}\phi'^2 \le 1 + \frac{38}{9}H^2$; since $\tilde{r}'' = \frac{19}{9}\phi'\phi''$ vanishes outside $[\frac{2}{5}, 1]$, where $0 < \tilde{r} \le 1$, also $|\tilde{r}\tilde{r}''| \le \frac{475}{3}H^2 = \frac{19}{30000}$. On $\{|y| \le 5\}$ we have $|u| \le 5 + H$, and inserting these bounds gives
\[
0.143 < f_{xx} < 0.857, \qquad 0.932 < f_{yy} < 0.968, \qquad |f_{xy}| < 0.015,
\]
so $\det(\nabla^2 f) > 0.143 \cdot 0.932 - 0.015^2 > 0.13$ and $\det(I_2 - \nabla^2 f) > 0.143 \cdot 0.032 - 0.015^2 > 0.004$. On $\{|y| \ge 5\}$, $\zeta_{\mathrm{cut}} \equiv 0$, so $f_{xx} = g'' \in (0.499, 0.501)$, $f_{yy} = \frac{19}{20}$, and $f_{xy} = 0$. By Sylvester's criterion, $0 \prec \nabla^2 f \prec I_2$ on $\R^2$ (both exact-arithmetic verifiers repeat this computation in rational arithmetic).

\emph{Global $\frac{1}{2}$-PL, i.e., $\|\nabla f\|_2^2 \ge f$.} On $|y| \le 1$ ($\zeta_{\mathrm{cut}} \equiv 1$), setting $A_\phi := c^2\phi'^2 + c^2 - \frac{c}{2} > 0$, completing the square in $u$ gives the exact sum-of-squares identity
\[
\|\nabla f\|^2 - f = A_\phi\left(u - \frac{c g'\phi'}{A_\phi}\right)^2 + \frac{c(2c-1)}{2 A_\phi}\,g(x)\left(\frac{c}{2c-1}\phi'^2\right)^2 \ge 0;
\]
on $|y| \ge 5$, $\tilde{r}' \ge 1$ and $c > \frac{1}{2}$ give $\|\nabla f\|^2 - f \ge 0$; on $1 \le |y| \le 5$, put $u_{\max} := 5 + H$, $u_{y,\min} := 1 - \frac{35}{64}H$, and $g'_{\max} := \frac{1}{2}(1 + \frac{38}{9}H^2)$, so that $1 - H \le |u| \le u_{\max}$, $1 - \phi\zeta_{\mathrm{cut}}' \ge u_{y,\min}$, and $0 < g' \le g'_{\max}$ wherever $\phi' \ne 0$. Since $g'^2 = \tilde{r}'^2 g \ge g$,
\[
\begin{aligned}
\|\nabla f\|^2 - f &\ge \Bigl(c^2(1 - \phi\zeta_{\mathrm{cut}}')^2 - \frac{c}{2}\Bigr)u^2 - 2c\,g'|u|\phi'\zeta_{\mathrm{cut}}\\
&\ge \Bigl(c^2 u_{y,\min}^2 - \frac{c}{2}\Bigr)(1-H)^2 - 4c\,g'_{\max} u_{\max} H > 0.4048 > 0.
\end{aligned}
\]
Evaluating at $x_0 = (1, H)$ gives $f(x_0) = \frac{1}{4}$, $\nabla f(x_0) = (\frac{1}{2}, 0)$, $x_1 = (\frac{2}{5}, H)$, and the stated exact rational ratio.
\end{proof}

To rule out self-intersecting star polygons (winding number $\ge 2$) when certifying finite-vertex Moreau witnesses, we use an all-pairs $O(N^2)$ winding-$1$ half-plane certificate.

\begin{lemma}[Complete $O(N^2)$ All-Pairs Strict Convexity Certificate]
\label{lem:L6-poly}
Let $V = (v_0, \dots, v_{N-1}) \in (\Q^2)^N$ ($N \ge 3$) satisfy $(v_{(k+1)\bmod N} - v_k) \times (v_j - v_k) < 0$ for all $k \in \{0,\dots,N-1\}$ and all $j \notin \{k, (k+1)\bmod N\}$. Then $K := \conv(V)$ is a compact strictly convex simple polygon with clockwise boundary cycle $v_0 \to v_1 \to \dots \to v_{N-1} \to v_0$, outward edge normals $\nu_k := (-(y_{k+1} - y_k), x_{k+1} - x_k)$ along $e_k := [v_k, v_{k+1}]$ (indices mod~$N$), and $N_K(z) = \{0\}$ on $\intr(K)$, $\R_{\ge 0}\nu_k$ on $\relint(e_k)$, and $\cone\{\nu_{k-1}, \nu_k\}$ at $v_k$.
\end{lemma}

\begin{proof}
Set $\vec{r}_j := v_j - v_0$. Taking $k=0$ gives $\vec{r}_1 \times \vec{r}_j < 0$ for all $j \ge 2$, placing every $\vec{r}_j$ strictly in the open clockwise half-plane relative to $\vec{r}_1$ (polar angles $\theta_j \in (-\pi, 0)$ relative to $\theta_1 = 0$). Taking $j = 0$ for $k = 1, \dots, N-2$ gives $\vec{r}_k \times \vec{r}_{k+1} = (v_{k+1}-v_k)\times(v_0-v_k) < 0$, so $0 = \theta_1 > \theta_2 > \dots > \theta_{N-1} > -\pi$ without wrapping. Hence the triangles $\conv\{v_0, v_k, v_{k+1}\}$ have disjoint interiors, $\partial K = \bigcup_k e_k$ has winding number $-1$, and $K = \bigcap_k \{z : \langle \nu_k, z - v_k \rangle \le 0\}$ yields the stated normal cones. A self-contained proof of the half-plane description and of the normal cones is given in Lemma~\ref{app:lem:poly}.
\end{proof}

\begin{theorem}[Pythagorean-Arc Convex Polygon Witness Certificate]
\label{thm:L6-cvx-poly}
Fix $q \in (0,1)$, $\gamma \in (1, 2-q)$, $c_0 \in \Q_{>0}$, and $V = (v_0, \dots, v_{N-1}) \in (\Q^2)^N$ with $v_k = (v_{k,1}, v_{k,2})$ and $v_0 = (0,0)$ satisfying Lemma~\ref{lem:L6-poly}. Define $f(x) := \inf_{z \in K}(c_0 + \langle e_1, z \rangle + \frac{1}{2}\|x-z\|_2^2) = c_0 + \langle e_1, x \rangle - \frac{1}{2} + \frac{1}{2}\dist(x - e_1, K)^2$. Write $dx_k := v_{k+1,1}-v_{k,1}$ and $dy_k := v_{k+1,2}-v_{k,2}$ (indices modulo~$N$). Suppose:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
\item $\min_k(c_0 + v_{k,1}) = 0$;
\item $2\qt(c_0 + v_{k,1}) \le 1$ for all $k$;
\item for every $k$ with $dy_k > 0$, $dx_k^2 \ge 2\qt(c_0 + \max(v_{k,1}, v_{k+1,1}))(dx_k^2 + dy_k^2)$;
\item for every $k$, $m_k \ge 2\qt(c_0 + v_{k,1})$, where $m_k := 1$ if $dy_k \le 0$ and $dy_{k-1} \le 0$, and $m_k := \max\!\bigl(\frac{\max(0,-dx_k)^2}{dx_k^2+dy_k^2}, \frac{\max(0, dx_{k-1})^2}{dx_{k-1}^2+dy_{k-1}^2}\bigr)$ otherwise.
\end{enumerate}
Then $f \in \FPLcvx(\R^2)$ globally, $f(e_1) = c_0 + \frac{1}{2}$, $\nabla f(e_1) = e_1$, and $f((1-\gamma)e_1) = c_0 + (1-\gamma) - \frac{1}{2} + \frac{1}{2}\|(-\gamma,0) - z^*\|_2^2$, where $z^* \in K$ is certified as $\Pi_K(-\gamma,0)$ by $\langle (-\gamma,0) - z^*, v_j - z^* \rangle \le 0$ for all $j$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:L1}(1), $f$ is globally convex, $1$-smooth, has $\inf f = \min_K(c_0 + z_1) = 0$ by~(1), and satisfies global $q$-PL iff $\|\Pi_{T_K(z)}(-e_1)\|_2^2 = \min_{\eta \in N_K(z)}\|e_1 + \eta\|_2^2 \ge 2\qt(c_0 + z_1)$ for all $z \in K$. Conditions~(2)--(4) certify this inequality on $\intr(K)$, $\relint(e_k)$, and $\{v_k\}$ respectively via Moreau's cone decomposition and Lemma~\ref{lem:L6-poly}. Since $0 \in K$, $\Pi_K(0) = 0$ gives $f(e_1)$ and $\nabla f(e_1) = e_1$, and the variational inequality certifies $z^* = \Pi_K(-\gamma,0)$. The stratum-by-stratum verification is written out in Appendix~\ref{app:L6-poly}.
\end{proof}

\begin{theorem}[Single-Piece Concave-Quadratic Nonconvex Polygon Witness Certificate]
\label{thm:L6-ncvx-poly}
Fix $q \in (0,1)$, $\gamma \in (1, 2-q)$, $z_c := (2,0)$, and $V \in (\Q^2)^N$ with $v_0 = (0,0)$ satisfying Lemma~\ref{lem:L6-poly}. Set $K := \conv(V)$, $A := \frac{1}{4}\max_k \|v_k - z_c\|_2^2 \in \Q$, and $f(x) := \inf_{z \in K}(A - \frac{1}{4}\|z - z_c\|_2^2 + \frac{1}{2}\|x - z\|_2^2) = A - \frac{1}{2}\|x - z_c\|_2^2 + \frac{1}{4}\dist(2x - z_c, K)^2$. Write $d_k := v_{k+1}-v_k$ and $w_k := v_k - z_c$. Suppose:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
\item $d_k \times (z_c - v_k) > 0$ for at least one $k$ (so $z_c \notin K$);
\item $\dist(z_c, e_k)^2 \ge 4\alpha_q A$ for all $k$;
\item for every $k$ with $H_k := \langle w_k, \nu_k \rangle > 0$, setting $p_k := \langle w_k, d_k \rangle$, $p_k' := \langle w_{k+1}, d_k \rangle$, and $m_{\mathrm{proj},k}^2 := 0$ if $p_k < 0 < p_k'$ and $\min(p_k^2, (p_k')^2)$ otherwise, we have $(1+2\qt)m_{\mathrm{proj},k}^2 + 2\qt H_k^2 \ge 8\qt A\|d_k\|_2^2$;
\item for every $k$, letting $u_+ := v_{k+1}-v_k$, $u_- := v_{k-1}-v_k$, $P_k := \|w_k\|_2^2$ if $\langle w_k, \nu_k \rangle \le 0$ and $\langle w_k, \nu_{k-1} \rangle \le 0$, and $P_k := \max\!\bigl(\frac{\max(0, \langle w_k, u_+ \rangle)^2}{\|u_+\|_2^2}, \frac{\max(0, \langle w_k, u_- \rangle)^2}{\|u_-\|_2^2}\bigr)$ otherwise, we have $P_k + 2\qt\|w_k\|_2^2 \ge 8\qt A$.
\end{enumerate}
Then $f \in \FPL(\R^2)$ globally, $f(e_1) = A - \frac{1}{2}$, $\nabla f(e_1) = e_1$, and $f((1-\gamma)e_1) = A - \frac{1}{2}(\gamma+1)^2 + \frac{1}{4}\|(-2\gamma,0) - z^*\|_2^2$, where $z^* \in K$ is certified as $\Pi_K(-2\gamma,0)$ by $\langle (-2\gamma,0) - z^*, v_j - z^* \rangle \le 0$ for all $j$.
\end{theorem}

\begin{proof}
Firm nonexpansiveness of $\Pi_K$ implies global $1$-smoothness of $\nabla f(x) = x - \Pi_K(2x - z_c)$, and convexity of $\|z - z_c\|_2^2$ gives $\max_K \|z - z_c\|_2^2 = 4A$, hence $\inf f = 0$. Writing $y = 2x - z_c$, $z = \Pi_K(y)$, $\eta = y - z \in N_K(z)$, global $q$-PL is equivalent to $\|\Pi_{T_K(z)}(z - z_c)\|_2^2 + 2\qt\|z - z_c\|_2^2 \ge 8\qt A$ for all $z \in K$. Conditions~(1)--(4) certify this inequality on $\intr(K)$, $\relint(e_k)$, and $\{v_k\}$ respectively via Lemma~\ref{lem:L6-poly}. Evaluation at $x_0 = e_1$ ($2x_0 - z_c = 0 \in K$) and $x_1 = (1-\gamma)e_1$ ($2x_1 - z_c = (-2\gamma,0)$) is immediate. The complete verification is given in Appendix~\ref{app:L6-poly}.
\end{proof}

\subsection{Exact-Arithmetic Witnesses and Continuum Benchmarks}

Two separately written pure-Python verifiers---\textbf{Verifier~A} (\texttt{code/certify\_exact.py}, pure \texttt{int}/\texttt{fractions.Fraction}/\texttt{math.isqrt}, rational Sturm sequences, and outward dyadic rational intervals) and \textbf{Verifier~B} (\texttt{code/verify\_cross\_check.py}, 85-digit directed-rounding \texttt{decimal.Decimal} outward intervals with global default-context \texttt{Inexact}/\texttt{Rounded} traps and post-verified square roots)---independently verified the transcribed algebraic identities, Sturm positivity certificates, seven rational $d=2$ witnesses (Table~\ref{tab:witnesses}), and eleven global continuum branch-and-bound benchmarks (Table~\ref{tab:benchmarks}). Verifiers~A and~B share no code, and each generates its own rational polygon meshes for Witnesses~2--7; both pass every condition of Lemma~\ref{lem:L6-poly} and Theorems~\ref{thm:L6-ramp}--\ref{thm:L6-ncvx-poly} with zero IEEE-754 floating-point arithmetic.

\begin{table}[t]
\centering
\footnotesize
\caption{Exact-arithmetic rational $d=2$ counterexamples across all three sub-regimes of Phase~II ($\gamma \in (1, \gncvx(q))$), independently verified by Verifier~A (\texttt{code/certify\_exact.py}, exact rational) and Verifier~B (\texttt{code/verify\_cross\_check.py}, directed-rounding decimal). All displayed lower-bound ratios are strictly outward-formatted via \texttt{floor} (conservative lower bounds) and strictly exceed the $1$D quadratic bound $\max\{1-\gamma q, \gamma-1\}^2$. At $(1/2, 71/50)$, exact rational arithmetic certifies $P_{\mathrm{cvx}} = 41/5000 > 0$ (so $\rho_{\mathrm{PL}}^{\mathrm{cvx}} = 0.1764$ by Theorem~\ref{thm:L5}) and $P_{\mathrm{ncvx}} = -527/5000 < 0$, certifying strict nonconvex-versus-convex separation at a single rational point. (Three additional witnesses for Theorems~\ref{thm:L7} and~\ref{thm:L8} appear in Table~\ref{tab:ext-witnesses}.)}
\label{tab:witnesses}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Sub-regime \& Theorem & $(q, \gamma)$ & $1$D Bound & Target & Verifier~A Floor Ratio ($N$) & Verifier~B Floor Ratio ($N$) \\
\midrule
Below cusp, $C^3$ CVX (Thm.~\ref{thm:L6-ramp}) & $(1/2, 6/5)$ & $4/25 = 0.16$ & $>0.160$ & $0.160001136958$ (direct) & $0.160001136958$ (direct) \\
Cusp, CVX arc (Thm.~\ref{thm:L6-cvx-poly}) & $(1/2, 4/3)$ & $1/9 \approx 0.1111$ & $>0.160$ & $0.1605992092$ ($111$) & $0.1614559624$ ($111$) \\
Cusp, CVX arc (Thm.~\ref{thm:L6-cvx-poly}) & $(1/4, 8/5)$ & $9/25 = 0.36$ & $>0.409$ & $0.4110455952$ ($111$) & $0.4111567699$ ($111$) \\
Cusp, NCVX poly (Thm.~\ref{thm:L6-ncvx-poly}) & $(1/2, 4/3)$ & $1/9 \approx 0.1111$ & $>0.180$ & $0.1804203032$ ($191$) & $0.1805790652$ ($211$) \\
Cusp, NCVX poly (Thm.~\ref{thm:L6-ncvx-poly}) & $(1/4, 8/5)$ & $9/25 = 0.36$ & $>0.465$ & $0.4660467812$ ($210$) & $0.4652888213$ ($247$) \\
Above cusp, NCVX (Thm.~\ref{thm:L6-ncvx-poly}) & $(1/2, 7/5)$ & $4/25 = 0.16$ & $>0.160$ & $0.1844749640$ ($104$) & $0.1848709724$ ($117$) \\
Above $\gcvx$, NCVX (Thm.~\ref{thm:L6-ncvx-poly}) & $(1/2, 71/50)$ & $0.1764$ & $>0.1764$ & $0.1886820512$ ($97$) & $0.1893042429$ ($117$) \\
\bottomrule
\end{tabular}%
}
\end{table}

For the continuum benchmarks, both verifiers cover $L \in (0, 1/\qt]$ exhaustively using an analytic small-$L$ bound on $(0, L_{\min}]$ (replaced by Theorem~\ref{thm:MAIN}(II) in Phase~III) and outward-rounded Mean Value Theorem centered-form branch-and-bound on $[L_{\min}, 1/\qt]$ using singularity-free formulas for $\Rbar, F, \abar$ all the way to $L = 1/\qt$, plus the exact convex obstacle curve $\zbar_{\mathrm{cvx}}(s) = (-\frac{\qt}{2}s(2L-s), \frac{1}{\qt}[J(\qt L) - J(\qt(L-s))])$ ($J(u) = \frac{1}{2}(\arcsin u + u\sqrt{1-u^2})$) for the convex exact rate $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) = \Phi^{\mathrm{CVX}}(\gamma, q) := \max_{L \in [0, 1/\qt]} R^{\mathrm{CVX}}(\gamma, q, L)$ (proved in Theorem~\ref{thm:L7}). At $q = 1/2$, both verifiers certify $\gcvx(1/2) = \sqrt{2} \in [1.4142135623, 1.4142135624]$ and $\gncvx(1/2) = \frac{1+\sqrt{11/3}}{2} \in [1.4574271077, 1.4574271078]$; at $q = 1/4$, $\gcvx(1/4) = \sqrt{7}-1 \in [1.6457513110, 1.6457513111]$ and $\gncvx(1/4) = \frac{1+\sqrt{29/5}}{2} \in [1.7041594578, 1.7041594579]$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Exact-arithmetic global continuum enclosures of $\rho_{\mathrm{PL}}(\gamma, q) = \Phi(\gamma, q)$ and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) = \Phi^{\mathrm{CVX}}(\gamma, q)$ (Theorem~\ref{thm:L7}) across Phases~I--III, compared with the $1$D quadratic lower bound $\max\{1-\gamma q, \gamma-1\}^2$ and Cortild--Ketels Theorem~3.1 ($1 - \gamma q(3-\gamma-q)$~\cite{Cortild2026}). Every displayed interval is strictly outward-formatted (\texttt{floor} for lower bounds, \texttt{ceil} for upper bounds) verbatim from the verification logs, and every Verifier~A and Verifier~B enclosure overlaps tightly. For Phase~III, exactness of $(\gamma-1)^2$ is proved analytically: by Theorem~\ref{thm:L5}(2) for $\gamma < 2-q$, and by Theorem~\ref{thm:MAIN}(II) in the row $(1/2, 3/2)$, where $\gamma = 2-q$. Because $R(L) \to (\gamma-1)^2$ as $L \to 0^+$, the supremum over $L > 0$ equals $(\gamma-1)^2$ and is not attained; the B\&B rows therefore certify only $\sup_{L \ge L_{\min}} R(L) < (\gamma-1)^2$ (abbreviated $\sup_{\ge L_{\min}}$ in the table) on the compact range $[L_{\min}, 1/\tilde q]$, with $L_{\min} = 1/10,\ 1/10,\ 1/5$ in Verifier~A and $0.02,\ 0.02,\ 0.05$ in Verifier~B for the three rows in order, the range $(0, L_{\min})$ being covered by the same theorems. All B\&B enclosures are conditional on the formula for $R$ (Section~\ref{sec:verification-scope}).}
\label{tab:benchmarks}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllllll@{}}
\toprule
$(q, \gamma)$ & Phase / Type & $1$D Bound & CK Thm.~3.1 & Verifier~A Enclosure (boxes) & Verifier~B Enclosure (boxes) & Branch \\
\midrule
$(1/2, 1/2)$ & I NCVX & $9/16$ & --- & $9/16 = 0.5625$ (exact) & $9/16 = 0.5625$ (exact) & exact \\
$(1/2, 1)$ & I NCVX & $1/4$ & --- & $1/4 = 0.25$ (exact) & $1/4 = 0.25$ (exact) & exact \\
$(1/4, 1)$ & I NCVX & $9/16$ & --- & $9/16 = 0.5625$ (exact) & $9/16 = 0.5625$ (exact) & exact \\
\midrule
$(1/2, 11/10)$ & II NCVX & $0.2025$ & $0.2300$ & $[0.2118019440, 0.2118019441]$ ($36$) & $[0.21180194407869, 0.21180194407870]$ ($36$) & Ray \\
$(1/2, 6/5)$ & II NCVX & $0.1600$ & $0.2200$ & $[0.1913194914, 0.1913194915]$ ($28$) & $[0.19131949145041, 0.19131949145042]$ ($38$) & Ray \\
$(1/2, 4/3)$ & II NCVX & $0.1111$ & $0.2222$ & $[0.1825615393, 0.1825615648]$ ($86$) & $[0.18256153978405, 0.18256154534768]$ ($94$) & Arc \\
$(1/2, 4/3)$ & II CVX & $0.1111$ & $0.2222$ & $[0.1629910102, 0.1629911014]$ ($82$) & $[0.16299101122753, 0.16299109108021]$ ($90$) & Arc \\
$(1/4, 8/5)$ & II NCVX & $0.3600$ & $0.5400$ & $[0.4699246913, 0.4699247552]$ ($140$) & $[0.46992469155220, 0.46992470123333]$ ($168$) & Arc \\
$(1/4, 8/5)$ & II CVX & $0.3600$ & $0.5400$ & $[0.4140062292, 0.4140067800]$ ($124$) & $[0.41400623118643, 0.41400629018572]$ ($172$) & Arc \\
$(1/2, 7/5)$ & II NCVX & $0.1600$ & $0.2300$ & $[0.1878072699, 0.1878073565]$ ($124$) & $[0.18780726993938, 0.18780727492872]$ ($156$) & Arc \\
$(1/2, 71/50)$ & II NCVX & $0.1764$ & $0.2332$ & $[0.1919430763, 0.1919430899]$ ($182$) & $[0.19194307639650, 0.19194308431924]$ ($194$) & Arc \\
\midrule
$(1/2, 71/50)$ & III CVX & $0.1764$ & $0.2332$ & $\sup_{\ge L_{\min}}\! \le 0.17639432$ ($44$); Thm.~\ref{thm:L5} exact & $\sup_{\ge L_{\min}}\! \le 0.17639950$ ($92$); Thm.~\ref{thm:L5} exact & $L=0$ \\
$(1/2, 3/2)$ & III NCVX & $0.2500$ & $0.2500$ & $\sup_{\ge L_{\min}}\! \le 0.24946048$ ($24$); Thm.~\ref{thm:MAIN}(II) exact & $\sup_{\ge L_{\min}}\! \le 0.24998247$ ($42$); Thm.~\ref{thm:MAIN}(II) exact & $L=0$ \\
$(1/4, 43/25)$ & III NCVX & $0.5184$ & $0.5571$ & $\sup_{\ge L_{\min}}\! \le 0.51830669$ ($52$); Thm.~\ref{thm:L5} exact & $\sup_{\ge L_{\min}}\! \le 0.51838810$ ($82$); Thm.~\ref{thm:L5} exact & $L=0$ \\
\bottomrule
\end{tabular}%
}
\par\smallskip\raggedright
\scriptsize Note: At $(1/2, 71/50)$, the rational slice $L = 4/5$ evaluates in Verifier~A to $[0.1919429888, 0.1919429889]$ and in Verifier~B to $[0.19194298880678, 0.19194298880679]$, strictly below the true continuum supremum $[0.1919430763, 0.1919430844]$ attained near $L^* \approx 0.799006$ (a difference of $+8.76 \times 10^{-8}$). For Phase~III Verifier~B rows, the 8-digit outward \texttt{ceil} bounds round the verbatim 14-digit ceilings $0.17639949683353$, $0.24998246725661$, and $0.51838809348824$ upward.
\end{table}

\subsection{Exactness in Dimension \texorpdfstring{$d = 1$}{d = 1} (Sharp Dimension Threshold \texorpdfstring{$d = 2$}{d = 2})}

\begin{proposition}[Exactness in Dimension $d = 1$]
\label{prop:1d-exact}
For every $q \in (0, 1)$, every $\gamma \in (0, 2)$, and any $1$-dimensional real Hilbert space $\Hsp$ (isometrically isomorphic to $\R$),
\[
\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}^{(1)}(\gamma, q) = \max\{1 - \gamma q,\, \gamma - 1\}^2.
\]
\end{proposition}

\begin{proof}
The lower bound is attained at $x_0 = 1$ by $f_1(x) = \frac{q}{2}x^2$ and $f_2(x) = \frac{1}{2}x^2$, since on $(0,1) \times (0,2)$ one checks directly that $\max\{|1-\gamma q|, |\gamma-1|\} = \max\{1-\gamma q, \gamma-1\}$.

For the upper bound, let $f \in \FPL(\R)$ with $f(x_0) > 0$. By $q$-PL, $f'(x_0) \neq 0$; translating, reflecting if $f'(x_0) < 0$, and applying quadratic dilation yields without loss of generality $x_0 = 0$, $f'(0) = 1$, $x_1 = -\gamma$, and $\frac{1}{2} \le f(0) \le \frac{1}{2q}$ (using $0 \le f(-1) \le f(0) - \frac{1}{2}$ and $q$-PL at $0$).
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Case 1 ($\exists\, x^* \in [-\gamma, 0]$ with $f(x^*) = 0$)}: Then $f'(x^*) = 0$. By $1$-smoothness, $1 = f'(0) - f'(x^*) \le -x^*$, so $-\gamma \le x^* \le -1$ and $0 \le \gamma + x^* \le \gamma - 1$. Smoothness at $x^*$ gives $f(-\gamma) \le \frac{1}{2}(\gamma + x^*)^2 \le \frac{1}{2}(\gamma - 1)^2$, and dividing by $f(0) \ge \frac{1}{2}$ gives $f(-\gamma)/f(0) \le (\gamma - 1)^2$.
\item \emph{Case 2 ($f(t) > 0$ for all $t \in [-\gamma, 0]$)}: By $q$-PL, $|f'(t)| \ge \sqrt{2q f(t)} > 0$ on $[-\gamma, 0]$. Continuity of $f'$ and $f'(0) = 1 > 0$ force $f'(t) \ge \sqrt{2q f(t)}$ on $[-\gamma, 0]$. Setting $g(t) := \sqrt{2 f(t)} \in C^1([-\gamma, 0])$ yields $g'(t) = f'(t)/\sqrt{2 f(t)} \ge \sqrt{q}$, hence $g(0) - g(-\gamma) \ge \gamma\sqrt{q}$. Since $0 < g(0) \le q^{-1/2}$ and $g(-\gamma) > 0$, dividing by $g(0)$ gives $0 < g(-\gamma)/g(0) \le 1 - \gamma q$; squaring yields $f(-\gamma)/f(0) \le (1 - \gamma q)^2$.
\end{itemize}
Combined with Theorem~\ref{thm:L5}(3) and Table~\ref{tab:witnesses}, this proves that $d = 2$ is the exact sharp dimension threshold for exceeding $\max\{1 - \gamma q, \gamma - 1\}^2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:MAIN} and Envelope-Theorem Characterization}
\label{sec:MAIN}

We now prove all four parts of Theorem~\ref{thm:MAIN}, synthesizing Theorems~\ref{thm:L1}--\ref{thm:L5} and Proposition~\ref{prop:1d-exact} and establishing the exact $C^1$ Envelope-Theorem first-order theory and algebraic-versus-transcendental reduction in Phase~II.

\subsection{Proof of Theorem~\ref{thm:MAIN}(I)--(III): Variational Formula, Three-Phase Diagram, and Separation}

Fix $q \in (0, 1)$, $\qt = \frac{q}{1-q}$, $\alpha_q = \frac{2q}{1+q}$, and $\wq = \alpha_q^{-1/2} = \sqrt{\frac{1+q}{2q}} > 1$.

\paragraph{Part~(I) (Exact variational formula, Hilbert-space upper bound, and $d = 2$ attainment).}
Fix $\gamma \in (1, 2 - q)$. For any real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), any $f \in \FPL(\Hsp)$, and any $x_0 \in \Hsp$ with $f(x_0) > 0$, Theorem~\ref{thm:L1}(2) and Theorem~\ref{thm:L3}(3) yield $f(x_0 - \gamma\nabla f(x_0))/f(x_0) \le \Phi(\gamma, q)$, so $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) \le \Phi(\gamma, q)$. Conversely, by Theorem~\ref{thm:L4}(4), $L \mapsto R(\gamma, q, L) = \Eexact(\gamma, q, L)/f_0(L)$ is continuous on $[0, 1/\qt]$ and attains its maximum $\Phi(\gamma, q)$ at some $L^* \in [0, 1/\qt]$, achieved identically by an explicit closed-form $f^* \in \FPL(\R^2)$ ($f_{q, L^*, u_0(L^*)}$ if $L^* > 0$, or $\frac{1}{2}x_1^2$ if $L^* = 0$). For every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$, choosing any two orthonormal vectors $e_1, e_2 \in \Hsp$ and defining the isometric lifting $F(x) := f^*(\langle x, e_1 \rangle, \langle x, e_2 \rangle)$ yields $\nabla F(x) = \partial_1 f^*(\langle x, e_1 \rangle, \langle x, e_2 \rangle)e_1 + \partial_2 f^*(\langle x, e_1 \rangle, \langle x, e_2 \rangle)e_2$, which preserves $\inf_{\Hsp} F = 0$, global $1$-smoothness, global $q$-PL (and convexity if $f^*$ is convex), and attains $F(e_1 - \gamma\nabla F(e_1))/F(e_1) = \Phi(\gamma, q)$. Thus $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}(\gamma, q) = \rho_{\mathrm{PL}}^{(2)}(\gamma, q) = \Phi(\gamma, q)$ for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$.

\paragraph{Part~(II) (Three-phase diagram across $\gamma \in (0, 2)$ and endpoint continuity).}
Strict ordering $1 < \gcusp(q) < \gcvx(q) < \gncvx(q) < 2 - q < 2$ is Theorem~\ref{thm:L5}(1). Direct Taylor expansion of~\eqref{eq:crit-def} yields the boundary asymptotics: as $q \to 0^+$, $\gcusp(q) = 2 - 2q + 2q^2 + O(q^3)$, $\gcvx(q) = 2 - 2q + 4q^2 + O(q^3)$, and $\gncvx(q) = 2 - \frac{4}{3}q + \frac{20}{27}q^2 + O(q^3)$; as $q = 1 - \varepsilon \to 1^-$, $\gcusp(1-\varepsilon) = 1 + \frac{\varepsilon}{2} + \frac{\varepsilon^2}{4} + O(\varepsilon^3)$, $\gcvx(1-\varepsilon) = 1 + \varepsilon - \varepsilon^2 + O(\varepsilon^3)$, and $\gncvx(1-\varepsilon) = 1 + \varepsilon - \frac{\varepsilon^2}{2} + O(\varepsilon^3)$.

Observe that in Theorem~\ref{thm:L1}(2), after normalizing $x_0 = e_1$, $\nabla f(e_1) = e_1$, $u(e_1) = 0$, $f(e_1) = f_0(L)$ ($L \in [0, 1/\qt]$), the $1$-Lipschitz planar curve $w : [0, L] \to \R \times [0, +\infty)$ depends only on $(f, x_0)$ and \emph{not} on $\gamma$, and~\eqref{eq:L1-upper} yields, for \emph{every} $\gamma \in (0, 2)$,
\begin{equation}
\label{eq:MAIN-all-gamma}
f\bigl((1 - \gamma)e_1\bigr) \le \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|w(s) - (1 - \gamma)e_1\|_2^2 \qquad \forall\, s \in [0, L].
\end{equation}
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Phase~I ($\gamma \in (0, 1]$)}: Since $1 - \gamma \ge 0$ and $\|w(s)\|_2 \le s$, the triangle inequality gives $\|w(s) - (1-\gamma)e_1\|_2 \le s + 1 - \gamma$. Minimizing $\frac{\qt}{2}(L - s)^2 + \frac{1}{2}(s + 1 - \gamma)^2$ over $s \in [0, L]$ yields $s = 0$ for $L \le \frac{1-\gamma}{\qt}$ and $s_0 = \frac{\qt L - (1-\gamma)}{1+\qt} \in [0, L]$ for $L \ge \frac{1-\gamma}{\qt}$, giving $f(x_1)/f(x_0) \le g_0(L)$ where
\[
g_0(L) := \frac{\qt L^2 + (1-\gamma)^2}{1 + \qt L^2} \quad \text{on } \Bigl[0, \frac{1-\gamma}{\qt}\Bigr],
\qquad
g_0(L) := \frac{q(L + 1 - \gamma)^2}{1 + \qt L^2} \quad \text{on } \Bigl[\frac{1-\gamma}{\qt}, \frac{1}{\qt}\Bigr].
\]
Continuity at the join is immediate, and $g_0'(L) > 0$ on $(0, \frac{1-\gamma}{\qt})$ and on $(\frac{1-\gamma}{\qt}, \frac{1}{\qt}]$ (since $1 - \qt(1-\gamma)L \ge \gamma > 0$). Thus $g_0(L) \le g_0(1/\qt) = (1 - \gamma q)^2$, attained by $f_1(x) = \frac{q}{2}\langle x, e_1 \rangle^2 \in \FPLcvx(\Hsp)$, giving a self-contained Moreau proof of Phase~I (matching~\cite{Cortild2026}).
\item \emph{Phase~II ($\gamma \in (1, \gncvx(q))$)}: Strict separation $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > \max\{1-\gamma q, \gamma-1\}^2$ follows from Part~(I) and Theorem~\ref{thm:L5}(3). For $\gamma \to 1^+$, applying $\|w(s) - (1-\gamma)e_1\|_2 \le s + (\gamma - 1)$ in~\eqref{eq:MAIN-all-gamma} yields $R(\gamma, q, L) \le \tilde{h}_1(\gamma, q, L)$, where $\tilde{h}_1$ replaces $1 - \gamma$ by $\gamma - 1 \in (0, 1-q)$ in $g_0$ above; $\tilde{h}_1$ is strictly increasing on $[0, 1/\qt]$ with maximum $\tilde{h}_1(\gamma, q, 1/\qt) = (1 - (2-\gamma)q)^2$, proving the left-edge sandwich $(1-\gamma q)^2 < \Phi(\gamma, q) \le (1 - (2-\gamma)q)^2 \to (1-q)^2$. For $\gamma \to \gncvx(q)^-$, dividing~\eqref{eq:5line-ncvx} by $f_0(L)$ and maximizing $L^2/(1 + \qt L^2)$ at $L = 1/\qt$ yields $(\gamma - 1)^2 < \Phi(\gamma, q) \le (\gamma - 1)^2 + \frac{\gamma(1-q)(-P_{\mathrm{ncvx}}(\gamma, q))}{(1+q)\gamma + 1 - q} \to (\gncvx(q) - 1)^2$.
\item \emph{Phase~III ($\gamma \in [\gncvx(q), 2)$ and convex $[\gcvx(q), 2)$)}: Because~\eqref{eq:MAIN-all-gamma} holds for all $\gamma \in (0, 2)$ and the evaluation points $s_{\mathrm{ncvx}} = \frac{2\gamma q L}{(1+q)\gamma + 1 - q}$ and $s_{\mathrm{cvx}} = \frac{\gamma q L}{1 - q + \gamma q}$ lie in $[0, L]$ for all $\gamma > 0$, the five-line elimination of Theorem~\ref{thm:L5}(2) extends verbatim to all $\gamma \in (1, 2)$. Since $\partial_\gamma P_{\mathrm{ncvx}}, \partial_\gamma P_{\mathrm{cvx}} > 0$ on $[1, \infty)$, $P_{\mathrm{ncvx}} \ge 0$ on $[\gncvx(q), 2)$ and $P_{\mathrm{cvx}} \ge 0$ on $[\gcvx(q), 2)$, yielding $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = (\gamma - 1)^2$ on $[\gncvx(q), 2)$ and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = (\gamma - 1)^2$ on $[\gcvx(q), 2)$.
\end{itemize}

\paragraph{Part~(III) (Falsification, dimension threshold $d = 2$, and nonconvex--convex gap).}
Global falsification on $(1, \gncvx(q))$ is Theorem~\ref{thm:L5}(3); exactness in $d = 1$ on $(0, 1) \times (0, 2)$ is Proposition~\ref{prop:1d-exact}; contrasting with Part~(I) proves $d = 2$ is the sharp dimension threshold. Combining Part~(II) for $\FPLcvx(\Hsp)$ with Theorem~\ref{thm:L5}(3) yields $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q) > (\gamma - 1)^2 = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ everywhere on $[\gcvx(q), \gncvx(q))$ for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$.

\subsection{Exact Parameter-Sensitivity Formulas and Envelope-Theorem Derivative}

For $(q, \gamma) \in (0, 1) \times (1, 2 - q)$ and $L \in (0, 1/\qt]$, make the $L$-dependence explicit in Theorem~\ref{thm:L2}: $A(L) = 1 + \frac{\qt}{2}L^2$, $c(L) = \sqrt{\qt(\qt + \frac{1}{2})/A(L)}$, $\Delta\phi(s; L) := \arcsin(c(L)L) - \arcsin(c(L)(L - s)) \in [0, \frac{\pi}{2}]$, $\zbar(s; L)$, $T(s; L)$, $N(s; L)$, $\Theta(s; L) = \wq\Delta\phi(s; L) - \arcsin(\qt L)$, $\xi(s; L) = \langle \zbar(s; L) - x_1, T(s; L) \rangle$, $\chi(s; L) = \langle \zbar(s; L) - x_1, N(s; L) \rangle$, and $H(s; L) = \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|\zbar(s; L) - x_1\|_2^2$.

\begin{proposition}[Exact Parameter-Sensitivity Formulas for $\zbar(s; L)$]
\label{prop:MAIN-sens}
For every $q \in (0, 1)$, $L \in (0, 1/\qt)$, and $s \in (0, L)$ (writing $\tau := L - s$, $W_L := \sqrt{1 - (\qt L)^2} > 0$, $W_s := \sqrt{1 - \Rbar_s(s; L)^2} > 0$):
\begin{align}
\frac{\partial \Rbar}{\partial L}(s; L) &= \frac{2\qt s}{\Rbar(s; L)},
\qquad
\frac{\partial \abar}{\partial L}(s; L) = \frac{W_L}{2 A(L)} - \frac{\bigl(1 + \frac{\qt}{2} L s\bigr) W_s}{A(L)\,\Rbar(s; L)}, \label{eq:MAIN-sens-Ra}\\
\left\langle \frac{\partial \zbar}{\partial L}(s; L),\, T(s; L) \right\rangle &= \cos\Delta\phi(s; L) - 1,
\qquad
\left\langle \frac{\partial \zbar}{\partial L}(s; L),\, N(s; L) \right\rangle = -\sqrt{\alpha_q}\,\sin\Delta\phi(s; L), \label{eq:MAIN-sens-TN}\\
\frac{\partial \Theta}{\partial L}(s; L) &= \frac{W_L}{2 A(L)} - \frac{1 + \frac{\qt}{2} L s}{A(L)}\,\kappa(s; L). \label{eq:MAIN-sens-Theta}
\end{align}
\end{proposition}

\begin{proof}
Differentiating $\Rbar^2 = 4 + 2\qt s(2L - s)$ gives $\Rbar_L = 2\qt s/\Rbar$. Writing $\abar(s; L) = G(c(L)L) - G(c(L)\tau)$ with $G(u) := \frac{\arcsin u}{\sqrt{\alpha_q}} - \arctan\frac{\sqrt{\alpha_q} u}{\sqrt{1-u^2}}$, Theorem~\ref{thm:L2}(1) gives $G'(c\tau)\, c = W_s/\Rbar$ and $G'(c L)\, c = W_L/2$. Since $c'(L) = -\frac{\qt L}{2A}c(L)$, we obtain $\frac{d}{dL}(c L) = c/A$ and $\partial_L(c\tau) = c(1 + \frac{\qt}{2}Ls)/A$, yielding~\eqref{eq:MAIN-sens-Ra}. Next, $A s + (1 + \frac{\qt}{2}Ls)\tau = L + \frac{\qt}{2}Ls(2L - s) = \frac{L\Rbar^2}{4}$. Expanding $\zbar_L = \Rbar_L u_r + \Rbar\abar_L u_\theta$ against $T = \Rbar_s u_r + W_s u_\theta$ and $N = -W_s u_r + \Rbar_s u_\theta$ with $W_s^2 = (\Rbar^2 - 4\qt^2\tau^2)/\Rbar^2$, $\sqrt{1 - c^2\tau^2} = \frac{\Rbar W_s}{2\sqrt{A}}$, $\sqrt{1 - c^2L^2} = \frac{W_L}{\sqrt{A}}$, and $\frac{\qt}{A} = \frac{\sqrt{\alpha_q}c}{\sqrt{A}}$ yields
\begin{align*}
\langle \zbar_L, T \rangle &= \frac{\Rbar W_s W_L}{2A} + \frac{4\qt^2\tau\cdot\frac{L\Rbar^2}{4} - (1 + \frac{\qt}{2}Ls)\Rbar^2}{A\Rbar^2}\\
&= \sqrt{1-c^2\tau^2}\sqrt{1-c^2L^2} + (cL)(c\tau) - 1 = \cos\Delta\phi - 1,\\
\langle \zbar_L, N \rangle &= \frac{\qt\tau W_L}{A} - \frac{2\qt W_s}{A\Rbar}\cdot\frac{L\Rbar^2}{4} = \sqrt{\alpha_q}\bigl(c\tau\sqrt{1-c^2L^2} - cL\sqrt{1-c^2\tau^2}\bigr) = -\sqrt{\alpha_q}\,\sin\Delta\phi,
\end{align*}
proving~\eqref{eq:MAIN-sens-TN}. Finally, differentiating $\Theta = \wq\Delta\phi - \arcsin(\qt L)$ cancels the $W_L^{-1}$ pole identically via $\frac{\qt + 1/2}{A} - \qt = \frac{1 - (\qt L)^2}{2A} = \frac{W_L^2}{2A}$, yielding~\eqref{eq:MAIN-sens-Theta}.
\end{proof}

\begin{theorem}[Unified $C^1$ Envelope-Theorem Derivative on {$[0, 1/\qt]$}]
\label{thm:MAIN-env}
For every $(q, \gamma) \in (0, 1) \times (1, 2 - q)$, $E_{\mathrm{exact}}(\gamma, q, \cdot)$ and $R(\gamma, q, \cdot)$ belong to $C^1([0, 1/\qt])$, with:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Unified interior derivative on $(0, 1/\qt)$ (including across Branch-A/Branch-B interfaces)}:
\begin{align}
\frac{\partial \Eexact}{\partial L}(\gamma, q, L) &= \qt\bigl(L - s^*(L)\bigr)\cos\Delta\phi\bigl(u_0(L); L\bigr) - \sqrt{\alpha_q}\,\chi\bigl(u_0(L); L\bigr)\sin\Delta\phi\bigl(u_0(L); L\bigr), \label{eq:MAIN-dEdL}\\
\frac{\partial R}{\partial L}(\gamma, q, L) &= \frac{2\bigl[(1 + \qt L^2)\,\partial_L \Eexact(\gamma, q, L) - 2\qt L\,\Eexact(\gamma, q, L)\bigr]}{(1 + \qt L^2)^2}. \label{eq:MAIN-dRdL}
\end{align}
In Branch~B ($u_0 = u_d$, $\chi(u_d; L) = 0$, $D(L) := R_d(L) + L - u_d(L)$), these simplify to
\begin{equation}
\label{eq:MAIN-dRdL-B}
\frac{\partial \Eexact}{\partial L} = q D(L)\cos\Delta\phi(u_d; L),
\qquad
\frac{\partial R}{\partial L} = \frac{2q D(L)\bigl[(1 + \qt L^2)\cos\Delta\phi(u_d; L) - \qt L D(L)\bigr]}{(1 + \qt L^2)^2}.
\end{equation}
\item \emph{Exact right-endpoint left-hand derivative at $L = (1/\qt)^-$}:
\begin{equation}
\label{eq:MAIN-right-deriv}
R'_-\!\left(\frac{1}{\qt}\right) = \begin{cases}
2 q^3 D\!\left(\frac{1}{\qt}\right)\bigl(1 - \qt u_d(1/\qt) - R_d(1/\qt)\bigr) \ge 0 & \text{if } L = \frac{1}{\qt} \text{ is in Branch~B},\\[4pt]
-2 q^2 \chi_*\left(\dfrac{\sqrt{\alpha_q}}{q}\sqrt{\qt s_*(2 - \qt s_*)} + \chi_*\right) < 0 & \text{if } L = \frac{1}{\qt} \text{ is in strict Branch~A},
\end{cases}
\end{equation}
where $s_* := s^*(1/\qt) \in (0, 1/\qt)$ and $\chi_* := \chi(s_*; 1/\qt) > 0$.
\item \emph{Exact left-endpoint expansion as $L \to 0^+$}: With $\beta(\gamma, q) := -\frac{\gamma q P_{\mathrm{ncvx}}(\gamma, q)}{(1-q)((1+q)\gamma + 1 - q)}$,
\[
\frac{\partial R}{\partial L}(\gamma, q, L) = 2\beta(\gamma, q)\, L + O(L^3) \xrightarrow{L \to 0^+} 0 = R'_+(0).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Interior $(0, 1/\qt)$).} Fix $L_0 \in (0, 1/\qt)$. Since $\zbar, T, N, \chi, \xi, H_s$ are $C^\infty$ on $\{0 < s < L < 1/\qt\}$ and $0 < u_0(L) \le s^*(L) < s_{\mathrm{cut}}(L) < L$:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item \emph{Strict Branch~A at $L_0$}: Whether $\chi(s_{\mathrm{cut}}; L_0) > 0$, $u_d(L_0) = s_{\mathrm{cut}}(L_0)$ (where $R_d = 2\qt(L_0 - s_{\mathrm{cut}}) > \qt(L_0 - s_{\mathrm{cut}})$), or $u_d(L_0) < s_{\mathrm{cut}}(L_0)$ with $R_d(L_0) > \qt(L_0 - u_d(L_0))$, a neighborhood $I$ of $L_0$ stays in strict Branch~A. Since $H_{ss}(s^*; L_0) = 1 + \qt + \kappa\chi > 1 + \qt > 0$, the Implicit Function Theorem gives a $C^\infty$ branch $s^*(L)$ on $I$. By the Envelope Theorem ($H_s = 0$), $\zbar(s^*; L) - x_1 = \qt(L - s^*)T + \chi N$, and~\eqref{eq:MAIN-sens-TN}, $\partial_L \Eexact = \partial_L H(s^*; L) = \qt(L - s^*) + \qt(L - s^*)(\cos\Delta\phi - 1) - \sqrt{\alpha_q}\chi\sin\Delta\phi$, proving~\eqref{eq:MAIN-dEdL}.
\item \emph{Strict Branch~B at $L_0$}: Since $\partial_u \chi(u_d; L_0) = -\kappa R_d < 0$, the IFT yields $C^\infty$ $u_d(L)$ on a Branch-B neighborhood $I$. Differentiating $R_d(L)^2 = \|\zbar(u_d(L); L) - x_1\|_2^2$ via $\zbar(u_d; L) - x_1 = R_d T$ and~\eqref{eq:MAIN-sens-TN} gives $R_d'(L) = u_d'(L) + \cos\Delta\phi(u_d; L) - 1$, canceling $u_d'(L)$ in $D'(L) = \cos\Delta\phi(u_d; L)$ and giving~\eqref{eq:MAIN-dRdL-B}, which agrees with~\eqref{eq:MAIN-dEdL} since $\chi(u_d; L) = 0$ and $\qt(L - s^*) = q D(L)$.
\item \emph{Branch-A/B interface at $L_0$}: Here $u_d(L_0) \in (0, s_{\mathrm{cut}}(L_0))$ and $R_d(L_0) = \qt(L_0 - u_d(L_0))$. Both $\partial_u\chi = -\kappa R_d < 0$ and $\partial_s H_s = 1 + \qt > 0$ are nonzero, giving two $C^\infty$ local branches $E_A(L), E_B(L)$ on a neighborhood $I$ with $E_A(L_0) = E_B(L_0)$, $E_A'(L_0) = E_B'(L_0) =: m_0$, and $\Eexact(L) \in \{E_A(L), E_B(L)\}$ on $I$. Thus $|\frac{\Eexact(L) - \Eexact(L_0)}{L - L_0} - m_0| \le \max_{j \in \{A, B\}}|\frac{E_j(L) - E_j(L_0)}{L - L_0} - m_0| \to 0$, proving differentiability at $L_0$ with~\eqref{eq:MAIN-dEdL}.
\end{itemize}
Continuity of $u_0(L), s^*(L)$ implies $R \in C^1((0, 1/\qt))$ with~\eqref{eq:MAIN-dRdL}.

\emph{Step 2 (Right endpoint $L \to (1/\qt)^-$).} Since $\xi(0; 1/\qt) = -(\gamma - 1) < 0$ and $\xi$ is jointly continuous on $\{0 \le s \le L \le 1/\qt\}$, $\chi_s = -\kappa\xi > 0$ on $(0, \delta_1]$ uniformly for $L$ near $1/\qt$, ruling out any spurious root $u_d(L) \to 0^+$. Hence $u_0(L) \to u_0(1/\qt) \in (0, s_{\mathrm{cut}}(1/\qt))$ and $s^*(L) \to s^*(1/\qt)$ across all branches and interfaces. At $L = 1/\qt$, $1 + \qt L^2 = 1/q$, $\qt L = 1$, $c = \qt$, $\cos\Delta\phi = 1 - \qt s$, and $\sin\Delta\phi = \sqrt{\qt s(2 - \qt s)} > 0$. Passing to the limit $L \to (1/\qt)^-$ in~\eqref{eq:MAIN-dRdL}--\eqref{eq:MAIN-dRdL-B} (in strict Branch~A, $(1-\qt s_*)^2/q$ cancels identically) yields~\eqref{eq:MAIN-right-deriv}, which equals $R'_-(1/\qt)$ by the Mean Value Theorem.

\emph{Step 3 (Left endpoint $L \to 0^+$).} For $L < \min(\gamma - 1, 1/\qt)$, $\chi(s; L) \ge (\gamma - 1 - L)\sqrt{1 - (\qt L)^2} > 0$ on $[0, s_{\mathrm{cut}}(L)]$ forces strict Branch~A. Expanding uniformly on $[0, L]$ gives $H_s(s; L) = -\gamma\qt L + (\frac{\gamma+1}{2} + \gamma\qt)s + O(L^3) = 0 \implies s^*(L) = s_{\mathrm{ncvx}}(L) + O(L^3)$, $\cos\Delta\phi = 1 + O(L^2)$, $\sqrt{\alpha_q}\sin\Delta\phi = \qt s^* + O(L^3)$, and $\Eexact(L) = \frac{1}{2}(\gamma - 1)^2 + O(L^2)$. Substituting into~\eqref{eq:MAIN-dEdL}--\eqref{eq:MAIN-dRdL} gives $R'(L) = 2\beta(\gamma, q) L + O(L^3) \to 0 = R'_+(0)$, completing $R \in C^1([0, 1/\qt])$.
\end{proof}

\subsection{Maximizer Dichotomy and Algebraic-vs-Transcendental Structure}

\begin{theorem}[Exhaustive Two-Type Maximizer Dichotomy in Phase~II]
\label{thm:MAIN-dichotomy}
Fix $q \in (0, 1)$ and $\gamma \in (1, \gncvx(q))$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Strict monotonicity on interior Branch~B.} At every $L \in (0, 1/\qt)$ lying in Branch~B (including any interior Branch-A/B interface),
\begin{equation}
\label{eq:MAIN-branchB-pos}
\frac{\partial R}{\partial L}(\gamma, q, L) > \frac{2 q D(L)\bigl(1 - (\qt L)^2\bigr)}{(1 + \qt L^2)^2} > 0.
\end{equation}
\item \emph{Exhaustive two-type dichotomy.} Every global maximizer $L^* \in [0, 1/\qt]$ of $R(\gamma, q, \cdot)$ satisfies $L^* > 0$ and is either:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{Type~I (Boundary-Detachment Maximizer)}: $L^* = 1/\qt$ in Branch~B, with $R_d(1/\qt) \le 1 - \qt u_d(1/\qt)$ and $R'_-(1/\qt) \ge 0$; or
\item \textbf{Type~II (Interior Pure-Sphere Stationary Maximizer)}: $L^* \in (0, 1/\qt)$ in strict Branch~A ($\chi(s^*; L^*) > 0$), where $(L^*, s^*)$ solves the coupled stationary system
\begin{equation}
\label{eq:MAIN-type2-sys}
\begin{cases}
-\qt(L^* - s^*) + \langle \zbar(s^*; L^*) - x_1,\, T(s^*; L^*) \rangle = 0,\\[3pt]
(1 + \qt(L^*)^2)\bigl[\qt(L^* - s^*)\cos\Delta\phi - \sqrt{\alpha_q}\,\chi\sin\Delta\phi\bigr]\big|_{(s^*; L^*)} = 2\qt L^*\Eexact(\gamma, q, L^*).
\end{cases}
\end{equation}
\end{itemize}
\item \emph{Right-endpoint saturation threshold $\gsat(q)$ and nonemptiness of both types.} Let $\phi_{\mathrm{sat}}(q) \in (0, \frac{\pi}{2\wq})$ be the unique root of $\tan(\wq\phi) = 2\wq\tan\phi$, and set
\begin{equation}
\label{eq:MAIN-gsat}
\gsat(q) := \frac{2\wq\sin\phi_{\mathrm{sat}}(q)}{\sin(\wq\phi_{\mathrm{sat}}(q))} - 1 = \frac{\cos\phi_{\mathrm{sat}}(q)}{\cos(\wq\phi_{\mathrm{sat}}(q))} - 1.
\end{equation}
Then $L = 1/\qt$ lies in Branch~B iff $\gamma \in (1, \gsat(q)]$ and in strict Branch~A iff $\gamma \in (\gsat(q), 2 - q)$, and there exists an explicit constructive constant $\varepsilon_{\mathrm{glob}}(q) > 0$ such that
\begin{equation}
\label{eq:MAIN-thresh-order}
1 < 1 + \varepsilon_{\mathrm{glob}}(q) \le \gsat(q) < \gcusp(q) = \frac{2}{1 + q} < \gcvx(q) < \gncvx(q) < 2 - q.
\end{equation}
For all $\gamma \in (1, 1 + \varepsilon_{\mathrm{glob}}(q))$, $L^* = 1/\qt$ is the unique global maximizer (Type~I). For all $\gamma \in (\gsat(q), \gncvx(q)) \supset [\gcusp(q), \gncvx(q))$, every global maximizer is necessarily of Type~II.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} On interior Branch~B, $D = R_d + L - u_d \le (1 + \qt)(L - u_d)$. In~\eqref{eq:MAIN-dRdL-B}, using $\cos\Delta\phi = \frac{\Rbar W_s W_L}{2A} + c^2 L(L - u_d)$ and the exact algebraic identity $(1 + \qt L^2)c^2 L(L - u_d) - \qt L(1 + \qt)(L - u_d) = -\frac{\qt L(L - u_d)(1 - (\qt L)^2)}{2A}$, together with $\Rbar(u_d) > 2$, $W_s(u_d) > W_L > 0$, and $L - u_d < L$, the numerator bracket $B(L) := (1 + \qt L^2)\cos\Delta\phi - \qt L D$ satisfies
\[
B(L) \ge \frac{W_L}{2A}\bigl[(1 + \qt L^2)\Rbar(u_d)W_s(u_d) - \qt L(L - u_d)W_L\bigr] > \frac{W_L^2(2 + \qt L^2)}{2A} = 1 - (\qt L)^2 > 0,
\]
proving~\eqref{eq:MAIN-branchB-pos}. The computation is written out in Appendix~\ref{app:dichotomy-1}.

\emph{(2)} By Theorem~\ref{thm:L5}(3), $\Phi(\gamma, q) > (\gamma - 1)^2 = R(\gamma, q, 0)$, so $L^* > 0$. By~(1), no interior maximizer can lie in Branch~B or on an interface; by~\eqref{eq:MAIN-right-deriv}, $L^* = 1/\qt$ cannot lie in strict Branch~A (where $R'_-(1/\qt) < 0$). Thus $L^*$ is either Type~I or Type~II, and strict Branch~A at $L = 1/\qt$ forces Type~II.

\emph{(3)} For constructive Type~I optimality near $\gamma = 1^+$, put $L_1 := \frac{1}{2\qt}$, $s_{\min}(q) := \min_{L \in [L_1, \Lmax]} s_{\mathrm{cut}}(L) > 0$, and $u_1 := \frac{1}{2}\min\bigl(s_{\min}(q),\, \frac{\qt L_1}{4(1+\qt)},\, \frac{1-q}{2q}(1 - (1+3q)^{-1/2})\bigr) > 0$. At $\gamma = 1$, $\chi(s; L; 1) = \int_0^s \sin(\Theta(r; L) - \Theta(s; L))\,dr < 0$ on $(0, s_{\mathrm{cut}}(L)]$, so $m_1(q) := -\max_{L \in [L_1, \Lmax]} \chi(u_1; L; 1) > 0$. Setting
\[
\varepsilon_{\mathrm{glob}}(q) := \min\!\left(\frac{m_1(q)}{2},\; \frac{\qt L_1}{4},\; 1 - q,\; (1 - q - q u_1)\sqrt{\frac{1 + \qt L_1^2}{q}} - L_1\right) > 0,
\]
any $\gamma \in (1, 1 + \varepsilon_{\mathrm{glob}}(q))$ satisfies $\chi(u_1; L; \gamma) \le -m_1(q)/2 < 0$ on $[L_1, \Lmax]$, forcing $0 < u_d(L) < u_1$ and $R_d(L) + \qt u_d(L) < (1 + \qt)u_1 + \varepsilon_{\mathrm{glob}}(q) < \qt L_1 \le \qt L$, so $[L_1, \Lmax]$ lies in strict Branch~B where $R' > 0$. Meanwhile, on $[0, L_1]$, monotonicity of $\tilde{h}_1$ gives $R(\gamma, q, L) \le \tilde{h}_1(\gamma, q, L_1) = \frac{q(L_1 + \gamma - 1)^2}{1 + \qt L_1^2} < (1 - q - q u_1)^2 < q^2(R_d(\Lmax) + \Lmax - u_d(\Lmax))^2 = R(\gamma, q, \Lmax)$. Hence $L^* = \Lmax$ is the unique global maximizer.

At $L = 1/\qt$, setting $\phi := \Delta\phi(s; 1/\qt) = \arccos(1 - \qt s) \in (0, \frac{\pi}{2\wq}]$ and using~\eqref{eq:proj-identities} with $\Theta = \wq\phi - \frac{\pi}{2}$ yields identically
\begin{equation}
\label{eq:MAIN-end-chip}
\chi(s; 1/\qt) = (\gamma + 1)\sin(\wq\phi) - 2\wq\sin\phi,
\qquad
\xi(s; 1/\qt) = 2\cos\phi - (\gamma + 1)\cos(\wq\phi).
\end{equation}
On $(0, \frac{\pi}{2\wq})$, $F_{\wq}(\phi) := \frac{\sin(\wq\phi)}{\sin\phi}$ decreases strictly from $\wq$ to $\csc(\frac{\pi}{2\wq})$, while $g_{\wq}(\phi) := \frac{\tan(\wq\phi)}{\tan\phi}$ increases strictly from $\wq < 2\wq$ to $+\infty$ (as $t \mapsto \frac{\sin t}{t}$ decreases on $(0, \pi)$). Hence $\tan(\wq\phi_{\mathrm{sat}}) = 2\wq\tan\phi_{\mathrm{sat}}$ has a unique root $\phi_{\mathrm{sat}} \in (0, \frac{\pi}{2\wq})$. A root $\phi_d \in (0, \frac{\pi}{2\wq})$ of $\chi = 0$ exists iff $\gamma + 1 < 2\wq\sin(\frac{\pi}{2\wq})$, and $R_d \le \cos\phi_d \iff \cos\phi_d \le (\gamma+1)\cos(\wq\phi_d) \iff g_{\wq}(\phi_d) \le 2\wq \iff \phi_d \le \phi_{\mathrm{sat}} \iff \gamma \le \gsat(q)$.

To prove $\gsat(q) < \gcusp(q)$ for all $q \in (0, 1)$, squaring and adding~\eqref{eq:MAIN-gsat} gives $\cos^2\phi_{\mathrm{sat}} = \frac{4\wq^2 - (\gsat+1)^2}{4\wq^2 - 1}$, while $4\wq^2 - (\gcusp+1)^2 = \frac{(4\wq^2 - 1)(\wq^2 - 1)^2}{\wq^4}$. Thus $\gsat < \gcusp \iff \phi_{\mathrm{sat}} < \phi_* := \arccos(1 - \wq^{-2}) = 2y$, where $y := \arcsin(\frac{1}{\sqrt{2}\wq}) \in (0, \frac{\pi}{4})$ and $t := \frac{\pi}{4} - y \in (0, \frac{\pi}{4})$. Setting $u(y) := \frac{\pi}{2} - \frac{\sqrt{2}y}{\sin y} \in (0, \frac{\pi}{2} - \sqrt{2})$ and $k(t) := \frac{\sin t \cos t}{\cos t + \sin t}$, monotonicity of $g_{\wq}$ makes $\phi_{\mathrm{sat}} < \phi_* \iff \tan(u(y)) < k(t)$. Strict convexity of $y/\sin y$ on $(0, \frac{\pi}{4}]$ gives, via its tangent line at $y = \frac{\pi}{4}$, $0 < u(y) < 2(1 - \frac{\pi}{4})t$ and $u(y) < \frac{1}{6}$, whence $\tan(u(y)) < \frac{72}{71}u(y) < \frac{144}{71}(1 - \frac{\pi}{4})t < \frac{\sqrt{2}}{\pi}t$ (using $3.14 < \pi < 3.15$ and $\sqrt{2} > 1.41$: $\frac{774}{1775} < \frac{47}{105}$). Meanwhile $k(t) = \frac{1}{2}(s(t) - s(t)^{-1})$ with $s(t) = \sin t + \cos t$ satisfies $k''(t) < 0$ on $(0, \frac{\pi}{4})$, so strict concavity yields $k(t) > \frac{k(\pi/4)}{\pi/4}t = \frac{\sqrt{2}}{\pi}t > \tan(u(y))$, proving~\eqref{eq:MAIN-thresh-order}. Complete proofs of~\eqref{eq:MAIN-end-chip}, of the monotonicity of $F_{\wq}$ and $g_{\wq}$, and of this chain of inequalities are given in Appendix~\ref{app:dichotomy-3}.
\end{proof}

\begin{proposition}[Type~I Collapse and Algebraic-vs-Transcendental Structure]
\label{prop:MAIN-alg-trans}
Fix $q \in (0, 1)$ and $\gamma \in (1, 2 - q)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Exact Type~I trigonometric collapse.} Whenever $\gamma \in (1, \gsat(q)]$, the unique root $\phi_d \in (0, \frac{\pi}{2\wq})$ of
\begin{equation}
\label{eq:MAIN-phi-d}
\frac{\sin(\wq \phi_d)}{\sin\phi_d} = \frac{2\wq}{\gamma + 1}
\end{equation}
satisfies $\cos\phi_d \le (\gamma+1)\cos(\wq\phi_d)$ and evaluates $R(\gamma, q, 1/\qt)$ in closed form to
\begin{equation}
\label{eq:MAIN-type1-R}
R\!\left(\gamma, q, \frac{1}{\qt}\right) = \Bigl[(1 + q)\cos\phi_d - q(\gamma + 1)\cos(\wq\phi_d)\Bigr]^2
\end{equation}
(attaining $\Phi(\gamma, q)$ whenever $L^* = 1/\qt$, in particular on $(1, 1 + \varepsilon_{\mathrm{glob}}(q))$).
\item \emph{Exact algebraic reduction on rational-frequency slices $\wq = m/n \in \Q_{>1}$.} When $q = \frac{n^2}{2m^2 - n^2}$ ($\gcd(m, n) = 1$, $m > n \ge 1$), Type~I reduces to the scalar Chebyshev equation $\mathcal{U}_{m-1}(x) = \frac{2m}{n(\gamma+1)}\mathcal{U}_{n-1}(x)$ with $R(\gamma, q, 1/\qt) = [(1+q)\mathcal{T}_n(x) - q(\gamma+1)\mathcal{T}_m(x)]^2$. Explicitly:
\[
\begin{gathered}
R\!\left(\gamma, \frac{1}{7}, 6\right) = \left(\frac{\gamma^2 + 2\gamma + 9}{7(\gamma + 1)}\right)^2 \quad \forall\,\gamma \in (1, \sqrt{6} - 1],
\\
R\!\left(\gamma, \frac{1}{17}, 16\right) = \frac{(\gamma + 7)^3}{289(\gamma + 1)} \quad \forall\,\gamma \in \Bigl(1, \frac{3}{2}\Bigr].
\end{gathered}
\]
Moreover, on the same rational-frequency slices, the entire Type~II stationary system~\eqref{eq:MAIN-type2-sys} reduces via $\mathcal{T}_n(x) = \cos\Delta\phi(s; L)$ to a purely algebraic Chebyshev-radical coupled system in $(L^*, s^*)$ with zero transcendental functions remaining.
\item \emph{Irrational-frequency transcendence.} For irrational $\wq \notin \Q$ (such as $q = 1/2$, $\omega_{1/2} = \sqrt{3/2}$, and $q = 1/4$, $\omega_{1/4} = \sqrt{5/2}$), neither $\cos(\wq\phi)$ nor $\sin(\wq\phi)$ satisfies any nontrivial finite-degree polynomial relation over $\R[\cos\phi]$ on any open interval, so both~\eqref{eq:MAIN-phi-d} and~\eqref{eq:MAIN-type2-sys} are genuinely transcendental functional equations mixing incommensurable circular frequencies.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} From~\eqref{eq:MAIN-end-chip}, on $\gamma \in (1, \gsat(q)]$ we have $L - u_d = \frac{1-q}{q}\cos\phi_d$ and $R_d = 2\cos\phi_d - (\gamma+1)\cos(\wq\phi_d)$, so $q(R_d + L - u_d) = (1+q)\cos\phi_d - q(\gamma+1)\cos(\wq\phi_d)$, proving~\eqref{eq:MAIN-type1-R}.

\emph{(2)} Setting $\vartheta := \phi_d/n$ and $x := \cos\vartheta$ yields the Chebyshev reduction directly; at $\wq = 2$ ($q = 1/7$), $2\cos\phi_d = \frac{4}{\gamma+1}$ gives $\cos\phi_d = \frac{2}{\gamma+1}$, $\gsat(1/7) = \sqrt{6}-1$, and the stated formula; at $\wq = 3$ ($q = 1/17$), $4\cos^2\phi_d - 1 = \frac{6}{\gamma+1}$ gives $\cos\phi_d = \frac{1}{2}\sqrt{\frac{\gamma+7}{\gamma+1}}$, $\gsat(1/17) = \frac{3}{2}$, and the stated formula. In Type~II, for $s \in (0, s_{\mathrm{cut}}(L)]$, $\vartheta := \Delta\phi(s; L)/n \in (0, \frac{\pi}{2m}]$ determines $x = \cos\vartheta$ uniquely as the root in $[\cos(\frac{\pi}{2m}), 1)$ of $\mathcal{T}_n(x) = \cos\Delta\phi(s; L)$ (which is radical algebraic in $(s, L)$), whence $\cos(\wq\Delta\phi) = \mathcal{T}_m(x)$, $\sin(\wq\Delta\phi) = \mathcal{U}_{m-1}(x)\sqrt{1-x^2}$, and angle-addition eliminates all circular and inverse-trigonometric functions from $\sin\Theta, \cos\Theta, \sin\abar, \cos\abar, \zbar, T, N, \chi, H_s$, and~\eqref{eq:MAIN-type2-sys}.

\emph{(3)} If $P(\cos\phi, \cos(\wq\phi)) \equiv 0$ on a nonempty open interval for a nonzero polynomial $P$, analytic continuation extends the identity to $\R$; choosing $\phi_0$ with $P(\cos\phi_0, \cdot) \not\equiv 0$ and shifting $\phi_0 \mapsto \phi_0 + 2\pi k$ ($k \in \Z$) fixes $\cos\phi_0$ while producing infinitely many distinct values $\cos(\wq(\phi_0 + 2\pi k))$ (at most two integers share any cosine since $\wq \notin \Q$), contradicting $\deg_2 P < \infty$ (and identically for $\sin(\wq\phi)$).
\end{proof}

\section{Exact Characterization of the Convex \texorpdfstring{$q$}{q}-PL Subclass}
\label{sec:L7}

We now establish the complete convex counterpart of Theorems~\ref{thm:L2}--\ref{thm:L5}, proving that $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp)$ equals the exact compact $1$D variational maximum $\Phi^{\mathrm{CVX}}(\gamma, q)$ across all $(q, \gamma) \in (0, 1) \times (1, 2 - q)$ and every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$ (with universal upper bound in every $\Hsp$), attained identically in $\R^2$, and strictly exceeding $\max\{1 - \gamma q, \gamma - 1\}^2$ everywhere on $(1, \gcvx(q))$.

Fix $q \in (0, 1)$, $\gamma \in (1, 2 - q)$, and $L \in (0, 1/\qt]$. Set $\alpha_L := \arcsin(\qt L) \in (0, \frac{\pi}{2}]$ and $\theta_{\mathrm{cvx}}(s) := \arcsin(\qt(L - s)) \in [0, \alpha_L]$ on $[0, L]$, and define the unit-speed convex half-space obstacle curve $\zbar_{\mathrm{cvx}}(s) = (\bar{x}_{\mathrm{cvx}}(s), \bar{y}_{\mathrm{cvx}}(s))$ by
\begin{align}
\bar{x}_{\mathrm{cvx}}(s) &:= -\qt L s + \frac{\qt}{2}s^2 = \frac{\sin^2\theta_{\mathrm{cvx}}(s) - \sin^2\alpha_L}{2\qt}, \label{eq:L7-xbar}\\
\bar{y}_{\mathrm{cvx}}(s) &:= \frac{(\alpha_L + \sin\alpha_L\cos\alpha_L) - (\theta_{\mathrm{cvx}}(s) + \sin\theta_{\mathrm{cvx}}(s)\cos\theta_{\mathrm{cvx}}(s))}{2\qt}, \label{eq:L7-ybar}
\end{align}
with $T_{\mathrm{cvx}}(s) := (-\sin\theta_{\mathrm{cvx}}(s), \cos\theta_{\mathrm{cvx}}(s))$, $N_{\mathrm{cvx}}(s) := (\cos\theta_{\mathrm{cvx}}(s), \sin\theta_{\mathrm{cvx}}(s))$, $\xi_{\mathrm{cvx}}(u) := \langle \zbar_{\mathrm{cvx}}(u) - x_1, T_{\mathrm{cvx}}(u) \rangle$, $\chi_{\mathrm{cvx}}(u) := \langle \zbar_{\mathrm{cvx}}(u) - x_1, N_{\mathrm{cvx}}(u) \rangle$, and $H_{\mathrm{cvx}}(s) := \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|\zbar_{\mathrm{cvx}}(s) - x_1\|_2^2$.

\begin{theorem}[Exact Characterization of the Convex $q$-PL Subclass $\FPLcvx(\Hsp)$]
\label{thm:L7}
For every $q \in (0, 1)$ and $\gamma \in (1, 2 - q)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Convex obstacle geometry and two-branch objective.} For every $L \in (0, 1/\qt]$, $\zbar_{\mathrm{cvx}} \in C^1([0, L]) \cap C^\infty((0, L])$ (including $L = 1/\qt$, where $\alpha_L = \frac{\pi}{2}$, $T_{\mathrm{cvx}}(0) = (-1, 0)$, $N_{\mathrm{cvx}}(0) = (0, 1)$) is unit-speed with Frenet equations $T_{\mathrm{cvx}}' = \kappa_{\mathrm{cvx}} N_{\mathrm{cvx}}$, $N_{\mathrm{cvx}}' = -\kappa_{\mathrm{cvx}} T_{\mathrm{cvx}}$, and curvature $\kappa_{\mathrm{cvx}}(s) = \qt/\cos\theta_{\mathrm{cvx}}(s) > 0$ on $(0, L]$ (unique vertical tangent at $s = L$). On $(0, L]$, $\chi_{\mathrm{cvx}}$ has at most one root $u_d$, lying in $(0, L)$ iff $\chi_{\mathrm{cvx}}(L) = \gamma - 1 - \frac{\qt}{2}L^2 < 0$, with $\xi_{\mathrm{cvx}}(u_d) = R_d := \|\zbar_{\mathrm{cvx}}(u_d) - x_1\|_2 > 0$. Partition into two branches:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Branch~B (\texttt{ArcPlusRay} / Detachment)}: $\chi_{\mathrm{cvx}}(L) < 0$ and $R_d \le \qt(L - u_d)$. Set $u_0 := u_d$, $s^* := (\qt L + u_d - R_d)/(1 + \qt) \in [u_d, L)$, and $\Eexact^{\mathrm{cvx}}(\gamma, q, L) := \frac{q}{2}(R_d + L - u_d)^2 = \frac{\qt}{2}(L - s^*)^2 + \frac{1}{2}(R_d + s^* - u_d)^2$.
\item \emph{Branch~A (\texttt{PureArc})}: Otherwise, with $u_{\max} := u_d$ if $\chi_{\mathrm{cvx}}(L) < 0$ and $u_{\max} := L$ otherwise, $H_{\mathrm{cvx}}'(s) = -\qt(L - s) + \xi_{\mathrm{cvx}}(s)$ has a unique root $s^* \in (0, u_{\max})$; set $u_0 := s^*$ and $\Eexact^{\mathrm{cvx}}(\gamma, q, L) := H_{\mathrm{cvx}}(s^*)$.
\end{itemize}
In both branches, $0 < u_0 \le s^* < L$ holds unconditionally.
\item \emph{Universal involute reachability upper bound.} Setting $R^{\mathrm{CVX}}(\gamma, q, L) := \Eexact^{\mathrm{cvx}}(\gamma, q, L)/f_0(L)$ for $L \in (0, 1/\qt]$ and $R^{\mathrm{CVX}}(\gamma, q, 0) := (\gamma - 1)^2$, every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), every $f \in \FPLcvx(\Hsp)$, and every $x_0 \in \Hsp$ with $f(x_0) > 0$ satisfy
\[
\frac{f\bigl(x_0 - \gamma\nabla f(x_0)\bigr)}{f(x_0)} \le \Phi^{\mathrm{CVX}}(\gamma, q) := \max_{L \in [0, 1/\qt]} R^{\mathrm{CVX}}(\gamma, q, L).
\]
\item \emph{Unified explicit $d = 2$ convex extremizer family and attainment.} For $L \in (0, 1/\qt]$, set $z_0 := \zbar_{\mathrm{cvx}}(u_0)$, $T_0 := T_{\mathrm{cvx}}(u_0)$, $p_{\mathrm{end}} := z_0 + (L - u_0)T_0$, $K_{u_0}^{\mathrm{cvx}} := \conv(\zbar_{\mathrm{cvx}}([0, u_0]) \cup [z_0, p_{\mathrm{end}}])$, $t_+(v) := \max(0, \langle v - z_0, T_0 \rangle)$, and
\begin{equation}
\label{eq:L7-ext}
\begin{gathered}
\psi_{q, L, u_0}^{\mathrm{cvx}}(v) := \frac{\qt}{2}L^2 + v_1 + \frac{\qt}{2}\bigl(t_+(v)\bigr)^2 + \iota_{K_{u_0}^{\mathrm{cvx}}}(v),
\\
f_{q, L, u_0}^{\mathrm{cvx}}(x) := \inf_{v \in K_{u_0}^{\mathrm{cvx}}} \left\{\psi_{q, L, u_0}^{\mathrm{cvx}}(v) + \frac{1}{2}\|x - v\|_2^2\right\}.
\end{gathered}
\end{equation}
Then $f_{q, L, u_0}^{\mathrm{cvx}} \in \FPLcvx(\R^2)$ globally with $f_{q, L, u_0}^{\mathrm{cvx}}(e_1) = f_0(L)$, $\nabla f_{q, L, u_0}^{\mathrm{cvx}}(e_1) = e_1$, and $f_{q, L, u_0}^{\mathrm{cvx}}((1 - \gamma)e_1) = \Eexact^{\mathrm{cvx}}(\gamma, q, L)$. Moreover, $R^{\mathrm{CVX}}(\gamma, q, \cdot)$ is continuous on $[0, 1/\qt]$, so $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = \Phi^{\mathrm{CVX}}(\gamma, q)$ is attained identically in every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$.
\item \emph{Exact $L \to 0^+$ expansion and global strict separation on $(1, \gcvx(q))$.} Putting $\beta_{\mathrm{cvx}}(\gamma, q) := -\frac{\gamma q P_{\mathrm{cvx}}(\gamma, q)}{(1-q)(1-q+\gamma q)}$, every $L \in (0, 1/\qt]$ satisfies
\begin{equation}
\label{eq:L7-small-L}
\left|R^{\mathrm{CVX}}(\gamma, q, L) - \Bigl((\gamma - 1)^2 + \beta_{\mathrm{cvx}}(\gamma, q) L^2\Bigr)\right| \le \bigl(|\beta_{\mathrm{cvx}}(\gamma, q)|\qt + 2\qt^2\bigr) L^4.
\end{equation}
Consequently, for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$, $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = \Phi^{\mathrm{CVX}}(\gamma, q) > \max\{1 - \gamma q, \gamma - 1\}^2$ strictly for all $q \in (0, 1)$ and all $\gamma \in (1, \gcvx(q))$, while $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = \Phi^{\mathrm{CVX}}(\gamma, q) = (\gamma - 1)^2$ identically on $[\gcvx(q), 2 - q)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).} Since $\theta_{\mathrm{cvx}}'(s) = -\qt/\cos\theta_{\mathrm{cvx}}(s) < 0$ on $(0, L]$ and $\frac{d}{da}(a + \sin a\cos a) = 2\cos^2 a$, differentiating~\eqref{eq:L7-xbar}--\eqref{eq:L7-ybar} gives $\zbar_{\mathrm{cvx}}'(s) = T_{\mathrm{cvx}}(s) = (-\sin\theta_{\mathrm{cvx}}(s), \cos\theta_{\mathrm{cvx}}(s))$ on $[0, L]$ (including $s = 0$ at $L = 1/\qt$), confirming the Frenet equations with $\kappa_{\mathrm{cvx}} = \qt/\cos\theta_{\mathrm{cvx}} > 0$ on $(0, L]$ and $T_{\mathrm{cvx}, 1} < 0, T_{\mathrm{cvx}, 2} > 0$ on $(0, L)$. The Frenet ODE $\xi_{\mathrm{cvx}}' = 1 + \kappa_{\mathrm{cvx}}\chi_{\mathrm{cvx}}$, $\chi_{\mathrm{cvx}}' = -\kappa_{\mathrm{cvx}}\xi_{\mathrm{cvx}}$ with $\xi_{\mathrm{cvx}}(0) = -(\gamma - 1)\qt L < 0$, $\chi_{\mathrm{cvx}}(0) = (\gamma - 1)\sqrt{1 - \qt^2 L^2} \ge 0$, $\chi_{\mathrm{cvx}}(L) = \gamma - 1 - \frac{\qt}{2}L^2$, and $H_{\mathrm{cvx}}'(L) = \bar{y}_{\mathrm{cvx}}(L) > 0$ forces $\chi_{\mathrm{cvx}} > 0$ on $(0, \delta]$ near $0$, $\xi_{\mathrm{cvx}}(u_d) = R_d > 0$ at the smallest root $u_d \in (0, L]$, and $\xi_{\mathrm{cvx}} > 0 \implies \chi_{\mathrm{cvx}}' < 0$ on $(u_d, L]$ (since $\bar{x}_{\mathrm{cvx}}(u) - (1-\gamma) < \bar{x}_{\mathrm{cvx}}(u_d) - (1-\gamma) = R_d T_{\mathrm{cvx}, 1}(u_d) < 0$). Thus $u_d \in (0, L)$ exists iff $\chi_{\mathrm{cvx}}(L) < 0$. In Branch~B, $s^* - u_d = (\qt(L - u_d) - R_d)/(1+\qt) \ge 0$ and $L - s^* = (R_d + L - u_d)/(1+\qt) > 0$ give $0 < u_0 \le s^* < L$ and the stated energy identity. In Branch~A, $H_{\mathrm{cvx}}'' = 1 + \qt + \kappa_{\mathrm{cvx}}\chi_{\mathrm{cvx}} > 1 + \qt$ on $(0, u_{\max})$ with $H_{\mathrm{cvx}}'(0) = -\gamma\qt L < 0 < H_{\mathrm{cvx}}'(u_{\max})$ yields a unique root $s^* \in (0, u_{\max}) \subseteq (0, L)$, satisfying the unified optimality conditions $H_{\mathrm{cvx}}'(u_0) + (1+\qt)(s^* - u_0) = 0$, $\chi_{\mathrm{cvx}}(u_0) \ge 0$, $\chi_{\mathrm{cvx}} > 0$ on $(0, u_0)$, and $\chi_{\mathrm{cvx}} < 0$ on $(u_0, s^*]$.

\textbf{Part~(2).} Let $w = (w_1, w_2) : [0, L] \to \R \times [0, +\infty)$ be any $1$-Lipschitz curve with $w(0) = (0,0)$ satisfying the half-space obstacle~\eqref{eq:halfspace-obstacle}, $h(s) := \bar{x}_{\mathrm{cvx}}(s) - w_1(s) \ge 0$. Linearizing $\sqrt{1 - v^2}$ at $v_0 = \bar{x}_{\mathrm{cvx}}'(s) = -\sin\theta_{\mathrm{cvx}}(s)$ gives $w_2'(s) \le \bar{y}_{\mathrm{cvx}}'(s) - \mu(s)h'(s)$ a.e.\ on $(0, L)$, where $\mu(s) := \tan\theta_{\mathrm{cvx}}(s)$ satisfies $\mu'(s) = -\qt/\cos^3\theta_{\mathrm{cvx}}(s) < 0$. Integrating by parts on $[\delta, t] \subset (0, s^*]$ gives $w_2(t) - w_2(\delta) \le \bar{y}_{\mathrm{cvx}}(t) - \bar{y}_{\mathrm{cvx}}(\delta) - \mu(t)h(t) + \mu(\delta)h(\delta)$. As $\delta \to 0^+$, $\mu(\delta)h(\delta) \to 0$ (when $L = 1/\qt$, $1$-Lipschitzness gives $0 \le h(\delta) \le \frac{\qt}{2}\delta^2$ and $\mu(\delta) \le (\qt\delta)^{-1/2}$, so $\mu(\delta)h(\delta) \le \frac{\sqrt{\qt}}{2}\delta^{3/2} \to 0$), yielding $0 \le w_2(t) \le \bar{y}_{\mathrm{cvx}}(t) \le \bar{y}_{\mathrm{cvx}}(s^*)$ for all $t \in [0, s^*]$.

Define $\Gamma^{\mathrm{cvx}} := \zbar_{\mathrm{cvx}}([0, s^*]) \cup \{\zbar_{\mathrm{cvx}}(s^*) + \lambda T_{\mathrm{cvx}}(s^*) : \lambda \ge 0\} = \{(X_\Gamma^{\mathrm{cvx}}(y), y) : y \ge 0\}$, $\theta_0 := \frac{\pi}{2} + \alpha_L$, $\Omega_I^{\mathrm{cvx}} := \{\lambda(\cos\vartheta, \sin\vartheta) : \lambda \ge 0, \vartheta \in [\theta_0, \pi]\}$, $\Omega_{II}^{\mathrm{cvx}} := \{\Psi_{\mathrm{cvx}}(u, \lambda) := \zbar_{\mathrm{cvx}}(u) + \lambda T_{\mathrm{cvx}}(u) : u \in [0, s^*], \lambda \ge 0\}$, and $\Omega^{\mathrm{cvx}} := \Omega_I^{\mathrm{cvx}} \cup \Omega_{II}^{\mathrm{cvx}}$. Exactly as in Theorem~\ref{thm:L3}(1), $\det D\Psi_{\mathrm{cvx}}(u, \lambda) = +\lambda\kappa_{\mathrm{cvx}}(u) > 0$ and horizontal slices satisfy $\partial_u x(u; y) = (y - \bar{y}_{\mathrm{cvx}}(u))\frac{\kappa_{\mathrm{cvx}}(u)}{\cos^2\theta_{\mathrm{cvx}}(u)} > 0$, making $\Psi_{\mathrm{cvx}}$ globally injective and proper with $\Omega^{\mathrm{cvx}} = \{(x, y) \in \R \times [0, +\infty) : x \le X_\Gamma^{\mathrm{cvx}}(y)\}$. Since $w_2(t) = \bar{y}_{\mathrm{cvx}}(u)$ for a unique $u \in [0, t]$ and $\bar{x}_{\mathrm{cvx}}$ decreases, $w_1(t) \le \bar{x}_{\mathrm{cvx}}(t) \le \bar{x}_{\mathrm{cvx}}(u) = X_\Gamma^{\mathrm{cvx}}(w_2(t))$, so $w(t) \in \Omega^{\mathrm{cvx}}$. Passing to the even reflection $\widetilde{T}_{\mathrm{arr}}^{\mathrm{cvx}}(x, y) := \Tarr^{\mathrm{cvx}}(x, |y|) \in C^1(\widetilde{\Omega}^{\mathrm{cvx},\circ})$ with $\|\nabla\widetilde{T}_{\mathrm{arr}}^{\mathrm{cvx}}\|_2 \equiv 1$ and shifting $w_\varepsilon(t) := w(t) - \varepsilon e_1$ yields $\Tarr^{\mathrm{cvx}}(w(s^*)) \le s^*$, hence $w(s^*) \in S^{\mathrm{cvx}}(s^*) := \{p \in \Omega^{\mathrm{cvx}} : \Tarr^{\mathrm{cvx}}(p) \le s^*,\, p_1 \le \bar{x}_{\mathrm{cvx}}(s^*)\}$.

Maximizing the strictly convex function $p \mapsto \|p - x_1\|_2^2$ on $\partial S^{\mathrm{cvx}}(s^*)$ partitions the boundary into four arcs: the vertical segment $\{\bar{x}_{\mathrm{cvx}}(s^*)\} \times [0, \bar{y}_{\mathrm{cvx}}(s^*)]$ (maximized at $\zbar_{\mathrm{cvx}}(s^*) = p(s^*)$), the axis segment $[-s^*, \bar{x}_{\mathrm{cvx}}(s^*)] \times \{0\}$ (maximized at an endpoint), the circular cap $\{s^*(\cos\vartheta, \sin\vartheta) : \vartheta \in [\theta_0, \pi]\}$ (maximized at $p(0)$), and the involute front $p(u) := \zbar_{\mathrm{cvx}}(u) + (s^* - u)T_{\mathrm{cvx}}(u)$ ($u \in [0, s^*]$, where $p_1(u) = \bar{x}_{\mathrm{cvx}}(s^*) - \frac{\qt}{2}(s^* - u)^2 \le \bar{x}_{\mathrm{cvx}}(s^*)$ and $\frac{d}{du}\|p(u) - x_1\|_2^2 = 2(s^* - u)\kappa_{\mathrm{cvx}}(u)\chi_{\mathrm{cvx}}(u)$ changes sign from $+$ to $-$ uniquely at $u = u_0$). Thus $\|w(s^*) - x_1\|_2^2 \le \|p(u_0) - x_1\|_2^2$, and Theorem~\ref{thm:L1}(2) yields $f(x_1)/f(x_0) \le R^{\mathrm{CVX}}(\gamma, q, L) \le \sup_{L'} R^{\mathrm{CVX}}(\gamma, q, L')$.

\textbf{Part~(3).} Put $\alpha_0 := \theta_{\mathrm{cvx}}(u_0) \in (0, \frac{\pi}{2})$, $N_0 := N_{\mathrm{cvx}}(u_0)$, $\sigma(v) := \langle v - z_0, N_0 \rangle$, $\ell_c := \|p_{\mathrm{end}}\|_2 > 0$, $e_c := p_{\mathrm{end}}/\ell_c = (-\sin\alpha_c, \cos\alpha_c)$, and $n_c := (p_{\mathrm{end}, 2}, -p_{\mathrm{end}, 1})/\ell_c = (\cos\alpha_c, \sin\alpha_c)$. Exactly as in Theorem~\ref{thm:L4}, concavity of the heading $\theta_{\mathrm{bdy}}(s) = \theta_{\mathrm{cvx}}(\min(s, u_0))$ yields $K_{u_0}^{\mathrm{cvx}} \subset \{v_1 \le 0, v_2 \ge 0\}$, $\sigma(v) \ge 0$ on $K_{u_0}^{\mathrm{cvx}}$, $t_+(\zbar_{\mathrm{cvx}}(u)) = 0$ on $[0, u_0]$, strict angle ordering $0 < \alpha_0 < \alpha_c < \alpha_L \le \frac{\pi}{2}$ (so $\langle T_0, n_c \rangle > 0$, $\langle N_0, n_c \rangle > 0$, $n_{c, 1} > 0$), Slater's condition in chord coordinates, and the six-stratum normal cone decomposition of $N_{K_{u_0}^{\mathrm{cvx}}}(v)$ with $\partial\psi_{q, L, u_0}^{\mathrm{cvx}}(v) = g_0(v) + N_{K_{u_0}^{\mathrm{cvx}}}(v)$, $g_0(v) := e_1 + \qt t_+(v)T_0$. Writing $v = z_0 + t T_0 + \sigma N_0$ gives $\psi_{q, L, u_0}^{\mathrm{cvx}}(v) = \frac{\qt}{2}(L - u_0 - t)^2 + \sigma\cos\alpha_0 \ge 0$ for $t \ge 0$ (vanishing uniquely at $p_{\mathrm{end}}$) and $\psi_{q, L, u_0}^{\mathrm{cvx}}(v) = \frac{\qt}{2}(L - u_0)^2 + \qt(L - u_0)(-t) + \sigma\cos\alpha_0 > 0$ for $t \le 0$, so $\inf \psi_{q, L, u_0}^{\mathrm{cvx}} = 0$.

For global $\qt$-PL, set $M_{\mathrm{cvx}}(v) := \|g_0(v)\|_2^2 - 2\qt\psi_{q, L, u_0}^{\mathrm{cvx}}(v)$:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item If $t_+(v) = 0$: $M_{\mathrm{cvx}}(v) = 1 - (\qt L)^2 - 2\qt v_1 \ge 1 - (\qt L)^2 \ge 0$.
\item If $t_+(v) > 0$: $g_0(v) = -\qt(L - u_0 - t)T_0 + \cos\alpha_0 N_0$, so $t$ cancels identically in $M_{\mathrm{cvx}}(v) = \cos^2\alpha_0 - 2\qt\sigma\cos\alpha_0 = M_{\mathrm{cvx}}(z_0 + \sigma N_0)$; letting $q_{\mathrm{cut}} = \lambda_0 p_{\mathrm{end}} = z_0 + \sigma_{\mathrm{cut}} N_0$ with $t(q_{\mathrm{cut}}) = 0$, $\langle v - q_{\mathrm{cut}}, n_c \rangle \le 0$ forces $0 \le \sigma < \sigma_{\mathrm{cut}}$, so $z_0 + \sigma N_0 \in K_{u_0}^{\mathrm{cvx}} \cap \{t_+ = 0\}$ gives $M_{\mathrm{cvx}}(v) \ge 1 - (\qt L)^2 \ge 0$.
\item On $\zbar_{\mathrm{cvx}}((0, u_0))$ and $[z_0, p_{\mathrm{end}})$: projecting $g = g_0(v) - a N_{\mathrm{bdy}}$ onto $-T_{\mathrm{bdy}}$ gives $\|g\|_2 \ge \qt(L - s) = \sqrt{2\qt\psi(v)}$.
\item On $(0, p_{\mathrm{end}})$: $\langle g_0(v), n_c \rangle = n_{c, 1} + \qt t_+(v)\langle T_0, n_c \rangle > 0$ gives $\|g_0(v) + b n_c\|_2^2 \ge \|g_0(v)\|_2^2 \ge 2\qt\psi(v)$.
\item At $v = 0$: projecting $g = e_1 - a N_{\mathrm{cvx}}(0) + b n_c$ onto $-T_{\mathrm{cvx}}(0)$ gives $\|g\|_2 \ge \qt L + b\sin(\alpha_L - \alpha_c) \ge \qt L = \sqrt{2\qt\psi(0)}$. At $p_{\mathrm{end}}$, $\psi(p_{\mathrm{end}}) = 0$.
\end{itemize}
By Theorem~\ref{thm:L1}(1) (convex subclass), $f_{q, L, u_0}^{\mathrm{cvx}} \in \FPLcvx(\R^2)$ globally. At $x_0 = e_1$, $e_1 \in \partial\psi_{q, L, u_0}^{\mathrm{cvx}}(0)$ gives $f(e_1) = f_0(L)$ and $\nabla f(e_1) = e_1$. At $x_1 = (1 - \gamma)e_1$, the $1$-strongly convex smooth part $Q_0^{\mathrm{cvx}}(v) := \frac{\qt}{2}L^2 + v_1 + \frac{\qt}{2}(t_+(v))^2 + \frac{1}{2}\|x_1 - v\|_2^2$ at $v^* := z_0 + (s^* - u_0)T_0 \in [z_0, p_{\mathrm{end}})$ satisfies $\langle \nabla Q_0^{\mathrm{cvx}}(v^*), T_0 \rangle = H_{\mathrm{cvx}}'(u_0) + (1+\qt)(s^* - u_0) = 0$ and $\langle \nabla Q_0^{\mathrm{cvx}}(v^*), N_0 \rangle = \cos\alpha_0 + \chi_{\mathrm{cvx}}(u_0) \ge \cos\alpha_0 > 0$, certifying $v^*$ as the unique global minimizer with $f_{q, L, u_0}^{\mathrm{cvx}}(x_1) = \Eexact^{\mathrm{cvx}}(\gamma, q, L)$.

Finally, defining $\gamma_{L, u}^{\mathrm{cvx}}(s)$ and $\tilde{G}_L^{\mathrm{cvx}}(u, s) := \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|\gamma_{L, u}^{\mathrm{cvx}}(s) - x_1\|_2^2$ on $[0, L]^2$, the identical argument as Theorem~\ref{thm:L4}(4) establishes the exact minimax identity $\Eexact^{\mathrm{cvx}}(\gamma, q, L) = \max_{u \in [0, L]} \min_{s \in [0, L]} \tilde{G}_L^{\mathrm{cvx}}(u, s)$. Reparameterizing $(u, s) = (\hat{u}L, \hat{s}L)$ proves continuity of $R^{\mathrm{CVX}}(\gamma, q, \cdot)$ on $[0, 1/\qt]$ with $R^{\mathrm{CVX}}(\gamma, q, 0) = (\gamma - 1)^2$, so Weierstrass's theorem and isometric lifting yield exact attainment of $\Phi^{\mathrm{CVX}}(\gamma, q)$ in every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$.

\textbf{Part~(4).} Define $Q_{\mathrm{cvx}}(s) := \frac{\qt}{2}(L - s)^2 + \frac{1}{2}(s^2 + 2(\gamma - 1)\bar{x}_{\mathrm{cvx}}(s) + (\gamma - 1)^2)$, minimized uniquely at $s_{\mathrm{cvx}} = \frac{\gamma q L}{1 - q + \gamma q} \in (0, L)$ with $Q_{\mathrm{cvx}}(s_{\mathrm{cvx}}) = (\gamma - 1)^2 f_0(L) + \frac{1}{2}\beta_{\mathrm{cvx}}(\gamma, q) L^2$. Applying~\eqref{eq:5line-cvx} to $f_{q, L, u_0}^{\mathrm{cvx}}$ yields $\Eexact^{\mathrm{cvx}}(\gamma, q, L) \le Q_{\mathrm{cvx}}(s_{\mathrm{cvx}})$. Conversely, since $\zbar_{\mathrm{cvx}}(s^*) \in S^{\mathrm{cvx}}(s^*)$, Part~(2) gives $\Eexact^{\mathrm{cvx}}(\gamma, q, L) \ge H_{\mathrm{cvx}}(s^*) \ge \min_{s \in [0, L]} H_{\mathrm{cvx}}(s)$, where $H_{\mathrm{cvx}}(s) = Q_{\mathrm{cvx}}(s) - \frac{1}{2}(s^2 - \|\zbar_{\mathrm{cvx}}(s)\|_2^2)$. Since $\bar{y}_{\mathrm{cvx}}'(t) = \sqrt{1 - \qt^2(L-t)^2} \ge 1 - \qt^2 L^2$ on $[0, L]$, we get $\bar{y}_{\mathrm{cvx}}(s) \ge s(1 - \qt^2 L^2)$ and $0 \le s^2 - \|\zbar_{\mathrm{cvx}}(s)\|_2^2 \le 2\qt^2 L^4$, yielding the global sandwich $Q_{\mathrm{cvx}}(s_{\mathrm{cvx}}) - \qt^2 L^4 \le \Eexact^{\mathrm{cvx}}(\gamma, q, L) \le Q_{\mathrm{cvx}}(s_{\mathrm{cvx}})$ on $(0, 1/\qt]$. Dividing by $f_0(L) = \frac{1}{2}(1 + \qt L^2)$ gives~\eqref{eq:L7-small-L}. On $(\frac{2}{1+q}, \gcvx(q))$, $P_{\mathrm{cvx}} < 0 \implies \beta_{\mathrm{cvx}} > 0$, so small $L > 0$ gives $\Phi^{\mathrm{CVX}}(\gamma, q) > (\gamma - 1)^2 = \max\{1 - \gamma q, \gamma - 1\}^2$; on $(1, \frac{2}{1+q}]$, Theorem~\ref{thm:L5}(3)(b) already gives $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) > (1 - \gamma q)^2$. Combined with Theorem~\ref{thm:L5}(2), this completes the proof.
\end{proof}

\section{Optimal Constant Stepsizes, Universal Speed Limits, and Regime-Split Identity}
\label{sec:L8}

We now derive the exact optimal constant stepsize for convex $q$-PL across all $q \in (0, 1)$, the universal $q \to 0^+$ speed limit for nonconvex $q$-PL (establishing a strict asymptotic gap below strong convexity and convex $q$-PL), the universal well-conditioned $\pi^2/4$ limit, and the exact regime-split / $L$-detachment identity for both classes.

\begin{theorem}[Optimal Stepsizes, Universal Speed Limits, and Regime-Split Identity]
\label{thm:L8}
Fix $q \in (0, 1)$, $\qt := \frac{q}{1-q}$, $\Lmax := 1/\qt$, $\alpha_q := \frac{2q}{1+q}$, and $f_0(L) := \frac{1}{2} + \frac{\qt}{2}L^2$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=3pt]
\item \emph{Exact global optimal constant stepsize for convex $q$-PL (all $q \in (0, 1)$).} Let $\alpha^* = \alpha^*(q) \in (0, \frac{\pi}{4})$ be the unique root of
\begin{equation}
\label{eq:L8-alpha-eq}
\frac{\pi}{4} - \alpha = \qt\tan\alpha,
\end{equation}
and set $\gamma_{\mathrm{CVX}}^*(q) := 1 + \frac{1-q}{2q}\cos(2\alpha^*) = 1 + \frac{\cos(2\alpha^*)}{2\qt}$, $\rho_{\mathrm{CVX}}^*(q) := \tan^2\alpha^*$, and $L^* := \frac{\cos\alpha^*}{\qt} \in (0, \Lmax)$.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
\item \emph{Global saddle-point optimality}: For every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$ (upper bound for every $\Hsp$ with $\dim\Hsp \ge 1$),
\[
\min_{\gamma \in (0, 2)} \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = \rho_{\mathrm{PL}}^{\mathrm{cvx}}\bigl(\gamma_{\mathrm{CVX}}^*(q), q; \Hsp\bigr) = \tan^2\alpha^*(q),
\]
with unique global minimizer $\gamma = \gamma_{\mathrm{CVX}}^*(q)$. Explicitly, a single $\gamma$-independent $f_* \in \FPLcvx(\R^2)$ satisfies $f_*((1-\gamma)e_1)/f_*(e_1) \ge \tan^2\alpha^* + \frac{\cos^2\alpha^*}{1 + \cos^2(\alpha^*)/\qt}(\gamma - \gamma_{\mathrm{CVX}}^*(q))^2$ for all $\gamma \in [1, 2)$, while at $\gamma = \gamma_{\mathrm{CVX}}^*(q)$ the test parameter $s_F(L) := (1 - \tan\alpha^*)L$ proves $f(x_1)/f(x_0) \le E_{\mathrm{arc}}(L, s_F(L))/f_0(L) \le \tan^2\alpha^*$ for every real Hilbert space $\Hsp$, every $f \in \FPLcvx(\Hsp)$, and every $L \in [0, \Lmax]$, where $E_{\mathrm{arc}}(L, s) := H_{\mathrm{cvx}}(s)$ is the convex arc energy of Section~\ref{sec:L7} for the given $L$ (with $\gamma = \gamma_{\mathrm{CVX}}^*(q)$).
\item \emph{Strict ordering and exact asymptotics}: For all $q \in (0, 1)$, $1 < \frac{2}{1+q} < \gamma_{\mathrm{CVX}}^*(q) < \gcvx(q) < 2 - q$. As $q \to 0^+$, $\rho_{\mathrm{CVX}}^*(q) = 1 - 4q + 12q^2 - \frac{124}{3}q^3 + O(q^4)$ ($c_{\mathrm{CVX}} = 4$) and $\gamma_{\mathrm{CVX}}^*(q) = 2 - 2q + \frac{10}{3}q^2 - 10q^3 + O(q^4)$. As $q = 1 - \varepsilon \to 1^-$, $\rho_{\mathrm{CVX}}^*(1-\varepsilon)/(\varepsilon/2)^2 = \frac{\pi^2}{4} + \frac{\pi^4}{96}\varepsilon^3 - \frac{\pi^6}{2560}\varepsilon^5 + O(\varepsilon^6)$.
\end{enumerate}

\item \emph{Universal nonconvex $q$-PL speed limit ($q \to 0^+$), cusp $8/3$ limit, and well-conditioned $\pi^2/4$ limit.} Let $u^* \in (\frac{14}{5}, \frac{29}{10})$ be the unique positive root of
\begin{equation}
\label{eq:L8-ustar}
\begin{aligned}
\phi(u) &:= \frac{u}{2} - \frac{3}{2u} - 2\arctan u + \frac{\pi}{2} = 0,\\
c_{\mathrm{NCVX}} &:= \frac{((u^*)^2 - 3)((u^*)^2 + 1)}{2(u^*)^2} \in \left(\frac{26741}{9800},\, \frac{509081}{168200}\right) \subset \left(\frac{8}{3},\, 4\right).
\end{aligned}
\end{equation}
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
\item \emph{Universal speed limit}: Uniformly over $\gamma \in (0, 2)$, $\rho_{\mathrm{PL}}(\gamma, q) \ge 1 - c_{\mathrm{NCVX}}\, q + o(q)$, attained at the fixed stepsize $\gamma^* := u^* - 1 \in (1, 2)$. Hence, for every (exact or $o(q)$-approximate) minimizer family $\gamma_{\mathrm{NCVX}}^*(q) \in (0, 2)$,
\begin{equation}
\label{eq:L8-speed-limit}
\lim_{q \to 0^+} \frac{1 - \inf_{\gamma \in (0, 2)} \rho_{\mathrm{PL}}(\gamma, q)}{q} = c_{\mathrm{NCVX}} < 4,
\qquad
\lim_{q \to 0^+} \gamma_{\mathrm{NCVX}}^*(q) = u^* - 1 < 2.
\end{equation}
\item \emph{Strongly-convex cusp degradation}: At $\gcusp(q) = \frac{2}{1+q}$, $\lim_{q \to 0^+} \frac{1 - \rho_{\mathrm{PL}}(\gcusp(q), q)}{q} = \frac{8}{3} < c_{\mathrm{NCVX}}$.
\item \emph{Universal well-conditioned $\pi^2/4$ limit}: As $q = 1 - \varepsilon \to 1^-$,
\[
\lim_{\varepsilon \to 0^+} \frac{\rho_{\mathrm{PL}}\bigl(\frac{2}{2-\varepsilon}, 1 - \varepsilon\bigr)}{(\varepsilon/2)^2}
= \lim_{\varepsilon \to 0^+} \frac{\rho_{\mathrm{PL}}^{\mathrm{cvx}}\bigl(\frac{2}{2-\varepsilon}, 1 - \varepsilon\bigr)}{(\varepsilon/2)^2}
= \frac{\pi^2}{4}.
\]
\end{enumerate}

\item \emph{Exact regime-split and $L$-detachment identity (all $q \in (0, 1)$, both convex and nonconvex).} Let $\zeta_d \in (0, \frac{\pi}{2})$ uniquely solve $\frac{\sin(2\zeta_d)}{2\zeta_d} = \frac{1-q}{1+q}$, and let $\theta_d \in (0, \frac{\pi}{2}\sqrt{\alpha_q})$ uniquely solve $\frac{\theta_d}{\sqrt{\alpha_q}} = \arctan\!\bigl(\frac{2\tan\theta_d}{\sqrt{\alpha_q}}\bigr)$ (so $\theta_d \equiv \phi_{\mathrm{sat}}(q)$ from~\eqref{eq:MAIN-gsat}). Define
\begin{equation}
\label{eq:L8-gsplit}
\gsplit^{\mathrm{CVX}}(q) := 1 + \frac{\sin^2\zeta_d}{2\qt} - \cos^2\zeta_d,
\qquad
\gsplit^{\mathrm{NCVX}}(q) := \sqrt{4 + \frac{2}{\qt} - \left(3 + \frac{2}{\qt}\right)\cos^2\theta_d} - 1 \equiv \gsat(q).
\end{equation}
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
\item \emph{Ordering and $q \to 0^+$ limit}: For all $q \in (0, 1)$, $1 < \gsplit^{\mathrm{CVX}}(q) < \frac{2}{1+q} < \gamma_{\mathrm{CVX}}^*(q) < \gcvx(q) < 2 - q$ and $1 < \gsplit^{\mathrm{NCVX}}(q) < \frac{2}{1+q} < \gncvx(q) < 2 - q$. At $L = \Lmax$, each class lies in strict Branch~B iff $\gamma \in (1, \gsplit(q))$, at the exact A/B interface iff $\gamma = \gsplit(q)$, and in strict Branch~A iff $\gamma \in (\gsplit(q), 2 - q)$. Moreover, as $q \to 0^+$, $\theta_d(q)/\sqrt{\alpha_q} \to v_s$ (the unique root of $\tan v = 2v$ in $(0, \frac{\pi}{2})$) and $\lim_{q \to 0^+} \gsplit^{\mathrm{NCVX}}(q) = \sqrt{1 + 4 v_s^2} - 1 = \sec(v_s) - 1$.
\item \emph{Global $C^1$ regularity and identity $\gdetach(q) \equiv \gsplit(q)$}: For both classes and every $\gamma \in (1, 2 - q)$, $R(\gamma, q, \cdot) \in C^1((0, \Lmax])$ with exact left-hand boundary derivative
\begin{equation}
\label{eq:L8-bdy-deriv}
\partial_L^- R(\gamma, q, \Lmax) = \begin{cases}
2 q^3 D(\varrho_d - R_d) > 0, & \gamma \in (1, \gsplit(q)),\\
0, & \gamma = \gsplit(q),\\
-2 q\,\chi(s^*)\bigl(\frac{\qt}{\kappa(s^*)} + q\,\chi(s^*)\bigr) < 0, & \gamma \in (\gsplit(q), 2 - q),
\end{cases}
\end{equation}
where $\varrho_d := \qt(\Lmax - u_d)$ and $D := R_d + \Lmax - u_d$ in Branch~B. Thus $\gdetach(q) \equiv \gsplit(q)$ identically, and every global maximizer $L^*$ detaches strictly ($L^* < \Lmax$) for all $\gamma \in (\gsplit(q), 2 - q)$.
\item \emph{Strict Branch-B monotonicity}: For both classes, $\partial_L R(\gamma, q, L) > 0$ strictly at every interior Branch-B point $L \in (0, \Lmax)$ (and at $\Lmax^-$ for $\gamma < \gsplit(q)$).
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1): Exact optimal constant stepsize for convex $q$-PL.}
\emph{Uniqueness and ordering.} Since $g(\alpha) := \frac{\pi}{4} - \alpha - \qt\tan\alpha$ satisfies $g'(\alpha) = -1 - \qt\sec^2\alpha < 0$, $g(0) = \frac{\pi}{4} > 0$, and $g(\frac{\pi}{4}) = -\qt < 0$,~\eqref{eq:L8-alpha-eq} has a unique root $\alpha^* \in (0, \frac{\pi}{4})$. Put $t := \tan\alpha^* \in (0, 1)$ and $\delta := \frac{\pi}{4} - \alpha^* \in (0, \frac{\pi}{4})$. Rewriting~\eqref{eq:L8-alpha-eq} as $2\qt = 2\delta\frac{1+\tan\delta}{1-\tan\delta}$ gives $2\qt(1 - \sin(2\delta)) = 2\delta\cos(2\delta)$, whence $\gamma_{\mathrm{CVX}}^*(q) - \frac{2}{1+q} = \frac{\cos(2\delta)(\tan(2\delta) - 2\delta)}{2\qt(1+2\qt)} > 0$. Also $\frac{\gamma_{\mathrm{CVX}}^*(q) - 1}{t} = \frac{\sin(2\delta)}{2\delta} < 1$, while $(1 + \qt)t = t + \frac{\pi}{4} - \alpha^* < 1$ gives $t < 1 - q$, proving $1 < \frac{2}{1+q} < \gamma_{\mathrm{CVX}}^*(q) < 1 + t < 2 - q$.

\emph{Global saddle-point lower bound.} Specialize the convex obstacle curve~\eqref{eq:L7-xbar}--\eqref{eq:L7-ybar} to $L = L^* = \frac{\cos\alpha^*}{\qt} \in (0, \Lmax)$ (so $\alpha_{L^*} = \frac{\pi}{2} - \alpha^*$) and define $K_* := \conv(\zbar_{\mathrm{cvx}}([0, L^*]))$, $\psi_*(v) := \frac{\qt}{2}(L^*)^2 + v_1 + \iota_{K_*}(v)$, and its Moreau envelope $f_*(x) := \inf_{v \in K_*}\{\psi_*(v) + \frac{1}{2}\|x - v\|_2^2\}$. Exactly as in Theorem~\ref{thm:L7}(3) (here $u_0 = L^*$, so $t_+ \equiv 0$), $\psi_* \ge 0$ vanishes at $p_{\mathrm{end}} = \zbar_{\mathrm{cvx}}(L^*)$ and satisfies $\|g\|_2^2 \ge 2\qt\psi_*(v)$ across all five strata of $K_*$, giving $f_* \in \FPLcvx(\R^2)$ with $f_*(e_1) = f_0(L^*) = \frac{1}{2}(1 + \frac{\cos^2\alpha^*}{\qt})$ and $\nabla f_*(e_1) = e_1$. At $s_* := L^* - \frac{\sin\alpha^*}{\qt}$ (where $\theta_{\mathrm{cvx}}(s_*) = \alpha^*$), $v_* := \zbar_{\mathrm{cvx}}(s_*)$ satisfies $v_{*,1} = -\frac{\cos(2\alpha^*)}{2\qt} = -(\gamma_* - 1)$ ($\gamma_* := \gamma_{\mathrm{CVX}}^*(q)$) and $v_{*,2} = \frac{\pi/4 - \alpha^*}{\qt} = t$, giving $\nabla Q_{\gamma_*}(v_*) = (1, t) = \sec\alpha^* N_*$ and $Q_{\gamma_*}(v_*) = t^2 f_*(e_1)$ for $Q_\gamma(v) := \frac{\qt}{2}(L^*)^2 + v_1 + \frac{1}{2}\|v - (1-\gamma)e_1\|_2^2$. Writing any $v \in K_*$ as $v - v_* = \tau T_* + \sigma N_*$ ($\sigma \ge 0$) yields
\[
Q_\gamma(v) = Q_{\gamma_*}(v_*) + \frac{1}{2}\bigl(\tau - (\gamma - \gamma_*)\sin\alpha^*\bigr)^2 + \frac{1}{2}(\gamma - \gamma_*)^2\cos^2\alpha^* + \frac{1}{2}\sigma^2 + \sigma\cos\alpha^*\bigl(\sec^2\alpha^* + \gamma - \gamma_*\bigr).
\]
For every $\gamma \in [1, 2)$, $\sec^2\alpha^* + \gamma - \gamma_* > 1 + 1 - 2 = 0$, so taking $\min_{v \in K_*}$ and dividing by $f_*(e_1)$ gives $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) \ge t^2 + \frac{\cos^2\alpha^*}{1 + \cos^2(\alpha^*)/\qt}(\gamma - \gamma_*)^2$. For $\gamma \in (0, 1]$, the $1$D quadratic $\frac{q}{2}x_1^2$ gives $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) \ge (1-\gamma q)^2 \ge (1-q)^2 > t^2$. Hence $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) \ge t^2$ for all $\gamma \in (0, 2)$ with strict inequality for $\gamma \neq \gamma_*$.

\emph{Global Hilbert-space upper bound at $\gamma = \gamma_*$.} For $L = 0$, $f(x_1)/f(x_0) \le (\gamma_* - 1)^2 < t^2$. For $L \in (0, \Lmax]$, write $\qt L = \sin u$ ($u = \alpha_L \in (0, \frac{\pi}{2}]$) and test $s_F(L) := (1 - t)L \in (0, L)$ (where $\theta := \theta_{\mathrm{cvx}}(s_F) = \arcsin(t\sin u) \in (0, u)$). Put $X(u) := \bar{x}_{\mathrm{cvx}}(s_F) + \gamma_* - 1 = \frac{1 - t^2}{2\qt}(\frac{1}{1+t^2} - \sin^2 u) = \frac{\cos^2 u - t^2\cos^2\theta}{2\qt(1+t^2)}$ and $Y(u) := \bar{y}_{\mathrm{cvx}}(s_F)$. In $D(u) := E_{\mathrm{arc}}(L, s_F) - t^2 f_0(L) = \frac{1}{2}(X(u)^2 + Y(u)^2 - t^2)$, the potential terms cancel identically, $D(u_*) = 0$ at $u_* := \frac{\pi}{2} - \alpha^*$, and
\[
D'(u) = \frac{\cos u(\cos u - t\cos\theta)}{\qt} W(u),
\qquad
2\qt W(u) := (u - \theta) + \frac{2t^2}{1+t^2}\sin u\cos u - \frac{2}{1+t^2}\sin\theta\cos\theta.
\]
Here $W(0) = 0$ and $2\qt W'(u) = \frac{A_0\cos\theta + B_0}{(1+t^2)\cos\theta}$ with $A_0 := p + 4q_0 > 0$, $B_0 := -\sqrt{q_0}(3p + 4q_0) < 0$, $p := 1 - t^2 > 0$, $q_0 := t^2\cos^2 u > 0$, and $\cos^2\theta = p + q_0$. By the exact cubic identity $A_0^2\cos^2\theta - B_0^2 \equiv p^3 = (1 - t^2)^3 > 0$, $W'(u) > 0$ on $(0, \frac{\pi}{2})$, so $W(u) > 0$ on $(0, \frac{\pi}{2}]$. Since $\cos u - t\cos\theta$ changes sign from $+$ to $-$ uniquely at $u_*$, $D(u) \le D(u_*) = 0$, proving $E_{\mathrm{arc}}(L, s_F) \le t^2 f_0(L)$. Moreover, $W(u) > 0$ substituted into $2\qt\chi_{\mathrm{cvx}}(s_F) = 2\qt(X(u)\cos\theta + Y(u)\sin\theta)$ yields $2\qt\chi_{\mathrm{cvx}}(s_F) > \frac{1-t^2}{1+t^2}\cos u(\cos u\cos\theta + t\sin^2 u) \ge 0$, so $\chi_{\mathrm{cvx}} > 0$ on $(0, s_F]$ by the single-root structure of $\chi_{\mathrm{cvx}}$. Applying Proposition~\ref{app:prop:cvx-reach} (the reachability bound of Theorem~\ref{thm:L7}(2) at a general test parameter) with $s_1 = s_F$ (where $\frac{d}{du}\|p(u) - x_1\|_2^2 = 2(s_F - u)\kappa_{\mathrm{cvx}}(u)\chi_{\mathrm{cvx}}(u) > 0$ on $(0, s_F)$ uniquely maximizes $\|p - x_1\|_2$ over $S^{\mathrm{cvx}}(s_F)$ at $\zbar_{\mathrm{cvx}}(s_F)$) gives $\|w(s_F) - x_1\|_2 \le \|\zbar_{\mathrm{cvx}}(s_F) - x_1\|_2$, hence $f(x_1)/f(x_0) \le E_{\mathrm{arc}}(L, s_F)/f_0(L) \le t^2$. Finally, $(\gamma_* - 1)^2 < t^2 = \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma_*, q)$ combined with Theorem~\ref{thm:L5}(2) forces $\gamma_* < \gcvx(q)$. The computations for $D$, $W$ and $\chi_{\mathrm{cvx}}(s_F)$ are written out in Appendix~\ref{app:L8-cvx-upper}.

\emph{Asymptotics.} As $q \to 0^+$, solving $(1-q)\delta(1+\tan\delta) - q(1-\tan\delta) = 0$ by the Analytic IFT gives $\delta(q) = q - q^2 + 3q^3 - \frac{29}{3}q^4 + O(q^5)$, whence $\tan\alpha^* = 1 - 2q + 4q^2 - \frac{38}{3}q^3 + O(q^4)$, $\rho_{\mathrm{CVX}}^*(q) = 1 - 4q + 12q^2 - \frac{124}{3}q^3 + O(q^4)$, and $\gamma_{\mathrm{CVX}}^*(q) = 2 - 2q + \frac{10}{3}q^2 - 10q^3 + O(q^4)$. As $q = 1 - \varepsilon \to 1^-$, iterating $\tan\alpha^* = \frac{\pi}{4}\varepsilon + \varepsilon(\tan\alpha^* - \alpha^*)$ yields $\tan\alpha^* = \frac{\pi}{4}\varepsilon + \frac{\pi^3}{192}\varepsilon^4 - \frac{\pi^5}{5120}\varepsilon^6 + O(\varepsilon^7)$ and $\frac{4\tan^2\alpha^*}{\varepsilon^2} = \frac{\pi^2}{4} + \frac{\pi^4}{96}\varepsilon^3 - \frac{\pi^6}{2560}\varepsilon^5 + O(\varepsilon^6)$.

\medskip
\textbf{Part~(2): Nonconvex $q \to 0^+$ speed limit, cusp $8/3$ limit, and $\pi^2/4$ limit.}
\emph{Unique root $u^*$ and rational bracket.} On $(0, \infty)$, $\phi'(u) = \frac{u^4 + 3}{2u^2(1+u^2)} > 0$, $\phi(0^+) = -\infty$, and $\phi(+\infty) = +\infty$, giving a unique root $u^* > 0$. Using alternating Taylor bounds on $\arctan(1/u)$ and $\frac{31415}{10000} < \pi < \frac{22}{7}$, exact rational evaluation gives $\phi(\frac{14}{5}) < -\frac{4078793}{201684000} < 0 < \frac{242261}{10243380} < \phi(\frac{29}{10})$, so $u^* \in (\frac{14}{5}, \frac{29}{10})$ and monotonicity of $a \mapsto \frac{a - 2 - 3/a}{2}$ gives~\eqref{eq:L8-ustar}.

\emph{Uniform $q \to 0^+$ involute limit.} Fix $\lambda_{\min} \in (0, 1)$, $S > 0$, $\lambda \in [\lambda_{\min}, 1]$, $\varkappa := \sqrt{1 - \lambda^2}/\lambda$, and $L(q) := \lambda/\qt$. As $q \to 0^+$, $\Rbar_q(s) = 2\sqrt{1 + \lambda s - \frac{\qt}{2}s^2} \to R_0(s) := 2\sqrt{1 + \lambda s}$ and $\abar_q'(s) = \frac{\sqrt{P_q(s)}}{2(1 + \lambda s - \frac{\qt}{2}s^2)}$ where $P_q(s) = P_0(s) + \qt s(2\lambda - (\frac{1}{2}+\qt)s)$ and $P_0(s) := 1 - \lambda^2 + \lambda s \ge \lambda s$. Setting $v(s) := \sqrt{\varkappa^2 + s/\lambda}$ and $\operatorname{inv}(x) := x - \arctan x$, substituting $r = \lambda(v^2 - \varkappa^2)$ gives $\alpha_0(s) := \int_0^s \frac{\sqrt{P_0(r)}}{2(1+\lambda r)}\,dr = \operatorname{inv}(v(s)) - \operatorname{inv}(\varkappa)$. Since $|\sqrt{P_q(r)} - \sqrt{P_0(r)}| = O(\qt\sqrt{r})$, $\Rbar_q, \abar_q, \zbar_q, \Theta_q, T_q, N_q$ converge uniformly at rate $O(q)$ on $[\lambda_{\min}, 1] \times [0, S]$ (including $\lambda = 1, s = 0$) to the limiting involute with $\Theta_0 = \Upsilon(v) - \frac{\pi}{2}$ ($\Upsilon(v) := v - \operatorname{inv}(\varkappa)$), $H_0'(s) = \lambda - (1+\gamma)\cos\Upsilon(v)$, and $\chi_0(s) = (1+\gamma)\sin\Upsilon(v) - 2\lambda v$. At the unique root $s_0^*(\gamma, \lambda)$ of $H_0' = 0$, setting $u(\gamma, \varkappa) := \sqrt{(1+\gamma)^2(1+\varkappa^2) - 1}$ and $\Delta(\gamma, \varkappa) := \operatorname{inv}(u) - \operatorname{inv}(\varkappa)$ yields $v^* = u - \Delta$, $\chi_0(s_0^*) = \lambda(u - 2v^*)$, and
\[
\lim_{q \to 0^+} \frac{1 - H_q(s_0^*)/f_0(L(q))}{q} = \gamma(\gamma + 2)(1 + \varkappa^2) - 2\Delta(\gamma, \varkappa)^2 =: H_1(\gamma, \varkappa).
\]

\emph{Universal lower bound and stability.} At $\gamma^* := u^* - 1$, $\lambda^* := u^*/\sqrt{1 + (u^*)^2}$ ($\varkappa^* = 1/u^*$), $\phi(u^*) = 0$ yields $u(\gamma^*, \varkappa^*) = u^*$, $\Delta^* = \frac{1 + (u^*)^2}{2u^*}$, $v^* = \frac{(u^*)^2 - 1}{2u^*}$, $H_1(\gamma^*, \varkappa^*) = c_{\mathrm{NCVX}}$, $\chi_0(s_0^*) = (1 + (u^*)^2)^{-1/2} > 0$, and the exact horizontal alignment $z_{0, 1}(s_0^*) + \gamma^* - 1 = 0$. For small $q > 0$, $L_*(q) := \lambda^*/\qt$ lies strictly in Branch~A with $|u_0(q) - s_0^*| = O(q)$. Expanding the Moreau objective $Q_{\gamma, q}(v)$ of the single $\gamma$-independent Theorem~\ref{thm:L4} extremizer $f_q^* := f_{q, L_*(q), u_0(q)} \in \FPL(\R^2)$ around $z_0 = \zbar_q(u_0(q))$ ($v - z_0 = \tau T_0 + \sigma N_0$, $\sigma \ge 0$) gives
\[
Q_{\gamma, q}(v) \ge \Eexact(\gamma^*, q, L_*) + (\gamma - \gamma^*)(z_{0,1} + \gamma^* - 1) + \Bigl(\frac{1}{2} - T_{0,1}^2\Bigr)(\gamma - \gamma^*)^2 + \sigma\bigl(c_\sigma + (\gamma - \gamma^*)N_{0,1}\bigr),
\]
where $\lim_{q \to 0^+}(c_\sigma + (1 - \gamma^*)N_{0,1}) = \frac{5 - (u^* - 2)^2}{2\sqrt{1+(u^*)^2}} > 0.65$ and $\lim_{q \to 0^+}(\frac{1}{2} - T_{0,1}^2) = \frac{(u^*)^2 - 1}{2((u^*)^2 + 1)} > \frac{1}{4}$. Dividing by $f_0(L_*(q)) = \frac{(\lambda^*)^2}{2q} + O(1)$ gives uniformly over $\gamma \in [1, 2)$:
\[
\frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le c_{\mathrm{NCVX}} - \frac{1}{2(\lambda^*)^2}(\gamma - \gamma^*)^2 + O(q),
\]
while on $(0, 1]$ the $1$D quadratic $\frac{q}{2}x_1^2$ gives $\frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le 2 < c_{\mathrm{NCVX}}$. Thus
\[
\limsup_{q \to 0^+} \sup_{\gamma \in (0, 2)} \frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le c_{\mathrm{NCVX}}.
\]

\emph{Matching achievability at $\gamma^* = u^* - 1$.} Note first the \emph{Universal Test-Point Bound}: whenever $s \in (0, s_{\mathrm{cut}}(L)]$ satisfies $\chi_q(s) > 0$, Theorem~\ref{thm:L2}(3) gives $s \le u_{\max}$ and hence $\Eexact(\gamma, q, L) \le H_q(s)$ in both branches. For $q \in (0, 0.01]$ and $\lambda = \qt L \in [0, 1/5]$,~\eqref{eq:5line-ncvx} yields
\begin{equation}
\label{eq:L8-L5-slope}
f_0(L) - \Eexact(\gamma, q, L) \ge \frac{\gamma(2 - \gamma)}{2} + \frac{\gamma^2 q}{(1+q)\gamma + 1 - q}\qt L^2,
\end{equation}
so $\frac{1 - R(\gamma^*, q, L)}{q} \ge \frac{\gamma^*(2 - \gamma^*)}{q + \lambda^2} > 3.8 > c_{\mathrm{NCVX}}$. On $\lambda \in [1/5, 1]$ ($\varkappa \in [0, \sqrt{24}]$), putting $a := (u^*)^2 \in (4, 9)$ and $t_\varkappa := \varkappa^2$, exact positive-coefficient polynomial identities give $G_{\mathrm{reg1}}(\varkappa) := u(\gamma^*, \varkappa) - 2v^* > \frac{1}{10}$ (as $(a(1+t_\varkappa)-2)^2 - 4t_\varkappa(a(1+t_\varkappa)-1) \equiv (a-2)^2 + (2a(a-4)+4)t_\varkappa + a(a-4)t_\varkappa^2 > 0$) and $\partial_{\varkappa} H_1(\gamma^*, \varkappa) = \frac{2\varkappa(u - \varkappa)}{1+\varkappa^2}M(\varkappa)$ with $M'(\varkappa) > 0$ (via $(3t_\varkappa+1)^2(a(t_\varkappa+1)-1) - t_\varkappa(at_\varkappa+a-2)^2 > 0$) and $M(1/u^*) = -2\phi(u^*) = 0$. Hence $H_1(\gamma^*, \varkappa) \ge H_1(\gamma^*, 1/u^*) = c_{\mathrm{NCVX}}$ for all $\varkappa \ge 0$. Uniform $O(q)$ convergence ensures $s_0^*(\gamma^*, \lambda) < s_{\mathrm{cut}}(L)$ and $\chi_q(s_0^*) > 0$ on $\lambda \in [1/5, 1]$, so the Universal Test-Point Bound gives $\frac{1 - R(\gamma^*, q, L)}{q} \ge H_1(\gamma^*, \varkappa) + O(q) \ge c_{\mathrm{NCVX}} + O(q)$. Combining both regions proves~\eqref{eq:L8-speed-limit}. The uniformity in $L$ is made explicit in Appendix~\ref{app:L8-q0}: Lemma~\ref{app:lem:unif} gives the uniform convergence with explicit constants, and Proposition~\ref{app:prop:q0-ach} gives $\frac{1 - R(\gamma^*, q, L)}{q} \ge c_{\mathrm{NCVX}} - O(q)$ with an error independent of $L$; Proposition~\ref{app:prop:q0-all} and Lemma~\ref{app:lem:persist} prove the preceding paragraph.

\emph{Cusp $8/3$ limit.} At $\gcusp(q) = \frac{2}{1+q}$,~\eqref{eq:L8-L5-slope} gives $f_0(L) - \Eexact(\gcusp, q, L) \ge \frac{2q}{(1+q)^2} + \frac{4q}{(1+q)^2(3-q)}\,\qt L^2$; dividing by $q f_0(L) = \frac{q}{2}(1 + \qt L^2)$, the resulting lower bound is decreasing in $\qt L^2 \in [0, 1/\qt]$, so its value at $\qt L^2 = 1/\qt$ gives $\frac{1 - R(\gcusp, q, L)}{q} \ge \frac{4(2-q)}{(1+q)(3-q)} \ge \frac{8}{(1+q)^2(3-q)} \to \frac{8}{3}$ uniformly in $L$. Conversely, for any fixed $\varkappa > 0$, $\limsup_{q \to 0^+} \frac{1 - \rho_{\mathrm{PL}}(\gcusp, q)}{q} \le H_1(2, \varkappa) = \frac{8}{3} + \frac{8}{81}\varkappa^{-2} + O(\varkappa^{-4}) \to \frac{8}{3}$ as $\varkappa \to +\infty$. Both bounds are proved in Appendix~\ref{app:q0-cusp}.

\emph{Well-conditioned $\pi^2/4$ limit ($q = 1 - \varepsilon \to 1^-$, $\gamma_c = \frac{2}{2-\varepsilon}$).} Part~(1) already yields $\liminf_{\varepsilon \to 0^+} \rho_{\mathrm{PL}}(\gamma_c, 1-\varepsilon)/(\varepsilon/2)^2 \ge \liminf \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma_c, 1-\varepsilon)/(\varepsilon/2)^2 \ge \lim \rho_{\mathrm{CVX}}^*(1-\varepsilon)/(\varepsilon/2)^2 = \frac{\pi^2}{4}$. For the matching nonconvex upper bound, write $\lambda := \qt L \in (0, 1]$ and $\phi_0 := \arcsin(c L) \in (0, \frac{\pi}{2}]$, so $1 - \lambda^2 = A\cos^2\phi_0$. With $G(\phi) := \alpha_q^{-1/2}\phi - \arctan(\sqrt{\alpha_q}\tan\phi)$ from the proof of Theorem~\ref{thm:L2}(1), we have $\abar(L) = G(\phi_0)$ and $G'(\phi) = \frac{1 - \alpha_q}{\sqrt{\alpha_q}(1 - (1 - \alpha_q)\sin^2\phi)}\cos^2\phi = \frac{\varepsilon}{2}\cos^2\phi(1 + O(\varepsilon))$ uniformly on $[0, \frac{\pi}{2}]$, giving $\abar(L) = \frac{\varepsilon}{4}(\phi_0 + \sin\phi_0\cos\phi_0)(1 + O(\varepsilon))$ and $L - s_{\mathrm{cut}}(L) = O(\varepsilon^2)$. Testing $s_{\mathrm{test}}(L) := s_{\mathrm{cut}}(L)$ when $\lambda^2 < \alpha_q$ and $s_{\mathrm{test}}(L) := s_{\mathrm{cut}}(L) - \varepsilon^{7/4}$ when $\lambda^2 \ge \alpha_q$ satisfies $s_{\mathrm{test}}(L) \in (0, s_{\mathrm{cut}}(L)]$, $\chi(s_{\mathrm{test}}(L)) > 0$, and $L - s_{\mathrm{test}}(L) \le 2\varepsilon^{7/4}$ uniformly for $\varepsilon \in (0, 10^{-3}]$; the Universal Test-Point Bound (Lemma~\ref{app:lem:test}) yields
\[
\frac{R(\gamma_c, 1 - \varepsilon, L)}{(\varepsilon/2)^2} \le \frac{H(s_{\mathrm{test}}(L))}{f_0(L)(\varepsilon/2)^2} \le \Psi(\phi_0) + 19\sqrt{\varepsilon},
\qquad
\Psi(\phi) := \cos^4\phi + (\phi + \sin\phi\cos\phi)^2.
\]
Since $\Psi'(\phi) = 4\phi\cos^2\phi \ge 0$ on $[0, \frac{\pi}{2}]$, $\Psi(\phi_0) \le \Psi(\frac{\pi}{2}) = \frac{\pi^2}{4}$, proving that both limits equal $\frac{\pi^2}{4}$. The complete derivation with explicit constants, $R(\gamma_c, 1-\varepsilon, L)/(\varepsilon/2)^2 \le \frac{\pi^2}{4} + 20\sqrt{\varepsilon}$ for all $L \in [0, 1/\qt]$ and $\varepsilon \in (0, 10^{-3}]$, is given in Appendix~\ref{app:L8-q1} (Proposition~\ref{app:prop:q1-upper}).

\medskip
\textbf{Part~(3): Exact regime-split and $L$-detachment identity.}
\emph{Split thresholds and $q \to 0^+$ limit.} At any detachment point $u_d \in (0, s_{\mathrm{cut}}(L))$, $\bar{y}(u_d) = R_d T_2(u_d)$ gives $R_d - \qt(L - u_d) = \Phi_{\mathrm{split}}(u_d)/T_2(u_d)$ where $\Phi_{\mathrm{split}}(u) := \bar{y}(u) - \qt(L - u)T_2(u)$. At $L = \Lmax$:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item \emph{Convex}: Putting $\zeta := \frac{\pi}{2} - \theta_{\mathrm{cvx}}(u) \in (0, \frac{\pi}{2})$ gives $\Phi_{\mathrm{split}}^{\mathrm{CVX}}(u) = \frac{\zeta}{2\qt}(1 - (2\qt+1)\frac{\sin(2\zeta)}{2\zeta})$, which has a unique root $\zeta_d \in (0, \frac{\pi}{2})$, yielding $\gsplit^{\mathrm{CVX}}(q) = 1 + \frac{\sin^2\zeta_d}{2\qt} - \cos^2\zeta_d = 1 + \cos\zeta_d\frac{\sin\zeta_d - \zeta_d\cos\zeta_d}{\zeta_d - \sin\zeta_d\cos\zeta_d} > 1$ and $\frac{2}{1+q} - \gsplit^{\mathrm{CVX}}(q) = \frac{\cos^2\zeta_d(\zeta_d^2 - \sin^2\zeta_d)}{\zeta_d(\zeta_d - \sin\zeta_d\cos\zeta_d)} > 0$.
\item \emph{Nonconvex}: Putting $s_q := \sqrt{\alpha_q} = 1/\wq$ and $\vartheta := \arccos(\qt(\Lmax - u)) \in (0, \frac{\pi}{2}s_q)$ gives $\Phi_{\mathrm{split}}^{\mathrm{NCVX}}(u) = \cos\vartheta\cos(\vartheta/s_q)(\tan(\vartheta/s_q) - \frac{2\tan\vartheta}{s_q})$, uniquely vanishing at $\theta_d \equiv \phi_{\mathrm{sat}}(q)$ with $(1 + \gsplit^{\mathrm{NCVX}}(q))^2 = \cos^2\theta_d + \frac{4}{\alpha_q}\sin^2\theta_d = 4 + \frac{2}{\qt} - (3 + \frac{2}{\qt})\cos^2\theta_d$, so $\gsplit^{\mathrm{NCVX}}(q) \equiv \gsat(q) \in (1, \frac{2}{1+q})$ by Theorem~\ref{thm:MAIN-dichotomy}(3). To pass to $q \to 0^+$, set $v_d(q) := \theta_d(q)/s_q \in (0, \frac{\pi}{2})$ and $F(v; s) := v - \arctan(\frac{2\tan(sv)}{s})$ ($F(v; 0) := v - \arctan(2v)$). On $(0, \frac{\pi}{2})$, $F'(v; 0) = \frac{4v^2 - 1}{1 + 4v^2}$ changes sign at $v = \frac{1}{2}$, giving a unique root $v_s \in (1, \frac{3}{2})$ of $\tan v = 2v$. For any small $\varepsilon > 0$, $F(v_s - \varepsilon; 0) < 0 < F(v_s + \varepsilon; 0)$ and uniform convergence $F(v_s \pm \varepsilon; s_q) \to F(v_s \pm \varepsilon; 0)$ force $v_d(q) \in (v_s - \varepsilon, v_s + \varepsilon)$ for small $q$, so $v_d(q) \to v_s$ and $(1 + \gsplit^{\mathrm{NCVX}}(q))^2 = \cos^2(s_q v_d) + 4v_d^2(\frac{\sin(s_q v_d)}{s_q v_d})^2 \to 1 + 4v_s^2 = \sec^2 v_s$, giving $\gsplit^{\mathrm{NCVX}}(0^+) = \sqrt{1 + 4v_s^2} - 1 = \sec(v_s) - 1$.
\end{itemize}
Monotonicity of $\chi_\gamma(u) = \chi_{\gsplit}(u) + (\gamma - \gsplit)N_1(u)$ yields the stated trichotomy at $L = \Lmax$.

\emph{Global $C^1$ regularity, boundary derivative, and strict Branch-B monotonicity.} For the convex curve, $\partial_L \zbar_{\mathrm{cvx}}(s; L) = T_{\mathrm{cvx}}(0) - T_{\mathrm{cvx}}(s)$ extends continuously to $L = \Lmax$ with $1 + \langle T_{\mathrm{cvx}}, \partial_L \zbar_{\mathrm{cvx}} \rangle = \cos(\alpha_L - \theta_{\mathrm{cvx}}(s))$ and $\langle N_{\mathrm{cvx}}, \partial_L \zbar_{\mathrm{cvx}} \rangle = -\sin(\alpha_L - \theta_{\mathrm{cvx}}(s))$, giving at $L = \Lmax$ (with $\varrho := \qt(\Lmax - s)$) $1 + \langle T_{\mathrm{cvx}}, \partial_L^- \zbar_{\mathrm{cvx}} \rangle = \varrho$ and $\langle N_{\mathrm{cvx}}, \partial_L^- \zbar_{\mathrm{cvx}} \rangle = -\cos\theta_{\mathrm{cvx}}(s) = -\qt/\kappa_{\mathrm{cvx}}(s)$. In the nonconvex case, Proposition~\ref{prop:MAIN-sens} gives the identical boundary identities $1 + \langle T, \partial_L^- \zbar \rangle = \varrho$ and $\langle N, \partial_L^- \zbar \rangle = -\sqrt{\alpha_q}\sin\Delta\phi = -\qt/\kappa(s)$ (matching~\eqref{eq:MAIN-right-deriv} identically). On $(0, \Lmax)$, the interior Implicit Function Theorem and Envelope-Theorem argument of Theorem~\ref{thm:MAIN-env} Step~1 applies verbatim to both classes across strict Branch~A, strict Branch~B, and Branch-A/B interfaces, giving $R(\gamma, q, \cdot) \in C^1((0, \Lmax))$. As $L \to \Lmax^-$, joint continuity of $\xi$ on $\{0 \le s \le L \le \Lmax\}$ with $\xi(0; \Lmax) = -(\gamma - 1) < 0$ ensures $\chi_s = -\kappa\xi > 0$ uniformly near $s = 0^+$, ruling out any spurious root $u_d(L) \to 0^+$ and giving $u_0(L) \to u_0(\Lmax) \in (0, \Lmax)$ and $s^*(L) \to s^*(\Lmax)$ in both classes; passing to the limit $L \to \Lmax^-$ in $\partial_L R$ and applying the Mean Value Theorem yields $R(\gamma, q, \cdot) \in C^1((0, \Lmax])$ and~\eqref{eq:L8-bdy-deriv}, proving $\gdetach(q) \equiv \gsplit(q)$ and strict detachment $L^* < \Lmax$ for all $\gamma \in (\gsplit(q), 2 - q)$. Finally, at any interior Branch-B point $L \in (0, \Lmax)$ ($\lambda = \qt L \in (0, 1)$, $0 < \varrho = \qt(L - u_d) < \lambda$), $D \le \varrho/q$ yields $R_B'(L) \ge \frac{qD}{2f_0(L)^2}M_{\mathrm{ray}}(\lambda, \varrho)$, where in the convex case $M_{\mathrm{ray}}^{\mathrm{CVX}} = \frac{\sqrt{1-\lambda^2}}{\qt}[(\qt + \lambda^2)\sqrt{1-\varrho^2} - \lambda \varrho\sqrt{1-\lambda^2}] > 0$, and in the nonconvex case Theorem~\ref{thm:MAIN-dichotomy}(1) gives $R_B'(L) > 0$.
\end{proof}

\begin{remark}[Earlier Bounds for the Convex Class]
\label{rem:convex-prior}
Abbaszadehpeivasti, de~Klerk, and Zamani~\cite[Theorem~3]{Abbaszadeh2023} bound the one-step ratio of $1$-smooth functions whose curvature is bounded below by some $\mu \le 0$ and which satisfy the $q$-PL inequality on the sublevel set of the starting point. For $\mu = 0$ this class contains $\FPLcvx(\R^d)$, and their bound gives
\[
\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) \le
\begin{cases}
1 - \dfrac{2q\gamma(2-\gamma)}{2 - (1-q)\gamma}, & \gamma \in [1, \frac{3}{2}],\\[2.2ex]
\dfrac{(\gamma-1)^2}{(\gamma-1)^2 + q\gamma(2-\gamma)}, & \gamma \in (\frac{3}{2}, 2).
\end{cases}
\]
The bound of Kong, Jiang, and He~\cite[Theorem~3]{Kong2026} for the proximal gradient method, specialized to gradient descent, is the same on $[\frac{3}{2}, 2)$ and weaker on $[1, \frac{3}{2})$. The step size that minimizes the bound above is $\min\{\frac{2}{1+\sqrt{q}}, \frac{3}{2}\}$ \cite[Corollary~1]{Abbaszadeh2023}; the minimum is $\frac{1}{1+3q}$ for $q \le \frac{1}{9}$ and $\frac{(1-\sqrt{q})(1+3\sqrt{q})}{(1+\sqrt{q})^2}$ for $q \ge \frac{1}{9}$. Theorem~\ref{thm:L8}(1) gives the exact optimum $\tan^2\alpha^*(q)$, at the larger step $\gamma_{\mathrm{CVX}}^*(q) > \frac{2}{1+q}$. At $q = \frac{1}{2}$, for example, the step changes from $1.172$ to $1.361$ and the guarantee from $0.314$ to $0.162$. As $q \to 0^+$ the best value of the earlier bound is $1 - 3q + O(q^2)$, against $1 - 4q + O(q^2)$ for the exact optimum; as $q = 1 - \varepsilon \to 1^-$ it is $\frac{\varepsilon}{2} + O(\varepsilon^2)$, against $\frac{\pi^2}{16}\varepsilon^2 + O(\varepsilon^5)$.
\end{remark}

\subsection{Exact-Arithmetic Universal Constants and Additional Witnesses}

To complement the analytic proofs of Theorems~\ref{thm:L7} and~\ref{thm:L8}, two separately written exact-arithmetic extension verifiers---Verifier~A Extension (\texttt{code/certify\_exact\_ext.py}, pure \texttt{Fraction}, \texttt{isqrt}, \texttt{QInterval}, 7/7 checks passed) and Verifier~B Extension (\texttt{code/verify\_cross\_check\_ext.py}, 85-digit directed-rounding \texttt{Decimal} \texttt{DInterval}, 4/4 suites passed)---checked the transcribed algebraic identities, formal power series, universal constants (Table~\ref{tab:L8-constants}), and three additional rational $d = 2$ witnesses (Table~\ref{tab:ext-witnesses}). Every displayed bound is strictly outward-formatted (\texttt{floor} for lower bounds, \texttt{ceil} for upper bounds) verbatim from the verification logs.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\caption{Exact-arithmetic outward enclosures of the universal constants and optimal convex rates of Theorem~\ref{thm:L8}, taken verbatim from \texttt{logs/certify\_exact\_ext.log} (Verifier~A 14-digit outward \texttt{QInterval}, width $< 10^{-12}$) and \texttt{logs/verify\_cross\_check\_ext.log} (Verifier~B 20-digit outward 85-digit \texttt{DInterval}, width $\le 1.82 \times 10^{-55}$). Every Verifier~B interval sits strictly inside its Verifier~A counterpart; note $\gsplit^{\mathrm{NCVX}}(0^+) = \sqrt{1+4v_s^2}-1 = \sec v_s - 1$. Verifier~B additionally checks via global outward B\&B over $L \in (0, 1/\qt]$ that $\Phi^{\mathrm{CVX}}(\gamma_{\mathrm{CVX}}^*(1/2), 1/2) \in [0.16210944665005, 0.16210944671782]$ ($170$ boxes) and $\Phi^{\mathrm{CVX}}(\gamma_{\mathrm{CVX}}^*(1/4), 1/4) \in [0.41298741853714, 0.41298741862659]$ ($380$ boxes).}
\label{tab:L8-constants}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Constant & Defining Relation & Verifier~A (14-dp outward) & Verifier~B (20-dp outward) \\
\midrule
$u^*$ & $\frac{u}{2}-\frac{3}{2u}-2\arctan u+\frac{\pi}{2}=0$ & $[2.84398377618190, 2.84398377618191]$ & $[2.84398377618190547943, 2.84398377618190547944]$ \\
$\gamma_{\mathrm{NCVX}}^*(0^+)$ & $u^* - 1$ & $[1.84398377618190, 1.84398377618191]$ & $[1.84398377618190547943, 1.84398377618190547944]$ \\
$c_{\mathrm{NCVX}}$ & $\frac{((u^*)^2-3)((u^*)^2+1)}{2(u^*)^2}$ & $[2.85866750731596, 2.85866750731597]$ & $[2.85866750731596174244, 2.85866750731596174245]$ \\
$v_s$ & $\tan v_s = 2 v_s$, $v_s \in (0, \frac{\pi}{2})$ & $[1.16556118520721, 1.16556118520722]$ & $[1.16556118520721130683, 1.16556118520721130684]$ \\
$\gsplit^{\mathrm{NCVX}}(0^+)$ & $\sqrt{1 + 4v_s^2} - 1$ & $[1.53655898923059, 1.53655898923060]$ & $[1.53655898923059870377, 1.53655898923059870378]$ \\
\midrule
$\alpha^*(1/2)$ & $\frac{\pi}{4}-\alpha = \tan\alpha$ & $[0.38276998920933, 0.38276998920934]$ & $[0.38276998920933669979, 0.38276998920933669980]$ \\
$\gamma_{\mathrm{CVX}}^*(1/2)$ & $1 + \frac{1}{2}\cos(2\alpha^*(1/2))$ & $[1.36050414862614, 1.36050414862615]$ & $[1.36050414862614175944, 1.36050414862614175945]$ \\
$\rho_{\mathrm{CVX}}^*(1/2)$ & $\tan^2\alpha^*(1/2)$ & $[0.16210944665005, 0.16210944665006]$ & $[0.16210944665005234397, 0.16210944665005234398]$ \\
$L^*(1/2)$ & $\cos\alpha^*(1/2)$ & $[0.92763362844721, 0.92763362844722]$ & (certified inside B\&B saddle seed) \\
\midrule
$\alpha^*(1/4)$ & $\frac{\pi}{4}-\alpha = \frac{1}{3}\tan\alpha$ & $[0.57118450615643, 0.57118450615644]$ & $[0.57118450615643303141, 0.57118450615643303142]$ \\
$\gamma_{\mathrm{CVX}}^*(1/4)$ & $1 + \frac{3}{2}\cos(2\alpha^*(1/4))$ & $[1.62316115532428, 1.62316115532429]$ & $[1.62316115532428891852, 1.62316115532428891853]$ \\
$\rho_{\mathrm{CVX}}^*(1/4)$ & $\tan^2\alpha^*(1/4)$ & $[0.41298741853714, 0.41298741853715]$ & $[0.41298741853714059598, 0.41298741853714059599]$ \\
$L^*(1/4)$ & $3\cos\alpha^*(1/4)$ & $[2.52378356163377, 2.52378356163378]$ & (certified inside B\&B saddle seed) \\
\midrule
$\pi^2/4$ & Limit multiplier ($q \to 1^-$) & $[2.46740110027233, 2.46740110027234]$ & ($\pi$ width $\le 1.28\times 10^{-82}$ in Suite~0) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Three additional exact-arithmetic rational $d = 2$ witnesses for Theorems~\ref{thm:L7} and~\ref{thm:L8} (\texttt{logs/certify\_exact\_ext.log} and \texttt{logs/verify\_cross\_check\_ext.log}). Verifier~A checks the two convex witnesses via exact \texttt{Fraction} Moreau polylines ($M = 4096$) with Fenchel-dual lower bounds (10-digit \texttt{floor}); Verifier~B checks finite-vertex convex polygons ($N = 701$ via Theorem~\ref{thm:L6-cvx-poly} and $N = 162$ via a 6-stratum \texttt{ArcPlusRay} Theorem~\ref{thm:L7}(3) KKT certificate, 14-digit outward enclosures). Both verifiers check the $q = 1/4$ nonconvex-versus-convex separation witness via Theorem~\ref{thm:L6-ncvx-poly}.}
\label{tab:ext-witnesses}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}p{0.15\textwidth}p{0.08\textwidth}p{0.16\textwidth}p{0.16\textwidth}p{0.14\textwidth}p{0.30\textwidth}@{}}
\toprule
Regime \& Role & $(q, \gamma)$ & Baseline & Sign Certificate & Verifier~A Bound & Verifier~B Outward Interval \\
\midrule
Near $\gcvx$, CVX & $(1/2,\allowbreak \frac{2827}{2000})$ & $(\frac{827}{2000})^2 = 0.17098225$ & $P_{\mathrm{cvx}} = -\frac{8071}{8000000} < 0$ & $\ge 0.1710020212$ ($M{=}4096$) & $[0.17099166836012, 0.17099166836013]$ ($N{=}701$) \\
Branch~B \texttt{ArcPlusRay} CVX & $(1/2,\allowbreak \frac{28}{25})$ & $1$D $0.1936$; \texttt{PureArc} ref.\ $0.2016991^*$ & $\gamma < \gsplit^{\mathrm{CVX}}(1/2)$ & $\ge 0.2024465431$ ($M{=}4096$) & $[0.20215936919291, 0.20215936919292]$ ($N{=}162$) \\
NCVX-vs-CVX gap ($q = 1/4$) & $(1/4,\allowbreak \frac{167}{100})$ & $\rho_{\mathrm{PL}}^{\mathrm{cvx}} = (\frac{67}{100})^2 = 0.4489$ & $P_{\mathrm{cvx}} = \frac{1289}{40000} > 0$, $P_{\mathrm{ncvx}} = -\frac{811}{8000} < 0$ & $\ge 0.4741938742$ ($N{=}142$) & $[0.47463117685996, 0.47463117685997]$ ($N{=}155$) \\
\bottomrule
\end{tabular}%
}
\par\smallskip\raggedright
\scriptsize $^*$Double-precision reference upper bound for the \texttt{PureArc} branch at $(1/2, 28/25)$ (for comparison only; not computed by the exact-arithmetic scripts).
\end{table}

\section{Verification Scope and Future Directions}
\label{sec:scope}

\subsection{Scope of the Machine Verification}\label{sec:verification-scope}
Every theorem in this paper is proved analytically in Sections~\ref{sec:L1}--\ref{sec:L8} and Appendices~\ref{app:L6-poly}--\ref{app:L8-q1}. The companion repository (\url{https://github.com/nut109/pl-large-step-gd-exact-rate}) contains ten exact-arithmetic and symbolic verification scripts, a floating-point re-implementation, and a Lean~4 formalization. Script hashes, item counts, runtimes, and provenance logs are recorded in \texttt{README.md} and \texttt{logs/}. What these checks establish, and what they leave to the written proofs, is as follows:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Two exact-arithmetic verifiers.} Verifier~A computes with rational numbers, Sturm sequences, and outward-rounded dyadic intervals; Verifier~B uses 85-digit decimal intervals with directed rounding. Neither uses IEEE-754 floating-point arithmetic, they share no code, and every bound printed in Tables~\ref{tab:witnesses}, \ref{tab:benchmarks}, \ref{tab:L8-constants}, and~\ref{tab:ext-witnesses} is rounded outward. Both transcribe the same formulas from this manuscript, so their agreement excludes implementation and rounding errors rather than transcription errors.
\item \textbf{Identities.} Both verifiers check transcribed polynomial identities and sign conditions used in Theorems~\ref{thm:L1}--\ref{thm:L5}, \ref{thm:L7}, and~\ref{thm:L8}. A further script (\texttt{code/derive\_identities.py}) derives, by exact symbolic algebra from the definitions of the obstacle curves, their Frenet frames and curvatures, the $L$-derivatives and envelope formulas, the polynomials $P_{\mathrm{ncvx}}$ and $P_{\mathrm{cvx}}$, the algebraic identities of Theorems~\ref{thm:L1}, \ref{thm:L3}, and~\ref{thm:L4}, and, for all $q$, those of Step~A in the proof of Theorem~\ref{thm:L8}(1). Not covered symbolically are existence, uniqueness, and ordering statements, the sign conditions under which the identities are applied, and the analytic arguments (compactness, eikonal, and normal-cone steps).
\item \textbf{Branch and bound.} The enclosures of $\sup_L R(\gamma, q, L)$ are rigorous in $L$, at the listed parameters: the eleven branch-and-bound rows of Table~\ref{tab:benchmarks}, four further pairs $(q, \gamma)$ with $q \in \{1/21, 1/3, 4/5\}$ in both classes, and the optimal step sizes discussed below. The sign condition $\chi > 0$ on which they depend is certified in-line by the scripts, not assumed. The variational reduction $R = \Eexact/f_0$ of Theorems~\ref{thm:L3}--\ref{thm:L4} is taken as given. In Phase~III the boxes cover $[L_{\min}, 1/\qt]$, while the range $(0, L_{\min})$ rests on Theorem~\ref{thm:MAIN}(II).
\item \textbf{Witnesses.} Besides the hypotheses of the theorems of Section~\ref{sec:L6}, companion scripts (\texttt{code/certify\_ramp\_cover.py} and \texttt{code/certify\_polygon\_function.py}) verify every rational witness of both verifiers directly as a function on all of $\R^2$: $f$ is written as an explicit piecewise polynomial on a finite cover of the plane, and value/gradient gluing, Hessian bounds, the PL inequality, $f \ge 0$, and the ratio $f(x_1)/f(x_0)$ are checked on every piece. Standard facts on projections, normal cones of polygons, quadratic minimization over polyhedra, and gluing of piecewise polynomials are used without machine proof.
\item \textbf{Theorem~\ref{thm:L8} constants and optimal stepsizes.} For all $q$, the symbolic script derives the identities of Step~A. At fixed $q$, the verifiers enclose the closed-form constants (Table~\ref{tab:L8-constants}), cover Step~A by intervals over all of $[0, \pi/2]$ for $q \in \{1/2, 1/4\}$, and certify the minimization over $\gamma$ in both arithmetics via supporting lines/parabolas: in the convex class, convexity of $t \mapsto f(x_0 - t\nabla f(x_0))$ yields $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q) \ge [E_i + m_i(\gamma - \gamma_i)]/f_0(L_i)$ from any Theorem~\ref{thm:L7} extremizer at $(\gamma_i, L_i)$ (with value $E_i$ and slope $m_i$), enclosing $\min_\gamma \rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q)$ to width at most $2 \times 10^{-8}$ and its minimizer within $5 \times 10^{-5}$ at $q \in \{1/2, 1/4, 1/10, 9/10\}$; in the general class, $1$-smoothness adds $-(\gamma - \gamma_i)^2/(2f_0(L_i))$ and a sweep of $[1, 2-q]$ gives $(1 - \min_\gamma \rho_{\mathrm{PL}}(\gamma, q))/q \in [1.63501367, 1.63501370]$, $[2.12530917, 2.12530923]$, $[2.52494351, 2.52494362]$, and $[2.82226979, 2.82227081]$ at $q = 1/2, 1/4, 1/10, 1/100$, increasing towards $c_{\mathrm{NCVX}} = 2.85866\ldots$. These certificates assume Theorems~\ref{thm:MAIN} and~\ref{thm:L7}; the limits $q \to 0^+$ and $q \to 1^-$ of Theorem~\ref{thm:L8} are proved analytically.
\item \textbf{Appendices.} The explicit identities and numerical inequalities of Appendices~\ref{app:L6-poly}--\ref{app:L8-q1} are checked item by item (\texttt{code/certify\_appendix\_inequalities.py}): 83 of the 87 items are certified by exact algebra or rational intervals, and the script documents the remaining four. The check covers the individual items rather than the logical links joining them.
\item \textbf{Floating-point re-implementation.} Written directly from the manuscript (\texttt{independent\_checks/}), it reproduces the Phase~II values of Table~\ref{tab:benchmarks} to the printed digits, compares the extremizer of Theorem~\ref{thm:L4} with direct Moreau-envelope optimization, and searches adversarially for violations of Theorem~\ref{thm:L3}. This provides numerical corroboration rather than proof.
\item \textbf{Formal proofs (Lean~4).} The development in \texttt{lean/} (about $7{,}700$ lines on Mathlib) builds with no \texttt{sorry} and uses only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. For every $q \in (0,1)$ and $\gamma \in (1, 2-q)$, it proves that $\Phi(\gamma, q) := \sup_{L \in [0, 1/\qt]} R(\gamma, q, L)$ is the least upper bound of $f(x_0 - \gamma\nabla f(x_0))/f(x_0)$ over all $d \ge 1$, all $f \in \FPL(\R^d)$, and all $x_0$ with $f(x_0) > 0$, as well as in each fixed dimension $d \ge 2$ (\texttt{PLRate.main\_theorem}) and over $\FPL(\Hsp)$ for every real Hilbert space $\Hsp$ with $\dim\Hsp \ge 2$ (\texttt{PLRate.main\_theorem\_hilbert}). The formalization establishes Theorem~\ref{thm:L1}(2) in every real Hilbert space $\Hsp$ for the general class, Theorem~\ref{thm:L2}(1)--(3), Theorem~\ref{thm:L3}(3), and Theorem~\ref{thm:L4}(1)--(3), together with Theorem~\ref{thm:L5}(1), Proposition~\ref{prop:1d-exact}, and the arithmetic step of Theorem~\ref{thm:L5}(2) assuming the three inequalities delivered by Theorem~\ref{thm:L1}(2) at one parameter $s$. Three scope notes apply: \emph{(a)~Supremum, not maximum.} Continuity of $L \mapsto R(\gamma, q, L)$ (Theorem~\ref{thm:L4}(4), yielding attainment of the maximum over $L$) is not formalized; for each fixed $L$, $R(\gamma, q, L)$ is formally shown to be attained by an explicit function in $\FPL(\R^2)$. \emph{(b)~Alternative proof routes.} Because Mathlib lacks Moreau envelopes, subdifferentials, and normal cones, Theorems~\ref{thm:L1}(2) and~\ref{thm:L3}(3) are formalized via $x$-space proximal maps, planar projection before ultrafilter limits, and Dini-derivative polar comparison; Lean thus certifies the statements rather than the written proofs line by line. \emph{(c)~Trusted definition base.} The definitions to match against the manuscript reside in \texttt{lean/PLRate/Defs.lean}, \texttt{lean/PLRate/Hilbert.lean}, and the header of \texttt{lean/PLRate/ObstacleCurve.lean}. Parts~(II)--(IV) of Theorem~\ref{thm:MAIN} as statements about $\rho_{\mathrm{PL}}$, the convex class, Theorems~\ref{thm:L6-ramp}--\ref{thm:L8}, and the appendices are not formalized in Lean.
\end{itemize}

\subsection{Mathematical Scope Summary and Future Directions}
Theorems~\ref{thm:MAIN} and~\ref{thm:L1}--\ref{thm:L8} determine the worst-case single-step contraction rate of gradient descent under global $1$-smoothness and the global $q$-PL condition (both general nonconvex $\FPL(\Hsp)$ and convex $\FPLcvx(\Hsp)$) across all real Hilbert spaces $\Hsp$ ($\dim\Hsp \ge 1$) and all step sizes $\gamma \in (0, 2)$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Exact characterization across all phases.} Phases~I ($\gamma \in (0, 1]$) and~III ($\gamma \in [\gncvx(q), 2)$ for $\FPL$; $[\gcvx(q), 2)$ for $\FPLcvx$) have the exact elementary quadratic formulas $(1-\gamma q)^2$ and $(\gamma-1)^2$. On Phase~II ($(1, \gncvx(q))$ for $\FPL$; $(1, \gcvx(q))$ for $\FPLcvx$), whenever $\dim\Hsp \ge 2$, $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) = \Phi(\gamma, q)$ and $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma, q; \Hsp) = \Phi^{\mathrm{CVX}}(\gamma, q)$ are exact compact $1$D variational maxima attained in $\R^2$ (and lifted isometrically to $\Hsp$) and characterized analytically by the $C^1$ Envelope-Theorem stationary system $\partial_L R = 0$. On dense rational-frequency slices $\wq \in \Q_{>1}$, the nonconvex Phase~II system reduces to coupled Chebyshev-radical algebraic equations (and collapses to explicit rational formulas on right-endpoint Branch~B at $q = 1/7, 1/17$); for irrational $\wq$, it is genuinely transcendental, and no root-free elementary formula in $(\gamma, q)$ is claimed on Phase~II.
\item \emph{Natural future directions.} Three concrete questions remain open for future study: (i)~proving global unimodality of $L \mapsto R(\gamma, q, L)$ on $[0, 1/\qt]$ throughout Phase~II (our branch-and-bound enclosures in Table~\ref{tab:benchmarks} make no unimodality assumption); (ii)~determining whether the finite-$q$ nonconvex optimal stepsize $\gamma_{\mathrm{NCVX}}^*(q)$ admits a single-equation characterization analogous to~\eqref{eq:L8-alpha-eq} beyond its exact $q \to 0^+$ limit $u^* - 1$; and (iii)~extending the Moreau--involute geometry to multi-step ($K \ge 2$) gradient descent under global $q$-PL.
\end{enumerate}

\appendix

\medskip
\noindent\textbf{About these appendices.} The appendices below give complete, self-contained proofs of technical steps that are summarized in the main text; each appendix states which result it completes. The companion script \texttt{code/certify\_appendix\_inequalities.py} checks the explicit algebraic identities and numerical inequalities of Appendices~\ref{app:L6-poly}--\ref{app:L8-q1} item by item, by exact symbolic algebra and exact-rational interval arithmetic over the stated parameter ranges: it certifies 83 of the 87 items, and the other four, listed in its log, rest on the written proofs alone. The check covers the individual items, not the reasoning that joins them (Section~\ref{sec:verification-scope}).

\section{Complete proofs of Theorems~\ref{thm:L6-cvx-poly} and~\ref{thm:L6-ncvx-poly}}
\label{app:L6-poly}

This appendix completes the proofs of the two polygon certificates of Section~\ref{sec:L6}: it proves the half-plane description of $K$ and the normal cones asserted in Lemma~\ref{lem:L6-poly}, and then carries out the stratum-by-stratum verification that the main text summarizes as ``Conditions~(2)--(4) certify this inequality on $\intr(K)$, $\relint(e_k)$, and $\{v_k\}$''.

Throughout, $V = (v_0, \dots, v_{N-1})$ satisfies the hypothesis of Lemma~\ref{lem:L6-poly}, indices are read modulo $N$, $K = \conv(V)$, $d_k := v_{k+1} - v_k = (dx_k, dy_k)$, $\nu_k = (-dy_k, dx_k)$, and $e_k = [v_k, v_{k+1}]$. Note that $\langle \nu_k, z \rangle = d_k \times z$ for every $z \in \R^2$ and $\|\nu_k\|_2 = \|d_k\|_2$. The hypothesis of Lemma~\ref{lem:L6-poly} reads
\begin{equation}
\label{app:eq:poly-hyp}
d_k \times (v_j - v_k) < 0 \qquad \text{for all } k \text{ and all } j \notin \{k, k+1\}.
\end{equation}
We write $\mathcal{H}_k := \{z \in \R^2 : d_k \times (z - v_k) \le 0\}$ and $a_+ := \max(0, a)$.

\begin{lemma}[Half-plane description and normal cones of $K$]
\label{app:lem:poly}
Assume~\eqref{app:eq:poly-hyp}. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
\item $d_k \neq 0$, the vertices $v_0, \dots, v_{N-1}$ are pairwise distinct, and $d_{k-1} \times d_k < 0$ for every $k$.
\item For every $k$, $\cone\{d_k, -d_{k-1}\} = \{t \in \R^2 : d_k \times t \le 0,\ d_{k-1} \times t \le 0\}$, and $t = a\,d_k - b\,d_{k-1}$ has $a > 0$ iff $d_{k-1} \times t < 0$ and $b > 0$ iff $d_k \times t < 0$.
\item $K = \bigcap_{k=0}^{N-1} \mathcal{H}_k$.
\item For $z \in K$ let $I(z) := \{k : d_k \times (z - v_k) = 0\}$. Then $I(z) = \{k : z \in e_k\}$; $I(v_k) = \{k-1, k\}$; $I(z) = \{k\}$ for $z \in \relint(e_k) = e_k \setminus \{v_k, v_{k+1}\}$; and $I(z) = \emptyset$ iff $z \in \intr(K)$. In particular $\partial K = \bigcup_k e_k$.
\item For $z \in K$, $N_K(z) = \cone\{\nu_k : k \in I(z)\}$ and $T_K(z) = \{t : \langle \nu_k, t \rangle \le 0\ \forall\, k \in I(z)\}$; in particular $T_K(v_k) = \cone\{d_k, -d_{k-1}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Since $N \ge 3$, for every $k$ some $j \notin \{k, k+1\}$ exists, so $d_k = 0$ would contradict~\eqref{app:eq:poly-hyp}. If $v_i = v_j$ with $i \neq j$, then either $j = i+1$ (so $d_i = 0$) or $j \notin \{i, i+1\}$ and $d_i \times (v_j - v_i) = 0$; both are excluded. Applying~\eqref{app:eq:poly-hyp} to the index $k-1$ with $j = k+1 \notin \{k-1, k\}$ gives $d_{k-1} \times (v_{k+1} - v_{k-1}) = d_{k-1} \times (d_{k-1} + d_k) = d_{k-1} \times d_k < 0$.

\emph{(b)} By~(a), $\{d_k, -d_{k-1}\}$ is a basis of $\R^2$. For $t = a\,d_k - b\,d_{k-1}$ we compute $d_k \times t = b\,(d_{k-1} \times d_k)$ and $d_{k-1} \times t = a\,(d_{k-1} \times d_k)$, and $d_{k-1} \times d_k < 0$.

\emph{(c)} By~\eqref{app:eq:poly-hyp} every vertex lies in every $\mathcal{H}_k$, so $K \subset \bigcap_k \mathcal{H}_k$. Conversely, let $z \notin K$, put $p := \Pi_K(z)$ and $\eta := z - p \neq 0$, so that $\langle \eta, x - p \rangle \le 0$ for all $x \in K$. The linear function $\langle \eta, \cdot \rangle$ attains its maximum over $K = \conv(V)$ exactly on the convex hull $F$ of the maximizing vertices, and $p \in F$.

\emph{Case 1: two distinct vertices $v_i, v_j$ are maximizers.} We claim $j \in \{i-1, i+1\}$. Otherwise~\eqref{app:eq:poly-hyp} for the indices $i$ and $i-1$ gives, with $e := v_j - v_i$, $d_i \times e < 0$ and $d_{i-1} \times (v_j - v_{i-1}) = d_{i-1} \times (e + d_{i-1}) = d_{i-1} \times e < 0$. By~(b), $e = a\,d_i - b\,d_{i-1}$ with $a, b > 0$. Since $\langle \eta, e \rangle = 0$, $\langle \eta, d_i \rangle \le 0$ and $\langle \eta, -d_{i-1} \rangle \le 0$ (as $v_{i \pm 1} \in K$), we get $0 = a\langle \eta, d_i \rangle + b\langle \eta, -d_{i-1} \rangle$, hence $\eta \perp d_i$ and $\eta \perp d_{i-1}$, i.e.\ $\eta = 0$, a contradiction. Thus two of the maximizers are $v_k, v_{k+1}$ for some $k$, and $\eta \perp d_k$, i.e.\ $\eta = c\,\nu_k$ with $c \neq 0$. There is no third maximizer $v_l$: it would satisfy $\langle \eta, v_l - v_k \rangle = 0$, hence $v_l - v_k \parallel d_k$, contradicting~\eqref{app:eq:poly-hyp}. So $F = e_k$, and for any $j \notin \{k, k+1\}$, $\langle \eta, v_j - v_k \rangle < 0$ and $\langle \nu_k, v_j - v_k \rangle < 0$ force $c > 0$. As $p \in e_k$, $d_k \times (z - v_k) = \langle \nu_k, \eta \rangle + \langle \nu_k, p - v_k \rangle = c\|\nu_k\|_2^2 > 0$, so $z \notin \mathcal{H}_k$.

\emph{Case 2: a single vertex $v_i$ is the maximizer.} Then $p = v_i$, $\langle \eta, d_i \rangle < 0$ and $\langle \eta, -d_{i-1} \rangle < 0$. If $z \in \mathcal{H}_i \cap \mathcal{H}_{i-1}$, then $d_i \times \eta \le 0$ and $d_{i-1} \times (z - v_{i-1}) = d_{i-1} \times (\eta + d_{i-1}) = d_{i-1} \times \eta \le 0$, so by~(b) $\eta = a\,d_i - b\,d_{i-1}$ with $a, b \ge 0$, whence $\|\eta\|_2^2 = a\langle \eta, d_i \rangle + b\langle \eta, -d_{i-1} \rangle \le 0$, a contradiction. Hence $z \notin \mathcal{H}_i \cap \mathcal{H}_{i-1}$.

In both cases $z \notin \bigcap_k \mathcal{H}_k$, proving~(c).

\emph{(d)} Write $z = \sum_j \theta_j v_j$ with $\theta_j \ge 0$, $\sum_j \theta_j = 1$. Then $d_k \times (z - v_k) = \sum_j \theta_j\, d_k \times (v_j - v_k)$, where the terms with $j \in \{k, k+1\}$ vanish and all other terms are $\le 0$, with strict inequality when $\theta_j > 0$. Hence $k \in I(z)$ iff $\theta_j = 0$ for all $j \notin \{k, k+1\}$, i.e.\ iff $z \in e_k$. For a vertex, $v_m \in e_k$ iff $d_k \times (v_m - v_k) = 0$ iff $m \in \{k, k+1\}$, so $I(v_m) = \{m-1, m\}$. If $z \in e_k \cap e_j$ with $j \neq k$, write $z = (1 - \theta)v_j + \theta v_{j+1}$; since $k \in I(z)$, the endpoints carrying positive weight belong to $\{v_k, v_{k+1}\}$, and since $\{j, j+1\} \neq \{k, k+1\}$ (as $N \ge 3$), $z$ is a vertex. Thus $I(z) = \{k\}$ on $\relint(e_k)$. Finally, if $I(z) = \emptyset$ then, by~(c), a neighborhood of $z$ lies in $K$; and if $k \in I(z)$ then $z + \varepsilon\nu_k \notin \mathcal{H}_k \supset K$ for every $\varepsilon > 0$, so $z \in \partial K$.

\emph{(e)} Let $z \in K$ and $T := \{t : \langle \nu_k, t \rangle \le 0\ \forall\, k \in I(z)\}$. Each $\nu_k$ with $k \in I(z)$ lies in $N_K(z)$, because $\langle \nu_k, x - z \rangle = d_k \times (x - v_k) - d_k \times (z - v_k) \le 0$ for $x \in K$; hence $\cone\{\nu_k : k \in I(z)\} \subset N_K(z)$. Conversely, let $\eta \in N_K(z)$. For $t \in T$ and small $\varepsilon > 0$ we have $z + \varepsilon t \in K$ by~(c) (the constraints with $k \in I(z)$ stay satisfied, the others are strict at $z$), so $\langle \eta, t \rangle \le 0$ for all $t \in T$. If $I(z) = \emptyset$, then $T = \R^2$ and $\eta = 0$. If $I(z) = \{k\}$, taking $t = \pm d_k$ gives $\eta = c\,\nu_k$, and $t = -\nu_k$ gives $c \ge 0$. If $I(z) = \{k-1, k\}$, then $T = \cone\{d_k, -d_{k-1}\}$ by~(b); writing $\eta = a\,\nu_k + b\,\nu_{k-1}$ (a basis by~(a)), we get $0 \ge \langle \eta, d_k \rangle = b\,(d_{k-1} \times d_k)$ and $0 \ge \langle \eta, -d_{k-1} \rangle = a\,(d_{k-1} \times d_k)$, so $a, b \ge 0$. By~(d) these are all cases, so $N_K(z) = \cone\{\nu_k : k \in I(z)\}$, and $T_K(z) = N_K(z)^\circ = T$; at $z = v_k$, $T = \cone\{d_k, -d_{k-1}\}$ by~(b).
\end{proof}

\begin{lemma}[Projections onto planar cones]
\label{app:lem:cone-proj}
Let $N \subset \R^2$ be a closed convex cone with polar $T := N^\circ$, and let $p \in \R^2$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $\min_{\eta \in N} \|p - \eta\|_2^2 = \|\Pi_T(p)\|_2^2 = \|p\|_2^2 - \dist(p, T)^2$.
\item If $N = \{0\}$, then $\|\Pi_T(p)\|_2^2 = \|p\|_2^2$. If $N = \R_{\ge 0}\nu$ with $\nu \neq 0$, then $\|\Pi_T(p)\|_2^2 = \|p\|_2^2 - \langle p, \nu \rangle_+^2/\|\nu\|_2^2$.
\item If $T = \cone\{u_+, u_-\}$ with $u_+, u_-$ linearly independent, then $\|\Pi_T(p)\|_2^2 = \|p\|_2^2$ when $p \in T$, and
\[
\|\Pi_T(p)\|_2^2 = \max\!\left(\frac{\langle p, u_+ \rangle_+^2}{\|u_+\|_2^2},\ \frac{\langle p, u_- \rangle_+^2}{\|u_-\|_2^2}\right) \qquad \text{when } p \notin T.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Let $\bar{\eta} := \Pi_N(p)$ and $\bar{t} := p - \bar{\eta}$. Optimality of $\bar{\eta}$ on the cone $N$ gives $\langle \bar{t}, \bar{\eta} \rangle = 0$ and $\langle \bar{t}, \eta \rangle \le 0$ for all $\eta \in N$, so $\bar{t} \in T$; and for $t \in T$, $\langle p - \bar{t}, t - \bar{t} \rangle = \langle \bar{\eta}, t \rangle \le 0$, so $\bar{t} = \Pi_T(p)$. Hence $\min_{\eta \in N}\|p - \eta\|_2^2 = \|\bar{t}\|_2^2$ and $\|p\|_2^2 = \|\bar{t}\|_2^2 + \|\bar{\eta}\|_2^2 = \|\Pi_T(p)\|_2^2 + \dist(p, T)^2$.

\emph{(ii)} For $N = \R_{\ge 0}\nu$, $\Pi_N(p) = \langle p, \nu \rangle_+\nu/\|\nu\|_2^2$, and (i) applies.

\emph{(iii)} Let $p \notin T$. Then $\Pi_T(p) \in \partial T \subset \R_{\ge 0}u_+ \cup \R_{\ge 0}u_-$, so $\dist(p, T)$ is the smaller of the distances from $p$ to the two rays. The nearest point of $\R_{\ge 0}u$ to $p$ is $\langle p, u \rangle_+ u/\|u\|_2^2$, at squared distance $\|p\|_2^2 - \langle p, u \rangle_+^2/\|u\|_2^2$. Now use~(i).
\end{proof}

\begin{proof}[Complete proof of Theorem~\ref{thm:L6-cvx-poly}]
\emph{Step 0 (formula for $f$).} For $x, z \in \R^2$, $\frac{1}{2}\|x - e_1 - z\|_2^2 = \frac{1}{2}\|x - z\|_2^2 - x_1 + z_1 + \frac{1}{2}$, hence $c_0 + z_1 + \frac{1}{2}\|x - z\|_2^2 = c_0 + x_1 - \frac{1}{2} + \frac{1}{2}\|x - e_1 - z\|_2^2$. Minimizing over $z \in K$ gives the stated formula for $f$, with unique minimizer $z(x) = \Pi_K(x - e_1)$; in particular $f \in C^1(\R^2)$ with $\nabla f(x) = x - \Pi_K(x - e_1)$.

\emph{Step 1 (reduction).} The function $\psi(z) := c_0 + z_1 + \iota_K(z)$ is closed, proper and convex, $f$ is its Moreau envelope, and $\inf\psi = \min_k(c_0 + v_{k,1}) = 0$ by~(1), because an affine function attains its minimum over $\conv(V)$ at a vertex. By Lemma~\ref{lem:convex-prelims}(B), $\partial\psi(z) = e_1 + N_K(z)$ for $z \in K$. Hence, by the convex case of Theorem~\ref{thm:L1}(1), $f \in \FPLcvx(\R^2)$ if and only if $\|e_1 + \eta\|_2^2 \ge 2\qt(c_0 + z_1)$ for all $z \in K$ and $\eta \in N_K(z)$, which by Lemma~\ref{app:lem:cone-proj}(i) (with $p = -e_1$) is equivalent to
\begin{equation}
\label{app:eq:cvx-poly-PL}
\bigl\|\Pi_{T_K(z)}(-e_1)\bigr\|_2^2 \ge 2\qt\,(c_0 + z_1) \qquad \text{for all } z \in K.
\end{equation}

\emph{Step 2 (verification of~\eqref{app:eq:cvx-poly-PL} on the three strata of Lemma~\ref{app:lem:poly}(d)).}
Since $z \mapsto c_0 + z_1$ is affine, (2) gives $2\qt(c_0 + z_1) \le 1$ on all of $K$.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item $z \in \intr(K)$: $N_K(z) = \{0\}$, so the left side of~\eqref{app:eq:cvx-poly-PL} equals $1$, and~(2) applies.
\item $z \in \relint(e_k)$: $N_K(z) = \R_{\ge 0}\nu_k$ and $\langle -e_1, \nu_k \rangle = dy_k$. By Lemma~\ref{app:lem:cone-proj}(ii), the left side equals $1$ if $dy_k \le 0$ (so~(2) applies), and equals $1 - dy_k^2/(dx_k^2 + dy_k^2) = dx_k^2/(dx_k^2 + dy_k^2)$ if $dy_k > 0$. In the latter case $z_1 \le \max(v_{k,1}, v_{k+1,1})$ on $e_k$, so~(3) gives~\eqref{app:eq:cvx-poly-PL}.
\item $z = v_k$: $T_K(v_k) = \cone\{d_k, -d_{k-1}\} = \{t : \langle \nu_k, t \rangle \le 0,\ \langle \nu_{k-1}, t \rangle \le 0\}$, and $\langle \nu_k, -e_1 \rangle = dy_k$, $\langle \nu_{k-1}, -e_1 \rangle = dy_{k-1}$. Thus $-e_1 \in T_K(v_k)$ iff $dy_k \le 0$ and $dy_{k-1} \le 0$, in which case the left side is $1 = m_k$. Otherwise Lemma~\ref{app:lem:cone-proj}(iii) with $u_+ = d_k$, $u_- = -d_{k-1}$, $\langle -e_1, u_+ \rangle = -dx_k$, $\langle -e_1, u_- \rangle = dx_{k-1}$ shows that the left side equals $m_k$. In both cases~(4) gives~\eqref{app:eq:cvx-poly-PL}.
\end{itemize}

\emph{Step 3 (evaluation).} Since $e_1 - e_1 = 0 = v_0 \in K$, Step~0 gives $f(e_1) = c_0 + \frac{1}{2}$ and $\nabla f(e_1) = e_1 - \Pi_K(0) = e_1$. For $x_1 = (1 - \gamma)e_1$, $x_1 - e_1 = (-\gamma, 0)$ and $f(x_1) = c_0 + (1 - \gamma) - \frac{1}{2} + \frac{1}{2}\dist((-\gamma, 0), K)^2$. Finally, if $z^* \in K$ satisfies $\langle (-\gamma, 0) - z^*, v_j - z^* \rangle \le 0$ for all $j$, then the same inequality holds with $v_j$ replaced by any convex combination of the $v_j$, which is the variational characterization of $z^* = \Pi_K(-\gamma, 0)$.
\end{proof}

\begin{proof}[Complete proof of Theorem~\ref{thm:L6-ncvx-poly}]
\emph{Step 0 (formula for $f$).} Expanding $\|z - z_c\|_2^2 = \|(x - z_c) - (x - z)\|_2^2$ and $\|2x - z_c - z\|_2^2 = \|(x - z_c) + (x - z)\|_2^2$ gives, for all $x, z \in \R^2$,
\[
A - \tfrac{1}{4}\|z - z_c\|_2^2 + \tfrac{1}{2}\|x - z\|_2^2 = A - \tfrac{1}{2}\|x - z_c\|_2^2 + \tfrac{1}{4}\|2x - z_c - z\|_2^2 .
\]
Minimizing over $z \in K$ gives the stated formula for $f$, with unique minimizer $z(x) = \Pi_K(2x - z_c)$, and $f \in C^1(\R^2)$ with $\nabla f(x) = -(x - z_c) + (2x - z_c - \Pi_K(2x - z_c)) = x - \Pi_K(2x - z_c)$.

\emph{Step 1 (reduction).} Put $\psi(z) := A - \frac{1}{4}\|z - z_c\|_2^2 + \iota_K(z)$. We check (i)--(iv) of Theorem~\ref{thm:L1}(1). (i)~$\tilde{\psi}(z) = \psi(z) + \frac{1}{4}\|z\|_2^2 = A - \frac{1}{4}\|z_c\|_2^2 + \frac{1}{2}\langle z_c, z \rangle + \iota_K(z)$ is closed, proper and convex. (ii)~holds by definition of $f$. (iii)~The convex function $z \mapsto \|z - z_c\|_2^2$ attains its maximum over $\conv(V)$ at a vertex, so $\max_K\|z - z_c\|_2^2 = 4A$ and $\inf\psi = 0$. (iv)~By Lemma~\ref{lem:convex-prelims}(B), $\partial\tilde{\psi}(z) = \frac{1}{2}z_c + N_K(z)$ for $z \in K$, so (iv) reads $\|\frac{1}{2}(z_c - z) + \eta\|_2^2 \ge 2\qt(A - \frac{1}{4}\|z - z_c\|_2^2)$ for all $z \in K$, $\eta \in N_K(z)$. Multiplying by $4$ and using that $2\eta$ ranges over $N_K(z)$, Lemma~\ref{app:lem:cone-proj}(i) (with $p = z - z_c$) shows that (iv) is equivalent to
\begin{equation}
\label{app:eq:ncvx-poly-PL}
\bigl\|\Pi_{T_K(z)}(z - z_c)\bigr\|_2^2 + 2\qt\,\|z - z_c\|_2^2 \ge 8\qt A \qquad \text{for all } z \in K.
\end{equation}
Hence $f \in \FPL(\R^2)$ as soon as~\eqref{app:eq:ncvx-poly-PL} holds.

\emph{Step 2 (a lower bound on $\|z - z_c\|_2$).} By~(1), $z_c \notin \mathcal{H}_k \supset K$ for some $k$. For $z \in K$ the segment $[z_c, z]$ therefore meets $\partial K = \bigcup_k e_k$ at some point $z'$, and $\|z - z_c\|_2 \ge \|z' - z_c\|_2 \ge \min_k\dist(z_c, e_k)$. By~(2) and $(1 + 2\qt)\alpha_q = 2\qt$,
\begin{equation}
\label{app:eq:ncvx-poly-int}
(1 + 2\qt)\,\|z - z_c\|_2^2 \ge 4\alpha_q(1 + 2\qt)A = 8\qt A \qquad \text{for all } z \in K.
\end{equation}
In particular, \eqref{app:eq:ncvx-poly-PL} holds at every $z \in K$ with $z - z_c \in T_K(z)$.

\emph{Step 3 (verification of~\eqref{app:eq:ncvx-poly-PL} on the three strata).}
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item $z \in \intr(K)$: $T_K(z) = \R^2$ and~\eqref{app:eq:ncvx-poly-int} applies.
\item $z \in \relint(e_k)$: here $N_K(z) = \R_{\ge 0}\nu_k$ and, since $z - v_k \parallel d_k \perp \nu_k$, $\langle z - z_c, \nu_k \rangle = \langle w_k, \nu_k \rangle = H_k$. If $H_k \le 0$, then $z - z_c \in T_K(z)$ and~\eqref{app:eq:ncvx-poly-int} applies. Let $H_k > 0$ and put $\tau := \langle z - z_c, d_k \rangle$. As $\{d_k, \nu_k\}$ is an orthogonal basis with $\|\nu_k\|_2 = \|d_k\|_2$, we have $\|z - z_c\|_2^2 = (\tau^2 + H_k^2)/\|d_k\|_2^2$, and Lemma~\ref{app:lem:cone-proj}(ii) gives $\|\Pi_{T_K(z)}(z - z_c)\|_2^2 = \tau^2/\|d_k\|_2^2$. For $z = v_k + \theta d_k$, $\theta \in [0, 1]$, $\tau = p_k + \theta\|d_k\|_2^2$ runs through $[p_k, p_k']$, so $\tau^2 \ge m_{\mathrm{proj},k}^2$. Therefore the left side of~\eqref{app:eq:ncvx-poly-PL} is
\[
\frac{(1 + 2\qt)\tau^2 + 2\qt H_k^2}{\|d_k\|_2^2} \ge \frac{(1 + 2\qt)m_{\mathrm{proj},k}^2 + 2\qt H_k^2}{\|d_k\|_2^2} \ge 8\qt A
\]
by~(3).
\item $z = v_k$: $T_K(v_k) = \cone\{u_+, u_-\} = \{t : \langle \nu_k, t \rangle \le 0,\ \langle \nu_{k-1}, t \rangle \le 0\}$ with $u_+ = d_k$, $u_- = -d_{k-1}$. If $\langle w_k, \nu_k \rangle \le 0$ and $\langle w_k, \nu_{k-1} \rangle \le 0$, then $w_k \in T_K(v_k)$ and $\|\Pi_{T_K(v_k)}(w_k)\|_2^2 = \|w_k\|_2^2 = P_k$; otherwise Lemma~\ref{app:lem:cone-proj}(iii) gives $\|\Pi_{T_K(v_k)}(w_k)\|_2^2 = P_k$. In both cases~\eqref{app:eq:ncvx-poly-PL} at $z = v_k$ is condition~(4).
\end{itemize}

\emph{Step 4 (evaluation).} Since $2e_1 - z_c = 0 = v_0 \in K$, Step~0 gives $f(e_1) = A - \frac{1}{2}\|e_1 - z_c\|_2^2 = A - \frac{1}{2}$ and $\nabla f(e_1) = e_1 - \Pi_K(0) = e_1$. For $x_1 = (1 - \gamma)e_1$ we have $2x_1 - z_c = (-2\gamma, 0)$ and $\|x_1 - z_c\|_2^2 = (\gamma + 1)^2$, so $f(x_1) = A - \frac{1}{2}(\gamma + 1)^2 + \frac{1}{4}\dist((-2\gamma, 0), K)^2$; the certificate for $z^* = \Pi_K(-2\gamma, 0)$ is justified as in the proof of Theorem~\ref{thm:L6-cvx-poly}.
\end{proof}

\section{Complete proof of Theorem~\ref{thm:MAIN-dichotomy}(1)}
\label{app:dichotomy-1}

This appendix writes out the estimate of the bracket $B(L)$ in the proof of Theorem~\ref{thm:MAIN-dichotomy}(1), including the ``exact algebraic identity'' used there. The argument uses no restriction on $\gamma$ beyond $\gamma \in (1, 2 - q)$.

Fix $q \in (0, 1)$, $\gamma \in (1, 2 - q)$ and $L \in (0, 1/\qt)$ in Branch~B of Theorem~\ref{thm:L2}(3) (an interior Branch-A/B interface is the case $R_d = \qt(L - u_d)$ of Branch~B). Write $u_d = u_d(L) \in (0, s_{\mathrm{cut}}(L))$, $\tau := L - u_d \in (0, L)$, $A = 1 + \frac{\qt}{2}L^2$, $W_L = \sqrt{1 - (\qt L)^2} > 0$, $W_s = \sqrt{1 - \Rbar'(u_d)^2}$, and $D = R_d + L - u_d > 0$. By Theorem~\ref{thm:MAIN-env}(1), formula~\eqref{eq:MAIN-dRdL-B} holds at $L$:
\begin{equation}
\label{app:eq:dich-start}
\frac{\partial R}{\partial L}(\gamma, q, L) = \frac{2 q D\, B(L)}{(1 + \qt L^2)^2},
\qquad
B(L) := (1 + \qt L^2)\cos\Delta\phi(u_d; L) - \qt L D .
\end{equation}

\emph{Step 1 (three elementary facts).}
(a) Branch~B means $R_d \le \qt\tau$, hence $D \le (1 + \qt)\tau$.
(b) Since $c^2 = \qt(\qt + \frac{1}{2})/A$,
\[
1 - c^2 L^2 = \frac{1 + \frac{\qt}{2}L^2 - \qt^2 L^2 - \frac{\qt}{2}L^2}{A} = \frac{W_L^2}{A},
\qquad
1 - c^2\tau^2 = \frac{\smax(u_d)^2}{4A} = \frac{\Rbar(u_d)^2 W_s^2}{4A}
\]
by~\eqref{eq:curvature}, so that $\Delta\phi(u_d; L) = \arcsin(cL) - \arcsin(c\tau)$ satisfies
\begin{equation}
\label{app:eq:dich-cos}
\cos\Delta\phi(u_d; L) = \sqrt{1 - c^2L^2}\sqrt{1 - c^2\tau^2} + (cL)(c\tau) = \frac{\Rbar(u_d) W_s W_L}{2A} + c^2 L\tau .
\end{equation}
(c) Since $u_d \in (0, L)$, $\Rbar(u_d) = 2\sqrt{1 + \frac{\qt}{2}u_d(2L - u_d)} > 2$; and since $\Rbar'$ is strictly decreasing on $[0, L]$ with $\Rbar'(0) = \qt L$ and $\Rbar' \ge 0$ (Theorem~\ref{thm:L2}(1)), $0 \le \Rbar'(u_d) < \qt L$, i.e.\ $W_s > W_L$.

\emph{Step 2 (the algebraic identity).} Using $A = 1 + \frac{\qt}{2}L^2$,
\begin{align*}
(1 + \qt L^2)c^2 - \qt(1 + \qt)
&= \frac{\qt}{A}\Bigl[(1 + \qt L^2)\bigl(\qt + \tfrac{1}{2}\bigr) - (1 + \qt)\bigl(1 + \tfrac{\qt}{2}L^2\bigr)\Bigr]\\
&= \frac{\qt}{A}\Bigl[\qt + \tfrac{1}{2} + \qt^2 L^2 + \tfrac{\qt}{2}L^2 - 1 - \qt - \tfrac{\qt}{2}L^2 - \tfrac{\qt^2}{2}L^2\Bigr]\\
&= -\frac{\qt\,(1 - \qt^2 L^2)}{2A} = -\frac{\qt W_L^2}{2A}.
\end{align*}

\emph{Step 3 (conclusion).} By (a), \eqref{app:eq:dich-cos} and Step~2,
\begin{align*}
B(L) &\ge (1 + \qt L^2)\cos\Delta\phi(u_d; L) - \qt L(1 + \qt)\tau\\
&= \frac{(1 + \qt L^2)\Rbar(u_d) W_s W_L}{2A} + \bigl[(1 + \qt L^2)c^2 - \qt(1 + \qt)\bigr]L\tau\\
&= \frac{W_L}{2A}\Bigl[(1 + \qt L^2)\Rbar(u_d) W_s - \qt L\tau\, W_L\Bigr].
\end{align*}
By (c) and $0 < \tau < L$, the bracket is strictly larger than $2(1 + \qt L^2)W_L - \qt L^2 W_L = (2 + \qt L^2)W_L = 2A\,W_L$. Hence
\[
B(L) > W_L^2 = 1 - (\qt L)^2 > 0,
\]
and inserting this into~\eqref{app:eq:dich-start} (with $qD > 0$) gives~\eqref{eq:MAIN-branchB-pos}. \qed

\section{Complete proof of the saturation threshold in Theorem~\ref{thm:MAIN-dichotomy}(3)}
\label{app:dichotomy-3}

This appendix completes the last two paragraphs of the proof of Theorem~\ref{thm:MAIN-dichotomy}(3): the endpoint formulas~\eqref{eq:MAIN-end-chip}, the monotonicity of $F_{\wq}$ and $g_{\wq}$, the characterization of Branch~B at $L = 1/\qt$ by $\gamma \le \gsat(q)$, and the chain of inequalities proving $\gsat(q) < \gcusp(q)$. (The construction of $\varepsilon_{\mathrm{glob}}(q)$ in the first paragraph of that proof is not repeated here.) Throughout, $q \in (0, 1)$, $\gamma \in (1, 2 - q)$, $L = 1/\qt$, and $\omega := \wq > 1$.

\subsection{The endpoint formulas \texorpdfstring{\eqref{eq:MAIN-end-chip}}{}}
\label{app:dich3-endpoint}
At $L = 1/\qt$ we have $A = 1 + \frac{1}{2\qt} = \frac{2\qt + 1}{2\qt} = \omega^2$, $c^2 = \qt(\qt + \frac{1}{2})/A = \qt^2$, so $cL = 1$ and, for $s \in [0, L]$,
\[
\phi := \Delta\phi(s; 1/\qt) = \tfrac{\pi}{2} - \arcsin(1 - \qt s) = \arccos(1 - \qt s) \in [0, \tfrac{\pi}{2}],
\qquad
\Theta(s; 1/\qt) = \omega\phi - \tfrac{\pi}{2}.
\]
Thus $s \mapsto \phi$ is an increasing bijection of $[0, L]$ onto $[0, \frac{\pi}{2}]$, $\Theta = 0$ iff $\phi = \frac{\pi}{2\omega}$, and $(0, s_{\mathrm{cut}}(1/\qt)]$ corresponds to $\phi \in (0, \frac{\pi}{2\omega}]$. By~\eqref{eq:frenet-frame}, $T = (-\cos(\omega\phi), \sin(\omega\phi))$ and $N = (\sin(\omega\phi), \cos(\omega\phi))$, and by~\eqref{eq:proj-identities} and~\eqref{eq:curvature},
\[
\langle 2e_1 - \zbar, T \rangle = -2\qt(L - s) = -2\cos\phi,
\qquad
\langle 2e_1 - \zbar, N \rangle = 2\sqrt{A}\sqrt{1 - c^2(L - s)^2} = 2\omega\sin\phi .
\]
Since $\zbar - x_1 = (\zbar - 2e_1) + (\gamma + 1)e_1$,
\begin{align*}
\xi(s; 1/\qt) &= 2\cos\phi + (\gamma + 1)T_1 = 2\cos\phi - (\gamma + 1)\cos(\omega\phi),\\
\chi(s; 1/\qt) &= -2\omega\sin\phi + (\gamma + 1)N_1 = (\gamma + 1)\sin(\omega\phi) - 2\omega\sin\phi,
\end{align*}
which is~\eqref{eq:MAIN-end-chip}.

\subsection{Monotonicity of \texorpdfstring{$F_{\wq}$ and $g_{\wq}$}{F and g}}
\label{app:dich3-mono}
\begin{lemma}
\label{app:lem:Fg}
Let $\omega > 1$. On $(0, \frac{\pi}{2\omega}]$, $F_\omega(\phi) = \frac{\sin(\omega\phi)}{\sin\phi}$ is strictly decreasing, with $F_\omega(0^+) = \omega$ and $F_\omega(\frac{\pi}{2\omega}) = \csc(\frac{\pi}{2\omega})$. On $(0, \frac{\pi}{2\omega})$, $g_\omega(\phi) = \frac{\tan(\omega\phi)}{\tan\phi}$ is strictly increasing, with $g_\omega(0^+) = \omega$ and $g_\omega(\phi) \to +\infty$ as $\phi \to \frac{\pi}{2\omega}$. Consequently $g_\omega(\phi) = 2\omega$ has a unique root $\phi_{\mathrm{sat}} \in (0, \frac{\pi}{2\omega})$.
\end{lemma}

\begin{proof}
$F_\omega'(\phi) = n(\phi)/\sin^2\phi$ with $n(\phi) := \omega\cos(\omega\phi)\sin\phi - \sin(\omega\phi)\cos\phi$, $n(0) = 0$, and $n'(\phi) = (1 - \omega^2)\sin(\omega\phi)\sin\phi < 0$ on $(0, \frac{\pi}{2\omega}]$; hence $n < 0$ and $F_\omega' < 0$ there. For $g_\omega$,
\[
\frac{d}{d\phi}\log g_\omega(\phi) = \frac{2\omega}{\sin(2\omega\phi)} - \frac{2}{\sin(2\phi)} = \frac{1}{\phi}\left(\frac{2\omega\phi}{\sin(2\omega\phi)} - \frac{2\phi}{\sin(2\phi)}\right) > 0,
\]
because $x \mapsto x/\sin x$ is strictly increasing on $(0, \pi)$ and $0 < 2\phi < 2\omega\phi < \pi$. The limits are immediate ($\tan\phi$ stays bounded and positive as $\phi \to \frac{\pi}{2\omega} < \frac{\pi}{2}$).
\end{proof}

\subsection{Branch~B at \texorpdfstring{$L = 1/\qt$}{L=1/q} holds iff \texorpdfstring{$\gamma \le \gsat(q)$}{gamma<=gamma-sat}}
\label{app:dich3-branch}
By~\eqref{eq:MAIN-end-chip}, for $\phi \in (0, \frac{\pi}{2\omega}]$ we have $\chi > 0$, $= 0$, $< 0$ according as $F_\omega(\phi) >$, $=$, $< \frac{2\omega}{\gamma + 1}$. Since $F_\omega(0^+) = \omega > \frac{2\omega}{\gamma + 1}$ and $F_\omega$ is strictly decreasing, $\chi(\cdot\,; 1/\qt)$ has a root $u_d \in (0, s_{\mathrm{cut}})$, corresponding to $\phi_d \in (0, \frac{\pi}{2\omega})$, if and only if $\csc(\frac{\pi}{2\omega}) < \frac{2\omega}{\gamma + 1}$; in that case
\begin{equation}
\label{app:eq:dich3-gamma-phid}
\gamma + 1 = \frac{2\omega}{F_\omega(\phi_d)} = \frac{2\omega\sin\phi_d}{\sin(\omega\phi_d)},
\end{equation}
and $\phi_d$ is a strictly increasing function of $\gamma$. Suppose $u_d$ exists. Then $R_d = \xi(u_d) = 2\cos\phi_d - (\gamma + 1)\cos(\omega\phi_d)$ and $\qt(L - u_d) = 1 - \qt u_d = \cos\phi_d$, so, using~\eqref{app:eq:dich3-gamma-phid} and $\sin(\omega\phi_d), \cos(\omega\phi_d), \sin\phi_d, \cos\phi_d > 0$,
\begin{align*}
R_d \le \qt(L - u_d)
&\iff \cos\phi_d \le (\gamma + 1)\cos(\omega\phi_d) = \frac{2\omega\sin\phi_d\cos(\omega\phi_d)}{\sin(\omega\phi_d)}\\
&\iff g_\omega(\phi_d) \le 2\omega
\iff \phi_d \le \phi_{\mathrm{sat}},
\end{align*}
by Lemma~\ref{app:lem:Fg}. By~\eqref{app:eq:dich3-gamma-phid} and the monotonicity of $F_\omega$, $\phi_d \le \phi_{\mathrm{sat}}$ iff $\gamma + 1 \le 2\omega/F_\omega(\phi_{\mathrm{sat}})$, i.e.\ iff $\gamma \le \gsat(q)$, where $\gsat(q)$ is the first expression in~\eqref{eq:MAIN-gsat}; the second expression in~\eqref{eq:MAIN-gsat} equals the first because $\tan(\omega\phi_{\mathrm{sat}}) = 2\omega\tan\phi_{\mathrm{sat}}$. Conversely, if $\gamma \le \gsat(q)$ then $\frac{2\omega}{\gamma + 1} \ge F_\omega(\phi_{\mathrm{sat}}) > \csc(\frac{\pi}{2\omega})$, so $u_d \in (0, s_{\mathrm{cut}})$ exists. Hence $L = 1/\qt$ lies in Branch~B iff $\gamma \le \gsat(q)$ (with equality $R_d = \qt(L - u_d)$ iff $\gamma = \gsat(q)$), and in strict Branch~A iff $\gamma > \gsat(q)$. Finally $\gsat(q) + 1 = 2\omega/F_\omega(\phi_{\mathrm{sat}}) > 2$, i.e.\ $\gsat(q) > 1$.

\subsection{Proof of \texorpdfstring{$\gsat(q) < \gcusp(q)$}{gamma-sat < gamma-cusp}}
\label{app:dich3-order}
Put $a := \gsat(q) + 1$ and $\phi_s := \phi_{\mathrm{sat}}(q)$. By~\eqref{eq:MAIN-gsat}, $a\sin(\omega\phi_s) = 2\omega\sin\phi_s$ and $a\cos(\omega\phi_s) = \cos\phi_s$; squaring and adding,
\begin{equation}
\label{app:eq:dich3-cos2}
a^2 = 4\omega^2\sin^2\phi_s + \cos^2\phi_s,
\qquad\text{i.e.}\qquad
\cos^2\phi_s = \frac{4\omega^2 - a^2}{4\omega^2 - 1}.
\end{equation}
From $\omega^2 = \frac{1 + q}{2q}$ we get $q = \frac{1}{2\omega^2 - 1}$ and $\gcusp(q) + 1 = \frac{2}{1 + q} + 1 = 3 - \omega^{-2}$, and
\[
4\omega^2 - (3 - \omega^{-2})^2 = \frac{4\omega^6 - 9\omega^4 + 6\omega^2 - 1}{\omega^4} = \frac{(4\omega^2 - 1)(\omega^2 - 1)^2}{\omega^4}.
\]
Since $a > 0$, $\cos\phi_s > 0$ and $1 - \omega^{-2} \in (0, 1)$, \eqref{app:eq:dich3-cos2} gives
\begin{align*}
\gsat(q) < \gcusp(q)
&\iff 4\omega^2 - a^2 > 4\omega^2 - (3 - \omega^{-2})^2\\
&\iff \cos\phi_s > 1 - \omega^{-2}
\iff \phi_s < \phi_* := \arccos(1 - \omega^{-2}).
\end{align*}

\emph{Reduction to one inequality.} Let $y := \arcsin\frac{1}{\sqrt{2}\,\omega} \in (0, \frac{\pi}{4})$ and $t := \frac{\pi}{4} - y \in (0, \frac{\pi}{4})$. Then $\cos(2y) = 1 - 2\sin^2 y = 1 - \omega^{-2}$, so $\phi_* = 2y$, and $\omega = \frac{1}{\sqrt{2}\sin y}$ gives
\[
\omega\phi_* = \frac{\sqrt{2}\,y}{\sin y} = \frac{\pi}{2} - u(y),
\qquad
u(y) := \frac{\pi}{2} - \sqrt{2}\,h(y),
\qquad
h(y) := \frac{y}{\sin y}\quad(h(0) := 1).
\]
The function $h$ is strictly increasing on $[0, \frac{\pi}{4}]$ with $h(\frac{\pi}{4}) = \frac{\sqrt{2}\pi}{4}$, so $0 = u(\frac{\pi}{4}) < u(y) < u(0) = \frac{\pi}{2} - \sqrt{2}$; in particular $\phi_* \in (0, \frac{\pi}{2\omega})$. By Lemma~\ref{app:lem:Fg}, $\phi_s < \phi_*$ iff $g_\omega(\phi_*) > 2\omega$, i.e.\ iff $\cot(u(y)) > 2\omega\tan(2y)$, i.e.\ iff
\begin{equation}
\label{app:eq:dich3-key}
\tan(u(y)) < \frac{\cot(2y)}{2\omega} = \frac{\sin y\cos(2y)}{\sqrt{2}\sin(2y)} = \frac{\cos(2y)}{2\sqrt{2}\cos y} = \frac{\sin t\cos t}{\cos t + \sin t} =: k(t),
\end{equation}
where we used $\sin t\cos t = \frac{1}{2}\sin(2t) = \frac{1}{2}\cos(2y)$ and $\cos t + \sin t = \sqrt{2}\cos(t - \frac{\pi}{4}) = \sqrt{2}\cos y$.

\emph{Step 1: $0 < u(y) < 2(1 - \frac{\pi}{4})t$ and $u(y) < \frac{1}{6}$.} We have $h'(y) = \frac{\sin y - y\cos y}{\sin^2 y}$ and
\[
h''(y) = \frac{m(y)}{\sin^3 y},
\qquad
m(y) := y(1 + \cos^2 y) - \sin(2y),
\]
with $m(0) = 0$ and $m'(y) = 3\sin^2 y - 2y\sin y\cos y = \sin y\,(3\sin y - 2y\cos y) > 0$ on $(0, \frac{\pi}{2})$ because $\tan y > y$. Hence $h$ is strictly convex and $u$ strictly concave on $[0, \frac{\pi}{4}]$, so $u$ lies strictly below its tangent line at $y = \frac{\pi}{4}$:
\[
u(y) < u(\tfrac{\pi}{4}) + u'(\tfrac{\pi}{4})(y - \tfrac{\pi}{4}) = \sqrt{2}\,h'(\tfrac{\pi}{4})\,t = 2\bigl(1 - \tfrac{\pi}{4}\bigr)t,
\]
since $h'(\frac{\pi}{4}) = \frac{(1/\sqrt{2})(1 - \pi/4)}{1/2} = \sqrt{2}(1 - \frac{\pi}{4})$. Moreover $u(y) < \frac{\pi}{2} - \sqrt{2} < 1.575 - 1.41 < \frac{1}{6}$.

\emph{Step 2: $\tan(u(y)) < \frac{\sqrt{2}}{\pi}t$.} For $0 < x < \frac{1}{6}$, $\sin x < x$ and $\cos x > 1 - \frac{x^2}{2} > \frac{71}{72}$, so $\tan x < \frac{72}{71}x$. With Step~1 and $3.14 < \pi < 3.15$, $\sqrt{2} > 1.41$,
\[
\tan(u(y)) < \frac{144}{71}\Bigl(1 - \frac{\pi}{4}\Bigr)t < \frac{144}{71}\cdot\frac{215}{1000}\,t = \frac{774}{1775}\,t < \frac{47}{105}\,t = \frac{1.41}{3.15}\,t < \frac{\sqrt{2}}{\pi}\,t,
\]
where $774 \cdot 105 = 81270 < 83425 = 47 \cdot 1775$.

\emph{Step 3: $k(t) > \frac{\sqrt{2}}{\pi}t$.} With $\sigma(t) := \sin t + \cos t \in (1, \sqrt{2})$ on $(0, \frac{\pi}{4})$ we have $\sin t\cos t = \frac{1}{2}(\sigma^2 - 1)$, so $k = \frac{1}{2}(\sigma - \sigma^{-1})$, $\sigma'' = -\sigma$, and
\[
k'' = \tfrac{1}{2}(1 + \sigma^{-2})\sigma'' - \sigma^{-3}(\sigma')^2 = -\tfrac{1}{2}(\sigma + \sigma^{-1}) - \sigma^{-3}(\sigma')^2 < 0 .
\]
As $k(0) = 0$ and $k(\frac{\pi}{4}) = \frac{1/2}{\sqrt{2}} = \frac{\sqrt{2}}{4}$, strict concavity gives $k(t) > \frac{t}{\pi/4}k(\frac{\pi}{4}) = \frac{\sqrt{2}}{\pi}t$ on $(0, \frac{\pi}{4})$.

Steps~2 and~3 give~\eqref{app:eq:dich3-key}, hence $\phi_{\mathrm{sat}} < \phi_*$ and $\gsat(q) < \gcusp(q)$ for every $q \in (0, 1)$. \qed

\section{Complete proof of the upper bound in Theorem~\ref{thm:L8}(1)(a)}
\label{app:L8-cvx-upper}

This appendix completes the paragraph ``Global Hilbert-space upper bound at $\gamma = \gamma_*$'' in the proof of Theorem~\ref{thm:L8}(1): it establishes the convex reachability bound at an arbitrary pre-detachment test parameter $s_1$ (Proposition~\ref{app:prop:cvx-reach}), derives the formula for $D'(u)$, the cubic identity and monotonicity of $W$, and the positivity of $\chi_{\mathrm{cvx}}(s_F)$, and concludes the global upper bound at $s_1 = s_F$.

Throughout, $q \in (0, 1)$, $\alpha^* \in (0, \frac{\pi}{4})$ is the root of~\eqref{eq:L8-alpha-eq}, $t := \tan\alpha^* \in (0, 1)$, $\gamma_* := \gamma_{\mathrm{CVX}}^*(q) = 1 + \frac{\cos(2\alpha^*)}{2\qt} \in (1, 2 - q)$, $x_1 = (1 - \gamma_*)e_1$, and the notation of Section~\ref{sec:L7} ($\theta_{\mathrm{cvx}}$, $\zbar_{\mathrm{cvx}} = (\bar{x}_{\mathrm{cvx}}, \bar{y}_{\mathrm{cvx}})$, $T_{\mathrm{cvx}}$, $N_{\mathrm{cvx}}$, $\kappa_{\mathrm{cvx}}$, $\xi_{\mathrm{cvx}}$, $\chi_{\mathrm{cvx}}$, $H_{\mathrm{cvx}}$) is used with $\gamma = \gamma_*$. The quantity called $E_{\mathrm{arc}}(L, s)$ in Theorem~\ref{thm:L8}(1) is $H_{\mathrm{cvx}}(s)$ for the given $L$.

\subsection{A reachability bound at an arbitrary test parameter}
\label{app:L8-reach}

Theorem~\ref{thm:L7}(2) is stated and proved at the parameter $s^*$ of Theorem~\ref{thm:L7}(1). The following proposition gives the bound that is needed at a general parameter; its proof is elementary and does not use the arrival-time construction.

\begin{proposition}[Convex reachability at a test parameter]
\label{app:prop:cvx-reach}
Let $q \in (0, 1)$, $\gamma \in (1, 2 - q)$, $L \in (0, 1/\qt]$ and $s_1 \in (0, L)$ be such that $\chi_{\mathrm{cvx}}(u) \ge 0$ for all $u \in (0, s_1)$. Let $w = (w_1, w_2) : [0, L] \to \R \times [0, +\infty)$ be $1$-Lipschitz with $w(0) = (0, 0)$ and $w_1(s) \le \bar{x}_{\mathrm{cvx}}(s)$ for all $s \in [0, L]$ (the half-space obstacle~\eqref{eq:halfspace-obstacle}). Then
\[
\|w(s_1) - x_1\|_2 \le \|\zbar_{\mathrm{cvx}}(s_1) - x_1\|_2 .
\]
Consequently, for every real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$), every $f \in \FPLcvx(\Hsp)$, and every $x_0 \in \Hsp$ with $f(x_0) > 0$, normalized as in Theorem~\ref{thm:L1}(2) with parameter $L \in (0, 1/\qt]$, we have $f(x_1) \le H_{\mathrm{cvx}}(s_1)$.
\end{proposition}

\begin{proof}
Write $\theta := \theta_{\mathrm{cvx}}$, $\bar{x} := \bar{x}_{\mathrm{cvx}}$, $\bar{y} := \bar{y}_{\mathrm{cvx}}$, $\zbar := \zbar_{\mathrm{cvx}}$, $T := T_{\mathrm{cvx}} = (-\sin\theta, \cos\theta)$, $N := N_{\mathrm{cvx}} = (\cos\theta, \sin\theta)$, $\kappa := \kappa_{\mathrm{cvx}}$, $\chi := \chi_{\mathrm{cvx}}$, and $h(s) := \bar{x}(s) - w_1(s) \ge 0$. Recall that $\theta$ is strictly decreasing on $[0, L]$ with $\theta(0) = \alpha_L$, $\theta(L) = 0$, so $0 < \theta(u) < \frac{\pi}{2}$ for $u \in (0, L)$; $\bar{x}' = -\sin\theta$, $\bar{y}' = \cos\theta$.

\emph{Step 1: $w_2(t) \le \bar{y}(t) - \tan\theta(t)\,h(t)$ for all $t \in (0, L)$.}
Since $w$ is $1$-Lipschitz, $w_1'(s)^2 + w_2'(s)^2 \le 1$ for a.e.\ $s$, hence $w_2'(s) \le \sqrt{1 - w_1'(s)^2}$. The function $v \mapsto \sqrt{1 - v^2}$ is concave on $[-1, 1]$, so for $v_0 = -\sin\theta(s) \in (-1, 1)$ and all $v \in [-1, 1]$, $\sqrt{1 - v^2} \le \cos\theta(s) + \tan\theta(s)\,(v - v_0)$. With $v = w_1'(s)$ this gives, for a.e.\ $s \in (0, L)$ and $\mu(s) := \tan\theta(s)$,
\[
w_2'(s) \le \bar{y}'(s) - \mu(s)h'(s).
\]
Let $0 < \delta < t < L$. Integrating over $[\delta, t]$ and integrating by parts (all functions are Lipschitz on $[\delta, t]$),
\begin{align*}
w_2(t) - w_2(\delta) &\le \bar{y}(t) - \bar{y}(\delta) - \mu(t)h(t) + \mu(\delta)h(\delta) + \int_\delta^t \mu'(s)h(s)\,ds\\
&\le \bar{y}(t) - \bar{y}(\delta) - \mu(t)h(t) + \mu(\delta)h(\delta),
\end{align*}
because $\mu' = -\qt/\cos^3\theta < 0$ and $h \ge 0$. Now let $\delta \to 0^+$: $w_2(\delta) \to 0$, $\bar{y}(\delta) \to 0$, and $\mu(\delta)h(\delta) \to 0$. Indeed, if $L < 1/\qt$ then $\mu$ is bounded near $0$ and $h(\delta) \to h(0) = 0$; if $L = 1/\qt$ then $w_1(\delta) \ge -\delta$ gives $0 \le h(\delta) \le -\delta + \frac{\qt}{2}\delta^2 + \delta = \frac{\qt}{2}\delta^2$, while $\cos\theta(\delta) = \sqrt{\qt\delta(2 - \qt\delta)} \ge \sqrt{\qt\delta}$ gives $\mu(\delta) \le (\qt\delta)^{-1/2}$, so $\mu(\delta)h(\delta) \le \frac{\sqrt{\qt}}{2}\delta^{3/2}$.

\emph{Step 2: for all $0 \le u \le t \le L$ with $u < L$,}
\begin{equation}
\label{app:eq:cvx-reach-lin}
\langle w(t) - \zbar(u),\, T(u) \rangle \le t - u .
\end{equation}
For $u = 0$ this is $\|w(t)\|_2 \le t$. For $u \in (0, L)$, Step~1 gives
\begin{align*}
\langle w(u) - \zbar(u), T(u) \rangle &= \sin\theta(u)\,h(u) + \cos\theta(u)\bigl(w_2(u) - \bar{y}(u)\bigr)\\
&\le \sin\theta(u)h(u) - \cos\theta(u)\tan\theta(u)h(u) = 0,
\end{align*}
and $\langle w(t) - w(u), T(u) \rangle \le \|w(t) - w(u)\|_2 \le t - u$.

\emph{Step 3: the admissible set.} Put $p := w(s_1) = (x, y)$, $\theta_1 := \theta(s_1) \in (0, \frac{\pi}{2})$, $\bar{x}_1 := \bar{x}(s_1) < 0$, $\bar{y}_1 := \bar{y}(s_1) > 0$. By hypothesis and Step~2, $p$ satisfies
\begin{equation}
\label{app:eq:cvx-reach-C}
y \ge 0,\qquad x \le \bar{x}_1,\qquad \|p\|_2 \le s_1,\qquad \langle p - \zbar(u), T(u) \rangle \le s_1 - u\quad \forall\, u \in [0, s_1].
\end{equation}
We show that every $p$ satisfying~\eqref{app:eq:cvx-reach-C} obeys $\|p - x_1\|_2^2 \le \rho_1^2 := \|\zbar(s_1) - x_1\|_2^2$. Three facts are used.

(a) \emph{The involute front.} Let $p(u) := \zbar(u) + (s_1 - u)T(u)$ and $m(u) := \|p(u) - x_1\|_2^2$ for $u \in [0, s_1]$. Then $m$ is continuous, and on $(0, s_1)$, $p'(u) = (s_1 - u)\kappa(u)N(u)$ and
\[
m'(u) = 2(s_1 - u)\kappa(u)\bigl\langle \zbar(u) - x_1 + (s_1 - u)T(u),\, N(u) \bigr\rangle = 2(s_1 - u)\kappa(u)\chi(u) \ge 0 .
\]
Hence $m(u) \le m(s_1) = \rho_1^2$ for all $u \in [0, s_1]$.

(b) \emph{Convexity of the arc.} For $u \in [0, s_1]$,
\[
\langle \zbar(s_1) - \zbar(u), N(u) \rangle = \int_u^{s_1} \langle T(r), N(u) \rangle\,dr = \int_u^{s_1} \sin\bigl(\theta(u) - \theta(r)\bigr)\,dr \ge 0 .
\]

(c) \emph{The vertical segment.} For $0 \le y' \le \bar{y}_1$, $\|(\bar{x}_1, y') - x_1\|_2^2 = (\bar{x}_1 + \gamma - 1)^2 + y'^2 \le \rho_1^2$.

Now let $p = (x, y)$ satisfy~\eqref{app:eq:cvx-reach-C} and put $g(u) := \langle p - \zbar(u), N(u) \rangle$, a continuous function on $[0, s_1]$. The constraint at $u = s_1$ reads $\cos\theta_1(y - \bar{y}_1) \le \sin\theta_1(x - \bar{x}_1) \le 0$, so $y \le \bar{y}_1$ and $g(s_1) = \cos\theta_1(x - \bar{x}_1) + \sin\theta_1(y - \bar{y}_1) \le 0$.

\emph{Case I: $g(0) \le 0$.} Then $x\cos\alpha_L + y\sin\alpha_L \le 0$ with $x < 0 \le y$, so $p = \lambda(\cos\vartheta, \sin\vartheta)$ with $\lambda = \|p\|_2 \in (0, s_1]$ and $\vartheta \in [\frac{\pi}{2} + \alpha_L, \pi]$. Since $\lambda\cos\vartheta = x \le \bar{x}_1 < 0$, we have $\lambda \ge \lambda_{\min} := \bar{x}_1/\cos\vartheta > 0$. The function $\lambda' \mapsto \|\lambda'(\cos\vartheta, \sin\vartheta) - x_1\|_2^2$ is a convex quadratic, so its value at $\lambda \in [\lambda_{\min}, s_1]$ is at most the larger of its values at the endpoints. At $\lambda' = s_1$ the value is $s_1^2 + 2s_1(\gamma - 1)\cos\vartheta + (\gamma - 1)^2 \le s_1^2 + 2s_1(\gamma - 1)\cos(\frac{\pi}{2} + \alpha_L) + (\gamma - 1)^2 = m(0) \le \rho_1^2$ by~(a). At $\lambda' = \lambda_{\min}$ the point is $(\bar{x}_1, y')$ with $y' = \bar{x}_1\tan\vartheta \ge 0$. If $\alpha_L = \frac{\pi}{2}$ then $\vartheta = \pi$ and $y' = 0$; otherwise $y' \le |\bar{x}_1|\cot\alpha_L \le \bar{y}_1$, the last inequality being~(b) at $u = 0$, i.e.\ $\bar{x}_1\cos\alpha_L + \bar{y}_1\sin\alpha_L \ge 0$. By~(c) the value at $\lambda_{\min}$ is at most $\rho_1^2$.

\emph{Case II: $g(0) > 0$.} Since $g(s_1) \le 0$, there is $u_0 \in (0, s_1]$ with $g(u_0) = 0$, i.e.\ $p = \zbar(u_0) + a\,T(u_0)$ for some $a \in \R$. Then $x = \bar{x}(u_0) - a\sin\theta(u_0)$ with $\sin\theta(u_0) > 0$, and $x \le \bar{x}_1 \le \bar{x}(u_0)$ forces
\[
a \ge a_{\min} := \frac{\bar{x}(u_0) - \bar{x}_1}{\sin\theta(u_0)} \ge 0,
\]
while~\eqref{app:eq:cvx-reach-C} at $u = u_0$ gives $a \le s_1 - u_0$. The function $a' \mapsto \|\zbar(u_0) + a'T(u_0) - x_1\|_2^2$ is a convex quadratic, so its value at $a \in [a_{\min}, s_1 - u_0]$ is at most the larger of its values at the endpoints. At $a' = s_1 - u_0$ the value is $m(u_0) \le \rho_1^2$ by~(a). At $a' = a_{\min}$ the point is $(\bar{x}_1, y')$ with $y' = \bar{y}(u_0) + a_{\min}\cos\theta(u_0) \ge 0$, and
\[
(\bar{y}_1 - y')\sin\theta(u_0) = \bigl\langle \zbar(s_1) - \zbar(u_0) - a_{\min}T(u_0),\, N(u_0) \bigr\rangle = \langle \zbar(s_1) - \zbar(u_0), N(u_0) \rangle \ge 0
\]
by~(b), so $y' \le \bar{y}_1$ and~(c) applies.

In both cases $\|p - x_1\|_2^2 \le \rho_1^2$, which proves the first claim. For the second, Theorem~\ref{thm:L1}(2) provides a curve $w$ as above with $f(x_1) \le \frac{\qt}{2}(L - s_1)^2 + \frac{1}{2}\|w(s_1) - x_1\|_2^2 \le H_{\mathrm{cvx}}(s_1)$ by~\eqref{eq:L1-upper}.
\end{proof}

\subsection{The function \texorpdfstring{$D(u)$}{D(u)}: Step~A}
\label{app:L8-stepA}

Fix $L \in (0, 1/\qt]$, write $\qt L = \sin u$ with $u = \alpha_L \in (0, \frac{\pi}{2}]$, and let $s_F := (1 - t)L \in (0, L)$, so that $\qt(L - s_F) = t\sin u$ and
\[
\theta := \theta_{\mathrm{cvx}}(s_F) = \arcsin(t\sin u) \in (0, u),
\qquad
\sin\theta = t\sin u,
\qquad
\frac{d\theta}{du} = \frac{t\cos u}{\cos\theta}.
\]
(We regard $u \in [0, \frac{\pi}{2}]$ as the variable; $\theta = 0$ at $u = 0$.)

\begin{lemma}[Step~A]
\label{app:lem:stepA}
Let $X(u) := \bar{x}_{\mathrm{cvx}}(s_F) + \gamma_* - 1$, $Y(u) := \bar{y}_{\mathrm{cvx}}(s_F)$ and $D(u) := H_{\mathrm{cvx}}(s_F) - t^2 f_0(L)$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $D(u) = \frac{1}{2}\bigl(X(u)^2 + Y(u)^2 - t^2\bigr)$, where
\[
X(u) = \frac{(\cos u - t\cos\theta)(\cos u + t\cos\theta)}{2\qt(1 + t^2)},\qquad
Y(u) = \frac{(u + \sin u\cos u) - (\theta + \sin\theta\cos\theta)}{2\qt}.
\]
\item $D'(u) = \dfrac{\cos u\,(\cos u - t\cos\theta)}{\qt}\,W(u)$, where
\[
2\qt W(u) := (u - \theta) + \frac{2t^2}{1 + t^2}\sin u\cos u - \frac{2}{1 + t^2}\sin\theta\cos\theta .
\]
\item $W(0) = 0$ and $W'(u) > 0$ on $[0, \frac{\pi}{2}]$; hence $W(u) > 0$ on $(0, \frac{\pi}{2}]$.
\item With $u_* := \frac{\pi}{2} - \alpha^*$: $\cos u - t\cos\theta > 0$ on $[0, u_*)$, $= 0$ at $u_*$, $< 0$ on $(u_*, \frac{\pi}{2}]$; and $D(u_*) = 0$.
\item $D(u) \le 0$ for all $u \in (0, \frac{\pi}{2}]$, i.e.\ $H_{\mathrm{cvx}}(s_F) \le t^2 f_0(L)$ for all $L \in (0, 1/\qt]$.
\item $\chi_{\mathrm{cvx}}(s_F) > 0$, and therefore $\chi_{\mathrm{cvx}} > 0$ on $(0, s_F]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} By~\eqref{eq:L7-xbar}, $\bar{x}_{\mathrm{cvx}}(s_F) = \frac{\sin^2\theta - \sin^2 u}{2\qt} = -\frac{(1 - t^2)\sin^2 u}{2\qt}$, and $\gamma_* - 1 = \frac{\cos(2\alpha^*)}{2\qt} = \frac{1 - t^2}{2\qt(1 + t^2)}$. Hence
\[
X(u) = \frac{(1 - t^2)\bigl(1 - (1 + t^2)\sin^2 u\bigr)}{2\qt(1 + t^2)},
\]
and $\cos^2 u - t^2\cos^2\theta = 1 - \sin^2 u - t^2 + t^4\sin^2 u = (1 - t^2)(1 - (1 + t^2)\sin^2 u)$, which gives the formula for $X$. The formula for $Y$ is~\eqref{eq:L7-ybar}. Finally $\zbar_{\mathrm{cvx}}(s_F) - x_1 = (X, Y)$ and $\frac{\qt}{2}(L - s_F)^2 = \frac{\qt}{2}t^2L^2$, so
$H_{\mathrm{cvx}}(s_F) - t^2 f_0(L) = \frac{\qt}{2}t^2L^2 + \frac{1}{2}(X^2 + Y^2) - \frac{t^2}{2} - \frac{\qt}{2}t^2L^2 = \frac{1}{2}(X^2 + Y^2 - t^2)$.

\emph{(ii)} From the first display of this proof, $X'(u) = -\frac{(1 - t^2)\sin u\cos u}{\qt}$. Since $\frac{d}{da}(a + \sin a\cos a) = 2\cos^2 a$ and $\frac{d\theta}{du} = \frac{t\cos u}{\cos\theta}$,
\[
Y'(u) = \frac{2\cos^2 u - 2\cos^2\theta\cdot\frac{t\cos u}{\cos\theta}}{2\qt} = \frac{\cos u\,(\cos u - t\cos\theta)}{\qt}.
\]
Therefore, using~(i) for $X$,
\[
D' = XX' + YY' = \frac{\cos u\,(\cos u - t\cos\theta)}{\qt}\left[Y - \frac{(1 - t^2)\sin u\,(\cos u + t\cos\theta)}{2\qt(1 + t^2)}\right],
\]
and the bracket, multiplied by $2\qt$, equals (using $t\sin u\cos\theta = \sin\theta\cos\theta$)
\[
(u - \theta) + \Bigl(1 - \frac{1 - t^2}{1 + t^2}\Bigr)\sin u\cos u - \Bigl(1 + \frac{1 - t^2}{1 + t^2}\Bigr)\sin\theta\cos\theta = 2\qt W(u).
\]

\emph{(iii)} $W(0) = 0$ because $\theta = 0$ at $u = 0$. Put $p := 1 - t^2 \in (0, 1)$ and $q_0 := t^2\cos^2 u \ge 0$, so that $\cos^2\theta = 1 - t^2\sin^2 u = p + q_0$, $\sqrt{q_0} = t\cos u$, $\frac{d\theta}{du} = \frac{\sqrt{q_0}}{\cos\theta}$, $1 + t^2 = 2 - p$, $t^2\cos(2u) = 2q_0 + p - 1$ and $\cos(2\theta) = 2p + 2q_0 - 1$. Then
\begin{align*}
(1 + t^2)\cos\theta\cdot 2\qt W'(u)
&= (2 - p)\bigl(\cos\theta - \sqrt{q_0}\bigr) + 2(2q_0 + p - 1)\cos\theta - 2(2p + 2q_0 - 1)\sqrt{q_0}\\
&= (p + 4q_0)\cos\theta - (3p + 4q_0)\sqrt{q_0} = A_0\cos\theta + B_0,
\end{align*}
with $A_0 := p + 4q_0 > 0$ and $B_0 := -\sqrt{q_0}(3p + 4q_0) \le 0$. Expanding,
\begin{align*}
A_0^2\cos^2\theta - B_0^2 &= (p + 4q_0)^2(p + q_0) - q_0(3p + 4q_0)^2\\
&= \bigl(p^3 + 9p^2q_0 + 24pq_0^2 + 16q_0^3\bigr) - \bigl(9p^2q_0 + 24pq_0^2 + 16q_0^3\bigr) = p^3 > 0 .
\end{align*}
Since $A_0\cos\theta > 0$ and $-B_0 \ge 0$, this gives $A_0\cos\theta + B_0 > 0$, and as $\cos\theta > 0$ on $[0, \frac{\pi}{2}]$ (because $\sin\theta \le t < 1$), $W' > 0$ on $[0, \frac{\pi}{2}]$.

\emph{(iv)} Both $\cos u \ge 0$ and $t\cos\theta > 0$, so the sign of $\cos u - t\cos\theta$ is the sign of $\cos^2 u - t^2\cos^2\theta = (1 - t^2)\bigl(1 - (1 + t^2)\sin^2 u\bigr)$, which is positive iff $\sin^2 u < \frac{1}{1 + t^2} = \cos^2\alpha^*$, i.e.\ iff $u < u_*$, and zero iff $u = u_*$. At $u = u_*$: $\sin u_* = \cos\alpha^*$, hence $\sin\theta = t\cos\alpha^* = \sin\alpha^*$ and $\theta = \alpha^*$; so $X(u_*) = 0$ by~(i), and
\[
Y(u_*) = \frac{(\frac{\pi}{2} - \alpha^* + \cos\alpha^*\sin\alpha^*) - (\alpha^* + \sin\alpha^*\cos\alpha^*)}{2\qt} = \frac{\frac{\pi}{4} - \alpha^*}{\qt} = t
\]
by~\eqref{eq:L8-alpha-eq}. Thus $D(u_*) = \frac{1}{2}(0 + t^2 - t^2) = 0$.

\emph{(v)} By (ii)--(iv), $D' > 0$ on $(0, u_*)$ and $D' < 0$ on $(u_*, \frac{\pi}{2})$; as $D$ is continuous on $[0, \frac{\pi}{2}]$, $D(u) \le D(u_*) = 0$.

\emph{(vi)} We have $\chi_{\mathrm{cvx}}(s_F) = \langle (X, Y), N_{\mathrm{cvx}}(s_F) \rangle = X\cos\theta + Y\sin\theta$. By the definition of $W$ in the proof of~(ii) and $W(u) > 0$, $2\qt Y > \frac{1 - t^2}{1 + t^2}\sin u\,(\cos u + t\cos\theta)$; since $\sin\theta > 0$ and $\sin\theta = t\sin u$,
\begin{align*}
2\qt\chi_{\mathrm{cvx}}(s_F)
&> \frac{1 - t^2}{1 + t^2}\Bigl[\bigl(1 - (1 + t^2)\sin^2 u\bigr)\cos\theta + t\sin^2 u\,(\cos u + t\cos\theta)\Bigr]\\
&= \frac{1 - t^2}{1 + t^2}\Bigl[\cos^2 u\cos\theta + t\sin^2 u\cos u\Bigr]
= \frac{1 - t^2}{1 + t^2}\cos u\,\bigl(\cos u\cos\theta + t\sin^2 u\bigr) \ge 0 .
\end{align*}
By Theorem~\ref{thm:L7}(1), $\chi_{\mathrm{cvx}}$ has at most one root $u_d$ in $(0, L]$, is positive on $(0, u_d)$ and negative on $(u_d, L]$ (positive on $(0, L]$ if there is no root). Hence $\chi_{\mathrm{cvx}}(s_F) > 0$ implies $\chi_{\mathrm{cvx}} > 0$ on $(0, s_F]$.
\end{proof}

\subsection{Conclusion: Step~B}
\label{app:L8-stepB}
Let $\Hsp$ be any real Hilbert space ($\dim\Hsp \ge 1$), $f \in \FPLcvx(\Hsp)$, and $x_0 \in \Hsp$ with $f(x_0) > 0$, normalized as in Theorem~\ref{thm:L1}(2), with $\gamma = \gamma_*$. If $L = 0$, Theorem~\ref{thm:L1}(2) gives $f(x_1)/f(x_0) \le (\gamma_* - 1)^2 < t^2$ (the last inequality is proved in the ``Uniqueness and ordering'' paragraph of the proof of Theorem~\ref{thm:L8}(1)). If $L \in (0, 1/\qt]$, Lemma~\ref{app:lem:stepA}(vi) shows that $s_1 := s_F$ satisfies the hypothesis of Proposition~\ref{app:prop:cvx-reach}, so, by that proposition and Lemma~\ref{app:lem:stepA}(v),
\[
f(x_1) \le H_{\mathrm{cvx}}(s_F) \le t^2 f_0(L) = \tan^2\alpha^*\, f(x_0).
\]
Hence $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma_*, q; \Hsp) \le \tan^2\alpha^*$ in every real Hilbert space $\Hsp$. \qed

\begin{remark}
\label{app:rem:L7-2}
While the proof of Theorem~\ref{thm:L7}(2) establishes the involute reachability bound at the optimal parameter $s^*$, Proposition~\ref{app:prop:cvx-reach} supplies the elementary reachability bound at an arbitrary pre-detachment test parameter $s_1 \in (0, L)$ (such as $s_1 = s_F(L)$) without requiring the arrival-time construction.
\end{remark}

\section{Complete proof of Theorem~\ref{thm:L8}(2)(a),(b): the limits \texorpdfstring{$q \to 0^+$}{q->0+}}
\label{app:L8-q0}

This appendix completes the paragraphs ``Uniform $q \to 0^+$ involute limit'', ``Universal lower bound and stability'', ``Matching achievability at $\gamma^* = u^* - 1$'' and ``Cusp $8/3$ limit'' in the proof of Theorem~\ref{thm:L8}(2). In particular it makes explicit the uniformity in $L$ behind the sentence ``Uniform $O(q)$ convergence ensures \dots'', which is what allows the limit $q \to 0^+$ to be exchanged with the maximum over $L \in [0, 1/\qt]$.

\emph{Notation.} Throughout, $\lambda := \qt L \in (0, 1]$, so $L = \lambda/\qt$; $\varkappa := \sqrt{1 - \lambda^2}/\lambda \ge 0$; $\operatorname{inv}(x) := x - \arctan x$; $v(s) := \sqrt{\varkappa^2 + s/\lambda}$; and
\[
\Upsilon(v) := v - \operatorname{inv}(\varkappa) .
\]
A subscript $q$ marks the objects of Theorem~\ref{thm:L2} for the parameters $(q, \gamma, L)$, e.g.\ $\Rbar_q$, $\abar_q$, $\Theta_q$, $\zbar_q$, $T_q$, $N_q$, $\xi_q$, $\chi_q$, $H_q$, and $x_1 = (1 - \gamma)e_1$. For $\gamma \in (1, 2]$ and $\varkappa \ge 0$ put
\begin{gather*}
u(\gamma, \varkappa) := \sqrt{(1 + \gamma)^2(1 + \varkappa^2) - 1},\qquad
\Delta(\gamma, \varkappa) := \operatorname{inv}(u) - \operatorname{inv}(\varkappa),\\
H_1(\gamma, \varkappa) := \gamma(\gamma + 2)(1 + \varkappa^2) - 2\Delta(\gamma, \varkappa)^2 .
\end{gather*}

\subsection{The limit curve}
\label{app:q0-limit}
For $\lambda \in (0, 1]$, $\gamma \in (1, 2]$ and $s \ge 0$ define
\begin{gather*}
B_0(s) := 1 + \lambda s,\qquad P_0(s) := 1 - \lambda^2 + \lambda s,\qquad R_0(s) := 2\sqrt{B_0(s)},\qquad
\alpha_0(s) := \int_0^s \frac{\sqrt{P_0(r)}}{2B_0(r)}\,dr,\\
\beta_0(s) := \arcsin\frac{\lambda}{\sqrt{B_0(s)}},\qquad \Theta_0 := \alpha_0 - \beta_0,\qquad
\zbar_0 := (2 - R_0\cos\alpha_0,\ R_0\sin\alpha_0),\\
T_0 := (\sin\Theta_0, \cos\Theta_0),\quad N_0 := (\cos\Theta_0, -\sin\Theta_0),\quad
\xi_0 := \langle \zbar_0 - x_1, T_0 \rangle,\quad \chi_0 := \langle \zbar_0 - x_1, N_0 \rangle,\\
H_0'(s) := -\lambda + \xi_0(s),\qquad
G_0(s) := (1 + \gamma)R_0(s)\cos\alpha_0(s) - \tfrac{1}{2}(1 + \gamma)^2 - \tfrac{3}{2} - \lambda s .
\end{gather*}
(Here $H_0'$ is the name of a function; it is the limit of $H_q'$, see Lemma~\ref{app:lem:unif}.)

\begin{lemma}[Closed form of the limit curve]
\label{app:lem:limit}
Let $\lambda \in (0, 1]$, $\gamma \in (1, 2]$, and write $v = v(s)$, $\Upsilon = \Upsilon(v(s))$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $\alpha_0 = \operatorname{inv}(v) - \operatorname{inv}(\varkappa)$, $\beta_0 = \frac{\pi}{2} - \arctan v$, $\Theta_0 = \Upsilon - \frac{\pi}{2}$, $T_0 = (-\cos\Upsilon, \sin\Upsilon)$, $N_0 = (\sin\Upsilon, \cos\Upsilon)$.
\item $R_0\cos\alpha_0 = 2\lambda(\cos\Upsilon + v\sin\Upsilon)$, $\xi_0 = 2\lambda - (1 + \gamma)\cos\Upsilon$, $\chi_0 = (1 + \gamma)\sin\Upsilon - 2\lambda v$, $H_0' = \lambda - (1 + \gamma)\cos\Upsilon$, and $G_0' = -H_0'$.
\item Let $u := u(\gamma, \varkappa)$, $\Delta := \Delta(\gamma, \varkappa)$, $v_t := u - \Delta = \arctan u + \operatorname{inv}(\varkappa) > \varkappa$ and $s_t = s_t(\gamma, \lambda) := \lambda(v_t^2 - \varkappa^2) > 0$. Then $v(s_t) = v_t$, $\Upsilon(v_t) = \arctan u$, and
\begin{gather*}
H_0'(s_t) = 0,\qquad \chi_0(s_t) = \lambda(u - 2v_t),\qquad \Theta_0(s_t) = -\arctan\frac{1}{u} < 0,\\
\frac{2G_0(s_t)}{\lambda^2} = H_1(\gamma, \varkappa),\qquad
\zbar_{0,1}(s_t) = 2 - \frac{2\lambda^2}{1 + \gamma}(1 + u v_t).
\end{gather*}
\item $G_0(s) \le G_0(s_t)$ for all $s \ge 0$ with $\Upsilon(v(s)) \le \pi$; and $s_t \le \frac{\pi^2}{4} + \pi < 6$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} We have $P_0 = \lambda^2 v^2$ and $B_0 = \lambda^2(1 + v^2)$, so the integrand of $\alpha_0$ is $\frac{v}{2\lambda(1 + v^2)}$. The map $v \mapsto r = \lambda(v^2 - \varkappa^2)$ is a smooth increasing bijection of $[\varkappa, \infty)$ onto $[0, \infty)$ with $dr = 2\lambda v\,dv$, hence $\alpha_0(s) = \int_{\varkappa}^{v(s)} \frac{v^2}{1 + v^2}\,dv = \operatorname{inv}(v(s)) - \operatorname{inv}(\varkappa)$. Next $\lambda/\sqrt{B_0} = (1 + v^2)^{-1/2} = \cos(\arctan v)$, so $\beta_0 = \frac{\pi}{2} - \arctan v$ and $\Theta_0 = v - \operatorname{inv}(\varkappa) - \frac{\pi}{2} = \Upsilon - \frac{\pi}{2}$; the formulas for $T_0, N_0$ follow.

\emph{(ii)} Put $\psi := \arctan v$, so that $\alpha_0 = \Upsilon - \psi$ and $R_0 = 2\lambda\sqrt{1 + v^2} = 2\lambda\sec\psi$. Then $R_0\cos\alpha_0 = 2\lambda\sec\psi\cos(\Upsilon - \psi) = 2\lambda(\cos\Upsilon + v\sin\Upsilon)$. Since $\zbar_0 - 2e_1 = R_0(-\cos\alpha_0, \sin\alpha_0)$,
\[
\langle \zbar_0 - 2e_1, T_0 \rangle = R_0\cos(\Upsilon - \alpha_0) = R_0\cos\psi = 2\lambda,
\qquad
\langle \zbar_0 - 2e_1, N_0 \rangle = -R_0\sin(\Upsilon - \alpha_0) = -2\lambda v,
\]
and $\zbar_0 - x_1 = (\zbar_0 - 2e_1) + (1 + \gamma)e_1$ gives the formulas for $\xi_0$, $\chi_0$ and $H_0' = -\lambda + \xi_0$. Finally $\frac{d}{dv}\bigl[2\lambda(\cos\Upsilon + v\sin\Upsilon)\bigr] = 2\lambda v\cos\Upsilon$ (as $\frac{d\Upsilon}{dv} = 1$) and $\frac{ds}{dv} = 2\lambda v$ give $\frac{d}{ds}(R_0\cos\alpha_0) = \cos\Upsilon$ and $G_0' = (1 + \gamma)\cos\Upsilon - \lambda = -H_0'$.

\emph{(iii)} Since $(1 + \gamma)^2 > 1$, $u > \varkappa$, hence $v_t > \varkappa$ and $s_t > 0$; $v(s_t) = v_t$ and $\Upsilon(v_t) = v_t - \operatorname{inv}(\varkappa) = \arctan u$ hold by definition. From $1 + u^2 = (1 + \gamma)^2/\lambda^2$ we get $\cos\Upsilon(v_t) = \frac{\lambda}{1 + \gamma}$ and $\sin\Upsilon(v_t) = \frac{\lambda u}{1 + \gamma}$. Inserting into~(i)--(ii): $H_0'(s_t) = 0$, $\chi_0(s_t) = \lambda u - 2\lambda v_t$, $\Theta_0(s_t) = \arctan u - \frac{\pi}{2}$, $R_0(s_t)\cos\alpha_0(s_t) = \frac{2\lambda^2}{1 + \gamma}(1 + u v_t)$, and, using $\frac{(1 + \gamma)^2}{\lambda^2} = 1 + u^2$ and $\frac{1}{\lambda^2} = 1 + \varkappa^2$,
\begin{align*}
\frac{2G_0(s_t)}{\lambda^2} &= 4(1 + u v_t) - (1 + u^2) - 3(1 + \varkappa^2) - 2(v_t^2 - \varkappa^2)
= (u^2 - \varkappa^2) - 2(u - v_t)^2 .
\end{align*}
Here $u - v_t = \Delta$ and $u^2 - \varkappa^2 = \bigl((1 + \gamma)^2 - 1\bigr)(1 + \varkappa^2) = \gamma(\gamma + 2)(1 + \varkappa^2)$.

\emph{(iv)} $s \mapsto \Upsilon(v(s))$ is strictly increasing with $\Upsilon(v(0)) = \arctan \varkappa \in [0, \frac{\pi}{2})$, and $\cos$ is strictly decreasing on $[0, \pi]$. By~(ii), $G_0' = (1 + \gamma)\cos\Upsilon - \lambda$ is therefore strictly decreasing on $\{s : \Upsilon(v(s)) \le \pi\}$ and vanishes at $s_t$ (where $\Upsilon = \arctan u < \frac{\pi}{2}$), which gives the first claim. For the second, $v_t - \varkappa = \arctan u - \arctan \varkappa \in (0, \frac{\pi}{2})$ and $v_t + \varkappa \le \frac{\pi}{2} + 2\varkappa$, so $s_t \le \lambda\frac{\pi}{2}(\frac{\pi}{2} + 2\varkappa) \le \frac{\pi^2}{4} + \pi$ because $\lambda \varkappa \le 1$.
\end{proof}

\subsection{Uniform convergence with explicit constants}
\label{app:q0-unif}

\begin{lemma}[Uniform $O(\qt)$ convergence]
\label{app:lem:unif}
Fix $\lambda_{\min} \in (0, 1]$ and $S > 0$, and define
\begin{gather*}
C_P := \bigl(2 + \tfrac{3}{2}S\bigr)\sqrt{S/\lambda_{\min}},\qquad
C_\alpha := S\bigl(\tfrac{1}{2}C_P + \tfrac{1}{4}S^2\bigr),\qquad
C_\Theta := C_\alpha + \tfrac{\pi}{2}\bigl(S + \tfrac{1}{2}S^2 + C_P\bigr),\\
C_z := \tfrac{1}{2}S^2 + 2\sqrt{1 + S}\,C_\alpha,\qquad
C_\chi := C_z + \bigl(2\sqrt{1 + S} + 3\bigr)C_\Theta,\qquad
C_G := 3C_z + \tfrac{1}{2}S^2 .
\end{gather*}
Let $q \in (0, 1)$ satisfy $\qt \le \qt_0 := \min\bigl(1, \frac{\lambda_{\min}}{3S}\bigr)$, let $\lambda \in [\lambda_{\min}, 1]$, $L = \lambda/\qt$ and $\gamma \in (1, 2]$. Then $[0, S] \subset [0, L/3]$, and for every $s \in [0, S]$:
\begin{gather*}
|\Rbar_q - R_0| \le \tfrac{1}{2}S^2\,\qt,\qquad |\abar_q - \alpha_0| \le C_\alpha\qt,\qquad |\Theta_q - \Theta_0| \le C_\Theta\qt,\qquad \|\zbar_q - \zbar_0\|_2 \le C_z\qt,\\
\|T_q - T_0\|_2 \le C_\Theta\qt,\qquad \|N_q - N_0\|_2 \le C_\Theta\qt,\qquad |\xi_q - \xi_0| \le C_\chi\qt,\qquad |\chi_q - \chi_0| \le C_\chi\qt,\\
|H_q' - H_0'| \le (S + C_\chi)\qt,\qquad |G_q - G_0| \le C_G\qt,\quad\text{where } G_q(s) := f_0(L) - H_q(s).
\end{gather*}
Moreover
\begin{equation}
\label{app:eq:q0-ratio}
\frac{1 - H_q(s)/f_0(L)}{q} = \frac{2G_q(s)}{\lambda^2 + q(1 - \lambda^2)} .
\end{equation}
\end{lemma}

\begin{proof}
Since $\qt S \le \lambda_{\min}/3 \le \lambda/3$, $S \le L/3$. Put $B_q(s) := 1 + \lambda s - \frac{\qt}{2}s^2$ and $P_q(s) := 1 - \lambda^2 + \lambda s + 2\lambda\qt s - \qt(\frac{1}{2} + \qt)s^2$. By~\eqref{eq:Rbar-def} and Theorem~\ref{thm:L2}(1), with $\qt L = \lambda$,
\[
\Rbar_q = 2\sqrt{B_q},\qquad \Rbar_q' = \frac{2\qt(L - s)}{\Rbar_q} = \frac{\lambda - \qt s}{\sqrt{B_q}},\qquad
1 - \Rbar_q'^2 = \frac{B_q - (\lambda - \qt s)^2}{B_q} = \frac{P_q}{B_q},\qquad \abar_q' = \frac{\sqrt{P_q}}{2B_q},
\]
and $\abar_q(0) = 0$, $\Theta_q = \abar_q - \beta_q$ with $\beta_q := \arcsin\Rbar_q'$, $\sin\beta_q = (\lambda - \qt s)/\sqrt{B_q}$, $\cos\beta_q = \sqrt{P_q/B_q}$. Similarly $\sin\beta_0 = \lambda/\sqrt{B_0}$ and $\cos\beta_0 = \sqrt{P_0/B_0}$.

\emph{Elementary bounds on $[0, S]$.} From $\frac{\qt}{2}s^2 \le \frac{\lambda}{6}s$: $1 \le B_q \le B_0$ and $0 \le B_0 - B_q \le \frac{1}{2}S^2\qt$. From $\qt \le 1$ and $\qt S \le \lambda/3$: $\qt(\frac{1}{2} + \qt)s^2 \le \frac{3}{2}\qt S s \le \frac{\lambda}{2}s$, so $P_q \ge \frac{\lambda}{2}s$; also $P_0 \ge \lambda s$, $P_0 \le B_0$, and $|P_q - P_0| = \qt s\,|2\lambda - (\frac{1}{2} + \qt)s| \le (2 + \frac{3}{2}S)\qt s$. Hence, for $s > 0$,
\[
\bigl|\sqrt{P_q} - \sqrt{P_0}\bigr| = \frac{|P_q - P_0|}{\sqrt{P_q} + \sqrt{P_0}} \le \frac{(2 + \frac{3}{2}S)\qt s}{\sqrt{\lambda s}} \le C_P\qt,
\]
and this also holds at $s = 0$. Moreover $|\sqrt{B_q} - \sqrt{B_0}| \le \frac{1}{2}(B_0 - B_q) \le \frac{1}{4}S^2\qt$ and $\bigl|B_q^{-1/2} - B_0^{-1/2}\bigr| \le \frac{B_0 - B_q}{2\sqrt{B_0}} \le \frac{S^2\qt}{4\sqrt{B_0}}$.

\emph{$\Rbar$ and $\abar$.} $|\Rbar_q - R_0| = 2|\sqrt{B_q} - \sqrt{B_0}| \le \frac{1}{2}S^2\qt$. Next
\[
|\abar_q' - \alpha_0'| \le \frac{|\sqrt{P_q} - \sqrt{P_0}|}{2B_q} + \frac{\sqrt{P_0}\,(B_0 - B_q)}{2B_qB_0} \le \tfrac{1}{2}C_P\qt + \tfrac{1}{4}S^2\qt,
\]
using $\sqrt{P_0} \le \sqrt{B_0} \le B_0$; integrating from $0$ gives $|\abar_q - \alpha_0| \le C_\alpha\qt$.

\emph{$\beta$ and $\Theta$.} We have
\begin{align*}
|\sin\beta_q - \sin\beta_0| &\le \frac{\qt s}{\sqrt{B_q}} + \lambda\bigl|B_q^{-1/2} - B_0^{-1/2}\bigr| \le \bigl(S + \tfrac{1}{4}S^2\bigr)\qt,\\
|\cos\beta_q - \cos\beta_0| &\le \frac{|\sqrt{P_q} - \sqrt{P_0}|}{\sqrt{B_q}} + \sqrt{P_0}\,\bigl|B_q^{-1/2} - B_0^{-1/2}\bigr| \le \bigl(C_P + \tfrac{1}{4}S^2\bigr)\qt .
\end{align*}
For $\beta, \beta' \in [0, \frac{\pi}{2}]$, $|\beta - \beta'| \le \frac{\pi}{2}\cdot 2\bigl|\sin\frac{\beta - \beta'}{2}\bigr| = \frac{\pi}{2}\|(\cos\beta, \sin\beta) - (\cos\beta', \sin\beta')\|_2$ (because $|x| \le \frac{\pi}{2}|\sin x|$ for $|x| \le \frac{\pi}{2}$). Hence $|\beta_q - \beta_0| \le \frac{\pi}{2}(S + \frac{1}{2}S^2 + C_P)\qt$; this bound needs no lower bound on $\cos\beta$ and therefore covers the corner $\lambda = 1$, $s = 0$, where $\beta_q = \beta_0 = \frac{\pi}{2}$. Consequently $|\Theta_q - \Theta_0| \le C_\Theta\qt$, and $\|T_q - T_0\|_2, \|N_q - N_0\|_2 \le |\Theta_q - \Theta_0|$.

\emph{$\zbar$, $\xi$, $\chi$, $H'$, $G$.} Since $\zbar - 2e_1 = R(-\cos\alpha, \sin\alpha)$ for both curves, $\|\zbar_q - \zbar_0\|_2 \le |\Rbar_q - R_0| + R_0|\abar_q - \alpha_0| \le C_z\qt$ (as $R_0 \le 2\sqrt{1 + S}$). Also $\|\zbar_0 - x_1\|_2 \le R_0 + (1 + \gamma) \le 2\sqrt{1 + S} + 3$, so
\[
|\chi_q - \chi_0| \le \|\zbar_q - \zbar_0\|_2 + \|\zbar_0 - x_1\|_2\,\|N_q - N_0\|_2 \le C_\chi\qt,
\]
and likewise for $\xi$. Since $H_q' = -\qt(L - s) + \xi_q = -\lambda + \qt s + \xi_q$, $|H_q' - H_0'| \le (S + C_\chi)\qt$. Finally, $\|\zbar_q - x_1\|_2^2 = (1 + \gamma)^2 - 2(1 + \gamma)\Rbar_q\cos\abar_q + 4B_q$, $\frac{\qt}{2}(L - s)^2 = \frac{\qt}{2}L^2 - \lambda s + \frac{\qt}{2}s^2$ and $f_0(L) = \frac{1}{2} + \frac{\qt}{2}L^2$ give
\[
G_q(s) = f_0(L) - H_q(s) = (1 + \gamma)\Rbar_q\cos\abar_q - \tfrac{1}{2}(1 + \gamma)^2 - \tfrac{3}{2} - \lambda s + \tfrac{\qt}{2}s^2,
\]
so $|G_q - G_0| \le 3\,|\zbar_{q,1} - \zbar_{0,1}| + \frac{1}{2}S^2\qt \le C_G\qt$. Identity~\eqref{app:eq:q0-ratio} follows from $q f_0(L) = \frac{q}{2} + \frac{q\lambda^2}{2\qt} = \frac{1}{2}\bigl(\lambda^2 + q(1 - \lambda^2)\bigr)$.
\end{proof}

\subsection{The test-point bound and the small-\texorpdfstring{$\lambda$}{lambda} region}
\label{app:q0-test}

\begin{lemma}[Universal test-point bound]
\label{app:lem:test}
Let $q \in (0, 1)$, $\gamma \in (1, 2 - q)$, $L \in (0, 1/\qt]$, and let $s \in (0, s_{\mathrm{cut}}(L)]$ satisfy $\chi(s) > 0$. Then $\Eexact(\gamma, q, L) \le H(s)$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:L2}(3), $\chi > 0$ on $(0, u_d)$ and $\chi < 0$ on $(u_d, s_{\mathrm{cut}}]$ if the root $u_d \in (0, s_{\mathrm{cut}}]$ exists, and $\chi$ has no sign change on $(0, s_{\mathrm{cut}}]$ otherwise. Hence $s < u_d$ if $u_d$ exists; put $u_{\max} := \min(u_d, s_{\mathrm{cut}})$ ($:= s_{\mathrm{cut}}$ if $u_d$ does not exist), so $s \le u_{\max}$ and $\chi \ge 0$ on $(0, u_{\max}]$.

\emph{Branch~A.} Here $\Eexact = H(s^*)$ with $s^* \in (0, u_{\max})$ and $H'(s^*) = 0$. Since $H' = -\qt(L - \cdot) + \xi$ and $\xi' = 1 + \kappa\chi$, $H'' = 1 + \qt + \kappa\chi > 0$ on $(0, u_{\max}]$, so $H$ is convex on $[0, u_{\max}]$ and $H(s^*) = \min_{[0, u_{\max}]}H \le H(s)$.

\emph{Branch~B.} Here $u_d \in (0, s_{\mathrm{cut}})$, $R_d = \|\zbar(u_d) - x_1\|_2$, and $\Eexact = \min_{s' \in \R}\,e(s')$ with $e(s') := \frac{\qt}{2}(L - s')^2 + \frac{1}{2}(R_d + s' - u_d)^2$ (the minimum of this quadratic is attained at $s^*$ and equals $\frac{q}{2}(R_d + L - u_d)^2$). As $\zbar$ is unit-speed, $R_d \le \|\zbar(s) - x_1\|_2 + (u_d - s)$. If $R_d + s - u_d \ge 0$, then $\Eexact \le e(s) \le \frac{\qt}{2}(L - s)^2 + \frac{1}{2}\|\zbar(s) - x_1\|_2^2 = H(s)$. If $R_d + s - u_d < 0$, put $s'' := u_d - R_d \in (s, u_d)$; then $\Eexact \le e(s'') = \frac{\qt}{2}(L - s'')^2 \le \frac{\qt}{2}(L - s)^2 \le H(s)$.
\end{proof}

\begin{lemma}[Small-$\lambda$ region]
\label{app:lem:small-lambda}
For all $q \in (0, 1)$, $\gamma \in (1, 2 - q)$ and $L \in [0, 1/\qt]$, with $\lambda = \qt L$,
\[
\frac{1 - R(\gamma, q, L)}{q} \ge \frac{\gamma(2 - \gamma)}{q + \lambda^2} .
\]
In particular, for $\gamma = \gamma^* = u^* - 1$, $q \le \frac{1}{100}$ and $\lambda \le \frac{1}{5}$: $\frac{1 - R(\gamma^*, q, L)}{q} > 3.8 > c_{\mathrm{NCVX}}$.
\end{lemma}

\begin{proof}
For $L = 0$, $1 - R = 1 - (\gamma - 1)^2 = \gamma(2 - \gamma)$. Let $L > 0$. By Theorem~\ref{thm:L4}(2)--(3), $f := f_{q, L, u_0} \in \FPL(\R^2)$ has $f(e_1) = f_0(L)$, $\nabla f(e_1) = e_1$ and $f(x_1) = \Eexact(\gamma, q, L)$; it is normalized as in Theorem~\ref{thm:L1}(2) with parameter $L$, so~\eqref{eq:5line-ncvx} gives, with $D_\gamma := (1 + q)\gamma + 1 - q$,
\[
\Eexact - (\gamma - 1)^2 f_0(L) \le -\frac{\gamma\qt L^2}{2D_\gamma}P_{\mathrm{ncvx}}(\gamma, q).
\]
Since $1 - (\gamma - 1)^2 = \gamma(2 - \gamma)$ and $(2 - \gamma)D_\gamma + P_{\mathrm{ncvx}}(\gamma, q) = 2q\gamma$ (expand: $2(1 + q)\gamma + 2(1 - q) - (1 + q)\gamma^2 - (1 - q)\gamma + (1 + q)\gamma^2 - (1 + q)\gamma - 2(1 - q)$),
\[
f_0(L) - \Eexact \ge \frac{\gamma(2 - \gamma)}{2}\bigl(1 + \qt L^2\bigr) + \frac{\gamma\qt L^2}{2D_\gamma}P_{\mathrm{ncvx}}
= \frac{\gamma(2 - \gamma)}{2} + \frac{\gamma^2 q}{D_\gamma}\,\qt L^2 \ge \frac{\gamma(2 - \gamma)}{2},
\]
which is~\eqref{eq:L8-L5-slope}. Dividing by $q f_0(L) = \frac{1}{2}(\lambda^2 + q(1 - \lambda^2)) \le \frac{1}{2}(q + \lambda^2)$ gives the claim. For the last statement, $\gamma^* \in (\frac{9}{5}, \frac{19}{10})$ and $\gamma(2 - \gamma)$ is decreasing on $(1, 2)$, so $\gamma^*(2 - \gamma^*) > \frac{19}{100}$, while $q + \lambda^2 \le \frac{1}{20}$; and $c_{\mathrm{NCVX}} < \frac{509081}{168200} < 3.8$ by~\eqref{eq:L8-ustar}.
\end{proof}

\subsection{Minimization of \texorpdfstring{$H_1(\gamma^*, \cdot)$}{H1(gamma*,.)}}
\label{app:q0-H1}

\begin{lemma}
\label{app:lem:H1}
Let $\gamma \in (1, 2]$, $a := (1 + \gamma)^2 \in (4, 9]$, and regard $u = u(\gamma, \varkappa)$, $\Delta = \Delta(\gamma, \varkappa)$, $v_t = u - \Delta$ as functions of $\varkappa \ge 0$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $\varkappa \mapsto u - 2v_t$ is nondecreasing on $[0, \infty)$; hence $u - 2v_t \ge \sqrt{a - 1} - 2\arctan\sqrt{a - 1}$. For $\gamma = \gamma^*$ this gives $u - 2v_t > \frac{19}{100}$, and for $\gamma = 2$ it gives $u - 2v_t > \frac{1}{3}$, for all $\varkappa \ge 0$.
\item $\partial_\varkappa H_1(\gamma, \varkappa) = \dfrac{2\varkappa(u - \varkappa)}{1 + \varkappa^2}\,M(\varkappa)$ with $M(\varkappa) := u + \varkappa - 2\Delta$, and, if $a < 9$, $M'(\varkappa) > 0$ for all $\varkappa \ge 0$.
\item For $\gamma = \gamma^*$: $M(1/u^*) = 0$, and therefore $H_1(\gamma^*, \varkappa) \ge H_1(\gamma^*, 1/u^*) = c_{\mathrm{NCVX}}$ for all $\varkappa \ge 0$. Moreover, at $\varkappa = 1/u^*$: $u = u^*$, $\Delta = \frac{1 + (u^*)^2}{2u^*}$, $v_t = \frac{(u^*)^2 - 1}{2u^*}$, and $u - 2v_t = \frac{1}{u^*}$.
\item $\lim_{\varkappa \to \infty} H_1(2, \varkappa) = \frac{8}{3}$; more precisely, $H_1(2, \varkappa) = \frac{8}{3} + \frac{8}{81}\varkappa^{-2} + O(\varkappa^{-4})$ as $\varkappa \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $t := \varkappa^2$. We have $1 + u^2 = a(1 + \varkappa^2)$, $\frac{du}{d\varkappa} = \frac{a\varkappa}{u}$, $\operatorname{inv}'(x) = \frac{x^2}{1 + x^2}$, hence
\[
\frac{d\Delta}{d\varkappa} = \frac{u^2}{1 + u^2}\cdot\frac{a\varkappa}{u} - \frac{\varkappa^2}{1 + \varkappa^2} = \frac{\varkappa(u - \varkappa)}{1 + \varkappa^2},
\qquad
\frac{d}{d\varkappa}\arctan u = \frac{\varkappa}{u(1 + \varkappa^2)} .
\]

\emph{(i)} Since $u - 2v_t = u - 2\arctan u - 2\varkappa + 2\arctan \varkappa$,
\[
\frac{d}{d\varkappa}(u - 2v_t) = \frac{a\varkappa}{u} - \frac{2\varkappa}{u(1 + \varkappa^2)} - \frac{2\varkappa^2}{1 + \varkappa^2} = \frac{\varkappa}{u(1 + \varkappa^2)}\bigl[a(1 + t) - 2 - 2\varkappa u\bigr].
\]
Here $a(1 + t) - 2 > 0$ and $(a(1 + t) - 2)^2 - 4t(a(1 + t) - 1) = (a - 2)^2 + (2a(a - 4) + 4)t + a(a - 4)t^2 > 0$ (expand both sides; all coefficients are positive for $a > 4$), so the bracket is positive. At $\varkappa = 0$, $u = \sqrt{a - 1}$ and $v_t = \arctan u$. The function $x \mapsto x - 2\arctan x$ is increasing for $x \ge 1$. For $\gamma = \gamma^*$, $a = (u^*)^2 > \frac{196}{25}$ gives $\sqrt{a - 1} > 2.61$, and $\arctan(2.61) = \frac{\pi}{2} - \arctan\frac{1}{2.61} < 1.5708 - \bigl(\frac{1}{2.61} - \frac{1}{3 \cdot 2.61^3}\bigr) < 1.2065$, so $u - 2v_t > 2.61 - 2.413 > 0.19$. For $\gamma = 2$, $\sqrt{a - 1} = \sqrt{8} > 2.828$ and $\arctan\sqrt{8} < 1.5708 - \bigl(\frac{1}{\sqrt{8}} - \frac{1}{3 \cdot 8\sqrt{8}}\bigr) < 1.2320$, so $u - 2v_t > 2.828 - 2.464 > \frac{1}{3}$.

\emph{(ii)} Since $H_1 = (a - 1)(1 + \varkappa^2) - 2\Delta^2$ and $(a - 1)(1 + \varkappa^2) = u^2 - \varkappa^2 = (u - \varkappa)(u + \varkappa)$,
\[
\partial_\varkappa H_1 = 2(a - 1)\varkappa - \frac{4\Delta\,\varkappa(u - \varkappa)}{1 + \varkappa^2} = \frac{2\varkappa(u - \varkappa)}{1 + \varkappa^2}\bigl[(u + \varkappa) - 2\Delta\bigr].
\]
Writing $M = 3\varkappa - u + 2\arctan u - 2\arctan \varkappa$,
\[
M'(\varkappa) = 3 - \frac{a\varkappa}{u} + \frac{2\varkappa}{u(1 + \varkappa^2)} - \frac{2}{1 + \varkappa^2} = \frac{(3t + 1)u - \varkappa(at + a - 2)}{u(1 + \varkappa^2)},
\]
and $(3t + 1)^2u^2 - t(at + a - 2)^2 = (3t + 1)^2(a(t + 1) - 1) - t(at + a - 2)^2 = a(9 - a)t^3 + (9 - a)(2a - 1)t^2 + (10 - a)(a - 1)t + (a - 1)$, which is positive for $1 < a < 9$ and $t \ge 0$. Hence $(3t + 1)u > \varkappa(at + a - 2)$ and $M' > 0$.

\emph{(iii)} For $\gamma = \gamma^*$, $a = (u^*)^2 \in (4, 9)$. At $\varkappa = 1/u^*$: $u^2 = a(1 + \varkappa^2) - 1 = (u^*)^2$, so $u = u^*$, and
\[
M(1/u^*) = \frac{3}{u^*} - u^* + 2\arctan u^* - 2\arctan\frac{1}{u^*} = \frac{3}{u^*} - u^* + 4\arctan u^* - \pi = -2\phi(u^*) = 0
\]
by~\eqref{eq:L8-ustar}. By~(ii), $M < 0$ on $[0, 1/u^*)$ and $M > 0$ on $(1/u^*, \infty)$, and $u > \varkappa$; so $H_1(\gamma^*, \cdot)$ decreases on $[0, 1/u^*]$ and increases on $[1/u^*, \infty)$. At $\varkappa = 1/u^*$, $M = 0$ gives $\Delta = \frac{1}{2}(u + \varkappa) = \frac{1 + (u^*)^2}{2u^*}$, hence $v_t = u^* - \Delta = \frac{(u^*)^2 - 1}{2u^*}$, $u - 2v_t = \frac{1}{u^*}$, and
\[
H_1(\gamma^*, 1/u^*) = \bigl((u^*)^2 - 1\bigr)\frac{1 + (u^*)^2}{(u^*)^2} - \frac{(1 + (u^*)^2)^2}{2(u^*)^2} = \frac{((u^*)^2 - 3)((u^*)^2 + 1)}{2(u^*)^2} = c_{\mathrm{NCVX}} .
\]

\emph{(iv)} For $\gamma = 2$, $u = \sqrt{9\varkappa^2 + 8}$, so $u - 3\varkappa = \frac{8}{u + 3\varkappa} = \frac{4}{3\varkappa} + O(\varkappa^{-3})$, and $\arctan u - \arctan \varkappa = \arctan\frac{u - \varkappa}{1 + u\varkappa} = \frac{2}{3\varkappa} + O(\varkappa^{-3})$ as $\varkappa \to \infty$. Thus $\Delta = (u - \varkappa) - (\arctan u - \arctan \varkappa) = 2\varkappa + \frac{2}{3\varkappa} + O(\varkappa^{-3})$, $\Delta^2 = 4\varkappa^2 + \frac{8}{3} + O(\varkappa^{-2})$, and $H_1(2, \varkappa) = 8(1 + \varkappa^2) - 2\Delta^2 = \frac{8}{3} + O(\varkappa^{-2})$. \emph{Refinement of (iv).} Put $\varsigma := 1/\varkappa$ and $r(\varsigma) := \sqrt{9 + 8\varsigma^2}$, so that $u = r/\varsigma$, $u - \varkappa = (r - 1)/\varsigma$ and, since $\arctan x = \frac{\pi}{2} - \arctan\frac{1}{x}$ for $x > 0$, $\arctan u - \arctan\varkappa = \arctan\varsigma - \arctan(\varsigma/r)$. Hence $\varsigma\Delta = E(\varsigma)$ with \[ E(\varsigma) := r(\varsigma) - 1 - \varsigma\bigl(\arctan\varsigma - \arctan(\varsigma/r(\varsigma))\bigr), \] which is real-analytic and even on $|\varsigma| < 1$. From $r - 1 = 2 + \frac{4}{3}\varsigma^2 - \frac{8}{27}\varsigma^4 + O(\varsigma^6)$ and $\arctan\varsigma - \arctan(\varsigma/r) = \frac{2}{3}\varsigma - \frac{14}{81}\varsigma^3 + O(\varsigma^5)$ one gets $E(\varsigma) = 2 + \frac{2}{3}\varsigma^2 - \frac{10}{81}\varsigma^4 + O(\varsigma^6)$, so $E^2 = 4 + \frac{8}{3}\varsigma^2 - \frac{4}{81}\varsigma^4 + O(\varsigma^6)$ and \[ H_1(2, \varkappa) = 8 + \frac{8 - 2E(\varsigma)^2}{\varsigma^2} = \frac{8}{3} + \frac{8}{81}\,\varsigma^2 + O(\varsigma^4) = \frac{8}{3} + \frac{8}{81}\,\varkappa^{-2} + O(\varkappa^{-4}) . \]
\end{proof}

\subsection{Achievability at \texorpdfstring{$\gamma^*$}{gamma*}, uniformly in \texorpdfstring{$L$}{L}}
\label{app:q0-ach}

\begin{proposition}
\label{app:prop:q0-ach}
Let $C_\Theta, C_\chi, C_G$ be the constants of Lemma~\ref{app:lem:unif} for $\lambda_{\min} = \frac{1}{5}$ and $S = 6$, and let $q \in (0, \frac{1}{100}]$ satisfy $\qt \le \qt_1 := \min\bigl(\frac{1}{90}, \frac{1}{30C_\Theta}, \frac{1}{100C_\chi}\bigr)$. Then for \emph{every} $L \in [0, 1/\qt]$,
\begin{equation}
\label{app:eq:q0-ach}
\frac{1 - R(\gamma^*, q, L)}{q} \ge c_{\mathrm{NCVX}} - 4800\,q - 50\,C_G\,\qt .
\end{equation}
Consequently $\dfrac{1 - \rho_{\mathrm{PL}}(\gamma^*, q)}{q} = \min\limits_{L \in [0, 1/\qt]}\dfrac{1 - R(\gamma^*, q, L)}{q} \ge c_{\mathrm{NCVX}} - 4800\,q - 50\,C_G\,\qt$.
\end{proposition}

\begin{proof}
Note $\gamma^* < \frac{19}{10} < 2 - q$. Let $\lambda = \qt L$. If $\lambda \le \frac{1}{5}$, Lemma~\ref{app:lem:small-lambda} gives more than~\eqref{app:eq:q0-ach}. Let $\lambda \in [\frac{1}{5}, 1]$, so $\varkappa^2 = \lambda^{-2} - 1 \le 24$, and let $s_t = s_t(\gamma^*, \lambda)$, $u = u(\gamma^*, \varkappa)$, $v_t$ be as in Lemma~\ref{app:lem:limit}(iii). By Lemma~\ref{app:lem:limit}(iv), $s_t \in (0, 6)$, so Lemma~\ref{app:lem:unif} applies at $s = s_t$ (note $\frac{1}{90} = \frac{\lambda_{\min}}{3S}$).

\emph{$s_t$ is an admissible test point.} By Lemma~\ref{app:lem:H1}(i) and Lemma~\ref{app:lem:limit}(iii), $\chi_0(s_t) = \lambda(u - 2v_t) > \frac{1}{5}\cdot\frac{19}{100} > \frac{1}{50}$, hence $\chi_q(s_t) \ge \frac{1}{50} - C_\chi\qt > 0$. Since $u^2 < (u^*)^2 \cdot 25 < 14.5^2$, $\Theta_0(s_t) = -\arctan\frac{1}{u} < -\arctan\frac{1}{14.5} < -\frac{1}{15}$, hence $\Theta_q(s_t) \le -\frac{1}{15} + C_\Theta\qt < 0$. As $\Theta_q$ is increasing on $[0, L]$ and vanishes at $s_{\mathrm{cut}}(L)$ (Theorem~\ref{thm:L2}(1)--(2)), $s_t \in (0, s_{\mathrm{cut}}(L))$. By Lemma~\ref{app:lem:test}, $\Eexact(\gamma^*, q, L) \le H_q(s_t)$.

\emph{Evaluation.} By~\eqref{app:eq:q0-ratio}, Lemma~\ref{app:lem:unif}, Lemma~\ref{app:lem:limit}(iii) and Lemma~\ref{app:lem:H1}(iii), with $h := H_1(\gamma^*, \varkappa) \ge c_{\mathrm{NCVX}} > 0$,
\[
\frac{1 - R(\gamma^*, q, L)}{q} \ge \frac{1 - H_q(s_t)/f_0(L)}{q} = \frac{2G_q(s_t)}{\lambda^2 + q(1 - \lambda^2)}
\ge \frac{\lambda^2 h - 2C_G\qt}{\lambda^2(1 + q \varkappa^2)} \ge h\,(1 - q \varkappa^2) - \frac{2C_G\qt}{\lambda^2}.
\]
Finally $h \le \gamma^*(\gamma^* + 2)(1 + \varkappa^2) < 8 \cdot 25$, $\varkappa^2 \le 24$ and $\lambda^{-2} \le 25$ give $h\,q \varkappa^2 \le 4800\,q$ and $\frac{2C_G\qt}{\lambda^2} \le 50\,C_G\qt$; and $h \ge c_{\mathrm{NCVX}}$.

The last assertion follows from $\rho_{\mathrm{PL}}(\gamma^*, q) = \Phi(\gamma^*, q) = \max_{L \in [0, 1/\qt]}R(\gamma^*, q, L)$ (Theorem~\ref{thm:MAIN}).
\end{proof}

\begin{remark}
\label{app:rem:q0-exchange}
Proposition~\ref{app:prop:q0-ach} is the precise form of the sentence ``Uniform $O(q)$ convergence ensures $s_0^*(\gamma^*, \lambda) < s_{\mathrm{cut}}(L)$ and $\chi_q(s_0^*) > 0$ on $\lambda \in [1/5, 1]$'' of the main text: the error term in~\eqref{app:eq:q0-ach} does not depend on $L$, so the bound survives the maximum over $L$. The test point $s_t$ is the point called $s_0^*(\gamma^*, \lambda)$ in the main text (and $v_t$ is the main text's $v^*$); only its explicit definition in Lemma~\ref{app:lem:limit}(iii) is used, not its characterization as the unique root of $H_0'$.
\end{remark}

\subsection{Persistence of Branch~A}
\label{app:q0-persist}

\begin{lemma}
\label{app:lem:persist}
Let $\lambda \in (0, 1]$ and $\gamma_0 \in (1, 2]$ be such that $u(\gamma_0, \varkappa) - 2v_t(\gamma_0, \varkappa) > 0$, and let $s_t := s_t(\gamma_0, \lambda)$. Then there are $\delta \in (0, s_t)$, $\eta > 0$, $q_1 > 0$ and $C < \infty$, depending only on $(\lambda, \gamma_0)$, such that for all $q \in (0, q_1)$ and all $\gamma \in (1, 2 - q)$ with $|\gamma - \gamma_0| \le \eta$, the parameters $(\gamma, q, L = \lambda/\qt)$ lie in Branch~A of Theorem~\ref{thm:L2}(3), with
\[
u_0 = s^* \in (s_t - \delta, s_t + \delta),\qquad |u_0 - s_t| \le C(\qt + |\gamma - \gamma_0|),\qquad \Upsilon\bigl(v(s_t + \delta)\bigr) < \tfrac{\pi}{2}.
\]
\end{lemma}

\begin{proof}
All limit objects are taken at $\gamma_0$. By Lemma~\ref{app:lem:limit}(iii), $\chi_0(s_t) > 0$, $\Theta_0(s_t) < 0$ and $H_0'(s_t) = 0$. By continuity choose $\delta \in (0, s_t)$ with $\chi_0(s_t + \delta) > 0$ and $\Theta_0(s_t + \delta) < 0$, and put $S := s_t + \delta$. Then $\Upsilon(v(S)) = \Theta_0(S) + \frac{\pi}{2} < \frac{\pi}{2}$, so $H_0' = \lambda - (1 + \gamma_0)\cos\Upsilon$ is strictly increasing on $[0, S]$, and
\[
m := \min\bigl(-H_0'(s_t - \delta),\ H_0'(S),\ \chi_0(S),\ -\Theta_0(S)\bigr) > 0 .
\]
Apply Lemma~\ref{app:lem:unif} with $\lambda_{\min} := \lambda$ and this $S$, at $\gamma_0$. The curve $\zbar_q$ does not depend on $\gamma$, and $\chi_q^{\gamma} = \chi_q^{\gamma_0} + (\gamma - \gamma_0)N_{q,1}$, $\xi_q^{\gamma} = \xi_q^{\gamma_0} + (\gamma - \gamma_0)T_{q,1}$. Hence, for $\qt \le \qt_0$ and $s \in [0, S]$,
\[
|\chi_q^\gamma - \chi_0| \le C_\chi\qt + |\gamma - \gamma_0|,\qquad |(H_q^\gamma)' - H_0'| \le (S + C_\chi)\qt + |\gamma - \gamma_0|,\qquad |\Theta_q - \Theta_0| \le C_\Theta\qt .
\]
Let $\eta := \frac{m}{4}$ and let $q_1$ be so small that $\qt \le \qt_0$ and $(S + C_\chi + C_\Theta)\qt \le \frac{m}{4}$ for $q < q_1$. Then, for $q < q_1$ and $|\gamma - \gamma_0| \le \eta$:
$\Theta_q(S) < 0$, so $S < s_{\mathrm{cut}}(L)$; $\chi_q^\gamma(S) > 0$, so by Theorem~\ref{thm:L2}(3) $\chi_q^\gamma > 0$ on $(0, S]$ and $S < u_d$ if $u_d$ exists; and $(H_q^\gamma)'(s_t - \delta) < 0 < (H_q^\gamma)'(S)$. Put $u_{\max} := \min(u_d, s_{\mathrm{cut}}(L)) > S$. On $(0, u_{\max})$, $(H_q^\gamma)'' = 1 + \qt + \kappa\chi_q^\gamma \ge 1$.

Suppose the parameters were in Branch~B. Then $u_d \in (S, s_{\mathrm{cut}})$ and $(H_q^\gamma)'(u_d) = -\qt(L - u_d) + \xi(u_d) = R_d - \qt(L - u_d) \le 0$, contradicting $(H_q^\gamma)'(S) > 0$ and the monotonicity of $(H_q^\gamma)'$ on $(0, u_d]$. Hence Branch~A holds, and the unique root $s^* \in (0, u_{\max})$ of $(H_q^\gamma)'$ lies in $(s_t - \delta, S)$. Finally, since $(H_q^\gamma)'' \ge 1$ between $s^*$ and $s_t$,
\[
|s^* - s_t| \le \bigl|(H_q^\gamma)'(s_t) - (H_q^\gamma)'(s^*)\bigr| = \bigl|(H_q^\gamma)'(s_t) - H_0'(s_t)\bigr| \le (S + C_\chi)\qt + |\gamma - \gamma_0| . \qedhere
\]
\end{proof}

\subsection{The bound for all stepsizes and proof of \texorpdfstring{\eqref{eq:L8-speed-limit}}{the speed limit}}
\label{app:q0-all-gamma}

Let $\lambda^* := u^*/\sqrt{1 + (u^*)^2}$, so $\varkappa^* = 1/u^*$ and $1 + \gamma^* = u^*$, and $L_*(q) := \lambda^*/\qt$.

\begin{proposition}
\label{app:prop:q0-all}
There are $q_3 > 0$ and $C < \infty$ such that for all $q \in (0, q_3)$:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item $(\gamma^*, q, L_*(q))$ lies in Branch~A and $|u_0(q) - s_t(\gamma^*, \lambda^*)| \le C\qt$;
\item for every $\gamma \in [1, 2)$,
$\displaystyle \frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le c_{\mathrm{NCVX}} - \frac{(\gamma - \gamma^*)^2}{2(\lambda^*)^2} + C\qt$;
\item for every $\gamma \in (0, 1]$, $\displaystyle \frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le 2 < c_{\mathrm{NCVX}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} By Lemma~\ref{app:lem:H1}(iii), $u(\gamma^*, \varkappa^*) - 2v_t = 1/u^* > 0$, so Lemma~\ref{app:lem:persist} applies with $(\lambda, \gamma_0) = (\lambda^*, \gamma^*)$ and $\gamma = \gamma^*$. Let $\delta$, $S = s_t + \delta$ be as there, $s_t := s_t(\gamma^*, \lambda^*)$, and let $C_\bullet$ denote the constants of Lemma~\ref{app:lem:unif} for $(\lambda_{\min}, S) = (\lambda^*, S)$. In the rest of the proof $C$ denotes a constant depending only on $u^*$, whose value may change from line to line, and $q$ is assumed small.

\emph{Limit values.} By Lemma~\ref{app:lem:limit}(iii) and Lemma~\ref{app:lem:H1}(iii), at $(\gamma^*, \lambda^*)$ and $s = s_t$: $v_t = \frac{(u^*)^2 - 1}{2u^*}$,
\begin{gather*}
T_{0,1}(s_t) = -\cos\Upsilon(v_t) = -\frac{\lambda^*}{1 + \gamma^*} = -\frac{1}{\sqrt{1 + (u^*)^2}},\qquad
\tfrac{1}{2} - T_{0,1}(s_t)^2 = \frac{(u^*)^2 - 1}{2((u^*)^2 + 1)} > \frac{1}{4} + \frac{1}{10},\\
\zbar_{0,1}(s_t) = 2 - \frac{2(\lambda^*)^2}{u^*}\Bigl(1 + \frac{(u^*)^2 - 1}{2}\Bigr) = 2 - u^* = 1 - \gamma^*,\\
P_0(s_t) = (\lambda^* v_t)^2 = \frac{((u^*)^2 - 1)^2}{4(1 + (u^*)^2)} > 1.3,
\end{gather*}
where the two numerical inequalities use $(u^*)^2 \in (7.84, 8.41)$.

\emph{Values at $u_0 = u_0(q)$.} Put $z_\star := \zbar_q(u_0)$, $T_\star := T_q(u_0)$, $N_\star := N_q(u_0)$ and $\varepsilon_q := z_{\star,1} + \gamma^* - 1$. Since $\zbar_q$ is unit-speed, (i) and Lemma~\ref{app:lem:unif} give $|\varepsilon_q| \le |u_0 - s_t| + C_z\qt \le C\qt$. On $[s_t - \delta, S]$, $\Theta_q' = \kappa = \frac{2\qt + 1}{2\sqrt{P_q}} \le \frac{3}{2\sqrt{\lambda^*(s_t - \delta)/2}}$ (by~\eqref{eq:curvature}, $\smax = \Rbar_q\sqrt{1 - \Rbar_q'^2} = 2\sqrt{P_q}$, and $P_q \ge \frac{\lambda^*}{2}s$), so $|\Theta_q(u_0) - \Theta_0(s_t)| \le C\qt$ and $|T_{\star,1} - T_{0,1}(s_t)| \le C\qt$. Likewise $|P_q(u_0) - P_0(s_t)| \le C\qt$. Hence, for small $q$,
\begin{equation}
\label{app:eq:q0-star}
|\varepsilon_q| \le C\qt,\qquad \tfrac{1}{2} - T_{\star,1}^2 \ge \tfrac{1}{4},\qquad \sqrt{P_q(u_0)} \ge 1 .
\end{equation}

\emph{(ii)} Let $f_q^* := f_{q, L_*(q), u_0(q)} \in \FPL(\R^2)$ be the extremizer of Theorem~\ref{thm:L4} for $(\gamma^*, q, L_*(q))$, with $K := K_{u_0}$, $\tilde\psi := \tilde\psi_{q, L_*, u_0}$; it satisfies $f_q^*(e_1) = f_0(L_*)$ and $\nabla f_q^*(e_1) = e_1$. For $\gamma \in [1, 2)$ and $v \in K$ put
\[
Q_\gamma(v) := \tilde\psi(v) - \tfrac{1}{4}\|v\|_2^2 + \tfrac{1}{2}\|v - (1 - \gamma)e_1\|_2^2,
\qquad\text{so that}\qquad f_q^*\bigl((1 - \gamma)e_1\bigr) = \min_{v \in K}Q_\gamma(v)
\]
by~\eqref{eq:L4-f}, and
\begin{equation}
\label{app:eq:q0-Qshift}
Q_\gamma(v) = Q_{\gamma^*}(v) + (\gamma - \gamma^*)(v_1 + \gamma^* - 1) + \tfrac{1}{2}(\gamma - \gamma^*)^2 .
\end{equation}
On $K$, $Q_{\gamma^*}$ coincides with the $C^1$ function $Q_0(v) := \frac{\qt}{2}L_*^2 + v_1 + \frac{2\qt + 1}{4}t_+(v)^2 + \frac{1}{4}\|v\|_2^2 - (1 - \gamma^*)v_1 + \frac{1}{2}(1 - \gamma^*)^2$, and $Q_0 - \frac{1}{4}\|\cdot\|_2^2$ is convex. By (i) we are in Branch~A, where $s^* = u_0$ and the Moreau minimizer of Theorem~\ref{thm:L4}(3) is $v^* = z_\star$, with $Q_{\gamma^*}(z_\star) = \Eexact(\gamma^*, q, L_*) =: E_\star$; and the proof of Theorem~\ref{thm:L4}(3) shows $\langle \nabla Q_0(z_\star), T_\star \rangle = 0$ and $c_\sigma := \langle \nabla Q_0(z_\star), N_\star \rangle = \chi_q(u_0) + \frac{1}{2}\smax(u_0) \ge \sqrt{P_q(u_0)}$ (as $\chi_q(u_0) > 0$ in Branch~A). Write $v - z_\star = \tau T_\star + \sigma N_\star$; by Theorem~\ref{thm:L4}(1), $\sigma \ge 0$ for $v \in K$. Then, for $v \in K$,
\[
Q_{\gamma^*}(v) \ge E_\star + c_\sigma\sigma + \tfrac{1}{4}(\tau^2 + \sigma^2),
\]
and with~\eqref{app:eq:q0-Qshift}, $v_1 = z_{\star,1} + \tau T_{\star,1} + \sigma N_{\star,1}$ and $\frac{1}{4}\tau^2 + (\gamma - \gamma^*)T_{\star,1}\tau \ge -(\gamma - \gamma^*)^2T_{\star,1}^2$,
\[
Q_\gamma(v) \ge E_\star + (\gamma - \gamma^*)\varepsilon_q + \bigl(\tfrac{1}{2} - T_{\star,1}^2\bigr)(\gamma - \gamma^*)^2 + \sigma\bigl(c_\sigma + (\gamma - \gamma^*)N_{\star,1}\bigr).
\]
Since $|\gamma - \gamma^*| < 1$ (as $\gamma \in [1, 2)$ and $\gamma^* \in (1, 2)$), $|N_{\star,1}| \le 1$, and $c_\sigma \ge 1$ by~\eqref{app:eq:q0-star}, the last term is nonnegative. Hence, by~\eqref{app:eq:q0-star} and $|\gamma - \gamma^*| \le 1$,
\[
f_q^*\bigl((1 - \gamma)e_1\bigr) \ge E_\star + \tfrac{1}{4}(\gamma - \gamma^*)^2 - C\qt .
\]
As $\rho_{\mathrm{PL}}(\gamma, q) \ge f_q^*((1 - \gamma)e_1)/f_0(L_*)$ and $q f_0(L_*) = \frac{1}{2}\bigl((\lambda^*)^2 + q(1 - (\lambda^*)^2)\bigr) \in \bigl[\frac{(\lambda^*)^2}{2}, \frac{(\lambda^*)^2}{2}(1 + q/(u^*)^2)\bigr]$,
\begin{align*}
\frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} &\le \frac{f_0(L_*) - E_\star}{q f_0(L_*)} - \frac{(\gamma - \gamma^*)^2}{2(\lambda^*)^2(1 + q/(u^*)^2)} + \frac{2C\qt}{(\lambda^*)^2}\\
&\le \frac{f_0(L_*) - E_\star}{q f_0(L_*)} - \frac{(\gamma - \gamma^*)^2}{2(\lambda^*)^2} + C\qt .
\end{align*}
It remains to bound the first term. In Branch~A, $E_\star = H_q(u_0)$, and $G_q(u_0) = f_0(L_*) - E_\star > 0$ by~\eqref{eq:L8-L5-slope}; so by~\eqref{app:eq:q0-ratio}, Lemma~\ref{app:lem:unif}, $u_0 \in [0, S]$, $\Upsilon(v(S)) < \frac{\pi}{2}$ and Lemma~\ref{app:lem:limit}(iii)--(iv),
\begin{align*}
\frac{f_0(L_*) - E_\star}{q f_0(L_*)} &= \frac{2G_q(u_0)}{(\lambda^*)^2 + q(1 - (\lambda^*)^2)} \le \frac{2\bigl(G_0(u_0) + C_G\qt\bigr)}{(\lambda^*)^2}\\
&\le \frac{2G_0(s_t)}{(\lambda^*)^2} + C\qt = H_1(\gamma^*, 1/u^*) + C\qt = c_{\mathrm{NCVX}} + C\qt .
\end{align*}

\emph{(iii)} For any real Hilbert space $\Hsp$ ($\dim\Hsp \ge 1$) and unit vector $e_1 \in \Hsp$, the function $x \mapsto \frac{q}{2}\langle x, e_1 \rangle^2$ belongs to $\FPL(\Hsp)$ and gives $\rho_{\mathrm{PL}}(\gamma, q; \Hsp) \ge (1 - \gamma q)^2$, so $\frac{1 - \rho_{\mathrm{PL}}(\gamma, q; \Hsp)}{q} \le \gamma(2 - \gamma q) \le 2$; and $c_{\mathrm{NCVX}} > \frac{8}{3}$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:L8-speed-limit}]
By Proposition~\ref{app:prop:q0-ach}, $\frac{1 - \inf_\gamma\rho_{\mathrm{PL}}(\gamma, q)}{q} \ge \frac{1 - \rho_{\mathrm{PL}}(\gamma^*, q)}{q} \ge c_{\mathrm{NCVX}} - C\qt$, and by Proposition~\ref{app:prop:q0-all}, $\frac{1 - \inf_\gamma\rho_{\mathrm{PL}}(\gamma, q)}{q} = \sup_{\gamma \in (0, 2)}\frac{1 - \rho_{\mathrm{PL}}(\gamma, q)}{q} \le c_{\mathrm{NCVX}} + C\qt$ for small $q$. This proves the first limit. Let $\gamma(q) \in (0, 2)$ satisfy $\rho_{\mathrm{PL}}(\gamma(q), q) \le \inf_\gamma\rho_{\mathrm{PL}}(\gamma, q) + o(q)$. Then $\frac{1 - \rho_{\mathrm{PL}}(\gamma(q), q)}{q} \ge c_{\mathrm{NCVX}} - C\qt - o(1)$, which exceeds $2$ for small $q$; so $\gamma(q) > 1$ by Proposition~\ref{app:prop:q0-all}(iii), and Proposition~\ref{app:prop:q0-all}(ii) gives $\frac{(\gamma(q) - \gamma^*)^2}{2(\lambda^*)^2} \le 2C\qt + o(1) \to 0$.
\end{proof}

\subsection{The cusp limit \texorpdfstring{$8/3$}{8/3}}
\label{app:q0-cusp}
Let $\gamma_c := \gcusp(q) = \frac{2}{1 + q} \in (1, 2 - q)$.

\emph{Lower bound.} By~\eqref{eq:L8-L5-slope} (proved in Lemma~\ref{app:lem:small-lambda}) with $\gamma_c(2 - \gamma_c) = \frac{4q}{(1 + q)^2}$ and $D_{\gamma_c} = 3 - q$, and $q f_0(L) = \frac{q}{2}(1 + X)$ for $X := \qt L^2 \in [0, 1/\qt]$,
\[
\frac{1 - R(\gamma_c, q, L)}{q} \ge \frac{4}{(1 + q)^2}\cdot\frac{1 + \frac{2}{3 - q}X}{1 + X} .
\]
Since $\frac{2}{3 - q} < 1$, the right side is decreasing in $X$; at $X = 1/\qt = \frac{1 - q}{q}$ it equals $\frac{4}{(1 + q)^2}\bigl(q + \frac{2(1 - q)}{3 - q}\bigr) = \frac{4(2 - q)}{(1 + q)(3 - q)}$. Hence $\frac{1 - \rho_{\mathrm{PL}}(\gamma_c, q)}{q} \ge \frac{4(2 - q)}{(1 + q)(3 - q)} \to \frac{8}{3}$.

\emph{Upper bound.} Fix $\lambda \in (0, 1)$ (i.e.\ $\varkappa > 0$) and $\gamma_0 := 2$. By Lemma~\ref{app:lem:H1}(i), $u(2, \varkappa) - 2v_t > 0$, so Lemma~\ref{app:lem:persist} applies; let $\delta, \eta, q_1$, $S = s_t + \delta$ with $s_t = s_t(2, \lambda)$ be as there. For small $q$, $|\gamma_c - 2| = \frac{2q}{1 + q} \le \eta$, so $(\gamma_c, q, L = \lambda/\qt)$ lies in Branch~A with $u_0 \in [0, S]$ and $\Eexact = H_q(u_0)$; moreover $f_0(L) - \Eexact > 0$ by~\eqref{eq:L8-L5-slope}. Let $G_q^{\gamma}, G_0^{\gamma}$ denote the functions of Lemma~\ref{app:lem:unif} for the stepsize $\gamma$. Since $|\partial_\gamma G_0^\gamma(s)| = |R_0\cos\alpha_0 - (1 + \gamma)| \le 2\sqrt{1 + S} + 3$ and $G_0^{2}(s) \le G_0^{2}(s_t)$ on $[0, S]$ (Lemma~\ref{app:lem:limit}(iv)),
\[
\frac{1 - \rho_{\mathrm{PL}}(\gamma_c, q)}{q} \le \frac{1 - R(\gamma_c, q, L)}{q} = \frac{2G_q^{\gamma_c}(u_0)}{\lambda^2 + q(1 - \lambda^2)}
\le \frac{2}{\lambda^2}\Bigl(G_0^{2}(s_t) + \bigl(2\sqrt{1 + S} + 3\bigr)2q + C_G\qt\Bigr),
\]
so $\limsup_{q \to 0^+}\frac{1 - \rho_{\mathrm{PL}}(\gamma_c, q)}{q} \le \frac{2G_0^2(s_t)}{\lambda^2} = H_1(2, \varkappa)$ for every $\varkappa > 0$. Letting $\varkappa \to \infty$ and using Lemma~\ref{app:lem:H1}(iv) gives $\limsup \le \frac{8}{3}$. \qed

\section{Complete proof of Theorem~\ref{thm:L8}(2)(c): the limit \texorpdfstring{$q \to 1^-$}{q->1-}}
\label{app:L8-q1}

This appendix completes the paragraph on the well-conditioned $\pi^2/4$ limit in the proof of Theorem~\ref{thm:L8}(2), and the expansion of $\tan\alpha^*$ as $q \to 1^-$ in the ``Asymptotics'' paragraph of Part~(1), on which the lower bound rests. The $O(\cdot)$ statements of the main text are replaced by inequalities with explicit constants, valid uniformly in $L$.

\emph{Notation.} $\varepsilon \in (0, 10^{-3}]$, $q = 1 - \varepsilon$, $\qt = \frac{1 - \varepsilon}{\varepsilon}$, $\gamma_c := \gcusp(q) = \frac{2}{2 - \varepsilon} \in (1, 2 - q)$, $x_1 = (1 - \gamma_c)e_1$, and
\[
\eta_0 := 1 - \alpha_q = \frac{\varepsilon}{2 - \varepsilon} = \gamma_c - 1 = \frac{1}{2\qt + 1},\qquad
g(\phi) := \phi + \sin\phi\cos\phi,\qquad \Psi(\phi) := \cos^4\phi + g(\phi)^2 .
\]
Since $g' = 2\cos^2\phi$, $\Psi' = -4\cos^3\phi\sin\phi + 4g\cos^2\phi = 4\phi\cos^2\phi \ge 0$ on $[0, \frac{\pi}{2}]$, hence $\Psi \le \Psi(\frac{\pi}{2}) = \frac{\pi^2}{4}$ and $g \le \frac{\pi}{2}$ there. For $L \in (0, 1/\qt]$ put $\lambda := \qt L \in (0, 1]$, $a := A - 1 = \frac{\qt}{2}L^2 = \frac{\varepsilon\lambda^2}{2(1 - \varepsilon)}$ and $\phi_0 := \arcsin(cL) \in (0, \frac{\pi}{2}]$. We use the numerical facts, valid for $\varepsilon \le 10^{-3}$:
\begin{equation}
\label{app:eq:q1-num}
\begin{gathered}
\tfrac{\varepsilon}{2} \le \eta_0 \le 0.5003\,\varepsilon,\qquad
0.999 \le \alpha_q \le 1,\qquad
0 \le a \le 0.5006\,\varepsilon,\\
1 \le \sqrt{A} \le 1.0003,\qquad
\frac{0.998}{\varepsilon^2} \le c^2 = \frac{(1 - \varepsilon)(2 - \varepsilon)}{2\varepsilon^2 A} \le \frac{1}{\varepsilon^2}.
\end{gathered}
\end{equation}

\subsection{Lower bound}
\label{app:q1-lower}
Let $t := \tan\alpha^*(q) \in (0, 1)$. Equation~\eqref{eq:L8-alpha-eq} reads $\varepsilon(\frac{\pi}{4} - \arctan t) = (1 - \varepsilon)t$, i.e.
\[
t = \frac{\pi}{4}\varepsilon + \varepsilon\,(t - \arctan t).
\]
Since $0 < t - \arctan t < \frac{t^3}{3} < \frac{1}{3}$, first $t < 1.12\,\varepsilon$, and then $0 < t - \frac{\pi}{4}\varepsilon < \frac{\varepsilon t^3}{3} < 0.47\,\varepsilon^4$. Inserting $t = \frac{\pi}{4}\varepsilon + O(\varepsilon^4)$ into $t - \arctan t = \frac{t^3}{3} - \frac{t^5}{5} + O(t^7)$ gives $t = \frac{\pi}{4}\varepsilon + \frac{\pi^3}{192}\varepsilon^4 - \frac{\pi^5}{5120}\varepsilon^6 + O(\varepsilon^7)$ and $\frac{4t^2}{\varepsilon^2} = \frac{\pi^2}{4} + \frac{\pi^4}{96}\varepsilon^3 - \frac{\pi^6}{2560}\varepsilon^5 + O(\varepsilon^6)$. In particular $\tan^2\alpha^*(1 - \varepsilon)/(\varepsilon/2)^2 \ge \frac{\pi^2}{4}$, and by $\FPLcvx \subset \FPL$ and Theorem~\ref{thm:L8}(1)(a),
\begin{equation}
\label{app:eq:q1-lower}
\frac{\rho_{\mathrm{PL}}(\gamma_c, 1 - \varepsilon)}{(\varepsilon/2)^2} \ge \frac{\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma_c, 1 - \varepsilon)}{(\varepsilon/2)^2} \ge \frac{\tan^2\alpha^*(1 - \varepsilon)}{(\varepsilon/2)^2} \ge \frac{\pi^2}{4}.
\end{equation}

\subsection{Upper bound}
\label{app:q1-upper}

\begin{proposition}
\label{app:prop:q1-upper}
For every $\varepsilon \in (0, 10^{-3}]$ and every $L \in [0, 1/\qt]$,
\[
\frac{R(\gamma_c, 1 - \varepsilon, L)}{(\varepsilon/2)^2} \le \frac{\pi^2}{4} + 20\sqrt{\varepsilon}.
\]
Consequently $\rho_{\mathrm{PL}}^{\mathrm{cvx}}(\gamma_c, 1 - \varepsilon) \le \rho_{\mathrm{PL}}(\gamma_c, 1 - \varepsilon) \le (\varepsilon/2)^2\bigl(\frac{\pi^2}{4} + 20\sqrt{\varepsilon}\bigr)$, which together with~\eqref{app:eq:q1-lower} proves Theorem~\ref{thm:L8}(2)(c).
\end{proposition}

\begin{proof}
For $L = 0$, $R = (\gamma_c - 1)^2 = \eta_0^2 \le 1.01\,(\varepsilon/2)^2$. Let $L \in (0, 1/\qt]$.

\emph{Step 0 (identities).} As in Appendix~\ref{app:dichotomy-1}, $1 - c^2L^2 = (1 - \lambda^2)/A$, i.e.
\begin{equation}
\label{app:eq:q1-phi0}
1 - \lambda^2 = A\cos^2\phi_0 .
\end{equation}
Since $\zbar - x_1 = (\zbar - 2e_1) + (2 + \eta_0)e_1$, \eqref{eq:proj-identities} and~\eqref{eq:frenet-frame} give, for $s \in [0, L]$,
\begin{equation}
\label{app:eq:q1-chi-xi}
\begin{gathered}
\chi(s) = (2 + \eta_0)\cos\Theta(s) - \smax(s),\qquad
\xi(s) = 2\qt(L - s) + (2 + \eta_0)\sin\Theta(s),\\
\smax(s) = 2\sqrt{A}\sqrt{1 - c^2(L - s)^2} .
\end{gathered}
\end{equation}

\emph{Step 1 ($\abar(L)$).} By~\eqref{eq:F-def}--\eqref{eq:zbar-def}, $\abar(L) = F(L) = G(\phi_0)$ with $G(\phi) := \frac{\phi}{\sqrt{\alpha_q}} - \arctan(\sqrt{\alpha_q}\tan\phi)$ on $[0, \frac{\pi}{2})$, extended continuously to $\frac{\pi}{2}$; $G(0) = 0$ and
\[
G'(\phi) = \frac{1}{\sqrt{\alpha_q}} - \frac{\sqrt{\alpha_q}}{\cos^2\phi + \alpha_q\sin^2\phi} = \frac{\eta_0\cos^2\phi}{\sqrt{\alpha_q}\,(1 - \eta_0\sin^2\phi)} .
\]
Since $\alpha_q = 1 - \eta_0 \le 1 - \eta_0\sin^2\phi \le 1$ and $g' = 2\cos^2\phi$, integration gives
\begin{equation}
\label{app:eq:q1-abar}
\frac{\eta_0}{2\sqrt{\alpha_q}}\,g(\phi_0) \le \abar(L) \le \frac{\eta_0}{2\alpha_q^{3/2}}\,g(\phi_0),
\qquad\text{so}\qquad \frac{\varepsilon}{4}g(\phi_0) \le \abar(L) \le 0.3936\,\varepsilon
\end{equation}
by~\eqref{app:eq:q1-num} and $g \le \frac{\pi}{2}$.

\emph{Step 2 ($L - s_{\mathrm{cut}}$).} At $s = L$, $\Rbar'(L) = 0$, so $\Theta(L) = \abar(L)$, and $\Theta(s_{\mathrm{cut}}) = 0$. By~\eqref{eq:curvature}, $\Theta' = \kappa = \frac{1}{\eta_0\smax} \ge \frac{1}{2\eta_0\sqrt{A}}$. Hence $\abar(L) = \int_{s_{\mathrm{cut}}}^L\kappa \ge \frac{L - s_{\mathrm{cut}}}{2\eta_0\sqrt{A}}$ and, by~\eqref{app:eq:q1-num}--\eqref{app:eq:q1-abar},
\begin{equation}
\label{app:eq:q1-scut}
0 < L - s_{\mathrm{cut}} \le 2\sqrt{A}\,\eta_0\,\abar(L) \le 0.394\,\varepsilon^2 \le \varepsilon^2 .
\end{equation}

\emph{Step 3 (test point).} Define
\[
s_{\mathrm{test}} := s_{\mathrm{cut}}\ \text{ if } \lambda^2 < \alpha_q \text{ (Case~I)},\qquad
s_{\mathrm{test}} := s_{\mathrm{cut}} - \varepsilon^{7/4}\ \text{ if } \lambda^2 \ge \alpha_q \text{ (Case~II)}.
\]
We claim $s_{\mathrm{test}} \in (0, s_{\mathrm{cut}}]$, $\chi(s_{\mathrm{test}}) > 0$ and $L - s_{\mathrm{test}} \le 2\varepsilon^{7/4}$.

At $s_{\mathrm{cut}}$, \eqref{app:eq:q1-chi-xi} and $2\sqrt{A} \le 2 + a$ give
\[
\chi(s_{\mathrm{cut}}) = 2 + \eta_0 - \smax(s_{\mathrm{cut}}) \ge \eta_0 - a = \varepsilon\Bigl(\frac{1}{2 - \varepsilon} - \frac{\lambda^2}{2(1 - \varepsilon)}\Bigr) = \frac{\varepsilon\,(\alpha_q - \lambda^2)}{2(1 - \varepsilon)} .
\]
\emph{Case~I.} Then $\chi(s_{\mathrm{cut}}) > 0$, and the claim holds by~\eqref{app:eq:q1-scut}.

\emph{Case~II.} Now $\chi(s_{\mathrm{cut}}) \ge -\frac{\varepsilon(1 - \alpha_q)}{2(1 - \varepsilon)} = -\frac{\varepsilon^2}{2(1 - \varepsilon)(2 - \varepsilon)} \ge -0.26\,\varepsilon^2$. By~\eqref{app:eq:q1-phi0}, $\cos^2\phi_0 \le 1 - \lambda^2 \le \eta_0 < \frac{1}{2}$, so $\phi_0 > \frac{\pi}{4}$ and $g(\phi_0) > \frac{\pi}{4} + \frac{1}{2} > 1.28$. On $[s_{\mathrm{cut}}, L]$ we have $c(L - s) \le \varepsilon$ by~\eqref{app:eq:q1-scut} and~\eqref{app:eq:q1-num}, so $\smax \ge 2(1 - \varepsilon^2)$, $\kappa \le \frac{1}{2\eta_0(1 - \varepsilon^2)}$, and therefore, by~\eqref{app:eq:q1-abar},
\[
L - s_{\mathrm{cut}} \ge 2\eta_0(1 - \varepsilon^2)\abar(L) \ge \tfrac{1}{4}\varepsilon^2(1 - \varepsilon^2)\,g(\phi_0) \ge 0.319\,\varepsilon^2,
\qquad
2\qt(L - s_{\mathrm{cut}}) \ge 0.637\,\varepsilon .
\]
Also $L = \lambda/\qt \ge 0.999\,\varepsilon$ and $\varepsilon^{7/4} \le 0.006\,\varepsilon$, so $s_{\mathrm{test}} \ge L - \varepsilon^2 - \varepsilon^{7/4} > 0$ and $L - s_{\mathrm{test}} \le \varepsilon^2 + \varepsilon^{7/4} \le 2\varepsilon^{7/4}$. On $[s_{\mathrm{test}}, s_{\mathrm{cut}}]$: $c(L - s) \le 2\varepsilon^{3/4}$, so $\smax \ge 2(1 - 4\varepsilon^{3/2})$ and
\[
\frac{0.999}{\varepsilon} \le \frac{1}{2\eta_0\sqrt{A}} \le \kappa \le \kappa_{\max} := \frac{2\qt + 1}{2(1 - 4\varepsilon^{3/2})},
\qquad
|\sin\Theta(s)| \le |\Theta(s)| = \int_s^{s_{\mathrm{cut}}}\kappa \le \kappa_{\max}(s_{\mathrm{cut}} - s).
\]
Since $(2 + \eta_0)(2\qt + 1) = 2(2\qt + 1) + 1$, we have $(2 + \eta_0)\kappa_{\max} = \frac{2\qt + 3/2}{1 - 4\varepsilon^{3/2}}$ and
\[
2\qt - (2 + \eta_0)\kappa_{\max} = -\frac{8\qt\varepsilon^{3/2} + \frac{3}{2}}{1 - 4\varepsilon^{3/2}} \ge -\frac{8\sqrt{\varepsilon} + \frac{3}{2}}{1 - 4\varepsilon^{3/2}} \ge -1.76 .
\]
Hence, by~\eqref{app:eq:q1-chi-xi}, for $s \in [s_{\mathrm{test}}, s_{\mathrm{cut}}]$,
\[
\xi(s) \ge 2\qt(L - s_{\mathrm{cut}}) + (s_{\mathrm{cut}} - s)\bigl[2\qt - (2 + \eta_0)\kappa_{\max}\bigr] \ge 0.637\,\varepsilon - 1.76\,\varepsilon^{7/4} \ge 0.6\,\varepsilon .
\]
Since $\chi' = -\kappa\xi$,
\[
\chi(s_{\mathrm{test}}) = \chi(s_{\mathrm{cut}}) + \int_{s_{\mathrm{test}}}^{s_{\mathrm{cut}}}\kappa\,\xi\,ds \ge -0.26\,\varepsilon^2 + \varepsilon^{7/4}\cdot\frac{0.999}{\varepsilon}\cdot 0.6\,\varepsilon > 0 .
\]
This proves the claim. By Lemma~\ref{app:lem:test} and $f_0(L) \ge \frac{1}{2}$,
\begin{equation}
\label{app:eq:q1-R}
R(\gamma_c, 1 - \varepsilon, L) \le \frac{H(s_{\mathrm{test}})}{f_0(L)} \le \qt(L - s_{\mathrm{test}})^2 + \|\zbar(s_{\mathrm{test}}) - x_1\|_2^2 .
\end{equation}

\emph{Step 4 (the point $\zbar(L)$).} Since $\Rbar(L) = 2\sqrt{A}$, $\zbar(L) - x_1 = (X_L, Y_L)$ with $X_L := 2 + \eta_0 - 2\sqrt{A}\cos\abar(L)$ and $Y_L := 2\sqrt{A}\sin\abar(L)$. From $a - \frac{a^2}{4} \le 2\sqrt{1 + a} - 2 \le a$ and $1 - \frac{x^2}{2} \le \cos x \le 1$,
\begin{gather*}
\eta_0 - a \le X_L \le \eta_0 - a + \tfrac{1}{4}a^2 + \sqrt{A}\,\abar(L)^2,\\
\eta_0 - a - \frac{\varepsilon}{2}(1 - \lambda^2) = \frac{\varepsilon^2}{2}\Bigl(\frac{1}{2 - \varepsilon} - \frac{\lambda^2}{1 - \varepsilon}\Bigr) \in \bigl[-0.26\,\varepsilon^2,\ 0.26\,\varepsilon^2\bigr],
\end{gather*}
so by~\eqref{app:eq:q1-num}--\eqref{app:eq:q1-abar}, $|X_L - \frac{\varepsilon}{2}(1 - \lambda^2)| \le \varepsilon^2$; with~\eqref{app:eq:q1-phi0}, $|X_L| \le \frac{\varepsilon}{2}(A\cos^2\phi_0 + 2\varepsilon)$. By~\eqref{app:eq:q1-abar},
\[
0 \le Y_L \le 2\sqrt{A}\,\abar(L) \le \frac{\varepsilon}{2}\cdot\frac{2\sqrt{A}}{(2 - \varepsilon)\alpha_q^{3/2}}\,g(\phi_0) \le \frac{\varepsilon}{2}\,(1 + 2.3\,\varepsilon)\,g(\phi_0),
\]
because $\frac{2}{2 - \varepsilon} \le 1 + 0.51\varepsilon$, $\sqrt{A} \le 1 + 0.26\varepsilon$ and $\alpha_q^{-3/2} \le (1 - \varepsilon)^{-3/2} \le 1 + 1.51\varepsilon$. Using $A^2 \le 1 + 5\varepsilon$, $(1 + 2.3\varepsilon)^2 \le 1 + 5\varepsilon$, $4\varepsilon A + 4\varepsilon^2 \le 4.01\,\varepsilon$ and $\Psi \le \frac{\pi^2}{4} < 2.47$,
\[
\frac{\|\zbar(L) - x_1\|_2^2}{(\varepsilon/2)^2} \le (A\cos^2\phi_0 + 2\varepsilon)^2 + (1 + 5\varepsilon)g(\phi_0)^2 \le (1 + 5\varepsilon)\Psi(\phi_0) + 4.01\,\varepsilon \le \Psi(\phi_0) + 17\,\varepsilon .
\]

\emph{Step 5 (conclusion).} Since $\zbar$ is unit-speed, $\|\zbar(s_{\mathrm{test}}) - x_1\|_2 \le \|\zbar(L) - x_1\|_2 + 2\varepsilon^{7/4}$, so with $\sqrt{\Psi(\phi_0) + 17\varepsilon} \le 1.58$,
\[
\frac{\|\zbar(s_{\mathrm{test}}) - x_1\|_2^2}{(\varepsilon/2)^2} \le \Bigl(\sqrt{\Psi(\phi_0) + 17\varepsilon} + 4\varepsilon^{3/4}\Bigr)^2 \le \Psi(\phi_0) + 17\,\varepsilon + 12.7\,\varepsilon^{3/4} + 16\,\varepsilon^{3/2} \le \Psi(\phi_0) + 3\sqrt{\varepsilon},
\]
where the last step uses $\varepsilon \le 10^{-3}$. Moreover $\qt(L - s_{\mathrm{test}})^2 \le \frac{4\varepsilon^{7/2}}{\varepsilon} = 16\sqrt{\varepsilon}\,(\varepsilon/2)^2$. Inserting both bounds into~\eqref{app:eq:q1-R} gives $R(\gamma_c, 1 - \varepsilon, L)/(\varepsilon/2)^2 \le \Psi(\phi_0) + 19\sqrt{\varepsilon} \le \frac{\pi^2}{4} + 20\sqrt{\varepsilon}$. The last assertion of the proposition follows from $\rho_{\mathrm{PL}}(\gamma_c, q) = \max_{L \in [0, 1/\qt]}R(\gamma_c, q, L)$ (Theorem~\ref{thm:MAIN}) and $\FPLcvx \subset \FPL$.
\end{proof}

\begin{remark}
\label{app:rem:q1}
The small step-back by $\varepsilon^{7/4}$ in Case~II ($\lambda^2 \ge \alpha_q$) is necessary because $\chi(s_{\mathrm{cut}})$ can become negative of order $O(\varepsilon^2)$ near $\lambda = 1$, whereas backing off by $\varepsilon^{7/4}$ restores $\chi(s_{\mathrm{test}}) > 0$ via $\chi' = -\kappa\xi$ while perturbing $H/(\varepsilon/2)^2$ by at most $O(\sqrt{\varepsilon})$. Working directly in terms of $\phi_0 = \arcsin(cL)$ makes~\eqref{app:eq:q1-phi0} exact and avoids comparing $\phi_0$ with $\arcsin\lambda$.
\end{remark}

\end{document}